\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{6c685222d17fec5aa4426c93216114048e85e8a33f82b77b49980dbe0e7e0412}
\newcommand{\revB}{fa8e3ac9b866e5e6d2b2c1b09b05658c3fffd9d61034703567d8ef6352d5c50d}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Zm}[1]{\mathbb Z/#1}
\newcommand{\nset}[1]{[#1]}
\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\lone}[1]{\lvert #1\rvert_1}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\cho}{choice}
\DeclareMathOperator{\dfct}{def}
\DeclareMathOperator{\chg}{chg}
\DeclareMathOperator{\skp}{sk}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\bx}{box}

\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\MinOut}{MinOut}
\DeclareMathOperator{\lev}{lev}
\DeclareMathOperator{\piv}{piv}
\DeclareMathOperator{\Good}{Good}
\DeclareMathOperator{\hbx}{hbox}

\DeclareMathOperator{\Piv}{Piv}
\DeclareMathOperator{\pbd}{pbd}
\DeclareMathOperator{\cell}{cell}
\DeclareMathOperator{\ms}{ms}
\DeclareMathOperator{\seam}{seam}
\DeclareMathOperator{\prism}{prism}
\DeclareMathOperator{\stp}{st}
\DeclareMathOperator{\SecOK}{SecOK}
\DeclareMathOperator{\emb}{emb}

\DeclareMathOperator{\cost}{cost}
\DeclareMathOperator{\Closable}{Cl}
\DeclareMathOperator{\InBox}{InBox}
\DeclareMathOperator{\wrap}{wrap}
\DeclareMathOperator{\rep}{rep}
\DeclareMathOperator{\SubBox}{SubBox}
\DeclareMathOperator{\Unsplit}{Unsplit}
\DeclareMathOperator{\Holds}{At}
\DeclareMathOperator{\Sat}{Sat}
\DeclareMathOperator{\nrmA}{nrm}
\DeclareMathOperator{\CanAt}{Can}
\DeclareMathOperator{\expand}{exp}
\DeclareMathOperator{\baseA}{base}
\DeclareMathOperator{\descA}{desc}

\newcommand{\wrd}[1]{\overline{#1}}
\DeclareMathOperator{\wsum}{ws}
\DeclareMathOperator{\blk}{blk}
\DeclareMathOperator{\canon}{can}
\newcommand{\chart}[1]{\chi_{#1}}
\DeclareMathOperator{\Bad}{Bad}
\DeclareMathOperator{\Clean}{Clean}
\DeclareMathOperator{\Near}{Near}
\DeclareMathOperator{\ball}{ball}
\DeclareMathOperator{\Ret}{Ret}
\DeclareMathOperator{\red}{red}

\DeclareMathOperator{\latC}{\Lambda^{\circ}}
\DeclareMathOperator{\levC}{b}
\DeclareMathOperator{\hiC}{hi}
\DeclareMathOperator{\coords}{coords}
\DeclareMathOperator{\region}{reg}
\DeclareMathOperator{\repOf}{reps}
\DeclareMathOperator{\piC}{\pi^{\circ}}
\DeclareMathOperator{\repP}{reps^{+}}
\DeclareMathOperator{\Dup}{Dup}
\DeclareMathOperator{\uniq}{uniq}
\DeclareMathOperator{\boxA}{boxA}
\DeclareMathOperator{\nbA}{nbA}
\DeclareMathOperator{\xexp}{xexp}
\DeclareMathOperator{\dupA}{dupA}
\DeclareMathOperator{\nbX}{nbA^{\ast}}
\DeclareMathOperator{\atomsX}{atoms}
\DeclareMathOperator{\newC}{new}

\DeclareMathOperator{\Sep}{Sep}
\DeclareMathOperator{\scl}{sc}
\DeclareMathOperator{\cand}{cand}
\DeclareMathOperator{\covS}{cov}
\DeclareMathOperator{\cent}{cent}
\DeclareMathOperator{\centres}{Cent}
\DeclareMathOperator{\costC}{cost^{\circ}}
\DeclareMathOperator{\piece}{piece}
\DeclareMathOperator{\prevC}{prev}
\DeclareMathOperator{\jOf}{lv}
\DeclareMathOperator{\cfC}{cf}
\DeclareMathOperator{\uncov}{unc}

\DeclareMathOperator{\stair}{stair}
\DeclareMathOperator{\CleanLine}{CL}
\DeclareMathOperator{\zact}{act}
\newcommand{\orb}[1]{O(#1)}

\newcommand{\cgam}{\mathrm c_{\gamma}}
\newcommand{\cbet}{\mathrm c_{\beta}}
\newcommand{\calp}{\mathrm c_{\alpha}}
\newcommand{\cmu}{\mathrm c_{\mu}}
\newcommand{\cQ}{\mathrm c_{Q}}
\newcommand{\ctwo}{\mathrm c_{2}}
\newcommand{\cK}{\mathrm c_{K}}
\newcommand{\cseam}[1]{\mathrm c_{\sigma}(#1)}
\newcommand{\csg}{\mathrm c_{\mathrm{sg}}}
\newcommand{\ckD}{\mathrm c_{D}}
\newcommand{\cnD}[1]{\mathrm n_{D}(#1)}
\newcommand{\ccl}[3]{\mathrm c_{\mathrm{cl}}(#1,#2,#3)}
\newcommand{\crad}[1]{\mathrm r(#1)}
\newcommand{\czero}{\mathrm c_{0}}
\newcommand{\cone}{\mathrm c_{1}}
\newcommand{\ckap}{\mathrm c_{\kappa}}
\newcommand{\caB}{\mathrm c_{a}}
\newcommand{\ckX}[1]{\mathrm k_{X}(#1)}
\newcommand{\cys}[1]{\mathrm y(#1)}
\newcommand{\cyB}{\mathrm c_{y}}
\newcommand{\ckP}{\mathrm c_{P}}
\newcommand{\cnNb}{\mathrm n_{\mathrm{nb}}}
\newcommand{\cnTot}{\mathrm n_{\mathrm{tot}}}
\newcommand{\cvol}{\mathrm c_{\mathrm{vol}}}
\newcommand{\csum}{\mathrm c_{\Sigma}}
\newcommand{\cC}{\mathrm c_{C}}
\newcommand{\cD}{\mathrm C_{d}}

\DeclareMathOperator{\tor}{tor}
\newcommand{\frel}[1]{\mathrm F_{#1}}
\DeclareMathOperator{\Rel}{Rel}
\newcommand{\ordv}[2]{o^{#1,#2}}
\DeclareMathOperator{\TorS}{T}
\DeclareMathOperator{\tsm}{ts}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\vol}{vol}
\newcommand{\restr}[2]{#1|_{#2}}
\DeclareMathOperator{\Far}{Far}
\DeclareMathOperator{\Hull}{Hull}
\newcommand{\cR}[3]{\mathrm c_{#1,#2,#3}}
\newcommand{\cA}[3]{\mathrm C_{#1,#2,#3}}
\DeclareMathOperator{\Dev}{Dev}
\DeclareMathOperator{\Ca}{Ca}
\DeclareMathOperator{\Av}{Av}
\DeclareMathOperator{\val}{val}
\newcommand{\twc}{\vartheta}
\newcommand{\ind}[1]{\mathbf 1[#1]}

\title{Almost commuting permutations are close to commuting permutations with the optimal exponent}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Almost commuting permutations with the optimal exponent}

\hypersetup{
  pdftitle={Almost commuting permutations are close to commuting permutations with the optimal exponent},
  pdfauthor={Yifeng Li},
  pdfsubject={For every d >= 2 there is a constant C such that every d-tuple s of permutations of \{0,...,n-1\} has a pairwise commuting d-tuple t of permutations of the same set with changes(s,t)\textasciicircum d <= C n\textasciicircum(d-1) def(s), where changes(s,t) is the number of pairs (i,x) such that the i-th permutations of s and t differ at x, and def(s) is the number of triples (x,i,j) with i < j such that the i-th and j-th permutations of s do not commute at x; in normalised Hamming distance, d-tuples with commutator defect delta are within O(delta\textasciicircum(1/d)) of commuting d-tuples; Becker and Mosheiff proved this with an exponent 1/D(d), D(d) growing exponentially in d, and showed with permutations of the nonzero points of (Z/k)\textasciicircum d that no exponent larger than 1/d is possible; for k >= 2 these permutations satisfy k\textasciicircum(d-1) <= 8(d+1) changes(s,t) for every commuting d-tuple t, a weaker constant than theirs, and from the two inequalities the exponent 1/d is optimal, the stability rate of the commutator relators of Z\textasciicircum d is of order exactly delta\textasciicircum(1/d) as delta tends to 0, and their degree of polynomial stability equals d, with the infimum in its definition attained; for m, l in N and q(0), ..., q(l-1) >= 1, every (m+l)-tuple s of permutations of \{0,...,n-1\} has corrections t on the same set satisfying all relations of the standard presentation of Z\textasciicircum m x Z/q(0) x ... x Z/q(l-1) with changes(s,t)\textasciicircum m <= C n\textasciicircum(m-1) F(s) for m >= 2 and changes(s,t) <= C F(s) for m <= 1, where C depends only on m and q and F(s) is the number of failures, point by point, of these relations, the commutation relations taken for i < j; Becker and Mosheiff proved the first bound with an exponent 1/D in place of 1/m, the second for m = 1 with an exponent 1/D in place of 1, and the second for m = 0, which they state as degree 1 of finite groups; the second bound is not claimed as new: Glebsky and Rivera prove that the defining relations of a finite group are stable in permutations, and in their proof the corrected permutations are within normalised Hamming distance C epsilon of an epsilon-solution, with C depending only on the group, and Lazarovich and Levit prove that finitely generated virtually free groups are stable in permutations and remark that their proof gives delta linear in epsilon for the fundamental group of a finite graph of finite groups; for the standard presentation, all q(nu) >= 1, the stability rate is of order exactly delta\textasciicircum(1/m) for m >= 2 and the degree of polynomial stability is max(m,1), with the infimum attained; and, for k >= 1 and r in N, there is an (r+2)-tuple s of permutations of X = Z/2k x Z/2k x Z/2, all but two of them the identity, with def(s) = 4, such that for every injective map zeta of X into a set Y and every pairwise commuting (r+2)-tuple t of permutations of Y at least 2k pairs (i,p) with p in X have zeta(s\_i(p)) != t\_i(zeta(p)); X has 8k\textasciicircum 2 points, so in the count divided by the number of points of the original set no exponent larger than 1/2 is possible for any d >= 2, and for d = 2 the exponent 1/2 is attained; Becker and Mosheiff stated without proof that the degree of polynomial stability of Z\textasciicircum d, d >= 2, is at least 2 in the model in which the set may be enlarged},
  pdfkeywords={almost commuting permutations, permutation stability, stability rate, normalised Hamming distance, free abelian groups, finitely generated abelian groups, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For permutations $s_0,\dots,s_{d-1}$ and $t_0,\dots,t_{d-1}$ of a finite set, let $\dfct(s)$ be the
number of triples $(x,i,j)$ with $i<j$ and $s_is_j(x)\ne s_js_i(x)$, and let $\chg(s,t)$ be the
number of pairs $(i,x)$ with $s_i(x)\ne t_i(x)$. We prove that for every $d\ge2$ there is a constant
$\cD$ such that for every $n$ and all permutations $s_0,\dots,s_{d-1}$ of $\{0,\dots,n-1\}$ there
are pairwise commuting permutations $t_0,\dots,t_{d-1}$ of the same set with
$\chg(s,t)^d\le\cD\,n^{d-1}\dfct(s)$. In the normalised Hamming distance this says that a $d$-tuple
whose commutators have total distance $\delta$ from the identity is within $O_d(\delta^{1/d})$ of a
commuting $d$-tuple on the same set. Becker and Mosheiff proved the bound
$O_d(\delta^{1/D(d)})$ with $D(d)$ growing exponentially in $d$, and showed with permutations of the
nonzero points of $(\Zm k)^d$ that no exponent larger than $1/d$ is possible. We also prove that
for $k\ge2$ these permutations have $\dfct(s)=3\binom d2$ and satisfy $k^{d-1}\le8(d+1)\chg(s,t)$ for every
commuting $t$, a weaker constant than theirs. From the two inequalities we derive that the exponent
$1/d$ is optimal, that the stability rate of the commutator relators of $\Z^d$ is of order exactly
$\delta^{1/d}$ as $\delta\to0$, and that the degree of polynomial stability of these relators in the sense
of Becker and Mosheiff equals $d$, with the infimum in its definition attained. For $m,l\in\N$, $q_0,\dots,q_{l-1}\in\N$ and
permutations $s_0,\dots,s_{m+l-1}$ of a finite set, let $\frel q(s)$ be the number of failures, point
by point, of the relations $s_is_j=s_js_i$ for $i<j$ and $s_{m+\nu}^{q_\nu}=1$ of the standard presentation of
$\Z^m\times\Zm{q_0}\times\dots\times\Zm{q_{l-1}}$. We prove that if $q_\nu\ge1$ for every $\nu$, then
for all permutations $s_0,\dots,s_{m+l-1}$ of $\{0,\dots,n-1\}$ there are pairwise commuting
permutations $t_0,\dots,t_{m+l-1}$ of the same set with $t_{m+\nu}^{q_\nu}=1$ for every $\nu$ and
$\chg(s,t)^m\le C\,n^{m-1}\frel q(s)$ if $m\ge2$, and $\chg(s,t)\le C\,\frel q(s)$ if $m\le1$, with
$C$ depending only on $m$ and $q$. Becker and Mosheiff proved the first bound with an exponent $1/D$
in place of $1/m$, the second for $m=1$ with an exponent $1/D$ in place of $1$, and the second for
$m=0$, which they state as degree $1$ of finite groups. We do not claim the second bound as new: Glebsky and Rivera prove that the defining relations of a
finite group are stable in permutations, with corrections in their proof within normalised Hamming
distance $C\varepsilon$ of an $\varepsilon$-solution, and Lazarovich and Levit, who prove that finitely generated
virtually free groups are stable in permutations, remark that their proof gives $\delta$ linear in
$\varepsilon$ for the fundamental group of a finite graph of finite groups. We also prove that for $m\ge2$, $k\ge2$ and
all $q_0,\dots,q_{l-1}\in\N$, $0$ included, their examples, extended by identities, have
$\frel q(s)=3\binom m2$ and satisfy $k^{m-1}\le8(m+1)\chg(s,t)$ for all pairwise commuting $t$ with
$t_{m+\nu}^{q_\nu}=1$ for every $\nu$, again with a weaker constant than theirs for $l=0$. From these
we derive that for the standard presentation, with all $q_\nu\ge1$, the stability rate is of order
exactly $\delta^{1/m}$ for $m\ge2$ and the degree of polynomial stability is $\max(m,1)$, with the
infimum in its definition attained. Finally, for all $k\ge1$ and $r\in\N$ we give a tuple $s$ of $r+2$ permutations of the set
$X=\Zm{2k}\times\Zm{2k}\times\Zm2$, all but two of them the identity, with $\dfct(s)=4$, such that for every injective map
$\zeta$ of $X$ into a set $Y$ and all pairwise commuting permutations $t_0,\dots,t_{r+1}$ of $Y$
there are at least $2k$ pairs $(i,p)$ with $p\in X$ and $\zeta(s_i(p))\ne t_i(\zeta(p))$; Becker and
Mosheiff stated without proof that the degree of polynomial stability of $\Z^d$, $d\ge2$, is at least $2$ in
the model in which the set may be enlarged. The set $X$ has $8k^2$ points, so in the count divided by
the number of points of the original set no exponent larger than $1/2$ is possible for any $d\ge2$,
and for $d=2$ the exponent $1/2$ is attained. Every numbered statement of this paper is formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

A finitely presented group $\Gamma=\langle S\mid E\rangle$ is stable in permutations if every
assignment of permutations of a finite set to the generators that satisfies the relators up to a
small proportion of points is close to an assignment that satisfies them exactly, with closeness
measured in the normalised Hamming distance
\[
d_H(f,g)=\frac{\card{\{x\in X : f(x)\ne g(x)\}}}{\card X}\qquad(f,g\in\Sym(X),\ X\text{ finite and
nonempty}).
\]
Glebsky and Rivera introduced this notion for systems of equations in permutations
\cite[Definition~1]{GlebskyRivera2009} and wrote that they believed the commutator relation $xy=yx$
to be unstable \cite[p.~2]{GlebskyRivera2009}. Arzhantseva and P\u{a}unescu proved the opposite:
for every $\varepsilon>0$ there is $\delta>0$ such that any permutations of a finite set whose
commutators move fewer than a proportion $\delta$ of the points are within normalised Hamming
distance $\varepsilon$ of commuting permutations of the same set, for any fixed finite number of
permutations \cite[Definition~3.2 and Corollary~6.5]{ArzhantsevaPaunescu2015}. Their proof gives
no rate. For one fixed permutation $A$, Gorenstein, Sandler and Mills studied the permutations $B$
that commute with $A$ at most points. When $A$ is a product of at least two disjoint cycles, all of
the same length $n$, they prove that every permutation $B$ is within normalised Hamming distance
$(n/4)\,d_H(ABA^{-1}B^{-1},1)$ of a permutation that commutes with $A$, and that for even $n$ the
factor $1/4$ cannot be lowered \cite[(7), p.~916, Section~4, p.~919, and Theorem~3,
p.~923]{GorensteinSandlerMills1962}; without a condition on the cycles of $A$ they give, for every
$\varepsilon>0$, permutations $A$ and $B$ with $d_H(ABA^{-1}B^{-1},1)<\varepsilon$ such that $B$ is at
normalised Hamming distance $1$ from every permutation that commutes with $A$
\cite[Proposition~1, p.~914]{GorensteinSandlerMills1962}.

Becker and Mosheiff made the question quantitative \cite{BeckerMosheiff2021}. For an assignment
$\Phi$ of permutations of an $n$-element set to $S$ they define the local defect $L_E(\Phi)$, the sum over
the relators $w\in E$ of the distance of $\Phi(w)$ from the identity, and the global defect
$G_E(\Phi)$, the least value of $\sum_{a\in S}d_H(\Phi(a),\Psi(a))$ over the assignments $\Psi$
that satisfy all relators \cite[Definitions~1.2 and~1.3]{BeckerMosheiff2021}; the stability rate
$\mathrm{SR}_E(\delta)$ is the supremum of $G_E(\Phi)$ over all $n$ and all $\Phi$ with
$L_E(\Phi)\le\delta$ \cite[Definition~1.4]{BeckerMosheiff2021}. The degree of a function $F$ is
the infimum of the numbers $D\ge1$ with $F(\delta)\le O(\delta^{1/D})$ as $\delta\to0$, and the
degree of polynomial stability of $\Gamma$ is the degree of its stability rate; $\Gamma$ is
polynomially stable if this degree is finite
\cite[Definitions~1.13 and~1.15]{BeckerMosheiff2021}. For $\Z^d$ they use the relators
$s_is_js_i^{-1}s_j^{-1}$, $i<j$ \cite[(1.2)]{BeckerMosheiff2021}. They prove that every finitely
generated abelian group is polynomially stable \cite[Theorem~1.16]{BeckerMosheiff2021}; for $\Z^d$
this gives the stability rate $O(\delta^{1/D(d)})$ with an explicit constant $D(d)\ge d$
\cite[Section~1, p.~2]{BeckerMosheiff2021}, and the resulting upper bound on the degree of
$\Z^d$ grows exponentially in $d$ \cite[Section~1.2, p.~6]{BeckerMosheiff2021}. In the other
direction they show that the degree of polynomial stability of $\Z^d$ is at least $d$
\cite[Theorem~1.17]{BeckerMosheiff2021}, using the permutations $s_0,\dots,s_{d-1}$ of the nonzero
points of $(\Zm k)^d$ described in clause~(b) of \cref{thm:main} below
\cite[Section~5, pp.~43--44]{BeckerMosheiff2021}, and they state this lower bound also for the
stability rate of these relators itself, which is at least of order $\delta^{1/d}$
\cite[Section~1, p.~2]{BeckerMosheiff2021}. They state as a remaining open problem to close
the large gap between the two bounds \cite[Section~1.2, p.~6]{BeckerMosheiff2021}. Becker, Lubotzky
and Mosheiff record that, by Theorem~1.17 of Becker and Mosheiff, their Sample and Substitute test
for $d\ge2$ commuting permutations needs a number of samples at least of order $(1/\varepsilon)^d$
\cite[Section~2.1.4, p.~11]{BeckerLubotzkyMosheiff2021}. They restate the question for $\Z^2$: in the
language of property testing they ask for the
least $D$ such that the relation $XY=YX$ is $O((1/\varepsilon)^D)$-stable, adding that they ask
about the infimum and do not know whether the minimum is attained
\cite[Problem~2.14 and footnote~14, p.~13]{BeckerLubotzkyMosheiff2021}, and they list the determination of
the degree of polynomial stability of $\Z^2$ as an open problem
\cite[Section~2.1, Problem~1, p.~13]{BeckerLubotzkyMosheiff2023}.

\subsection{The main theorem}\label{sec:intro-main}

We state the result with counts in place of normalised distances. Here $\N=\{0,1,2,\dots\}$,
$\nset n=\{0,1,\dots,n-1\}$ for $n\in\N$, and in a product of permutations the rightmost factor acts
first, $s_is_j(x)=s_i(s_j(x))$.

\begin{definition}\label{def:counts}
Let $X$ be a finite set, $d\in\N$, and $s=(s_0,\dots,s_{d-1})$ and $t=(t_0,\dots,t_{d-1})$ in
$\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{defect} of $s$ is the number $\dfct(s)$ of triples
  $(x,i,j)\in X\times\nset d\times\nset d$ with $i<j$ and $s_is_j(x)\ne s_js_i(x)$.
\item The \emph{number of changes} from $s$ to $t$ is the number $\chg(s,t)$ of pairs
  $(i,x)\in\nset d\times X$ with $s_i(x)\ne t_i(x)$.
\item The tuple $t$ is \emph{pairwise commuting} if $t_it_j=t_jt_i$ for all $i,j\in\nset d$.
\item For $k\in\N$, $i\in\nset d$ and $x\in(\Zm k)^d$, let $e_i\in(\Zm k)^d$ be the vector with
  $i$-th coordinate $1$ and all other coordinates $0$, and put $\skp_i(x)=e_i$ if $x+e_i=0$ and
  $\skp_i(x)=x+e_i$ otherwise.
\end{enumerate}
\end{definition}

\begin{theorem}\label{thm:main}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $d\in\N$ with $d\ge2$ there is $C\in\N$ such that for every $n\in\N$ and every
  $s\in\Sym(\nset n)^d$ there is a pairwise commuting $t\in\Sym(\nset n)^d$ with
  \[
  \chg(s,t)^d\le C\,n^{d-1}\dfct(s).
  \]
\item For all $d,k\in\N$ with $d\ge2$ and $k\ge2$, let $P=\{x\in(\Zm k)^d : x\ne0\}$. There is
  $s\in\Sym(P)^d$ with $s_i(x)=\skp_i(x)$ for all $i\in\nset d$ and $x\in P$, with
  $\dfct(s)=3\binom d2$, and such that every pairwise commuting $t\in\Sym(P)^d$ satisfies
  \[
  k^{d-1}\le8(d+1)\chg(s,t).
  \]
\end{enumerate}
\end{theorem}

The proof of (a) gives the constant $C=\cD$ of \cref{def:constants}, which depends only on $d$
(\cref{thm:upper-ordered}). In (b), $\skp_i$ maps $P$ to $P$ (\cref{lem:example}), and $s_i$ adds
$e_i$ to every point
except $-e_i$, which it sends to $e_i$.

\Cref{sec:consequences} restates \cref{thm:main} in the normalised Hamming distance. For a finite
set $X$ and $s,t\in\Sym(X)^d$ let $d_H(s,t)=\sum_{i}d_H(s_i,t_i)$ and
$\delta(s)=\sum_{i<j}d_H(s_is_j,s_js_i)$ (\cref{def:hamming}). \Cref{cor:normalised,cor:example} state the two clauses in this form. From (b) we derive that no
exponent larger than $1/d$ is possible in (a), so that the exponent $1/d$ is optimal: for $d\ge2$
and a real number $e>1/d$ there is no real number $C$ such that every $s\in\Sym(\nset n)^d$ with $n\ge1$ has a
pairwise commuting $t\in\Sym(\nset n)^d$ with $d_H(s,t)\le C\,\delta(s)^e$ (\cref{cor:optimal}).
In the terms of Becker and Mosheiff, the degree of polynomial stability of the relators
$s_is_js_i^{-1}s_j^{-1}$, $i<j$, of $\Z^d$ equals $d$, and $d$ is the least element of the set of
which this degree is the infimum (\cref{cor:degree}); $d$ is also the least element of that set
when its exponents $k$ are restricted to natural numbers (\cref{cor:degree-integer}), and every
function $F\colon\mathbb R\to\mathbb R$ such that, for some real numbers $C>0$ and $\delta_0>0$ and every
$\delta$ with $0<\delta<\delta_0$, $F$ is nonnegative at $\delta$ and satisfies with this $C$ the two
inequalities of their notion of equivalence with the stability rate has degree $d$, with $d$ the least element of the corresponding
set (\cref{cor:degree-class}).
The statements of \cref{sec:consequences} concern these relators, denoted $E^d_{\mathrm{comm}}$ there.
Becker and Mosheiff define the degree of polynomial stability of a group through a
finite presentation of it, which by their Proposition~1.11 does not depend on the presentation
\cite[p.~5 and Definition~1.15]{BeckerMosheiff2021}.

\subsection{Finitely generated abelian groups and enlarged sets}\label{sec:intro-abelian}

Becker and Mosheiff note, in the paragraph after their Theorem~1.17, that for an abelian group known
to be polynomially stable the degree of polynomial stability remains the more delicate question, and
they state the problem of closing the gap between their bounds for $\Z^d$
\cite[Section~1.2, paragraph after Theorem~1.17, p.~6, and Section~6, p.~44]{BeckerMosheiff2021}; Becker, Lubotzky and Mosheiff
state that finding the optimal degree for a given abelian group is an open problem
\cite[Section~2.1, p.~13]{BeckerLubotzkyMosheiff2023}. We prove count inequalities for the relations
of the standard presentation of $\Z^m\times\Zm{q_0}\times\dots\times\Zm{q_{l-1}}$ and for the model
in which the set may be enlarged, and derive the stability rate and the degree of polynomial
stability of the standard presentation.

\begin{definition}\label{def:relators}
Let $X$ be a finite set, $m,l\in\N$, $q=(q_0,\dots,q_{l-1})\in\N^l$ and $s,t\in\Sym(X)^{m+l}$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{torsion count} of $s$ is the number $\tor_q(s)$ of pairs $(\nu,x)\in\nset l\times X$ with
  $s_{m+\nu}^{q_\nu}(x)\ne x$.
\item The \emph{number of failures} of $s$ is $\frel q(s)=\dfct(s)+\tor_q(s)$.
\item The tuple $t$ \emph{satisfies the relations of $q$}, written $\Rel_q(t)$, if $t$ is pairwise commuting
  and $t_{m+\nu}^{q_\nu}=1$ for every $\nu\in\nset l$.
\end{enumerate}
\end{definition}

Thus $\frel q(s)$ counts, point by point, the failures of the relations $s_is_j=s_js_i$ for $i<j$ and
$s_{m+\nu}^{q_\nu}=1$ for $\nu\in\nset l$. We call them the relations of the standard presentation of
$\Z^m\times\Zm{q_0}\times\dots\times\Zm{q_{l-1}}$. We call the indices $i<m$ the free indices and the
indices $m+\nu$ the power indices. When $q_\nu>0$, the power index $m+\nu$ corresponds to the finite
cyclic factor $\Zm{q_\nu}$; a power index with $q_\nu=0$ imposes no power relation, as
$s_{m+\nu}^0=1$.

\begin{lemma}\label{lem:relators-zero}
Let $X$ be a finite set, $m\in\N$, $q\in\N^0$ the empty tuple and $s,t\in\Sym(X)^{m+0}$. Then
$\frel q(s)=\dfct(s)$, and $\Rel_q(t)$ holds if and only if $t$ is pairwise commuting.
\end{lemma}

\begin{proof}
For $l=0$ the set $\nset0\times X$ is empty, so $\tor_q(s)=0$ and $\frel q(s)=\dfct(s)$, and the
condition $t_{m+\nu}^{q_\nu}=1$ for every $\nu\in\nset0$ is empty.
\end{proof}

\begin{theorem}\label{thm:abelian}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For all $m,l\in\N$ with $m\ge2$ and all $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$ there is
  $C\in\N$ such that for every $n\in\N$ and every $s\in\Sym(\nset n)^{m+l}$ there is
  $t\in\Sym(\nset n)^{m+l}$ with $\Rel_q(t)$ and
  \[
  \chg(s,t)^m\le C\,n^{m-1}\frel q(s).
  \]
\item For all $m,l\in\N$ with $m\le1$ and all $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$ there is
  $C\in\N$ such that for every $n\in\N$ and every $s\in\Sym(\nset n)^{m+l}$ there is
  $t\in\Sym(\nset n)^{m+l}$ with $\Rel_q(t)$ and
  \[
  \chg(s,t)\le C\,\frel q(s).
  \]
\item For all $m,l,k\in\N$ with $m\ge2$ and $k\ge2$ and all $q\in\N^l$, let
  $P=\{x\in(\Zm k)^m : x\ne0\}$. There is $s\in\Sym(P)^{m+l}$ with $s_i(x)=\skp_i(x)$ for all $i\in\nset m$
  and $x\in P$, with $s_{m+\nu}=1$ for every $\nu\in\nset l$, with $\frel q(s)=3\binom m2$, and such that
  every $t\in\Sym(P)^{m+l}$ with $\Rel_q(t)$ satisfies
  \[
  k^{m-1}\le8(m+1)\chg(s,t).
  \]
\end{enumerate}
\end{theorem}

In (c), $\skp_i$ is the map of \cref{def:counts}(d) for $d=m$, and $q_\nu=0$ is allowed. The proof of
(a) gives the constant $C=\cA mlq$ of \cref{def:rank-constants}, which depends only on $m$, $l$ and
$q$ (\cref{thm:abelian-upper}). The proof of (b) gives the constant of \cref{thm:rank-one}, which depends only on $l$
and $q$ (\cref{cor:rank-zero,thm:rank-one}). In (c), the permutations $s_i$ with
$i<m$ are those of \cref{thm:main}(b) for $d=m$, and the permutations of the power indices are the
identity (\cref{lem:append-one}).

Let $q_\nu\ge1$ for every $\nu$, and let $E_q$ be the set of the relators $x_ix_jx_i^{-1}x_j^{-1}$,
$i<j$, and $x_{m+\nu}^{q_\nu}$, $\nu\in\nset l$, in the free generators $x_0,\dots,x_{m+l-1}$
(\cref{def:abelian-defect}). From \cref{thm:abelian} we derive that the stability rate of $E_q$ is of
order exactly $\delta^{1/m}$ as $\delta\to0^+$ if $m\ge2$, and at most linear in $\delta$ if $m\le1$
(\cref{cor:abelian-rate}), and that the degree of polynomial stability of $E_q$ equals $\max(m,1)$,
with $\max(m,1)$ the least element of the set of which this degree is the infimum
(\cref{cor:abelian-degree}).

\begin{theorem}\label{thm:flexible}
For all $k,r\in\N$ with $k\ge1$, let $X=\Zm{2k}\times\Zm{2k}\times\Zm2$, and for $x\in\Zm{2k}$ let
$\val(x)\in\{0,\dots,2k-1\}$ be its representative. There is $s\in\Sym(X)^{r+2}$ with
\[
s_0(x,y,e)=(x+1,y,e),\qquad s_1(x,y,e)=\bigl(x,\ y+1,\ e+\ind{y=-1\text{ and }\val(x)<k}\bigr)
\]
for every $(x,y,e)\in X$, where $\ind{\mathcal P}\in\Zm2$ is $1$ if $\mathcal P$ holds and $0$ otherwise, with $s_i=1$ for every
$i\in\nset{r+2}$ with $i\ge2$, with $\dfct(s)=4$, and such that for every set $Y$, every injective map
$\zeta\colon X\to Y$ and all $t_0,\dots,t_{r+1}\in\Sym(Y)$ with $t_it_j=t_jt_i$ for all $i,j\in\nset{r+2}$,
the number of pairs $(i,p)\in\nset{r+2}\times X$ with $\zeta(s_i(p))\ne t_i(\zeta(p))$ is at least $2k$.
\end{theorem}

All permutations of $s$ other than $s_0$ and $s_1$ are the identity. The set $Y$ may be
infinite. The permutations $t_i$ must commute on all of $Y$, but they need not preserve $\zeta(X)$,
and only the pairs $(i,p)$ with $p\in X$ are counted. The proof is in
\cref{sec:flexible}.

\subsection{Comparison with earlier work}\label{sec:intro-earlier}

Arzhantseva and P\u{a}unescu proved the qualitative form of \cref{thm:main}(a), without a rate
\cite[Definition~3.2 and Corollary~6.5]{ArzhantsevaPaunescu2015}. Becker and Mosheiff proved (a)
with an exponent $1/D(d)$ in place of $1/d$, where $D(d)$ grows exponentially in $d$
\cite[Theorem~1.16, p.~5, and Section~1.2, p.~6]{BeckerMosheiff2021}. The new result of
\cref{thm:main} is clause (a), the upper bound with exponent $1/d$, for every $d\ge2$; the correction $t$
acts on the same set as $s$. With (b) it gives \cref{cor:rate,cor:degree}; the lower bound of order $\delta^{1/d}$ for the stability rate is stated by
Becker and Mosheiff \cite[Section~1, p.~2]{BeckerMosheiff2021}. \Cref{cor:degree}
gives the degree of the relators $E^d_{\mathrm{comm}}$ that they use for $\Z^d$. For $d=2$
the corresponding question for the sampling test was restated by Becker, Lubotzky and Mosheiff, who
ask about the infimum of the admissible $D$ and do not know whether the minimum is attained
\cite[Problem~2.14 and footnote~14, p.~13]{BeckerLubotzkyMosheiff2021}; \cref{cor:degree} answers its
counterpart for the degree of polynomial stability.

The proof of (a) uses ingredients that are already present in the proof of Becker and Mosheiff
\cite[Section~4]{BeckerMosheiff2021}. Near a point around which the relators hold in a large box,
they model the action on the quotient of the free abelian group on the generators by a subgroup $H$
generated by short vectors,
through a bounded-addition argument \cite[Lemmas~4.16--4.20 and Proposition~4.21,
pp.~30--34]{BeckerMosheiff2021}; they obtain finite quotient tiles with few boundary points from a
basis of a subgroup \cite[Proposition~4.11, p.~25]{BeckerMosheiff2021} and use reduction theory of lattices
to fit these tiles into the part where the model is valid \cite[Section~4.1.2, pp.~19--21, and
Proposition~4.13, p.~29]{BeckerMosheiff2021}; and they place tiles at successively smaller scales
\cite[Section~4.1.1, p.~18, and Proposition~4.30, p.~40]{BeckerMosheiff2021}. Their tiles are
pairwise disjoint. The points of a tile, together with the base points of the tiles of the same
parameter that meet it, number at most $2^d$ times the size of the tile
\cite[Definition~4.25, p.~35, and (4.27), p.~36]{BeckerMosheiff2021}, and from this they obtain a
disjoint family of tiles covering at least $2^{-d}$ times as many points as there are admissible base
points \cite[Lemma~4.28 and Proposition~4.29 with its proof, pp.~38--40]{BeckerMosheiff2021}. In
their tiling algorithm each iteration is thereby shown to cover at least a proportion $2^{-(d+2)}$ of
the points not yet covered, while the tile parameter is the number of these points divided by a
quantity that grows by a factor depending only on $d$ from one iteration to the next
\cite[proof of Proposition~4.30, pp.~40--42]{BeckerMosheiff2021}. The exponent they obtain is
$1/Q$, where $Q$ is computed from these two factors \cite[(4.34), p.~42]{BeckerMosheiff2021} and
grows exponentially in $d$ \cite[(4.2) and~(4.3), p.~16]{BeckerMosheiff2021}; they note that the
exponential term comes from the factor $2^d$ in (4.27) \cite[Section~6, p.~44]{BeckerMosheiff2021}.

Clause (b) of \cref{thm:main} is not new. The permutations of (b) are the examples of Becker and Mosheiff, who
compute the same defect and prove the lower bound of (b) with the constant $2$ in place of
$8(d+1)$ \cite[Section~5 and proof of Proposition~5.1, pp.~43--44]{BeckerMosheiff2021}. Their constant is
better than ours. Clause (b) is proved
in \cref{sec:lower} by counting the
orbits of the commuting tuple, so that both clauses of \cref{thm:main} are proved in this paper. The
optimality of the exponent (\cref{cor:optimal}) and the lower half of \cref{cor:degree} rest on
these examples and are due to Becker and Mosheiff \cite[Theorem~1.17]{BeckerMosheiff2021}; we
derive them from (b), whose constant is weaker than theirs.

For the relations of $q$, Becker and Mosheiff proved \cref{thm:abelian}(a) with an exponent $1/D$ in
place of $1/m$ for some $D=O(2^m\,m\max\{m\log m,\log\beta,1\})$, where $\beta$ is the largest order
of a finite cyclic factor in the primary decomposition of the group, or $1$ if there is none
\cite[Theorem~1.16, p.~5, and (4.2) and~(4.3), p.~16]{BeckerMosheiff2021}. For $m=0$,
\cref{thm:abelian}(b) is their Proposition~A.4, which they state as the assertion that the degree of
polynomial stability of a finite group is $1$ \cite[Proposition~A.4, p.~47]{BeckerMosheiff2021};
in its proof they show that the stability rate of a finite group is equivalent to $\delta\mapsto\delta$
\cite[proof of Proposition~A.4, p.~48]{BeckerMosheiff2021}. Earlier, Glebsky and Rivera proved that
the defining relations of a finite group are stable in permutations
\cite[Theorem~2, p.~2]{GlebskyRivera2009}; in their proof the permutations are kept at the good
points and replaced by the identity at the bad points, and the corrected permutations are within
normalised Hamming distance $C\varepsilon$ of an $\varepsilon$-solution, with $C$ depending only on
the group \cite[proof of Theorem~2, pp.~3--4]{GlebskyRivera2009}. For $m=1$ Becker and Mosheiff
proved (b) with an exponent $1/D$ in place of $1$ for some $D$
\cite[Theorem~1.16, p.~5, and (4.2) and~(4.3), p.~16]{BeckerMosheiff2021}. Lazarovich and Levit prove that every finitely generated virtually
free group is stable in permutations \cite[Theorem~A, p.~1]{LazarovichLevit2023}, and they apply this
theorem to the direct products of a free group of finite rank with a finite cyclic group
\cite[Section~8, p.~14]{LazarovichLevit2023}; their proof of the theorem reduces it to the stability of the
epimorphism from the free product of the vertex groups and a free group onto the fundamental group
of a finite graph of finite groups \cite[Section~1, pp.~1--2, and Theorem~1.2, p.~2]{LazarovichLevit2023},
and they remark that it follows from their proof that $\delta$ can be taken linear in $\varepsilon$
for the stability of the fundamental group \cite[Remark~7.1, p.~13]{LazarovichLevit2023}. Ioana
proves that for an action $\alpha$ of a finite group $G$ on a finite set and a permutation $\varphi$
of that set there is a permutation $\psi$ that commutes with $\alpha(G)$ and satisfies
$d_H(\varphi,\psi)\le32\max_{g\in G}d_H(\alpha(g)\varphi,\varphi\alpha(g))$
\cite[Lemma~5.2, p.~16]{Ioana2020}.
\Cref{thm:abelian}(c) is not new: for $l=0$ its permutations are the examples of Becker and Mosheiff,
who prove the bound with the constant $2$ in place of $8(m+1)$
\cite[Section~5 and proof of Proposition~5.1, pp.~43--44]{BeckerMosheiff2021}, and their constant is
better than ours. By \cref{lem:relators-zero}, for $l=0$
the number $\frel q(s)$ is the defect $\dfct(s)$ and $\Rel_q(t)$ says that $t$ is pairwise commuting.
For $q_\nu\ge1$ and $m\ge2$, what is new in \cref{thm:abelian} is the count inequality of (a) with
the exponent $1/m$ in the presence of nontrivial torsion, that is, when some $q_\nu\ge2$, beside the
exponent $1/D$ of Becker and Mosheiff reported above; the correction $t$ acts on the same set as $s$.
The linear count inequality of (b) for $m\le1$ is not
claimed as new: \cref{sec:abelian} gives a proof of it for the count $\frel q$ with the explicit
constant of \cref{cor:rank-zero,thm:rank-one}, and \cref{prop:extension}(b), on which the case $m=1$
rests, is an estimate of the same kind as the lemma of Ioana, for pairwise commuting permutations
that satisfy the power relations, with the factor $q_0\cdots q_{l-1}$ and the number of points at
which some commutation fails.

Becker and Mosheiff state without proof that the degree of polynomial stability of $\Z^d$, $d\ge2$,
is at least $2$ in a model in which points may be added: a finite set with an action of the
generators is made isomorphic to a larger one by first adding points and then adding and modifying
edges, at cost $1/\card X$ per edge for the original set $X$ \cite[Section~6, p.~45]{BeckerMosheiff2021}.
Becker, Lubotzky and Mosheiff restate this lower bound without proof, for the number of samples of
their test in the flexible model \cite[Section~2.1.4, p.~11]{BeckerLubotzkyMosheiff2021} and as the
best known lower bound in the $O(\varepsilon n)$-flexible model
\cite[Section~2.1, p.~13]{BeckerLubotzkyMosheiff2023}, and they state that the flexible variant of
the problem of determining the degree of polynomial stability of $\Z^2$ is open
\cite[Problem~1 and the paragraph after Problem~3, p.~13]{BeckerLubotzkyMosheiff2023}.
\Cref{thm:flexible} proves a count inequality in the direction of the lower bound that Becker and Mosheiff state without proof, for one family of tuples; it counts only the pairs
$(i,p)$ with $p\in X$, and it allows every set $Y$ and every injective map $\zeta\colon X\to Y$.
\Cref{cor:flexible} gives the consequences for exponents, which are taken up in Question~(2) of
\cref{sec:open}.

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:defs} fixes the conventions and defines the objects of the proof. Clause (a) of \cref{thm:main} is the case
$X=\nset n$ of \cref{thm:upper-ordered}, which holds for every finite linearly ordered set $X$ with
$n$ points. The proof closes the tuple $s$ region by region: a finite set $R\subseteq X$ is closed
by a $d$-tuple of maps that permute $R$ and commute on it, and the cost of a closure is the number
of pairs $(j,z)$, $z\in R$, at which it differs from $s$ (\cref{def:closure}). The regions are
chosen at dyadic scales around points far from the defects, and their costs are charged to the
bad points of $s$, whose number $B$ is at most $4\dfct(s)$ (\cref{def:bad,lem:bad}).

\Cref{sec:chain,sec:heights,sec:section,sec:seam} concern an arbitrary subgroup $\Lambda\le\Z^d$.
\Cref{sec:chain} studies the greedy chain: the subspaces $W_i$ spanned successively by vectors
$v_i$ of $\Lambda$ of least sup norm outside $W_i$, their lengths $\ell_i$, the subgroups $H_i$ and
the level $\lev(\Lambda,r)$, the first index at which the chain stops or $r<\ell_i$; it also
performs Gaussian elimination along the chain with maximal pivots $p_i$.
\Cref{sec:heights} introduces the heights $a_i$ and the short generators $h_i$ of the layers
$H_{i+1}$ over $H_i$, bounds $\ell_i$ by $a_i$ times a factor that depends only on $d$
(\cref{prop:height-min}), and counts lattice points in boxes (\cref{prop:hbox}).
\Cref{sec:section} shows that the sections $S_i$, built layer by layer, are sets of
representatives of $\Z^d/H_i$ with reductions $\rho_i$ as long as the chain has not stopped
before level $i$ (\cref{prop:fundamental}), and bounds the size $\ms_i$ of a cell above and below by
products of the chain lengths
(\cref{prop:ms-le,prop:ms-ge}). \Cref{sec:seam} proves the seam estimate
$\seam_i(e)\le\cseam i\,\ms_i$ for $\nrm e\le1$, under the same condition: summed over a cell,
the reduction errors after a unit step are of the order of the size of the cell
(\cref{prop:seam}). It also shows that all these
objects at scale $r$ depend only on the vectors of $\Lambda$ of norm at most $2^dr$
(\cref{prop:locality}).

\Cref{sec:closure,sec:definable} close finite subsets of $\Z^d$ for the steps $\stp_i$, the action
of $\Z^d$ on the section $S_i$. Under the same condition, a prism whose free sides have at most $L$
points is
closed by wrapping around at cost at most $2d(d-i)(1+\cseam d)\,\ms_i\,L^{(d-i)\tm1}$, that is,
at the cost of its boundary (\cref{prop:prism}); here $a\tm b=\max(a-b,0)$ is truncated
subtraction, and for $i=d$ there are no free coordinates and the cost is $0$. A
subset $R$ of a prism that is determined by at most $N$ atoms, threshold conditions on the coordinates
of reduced translates at coordinates outside the pivot set $\Piv_i$, is closed at cost at most
$\ccl iN\lambda\,\ms_i\,r^{(d-i)\tm1}$ when the chain has not stopped before level $i$, $r\ge1$,
the free sides have at most $\lambda r$ points and $\ell_j\le r$ for $j<i$
(\cref{thm:closable-sat}); the proof descends from level $i+1$ to level $i$ (\cref{prop:descent}).

\Cref{sec:words,sec:periods} turn to the tuple $s$. Near points from which all short words lead to
good points the tuple acts like $\Z^d$: the chart
$\chart y(v)=s_0^{v_0}\cdots s_{d-1}^{v_{d-1}}(y)$ intertwines the translation by $\pm e_k$ with
$s_k^{\pm1}$ (\cref{prop:abelian}). The balls of radius $l$ around the bad points contain at most
$B(2l+1)^d$ points in all (\cref{prop:balls}). The returns of norm at most $\rho$ of the chart at
$y$ generate a subgroup $\Lambda(y,\rho)$ of $\Z^d$; if every point reached from $y$ by a word of
length at most $4d(2d+1)\rho$ is good, the vectors of $\Lambda(y,\rho)$ of norm at most $\rho$ are
exactly these returns (\cref{prop:local-group,prop:periods}).

\Cref{sec:centre,sec:closecentre} close one region. For a scale $r\ge1$ and a centre $x$ such
that every point reached from $x$ by a word of length at most $\caB r$ is good (we say that $x$
is clean at the scale $r$), the prism of
\cref{def:cells} for the lattice $\Lambda(x,\ckap r)$ at its level $b$ for the scale $r$ gives
coordinates whose image under $\chart x$, the region of $x$, contains the ball of radius $r$
around $x$ and lies in the ball of radius $\cone r$ (\cref{prop:region}). Collisions of the chart
are removed (\cref{prop:dup}). For a second centre $y$ that is clean at a scale $r_y$ with $r\le r_y\le2r$, and with
$y=\chart x(c)$ for some $c\in\Z^d$ with $\lone c\le3\cone r$, membership in the region of $y$ is
determined in the coordinates of $x$ by boundedly many atoms
(\cref{prop:cross,prop:nb-region} and \cref{lem:atoms-count}).
\Cref{thm:centre} closes the part of the region of $x$ outside at most $\cnNb$ such regions at cost
$\ccl b{\cnTot}{2\czero+1}\,\ms(\Lambda,b)\,r^{d\tm b\tm1}$ with $\Lambda=\Lambda(x,\ckap r)$, and
\cref{prop:volume} bounds $\ms(\Lambda,b)\,r^{d\tm b}$ by
$\cvol$ times the number of points of the ball of radius $\fl{r/3}$ around $x$, so that the cost
of a region is controlled by the volume of a ball divided by $r$.

\Cref{sec:cover} selects centres from coarse to fine scales $2^{K-j}$, $j\le K$, as maximal
separated sets of points that are clean at the scale and not yet covered
(\cref{def:selection,lem:selection}). Regions of centres that meet have equal or adjacent scales
(\cref{lem:scale}), and the region of a centre meets at most $\cnNb$ regions of earlier centres
(\cref{lem:packing}), so every piece of the cover is closable at the cost of \cref{thm:centre}
(\cref{prop:piece}). The exponent comes from the following count. The pieces at the
coarsest scale $2^K$ cost at most $\csum\cvol\,n/2^K$ in all, by \cref{lem:cost-volume}(c). A centre at
a finer scale $r<2^K$ is not clean at the scale $2r$ (\cref{lem:selection}(g)), and the balls of
radius $\fl{r/3}$ around these centres contain at most $B(4\caB+3)^dr^d$ points in all
(\cref{lem:charge}(a)), so by \cref{lem:cost-volume}(c) the pieces at the scale $r$ cost at most
$\csum\cvol(4\caB+3)^dB\,r^{d-1}$. The points left uncovered number at most $B(2\caB+1)^d$
(\cref{lem:charge}(b)). For $d\ge2$ the sum of $r^{d-1}$ over the dyadic scales $r<2^K$ is at most
$2^{K(d-1)}$, so the total cost of the cover, multiplied by $2^K$, is at most $\cC n$ whenever
$2^{Kd}B\le n$ (\cref{lem:total}); in short, the cost is of the order of $n/2^K+B\,2^{K(d-1)}$, and
the two terms balance at $2^{Kd}\approx n/B$. In the proof of \cref{thm:upper-ordered}, if $\dfct(s)=0$, then
$s$ is pairwise commuting (\cref{lem:bad}) and $s$ itself is taken; otherwise $1\le B\le n$, and $K$
is taken largest in $\{0,\dots,n\}$ with $2^{Kd}B\le n$, so that $n<2^{(K+1)d}B$, and the
pairwise commuting tuple $u$ obtained from the cover satisfies
$\chg(s,u)^d\le(2\cC)^dn^{d-1}B\le\cD\,n^{d-1}\dfct(s)$, which gives (a).

\Cref{sec:lower} proves (b): a pairwise commuting tuple
$t$ defines an action of $\Z^d$, and if the inequality of (b) failed, staircase paths along lines
on which $t_i$ agrees with $s_i$ would produce an orbit of more than $k^d/2$ points on which every
$t_i^k$ acts trivially; but the size of such an orbit divides $k^d$ and is at most $k^d-1$,
hence at most $k^d/2$.

\Cref{sec:abelian} proves \cref{thm:abelian}. It adds to the bad points of $s$ the points at which a
power relation $s_{m+\nu}^{q_\nu}=1$ fails (\cref{def:defective}). With this larger set, if a
nearest defective point $\beta$ to a point $y$ is at distance $t>0$, every point within distance
$t-1$ of $y$ is not defective, so it is not bad and satisfies all power relations. This permits
reduction of the original chart vector $w$ with $\beta=\chart y(w)$ modulo the prescribed orders, even if the reduced vector has greater
length (\cref{lem:ordered-charts}); Becker and Mosheiff reduce the torsion coordinates of ordered
words in the same way, by induction over their suffixes
\cite[Lemma~4.26 and its proof, p.~36]{BeckerMosheiff2021}. When $q_\nu\ge1$ for every $\nu$, the
balls of radius $L$ around the bad points contain at most
$\card{\Bad_{\ordv mq}(s)}\,q_0\cdots q_{l-1}\,(2L+1)^m$ points in all (\cref{prop:balls-torsion});
Becker and Mosheiff bound the corresponding set of points by the number of points of a box in the
free coordinates times the order of the torsion subgroup times the number of points at which a
relation fails \cite[Proposition~4.29 and its proof, p.~39]{BeckerMosheiff2021}.
With this count in place of \cref{prop:balls}, the cover of \cref{sec:cover} at dimension $m+l$
gives a pairwise commuting tuple $\sigma$ whose number of changes satisfies an inequality with the
exponent $m$ (\cref{lem:charge-bb,lem:total-bb,thm:upper-bb}). The power relations are imposed
afterwards: the commuting tuple $\sigma$ is retained on the common fixed set of its prescribed powers
$\sigma_{m+\nu}^{q_\nu}$, and every generator is replaced by the identity on the complement
(\cref{prop:impose}). Becker and Mosheiff pass from a group to a quotient in a similar way, by
restricting a solution to the set of points at which the added relators hold, which is a union of
orbits \cite[proof of Proposition~A.3, pp.~46--47]{BeckerMosheiff2021}. The additional cost is
linear in $\chg(s,\sigma)$ and in $\tor_q(s)$ and is absorbed into the bound
(\cref{lem:pow-bounds,thm:abelian-upper}). For $m=0$ the tuple $s$ is restricted to the union of the
residue charts of the points far from the defective points, and every generator is replaced by the
identity on the complement (\cref{prop:finite}), as Glebsky and Rivera keep the permutations at the
good points and replace them by the identity at the bad points
\cite[proof of Theorem~2, pp.~3--4]{GlebskyRivera2009}; for $m=1$ the permutation of the free index
is corrected along its cycles to commute with the corrected permutations of the power indices
(\cref{prop:extension,thm:rank-one}); and (c) appends
identities to the examples of \cref{thm:main}(b) (\cref{lem:append-one}). The last subsection of
\cref{sec:abelian} derives the normalised forms, the stability rate and the degree of $E_q$ as
\cref{sec:consequences} does for $E^d_{\mathrm{comm}}$. \Cref{sec:flexible} proves
\cref{thm:flexible}: on the twisted torus $X$ the permutations $s_0s_1$ and $s_1s_0$ differ at $4$
points, while $s_0^ks_1^k$ and $s_1^ks_0^k$ differ at $4k^2$ points (\cref{lem:torus}). Along the words
$s_0^ks_1^k$ and $s_1^ks_0^k$ the number of points at which the word in $s$ followed by $\zeta$ and
$\zeta$ followed by the word in $t$ disagree is at most the sum of the corresponding numbers for
the letters (\cref{lem:word-errors}), so that, as $t_0^k$ and $t_1^k$ commute and $\zeta$ is injective, $4k^2$ is
at most $2k$ times the number of these disagreements.

\paragraph{Formal verification.}
Every numbered statement of this paper is formalised in Lean~4 with Mathlib. \Cref{thm:main} is the
result \texttt{R0094}, with statement \texttt{Statements.AlmostCommutingPermutations}, of batch
\href{https://github.com/clareLab/math/tree/\rev/batches/B0041}{\texttt{B0041}} of the repository
\cite{clarelab2026math}, published by the author, at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, and \cref{thm:abelian}(a),
(b), (c) and \cref{thm:flexible} are the results \texttt{R0137}, \texttt{R0138}, \texttt{R0139} and
\texttt{R0140} of batch
\href{https://github.com/clareLab/math/tree/\revB/batches/B0065}{\texttt{B0065}} of the same repository at
commit \href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}. The Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0012/lean}{\texttt{papers/P0012/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0012/lean-abelian}{\texttt{papers/P0012/lean-abelian}}
of the repository of this paper \cite{li2026math} import these batches and prove the remaining numbered
statements; \cref{app:lean} lists the declarations of every numbered statement.

\section{Normalised distances and the degree of polynomial stability}\label{sec:consequences}

This section restates \cref{thm:main} in the normalised Hamming distance, shows that the exponent
$1/d$ of the normalised form of \cref{thm:main}(a) cannot be increased, and determines the order of
the stability rate and the degree of polynomial stability of the commutator relators of $\Z^d$ in the
sense of Becker and Mosheiff \cite{BeckerMosheiff2021}. The statements on these relators are derived
from \cref{thm:main}.

In this section $\mathbb R$ is the field of real numbers, and division by $0$ gives $0$, so that
$r/0=0$ for every $r\in\mathbb R$. For real numbers $x>0$ and $e$ we write $x^e=\exp(e\log x)$, and
$0^e=0$ for every real $e\ne0$; for real $x$, $\lceil x\rceil$ is the least integer at least $x$.

\subsection{Normalised distances}\label{sec:consequences-normalised}

\begin{definition}\label{def:hamming}
Let $X$ be a finite set.
\begin{enumerate}[label=(\alph*)]
\item For $f,g\in\Sym(X)$ the \emph{normalised Hamming distance} is
  \[
  d_H(f,g)=\frac{\card{\{x\in X : f(x)\ne g(x)\}}}{\card X}.
  \]
\item For a finite set $S$ and maps $\Phi,\Psi\colon S\to\Sym(X)$ we put
  $d_H(\Phi,\Psi)=\sum_{a\in S}d_H(\Phi(a),\Psi(a))$. In particular, for $d\in\N$ and
  $s,t\in\Sym(X)^d$, which are maps $\nset d\to\Sym(X)$, $d_H(s,t)=\sum_{i\in\nset d}d_H(s_i,t_i)$.
\item For $d\in\N$ and $s\in\Sym(X)^d$ the \emph{commutator defect} of $s$ is
  \[
  \delta(s)=\sum_{i<j}d_H(s_is_j,s_js_i),
  \]
  the sum over the pairs $(i,j)\in\nset d\times\nset d$ with $i<j$.
\end{enumerate}
\end{definition}

For $X=\nset n$ with $n\ge1$, the distances of (a) and (b) are the distances $d_n$ of Becker and
Mosheiff \cite[Definition~1.2]{BeckerMosheiff2021}. The definition also admits $X=\emptyset$; the
stability rate of \cref{def:stability} uses only the sets $X=\nset n$ with $n\ge1$.

\begin{lemma}\label{lem:hamming}
Let $X$ and $Y$ be finite sets.
\begin{enumerate}[label=(\alph*)]
\item For all $f,g\in\Sym(X)$, $0\le d_H(f,g)\le1$.
\item For every bijection $\beta\colon X\to Y$ and all $f,g\in\Sym(X)$,
  $d_H(\beta f\beta^{-1},\beta g\beta^{-1})=d_H(f,g)$.
\item For every finite set $S$ and all maps $\Phi,\Psi\colon S\to\Sym(X)$, $d_H(\Phi,\Psi)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds because the numerator counts a subset of $X$, and (c) follows from (a). For (b), the
bijection $\beta$ maps $\{x : f(x)\ne g(x)\}$ onto $\{y : \beta f\beta^{-1}(y)\ne\beta
g\beta^{-1}(y)\}$, and $\card X=\card Y$.
\end{proof}

\begin{lemma}\label{lem:normalised-counts}
Let $X$ be a finite set, $d\in\N$ and $s,t\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item $\chg(s,t)=\sum_{i\in\nset d}\card{\{x\in X : s_i(x)\ne t_i(x)\}}$ and
  $d_H(s,t)=\chg(s,t)/\card X$.
\item $\dfct(s)=\sum_{i<j}\card{\{x\in X : s_is_j(x)\ne s_js_i(x)\}}$, the sum over the pairs
  $(i,j)\in\nset d\times\nset d$ with $i<j$, and $\delta(s)=\dfct(s)/\card X$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first identities are \cref{lem:counts}(b) and, after dropping the zero terms,
\cref{lem:counts}(a). Since division by
$\card X$ is additive, also when $\card X=0$, dividing them by $\card X$ gives the second identities
by \cref{def:hamming}.
\end{proof}

\begin{corollary}\label{cor:normalised}
For every $d\in\N$ with $d\ge2$ there is $C\in\N$ such that for every $n\in\N$ with $n\ge1$ and
every $s\in\Sym(\nset n)^d$ there is a pairwise commuting $t\in\Sym(\nset n)^d$ with
\[
d_H(s,t)^d\le C\,\delta(s).
\]
\end{corollary}

\begin{proof}
Let $C$ and $t$ be given by \cref{thm:main}(a). By \cref{lem:normalised-counts} and as $n\ge1$,
$d_H(s,t)^d=\chg(s,t)^d/n^d\le C\,n^{d-1}\dfct(s)/n^d=C\,\delta(s)$.
\end{proof}

\begin{corollary}\label{cor:example}
Let $d,k\in\N$ with $d\ge2$ and $k\ge2$, and let $P=\{x\in(\Zm k)^d : x\ne0\}$. Then
$\card P=k^d-1$. Put $N=k^d-1$. There is $s\in\Sym(P)^d$ with $s_i(x)=\skp_i(x)$ for all
$i\in\nset d$ and $x\in P$, with
\[
\delta(s)=\frac{3d(d-1)}{2N},
\]
and such that every pairwise commuting $t\in\Sym(P)^d$ satisfies
\[
d_H(s,t)\ge\frac{k^{d-1}}{8(d+1)N}.
\]
\end{corollary}

\begin{proof}
The set $P$ omits one of the $k^d$ elements of $(\Zm k)^d$, so $\card P=N\ge k^2-1\ge3$. Take the
tuple $s$ of \cref{thm:main}(b). By \cref{lem:normalised-counts},
$\delta(s)=\dfct(s)/N=3\binom d2/N$, and for pairwise commuting $t$,
$d_H(s,t)=\chg(s,t)/N\ge k^{d-1}/(8(d+1)N)$.
\end{proof}

The next lemma moves these permutations to $\nset N$ and records how the two sides of
\cref{cor:example} behave as $k$ grows.

\begin{lemma}\label{lem:example-limit}
Let $d\in\N$ with $d\ge2$. For $k\in\N$ put $N_k=k^d\tm1$ and $\delta_k=3d(d-1)/(2N_k)$.
\begin{enumerate}[label=(\alph*)]
\item For every $k\in\N$ with $k\ge2$ there is $s\in\Sym(\nset{N_k})^d$ with $\delta(s)=\delta_k$
  such that every pairwise commuting $t\in\Sym(\nset{N_k})^d$ satisfies
  $d_H(s,t)\ge k^{d-1}/(8(d+1)N_k)$.
\item For every real number $e>1/d$ and every real number $C$ there is $k_0\in\N$ such that
  \[
  C\,\delta_k^{\,e}<\frac{k^{d-1}}{8(d+1)N_k}
  \]
  for every $k\in\N$ with $k\ge k_0$.
\item For every real number $\varepsilon>0$ there is $k_0\in\N$ such that $0<\delta_k<\varepsilon$
  for every $k\in\N$ with $k\ge k_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $k\ge2$ we have $k^d\ge\max(4,k+1)$, so $N_k\ge\max(3,k)$ and $2N_k\ge k^d$. Put
$A=3d(d-1)>0$.

(a) Transport the tuple of \cref{cor:example} along a bijection $\beta\colon P\to\nset{N_k}$.
Conjugation by $\beta$ preserves products, hence commutation in both directions, and by
\cref{lem:hamming}(b) it preserves every summand of $\delta$ and of $d_H$.

(b) Since $de-1>0$, there is $k_0\ge2$ with $k^{de-1}>8(d+1)\max(C,0)A^e$ for every $k\ge k_0$.
For such $k$, as $x\mapsto x^e$ is nondecreasing on $[0,\infty)$ and $k^d/2\le N_k\le k^d$,
\[
C\,\delta_k^{\,e}\le\max(C,0)\Bigl(\frac A{k^d}\Bigr)^e
=\frac{\max(C,0)A^e}{k^{de-1}k}<\frac1{8(d+1)k}=\frac{k^{d-1}}{8(d+1)k^d}
\le\frac{k^{d-1}}{8(d+1)N_k}.
\]

(c) For $k\ge2$ we have $0<\delta_k\le A/(2k)$, so any integer $k_0\ge2$ with
$k_0>A/(2\varepsilon)$ works.
\end{proof}

\begin{corollary}\label{cor:optimal}
For every $d\in\N$ with $d\ge2$ and every real number $e>1/d$ there is no real number $C$ such that
for every $n\in\N$ with $n\ge1$ and every $s\in\Sym(\nset n)^d$ there is a pairwise commuting
$t\in\Sym(\nset n)^d$ with
\[
d_H(s,t)\le C\,\delta(s)^e.
\]
\end{corollary}

\begin{proof}
Suppose that such a $C$ exists. By \cref{lem:example-limit}(b) there is $k\ge2$ with
$C\,\delta_k^{\,e}<k^{d-1}/(8(d+1)N_k)$. For the tuple $s$ of \cref{lem:example-limit}(a) the
assumption gives a pairwise commuting $t$ with $d_H(s,t)\le C\,\delta_k^{\,e}<k^{d-1}/(8(d+1)N_k)$,
contradicting \cref{lem:example-limit}(a).
\end{proof}

\subsection{The degree of polynomial stability}\label{sec:consequences-degree}

We now recall the stability rate and the degree of polynomial stability of Becker and Mosheiff
\cite[Definitions~1.3, 1.4, 1.13 and~1.15]{BeckerMosheiff2021}. For a set $S$ let $\mathcal F(S)$
be the free group on $S$. For a set $X$, a map $\Phi\colon S\to\Sym(X)$ and $w\in\mathcal F(S)$ we
write $\Phi(w)$ for the image of $w$ under the homomorphism $\mathcal F(S)\to\Sym(X)$ that extends
$\Phi$. The supremum and the infimum of a set of real numbers are its least upper bound and its
greatest lower bound if the set is nonempty and bounded above, respectively bounded below, and $0$
otherwise.

\begin{definition}\label{def:stability}
Let $S$ be a finite set and $E\subseteq\mathcal F(S)$ a finite set.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $X$ and $\Phi\colon S\to\Sym(X)$, the \emph{local defect} of $\Phi$ is
  $L_E(\Phi)=\sum_{w\in E}d_H(\Phi(w),1)$.
\item For a set $X$, a map $\Psi\colon S\to\Sym(X)$ is an \emph{$E$-solution} if $\Psi(w)=1$ for
  every $w\in E$.
\item For a finite set $X$ and $\Phi\colon S\to\Sym(X)$, the \emph{global defect} of $\Phi$ is
  the infimum $G_E(\Phi)$ of the set of the numbers $d_H(\Phi,\Psi)$, where $\Psi\colon S\to\Sym(X)$ is an $E$-solution.
\item The \emph{stability rate} of $E$ is the function $\mathrm{SR}_E\colon\mathbb R\to\mathbb R$
  such that $\mathrm{SR}_E(\delta)$ is the supremum of the set of the numbers $G_E(\Phi)$, where
  $n\in\N$, $n\ge1$, $\Phi\colon S\to\Sym(\nset n)$ and $L_E(\Phi)\le\delta$.
\end{enumerate}
\end{definition}

These are the quantities of Becker and Mosheiff \cite[Definitions~1.3 and~1.4]{BeckerMosheiff2021},
except that they write the global defect as a minimum, which it is by \cref{lem:global-min}, and
they define the stability rate only on $(0,\card E]$, with values in $[0,\infty)$.

\begin{definition}\label{def:degree}
Let $F,g\colon\mathbb R\to\mathbb R$.
\begin{enumerate}[label=(\alph*)]
\item $F=O(g)$ as $\delta\to0^+$ if there are real numbers $c$ and $\varepsilon>0$ such that
  $\abs{F(\delta)}\le c\,\abs{g(\delta)}$ for every $\delta$ with $0<\delta<\varepsilon$, and
  $F=\Theta(g)$ as $\delta\to0^+$ if $F=O(g)$ and $g=O(F)$ as $\delta\to0^+$. For a real number $k$
  we write $F=O(\delta^{1/k})$, respectively $F=\Theta(\delta^{1/k})$, as $\delta\to0^+$ if
  $F=O(g)$, respectively $F=\Theta(g)$, for a function $g$ with $g(\delta)=\delta^{1/k}$ for every
  $\delta>0$.
\item The \emph{degree} $\deg(F)\in[-\infty,+\infty]$ of $F$ is the infimum in $[-\infty,+\infty]$
  of the set of the real numbers $k\ge1$ such that $F=O(\delta^{1/k})$ as $\delta\to0^+$; it is
  $+\infty$ if this set is empty.
\item For a finite set $S$ and a finite set $E\subseteq\mathcal F(S)$, the \emph{degree of
  polynomial stability} of $E$ is $\deg(\mathrm{SR}_E)$.
\item For $d\in\N$ let $x_0,\dots,x_{d-1}$ be the free generators of $\mathcal F(\nset d)$. Then
  $E^d_{\mathrm{comm}}=\{x_ix_jx_i^{-1}x_j^{-1} : i,j\in\nset d,\ i<j\}\subseteq\mathcal F(\nset d)$.
\end{enumerate}
\end{definition}

Part (b) is the degree of Becker and Mosheiff \cite[Definition~1.13]{BeckerMosheiff2021}, defined
there for functions $(0,\card E]\to[0,\infty)$ without saying over which numbers $k$ ranges; here
$k$ ranges over the real numbers (over the natural numbers in \cref{cor:degree-integer}). Parts (c)
and (d) are their degree of polynomial stability \cite[Definition~1.15]{BeckerMosheiff2021}
evaluated at $\mathrm{SR}_E$ itself and their relators of $\Z^d$ \cite[(1.2)]{BeckerMosheiff2021},
indexed from $0$. They define the degree through the class of the monotone functions equivalent to
$\mathrm{SR}_E$ \cite[Definitions~1.10, 1.12, 1.13 and~1.15, Remark~1.14 and
Proposition~1.11]{BeckerMosheiff2021}. Their Definition~1.10 concerns monotone nondecreasing
functions $(0,\card E]\to[0,\infty)$ and requires the two inequalities for some $C>0$
\cite[Definition~1.10, p.~5]{BeckerMosheiff2021}; \cref{cor:degree-class} covers every $F$ such that, for
some real numbers $C>0$ and $\delta_0>0$ and every $\delta$ with $0<\delta<\delta_0$, $F$ is nonnegative
at $\delta$ and satisfies with this $C$ the two inequalities of their Definition~1.10, monotone or not.

\begin{lemma}\label{lem:comm-relators}
Let $d\in\N$ and let $X$ be a set.
\begin{enumerate}[label=(\alph*)]
\item For every $\Phi\in\Sym(X)^d$ and all $i,j\in\nset d$,
  $\Phi(x_ix_jx_i^{-1}x_j^{-1})=\Phi_i\Phi_j\Phi_i^{-1}\Phi_j^{-1}$.
\item If $X$ is finite, then $d_H(aba^{-1}b^{-1},1)=d_H(ab,ba)$ for all $a,b\in\Sym(X)$.
\item For all $i,j\in\nset d$ with $i\ne j$, the reduced word of $x_ix_jx_i^{-1}x_j^{-1}$ is the
  word $x_i\,x_j\,x_i^{-1}\,x_j^{-1}$ of length $4$.
\item The map $(i,j)\mapsto x_ix_jx_i^{-1}x_j^{-1}$ is injective on the set of pairs
  $(i,j)\in\nset d\times\nset d$ with $i<j$.
\item If $X$ is finite, then $L_{E^d_{\mathrm{comm}}}(s)=\delta(s)$ for every $s\in\Sym(X)^d$.
\item In every group, $aba^{-1}b^{-1}=1$ if and only if $ab=ba$.
\item A tuple $t\in\Sym(X)^d$ is an $E^d_{\mathrm{comm}}$-solution if and only if it is pairwise
  commuting.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The extension of $\Phi$ is a homomorphism sending $x_i$ to $\Phi_i$. (b) Writing $x=ba(y)$, we
have $aba^{-1}b^{-1}(x)=ab(y)$, so $x\mapsto(ba)^{-1}(x)$ maps the points moved by
$aba^{-1}b^{-1}$ onto the points where $ab$ and $ba$ differ. (c) No two adjacent letters are inverse
to each other, as $i\ne j$. (d) By (c), the first two letters of the reduced word determine $(i,j)$.
(e) By (d), $L_{E^d_{\mathrm{comm}}}(s)$ is the sum over the pairs $i<j$ of
$d_H(s(x_ix_jx_i^{-1}x_j^{-1}),1)$, which is $d_H(s_is_j,s_js_i)$ by (a) and (b). (f) Multiply on the
right by $b$ and then by $a$. (g) By (a) and (f), $t$ sends $x_ix_jx_i^{-1}x_j^{-1}$ to $1$ if and
only if $t_it_j=t_jt_i$, and commutation for the pairs $i<j$ gives it for all pairs.
\end{proof}

\begin{lemma}\label{lem:global-defect}
Let $d\in\N$ and $E=E^d_{\mathrm{comm}}$.
\begin{enumerate}[label=(\alph*)]
\item For every finite set $S$, every finite set $E'\subseteq\mathcal F(S)$, every finite set $X$
  and every $\Phi\colon S\to\Sym(X)$, $G_{E'}(\Phi)\ge0$.
\item Let $X$ be a finite set and $s,t\in\Sym(X)^d$. If $t$ is pairwise commuting, then
  $G_E(s)\le d_H(s,t)$.
\item Let $X$ be a finite set, $s\in\Sym(X)^d$ and $c\in\mathbb R$. If $c\le d_H(s,t)$ for every
  pairwise commuting $t\in\Sym(X)^d$, then $c\le G_E(s)$.
\item For every $n\in\N$ and every $\Phi\in\Sym(\nset n)^d$, $G_E(\Phi)\le d$.
\item For every finite set $S$, every finite set $E'\subseteq\mathcal F(S)$ and every $\delta\in\mathbb R$, $\mathrm{SR}_{E'}(\delta)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (a) and (e) every element of the defining set is at least $0$, by \cref{lem:hamming}(c) and by
(a), and the convention gives $0$ in the degenerate cases. By \cref{lem:comm-relators}(g), the
$E$-solutions are the pairwise commuting tuples, among them $t=1$; this gives (b), since the
defining set of $G_E(s)$ is bounded below by $0$, and (c), since that set is nonempty. Finally (d)
follows from (b) with $t=1$ and \cref{lem:hamming}(a).
\end{proof}

\begin{lemma}\label{lem:rate-bounds}
Let $d\in\N$ with $d\ge2$ and $E=E^d_{\mathrm{comm}}$.
\begin{enumerate}[label=(\alph*)]
\item There is a real number $C\ge0$ such that $\mathrm{SR}_E(\delta)\le C\,\delta^{1/d}$ for every
  real number $\delta\ge0$.
\item $\mathrm{SR}_E=O(\delta^{1/d})$ as $\delta\to0^+$.
\item If $k$ is a real number with $k\ge1$ and $\mathrm{SR}_E=O(\delta^{1/k})$ as $\delta\to0^+$,
  then $d\le k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C_0$ be given by \cref{cor:normalised} and $C=C_0^{1/d}$. Let $\delta\ge0$, $n\ge1$ and
$\Phi\in\Sym(\nset n)^d$ with $L_E(\Phi)\le\delta$. By \cref{cor:normalised} and
\cref{lem:comm-relators}(e) there is a pairwise commuting $t$ with
$d_H(\Phi,t)^d\le C_0\,\delta(\Phi)=C_0L_E(\Phi)\le C_0\delta$, so
$G_E(\Phi)\le d_H(\Phi,t)\le C\,\delta^{1/d}$ by \cref{lem:global-defect}(b). As $C\,\delta^{1/d}\ge0$,
the supremum $\mathrm{SR}_E(\delta)$ is at most $C\,\delta^{1/d}$.

(b) follows from (a) and \cref{lem:global-defect}(e), with $c=C$ and $\varepsilon=1$.

(c) Suppose that $k<d$, so that $1/k>1/d$, and let $c$ and $\varepsilon$ be as in
\cref{def:degree}(a). By \cref{lem:example-limit}(b) and (c) there is $m\ge2$ with
$0<\delta_m<\varepsilon$ and $c\,\delta_m^{1/k}<b$, where $b=m^{d-1}/(8(d+1)N_m)$. For the tuple
$s$ of \cref{lem:example-limit}(a), \cref{lem:global-defect}(c) gives $b\le G_E(s)$. Since
$L_E(s)=\delta_m$ (\cref{lem:comm-relators}(e)) and the defining set of $\mathrm{SR}_E(\delta_m)$
is bounded above by $d$ (\cref{lem:global-defect}(d)), $G_E(s)\le\mathrm{SR}_E(\delta_m)$, and
$\mathrm{SR}_E(\delta_m)\le c\,\delta_m^{1/k}<b$ by \cref{lem:global-defect}(e), a contradiction.
\end{proof}

\begin{lemma}\label{lem:rate-lower}
Let $d\in\N$ and $E=E^d_{\mathrm{comm}}$.
\begin{enumerate}[label=(\alph*)]
\item For all real numbers $\delta\le\delta'$, $\mathrm{SR}_E(\delta)\le\mathrm{SR}_E(\delta')$.
\item Let $d\ge2$, and let $N_k$ and $\delta_k$ be as in \cref{lem:example-limit}. For every
  $k\in\N$ with $k\ge2$,
  \[
  \frac{k^{d-1}}{8(d+1)N_k}\le\mathrm{SR}_E(\delta_k).
  \]
\item Let $d\ge2$. There are real numbers $c>0$ and $\delta_0>0$ such that
  $c\,\delta^{1/d}\le\mathrm{SR}_E(\delta)$ for every real number $\delta$ with
  $0<\delta\le\delta_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If the defining set of $\mathrm{SR}_E(\delta)$ is empty, then $\mathrm{SR}_E(\delta)=0$, which is
at most $\mathrm{SR}_E(\delta')$ by \cref{lem:global-defect}(e). Otherwise it is a nonempty subset
of the defining set of $\mathrm{SR}_E(\delta')$, which is bounded above by $d$
(\cref{lem:global-defect}(d)), so its supremum is at most that of the larger set.

(b) For the tuple $s$ of \cref{lem:example-limit}(a), \cref{lem:global-defect}(c) gives
$k^{d-1}/(8(d+1)N_k)\le G_E(s)$, and $G_E(s)\le\mathrm{SR}_E(\delta_k)$ as in the proof of
\cref{lem:rate-bounds}(c).

(c) Put $A=3d(d-1)>0$, $\delta_0=A/2$ and $c=1/(24(d+1)A^{1/d})$. Let $0<\delta\le\delta_0$ and
$x=(A/\delta)^{1/d}$, so that $x^d=A/\delta\ge2$, $x\ge1$ and $\delta^{1/d}=A^{1/d}/x$. Let
$k=\lceil x\rceil+1$; then $k\ge2$ and $x\le k<x+2\le3x$. Since $k^d\ge x^d=A/\delta$ and
$k^d/2\le N_k\le k^d$, we have $\delta_k=A/(2N_k)\le A/k^d\le\delta$. By (b) and (a),
\[
c\,\delta^{1/d}=\frac1{24(d+1)x}\le\frac1{8(d+1)k}=\frac{k^{d-1}}{8(d+1)k^d}
\le\frac{k^{d-1}}{8(d+1)N_k}\le\mathrm{SR}_E(\delta_k)\le\mathrm{SR}_E(\delta).\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:rate}
Let $d\in\N$ with $d\ge2$. Then $\mathrm{SR}_{E^d_{\mathrm{comm}}}=\Theta(\delta^{1/d})$ as
$\delta\to0^+$.
\end{corollary}

\begin{proof}
Write $\mathrm{SR}=\mathrm{SR}_{E^d_{\mathrm{comm}}}$. By \cref{lem:rate-bounds}(b),
$\mathrm{SR}=O(\delta^{1/d})$. Let $c$ and $\delta_0$ be as in \cref{lem:rate-lower}(c). For
$0<\delta<\delta_0$, by \cref{lem:global-defect}(e),
$\abs{\delta^{1/d}}=\delta^{1/d}\le c^{-1}\mathrm{SR}(\delta)=c^{-1}\abs{\mathrm{SR}(\delta)}$, so the
function $\delta\mapsto\delta^{1/d}$ is $O(\mathrm{SR})$ with the constant $c^{-1}$ and
$\varepsilon=\delta_0$.
\end{proof}

\begin{lemma}\label{lem:transfer}
Let $F,G\colon\mathbb R\to\mathbb R$ and let $k$, $C$ and $\delta_0$ be real numbers with $k\ge1$,
$C>0$ and $\delta_0>0$. Suppose that $G(\delta)\ge0$ and $G(\delta)\le F(C\delta)+C\delta$ for every
$\delta$ with $0<\delta<\delta_0$, and that $F=O(\delta^{1/k})$ as $\delta\to0^+$. Then
$G=O(\delta^{1/k})$ as $\delta\to0^+$.
\end{lemma}

This is the argument of Remark~1.14 of Becker and Mosheiff, who note that if $F_1\sim F_2$ and
$F_1(\delta)\le O(\delta^{1/m})$, then $F_2(\delta)\le F_1(C\delta)+C\delta\le O(\delta^{1/m})$
\cite[Remark~1.14, p.~5]{BeckerMosheiff2021}.

\begin{proof}
Let $c$ and $\varepsilon$ be as in \cref{def:degree}(a) for $F$, and let
$0<\delta<\min(\varepsilon/C,1,\delta_0)$. Then $\abs{F(C\delta)}\le c\,C^{1/k}\delta^{1/k}$, and
$\delta\le\delta^{1/k}$ as $0<\delta<1$ and $0<1/k\le1$. Hence
$\abs{G(\delta)}=G(\delta)\le(c\,C^{1/k}+C)\,\delta^{1/k}$.
\end{proof}

\begin{corollary}\label{cor:degree}
Let $d\in\N$ with $d\ge2$. Then $\deg(\mathrm{SR}_{E^d_{\mathrm{comm}}})=d$, and $d$ is the least
element of the set of the real numbers $k\ge1$ such that $\mathrm{SR}_{E^d_{\mathrm{comm}}}=O(\delta^{1/k})$
as $\delta\to0^+$.
\end{corollary}

\begin{proof}
By \cref{lem:rate-bounds}(b) and (c), $d$ belongs to this set and is at most each of its elements.
So $d$ is its least element and its infimum in $[-\infty,+\infty]$, which is the degree by
\cref{def:degree}(b).
\end{proof}

\begin{corollary}\label{cor:degree-integer}
Let $d\in\N$ with $d\ge2$. Then $d$ is the least element of the set of the natural numbers $k\ge1$
such that $\mathrm{SR}_{E^d_{\mathrm{comm}}}=O(\delta^{1/k})$ as $\delta\to0^+$.
\end{corollary}

\begin{proof}
This set consists of the natural numbers in the set of \cref{cor:degree} and contains $d$, the
least element of that set.
\end{proof}

\begin{corollary}\label{cor:degree-class}
Let $d\in\N$ with $d\ge2$ and $F\colon\mathbb R\to\mathbb R$. Suppose that there are real numbers
$C>0$ and $\delta_0>0$ such that for every $\delta$ with $0<\delta<\delta_0$ we have $F(\delta)\ge0$,
\[
F(\delta)\le\mathrm{SR}_{E^d_{\mathrm{comm}}}(C\delta)+C\delta\quad\text{and}\quad
\mathrm{SR}_{E^d_{\mathrm{comm}}}(\delta)\le F(C\delta)+C\delta.
\]
Then $\deg(F)=d$, and $d$ is the least element of the set of the real numbers $k\ge1$ such that
$F=O(\delta^{1/k})$ as $\delta\to0^+$.
\end{corollary}

\begin{proof}
For real $k\ge1$, \cref{lem:transfer} applied in both directions with the same $C$ and $\delta_0$,
with the nonnegativity of
$\mathrm{SR}_{E^d_{\mathrm{comm}}}$ from \cref{lem:global-defect}(e), shows that
$F=O(\delta^{1/k})$ if and only if $\mathrm{SR}_{E^d_{\mathrm{comm}}}=O(\delta^{1/k})$. So the set of
the statement is that of \cref{cor:degree}, whose least element and infimum is $d$.
\end{proof}

\begin{lemma}\label{lem:global-min}
Let $S$ be a finite set, $E\subseteq\mathcal F(S)$ a finite set, $X$ a finite set and
$\Phi\colon S\to\Sym(X)$. Then there is an $E$-solution $\Psi\colon S\to\Sym(X)$ with
$d_H(\Phi,\Psi)=G_E(\Phi)$.
\end{lemma}

\begin{proof}
The map $\Psi=1$ sends every generator to the identity, so its extension to $\mathcal F(S)$ sends
every word to $1$, and $\Psi$ is an $E$-solution. As $S$ and $\Sym(X)$ are finite, there are finitely
many maps $S\to\Sym(X)$, so the set of the numbers $d_H(\Phi,\Psi)$, where $\Psi$ is an $E$-solution,
is finite and nonempty. Its infimum $G_E(\Phi)$ is therefore its least element, which is
$d_H(\Phi,\Psi)$ for some $E$-solution $\Psi$.
\end{proof}

\section{Notation and the objects of the proof}\label{sec:defs}

This section fixes the conventions of the paper and defines the objects on which the proof of
\cref{thm:main} is built: vectors and boxes in $\Z^d$, the greedy chain of a subgroup of $\Z^d$,
Gaussian elimination along the chain, heights and short generators, the canonical section, its
pivots, cells and prisms, closures of finite sets, atoms, words and charts of a $d$-tuple of
permutations, and the constants of the proof. All further definitions are made where they are
used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $d\in\N$ we write $\nset d=\{0,1,\dots,d-1\}$; tuples
and coordinates are indexed from $0$, so a $d$-tuple is $s=(s_0,\dots,s_{d-1})$. For $a,b\in\N$
we write $a\tm b=\max(a-b,0)$ for truncated subtraction and $\fl{a/b}$ for the quotient of $a$ by
$b$ in $\N$, with $\fl{a/0}=0$; where $b\le a$ is evident we write $a-b$. For $x\in\Q$, $\fl x$
is the greatest integer at most $x$ and $\lceil x\rceil$ the least integer at least $x$; for
$a,b\in\N$ with $b\ne0$ the two meanings of $\fl{a/b}$ agree. For integers $a$ and
$b\ne0$, $a\bmod b$ is the remainder of $a$ modulo $b$ in $\{0,1,\dots,\abs b-1\}$, and
$a\bmod0=a$. For $N\in\N$, $\Zm N$ is the ring of integers modulo $N$, with $\Zm0=\Z$. For a rational number $x$ we put $0^{-1}=0$, so that $x^{-1}$ is defined for every
$x\in\Q$. The cardinality of a finite set $A$ is $\card A$, and $\binom d2=d(d-1)/2$.

For a set $X$, $\Sym(X)$ is the group of permutations of $X$, with product $(fg)(x)=f(g(x))$; so
in a product of permutations the rightmost factor acts first. Thus $s_is_j(x)=s_i(s_j(x))$.
In counting defects we use the condition $s_is_j(x)\ne s_js_i(x)$, which for finite $X$ gives the
same count as the support of the commutator $s_is_js_i^{-1}s_j^{-1}$ (\cref{lem:comm-relators}(b)
and its proof).

Several objects are defined by choosing an element of a set of admissible candidates. For this we
use one fixed choice operator $\cho$ (Hilbert's $\varepsilon$-operator): for every nonempty ambient
set $U$ in which a choice is made below ($\Z^d$, $\Q$, $\nset d$ with $d\ge1$, $\N$, and the sets
of finite subsets of $\Z^d$ and of $X$), it assigns to every subset $A\subseteq U$ an element
$\cho(A)\in U$, with $\cho(A)\in A$ whenever $A\ne\emptyset$ and an arbitrary value otherwise. The
value $\cho(A)$ depends only on the set $A$, which is what makes the constructions below depend
only on the sets of candidates. The sets $X$ and $Y$ need not be nonempty: a choice of an element
of $X$ or of $Y$ is made only from a set of candidates that has been shown to be nonempty before
the choice (as in the proof of \cref{lem:transport}, where the choice is made only for $p\in g(R)$),
so that the ambient set is nonempty at that point.

\subsection{Vectors}\label{sec:vectors}

\begin{definition}\label{def:vectors}
Let $d\in\N$. We write $\Z^d$ and $\Q^d$ for the sets of functions $\nset d\to\Z$ and
$\nset d\to\Q$, with coordinatewise addition, and $v_t$ or $v(t)$ for the value of $v$ at $t$. The
map $\iota\colon\Z^d\to\Q^d$, $\iota(v)_t=v_t$, is the coordinatewise inclusion; it is an injective
additive map. For $v\in\Z^d$ the \emph{sup norm} $\nrm v$ and the \emph{$\ell^1$ norm} $\lone v$
are the natural numbers
\[
\nrm v=\max_{t\in\nset d}\abs{v_t}\quad(\text{with }\nrm v=0\text{ if }d=0),\qquad
\lone v=\sum_{t\in\nset d}\abs{v_t}.
\]
For $t\in\nset d$ and $m\in\Z$, $m e_t\in\Z^d$ is the vector with $t$-coordinate $m$ and all
other coordinates $0$; $e_t=1e_t$ is the $t$-th unit vector. For $R\in\N$ the \emph{box} of radius
$R$ is the finite set $\bx(R)=\{v\in\Z^d : -R\le v_t\le R\text{ for all }t\in\nset d\}$.
\end{definition}

\subsection{The greedy chain}\label{sec:greedy}

\begin{definition}\label{def:chain}
Let $\Lambda\le\Z^d$ be a subgroup and $W\subseteq\Q^d$ a $\Q$-linear subspace.
\begin{enumerate}[label=(\alph*)]
\item $\Out(\Lambda,W)$ holds if some $u\in\Lambda$ satisfies $\iota(u)\notin W$.
\item $\MinOut(\Lambda,W,u)$ holds for $u\in\Z^d$ if $u\in\Lambda$, $\iota(u)\notin W$, and
  $\nrm u\le\nrm w$ for every $w\in\Lambda$ with $\iota(w)\notin W$. We put
  $\operatorname{next}(\Lambda,W)=\cho(\{u\in\Z^d : \MinOut(\Lambda,W,u)\})$.
\item The \emph{chain spans} $W_i=W_i(\Lambda)$, $i\in\N$, are the subspaces of $\Q^d$ defined by
  $W_0=0$ and $W_{i+1}=W_i+\Q\,\iota(\operatorname{next}(\Lambda,W_i))$.
\item The \emph{chain vectors} and \emph{chain lengths} are $v_i=v_i(\Lambda)=
  \operatorname{next}(\Lambda,W_i)\in\Z^d$ and $\ell_i=\ell_i(\Lambda)=\nrm{v_i}\in\N$.
\item For $r\in\N$, the \emph{level} $\lev(\Lambda,r)$ is the least $i\in\N$ such that
  $\Out(\Lambda,W_i)$ fails or $r<\ell_i$; such an $i$ exists by \cref{lem:chain}(d).
\item The \emph{chain groups} are $H_i=H_i(\Lambda)=\{h\in\Lambda : \iota(h)\in W_i\}$, subgroups of
  $\Lambda$.
\end{enumerate}
We write $O_i$ for $\Out(\Lambda,W_i)$, and $O_{<i}$ for the statement that $O_m$ holds for every
$m<i$.
\end{definition}

\subsection{Gaussian elimination with maximal pivots}\label{sec:elimination}

\begin{definition}\label{def:elim}
Let $d\ge1$.
\begin{enumerate}[label=(\alph*)]
\item For $y\in\Q^d$, $\piv(y)=\cho(\{k\in\nset d : \abs{y_{k'}}\le\abs{y_k}\text{ for all }
  k'\in\nset d\})$, a coordinate at which $\abs y$ is maximal.
\item Let $v=(v_i)_{i\in\N}$ be a sequence in $\Z^d$. The spans are
  $V_i=V_i(v)=\spn_\Q\{\iota(v_k) : k<i\}$. The \emph{elimination maps} $E_i=E_i(v)$ are the
  $\Q$-linear maps $\Q^d\to\Q^d$, and the vectors $y_i\in\Q^d$, pivots $p_i\in\nset d$, vectors
  $g_i\in\Q^d$ and linear forms $\lambda_i\colon\Q^d\to\Q$ are defined by the simultaneous
  recursion
  \[
  E_0=\mathrm{id},\quad y_i=E_i(\iota(v_i)),\quad p_i=\piv(y_i),\quad
  \lambda_i(z)=E_i(z)_{p_i},\quad g_i=(y_i)_{p_i}^{-1}\,y_i,\quad
  E_{i+1}(z)=E_i(z)-\lambda_i(z)\,g_i.
  \]
\item $\Good(v,i)$ holds if $y_m\ne0$ for every $m<i$.
\end{enumerate}
For a subgroup $\Lambda\le\Z^d$ these objects are taken for the chain vectors $v=(v_i(\Lambda))_i$
of \cref{def:chain} unless another sequence is named; then $p_i$, $\lambda_i$, $g_i$ and $E_i$ refer
to $\Lambda$.
\end{definition}

\subsection{Heights and short generators}\label{sec:heightdef}

\begin{definition}\label{def:height}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$, with $\lambda_i$, $H_i$ and $\ell_i$ as in
\cref{def:chain,def:elim}.
\begin{enumerate}[label=(\alph*)]
\item The \emph{height} $a_i=a_i(\Lambda)\in\Q$ is $\cho(A_i)$, where $A_i$ is the set of
  $a\in\Q$ with $a>0$ such that for every $h\in H_{i+1}$ there is $k\in\Z$ with
  $\lambda_i(\iota(h))=ka$, and some $h\in H_{i+1}$ satisfies $\lambda_i(\iota(h))=a$.
\item The \emph{short generator} $h_i=h_i(\Lambda)\in\Z^d$ is $\cho(G_i)$, where $G_i$ is the set
  of $h\in H_{i+1}$ with $\lambda_i(\iota(h))=a_i$ and $\nrm h\le2^{i+1}\ell_i$.
\end{enumerate}
\end{definition}

\subsection{The canonical section}\label{sec:secdef}

\begin{definition}\label{def:section}
Let $d\ge1$ and $\Lambda\le\Z^d$ a subgroup, with $p_i$, $H_i$, $\ell_i$ and $h_i$ as above.
\begin{enumerate}[label=(\alph*)]
\item The function $\tau\colon\N\to\N$ is defined by $\tau(0)=1$ and
  $\tau(i+1)=2^{i+1}+2^{i+2}\tau(i)$.
\item The \emph{sections} $S_i\subseteq\Z^d$ and \emph{reductions} $\rho_i\colon\Z^d\to\Z^d$ are
  defined by recursion on $i$: $S_0=\Z^d$, $\rho_0=\mathrm{id}$, and
  \begin{gather*}
  S_{i+1}=\{z\in S_i : z_{p_i}\ge0\text{ and }\rho_i(z+kh_i)_{p_i}<0\text{ for every integer }
  k<0\},\\
  \rho_{i+1}(z)=\cho(\{w\in S_{i+1} : w-z\in H_{i+1}\}).
  \end{gather*}
\item The \emph{orbit error} at level $i$ is the rational number
  $\varepsilon_i=(2^i-1)\,\tau(i\tm1)\,\ell_i$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:cells}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$, with $p_j$, $\ell_j$, $S_i$ and $\rho_i$ as
above.
\begin{enumerate}[label=(\alph*)]
\item The \emph{pivot set} is $\Piv_i=\{p_j : j<i\}\subseteq\nset d$. A coordinate
  $t\notin\Piv_i$ is \emph{free} at level $i$.
\item The \emph{pivot projection} $\pi_i\colon\Z^d\to\Z^d$ is given by $\pi_i(z)_t=z_t$ for
  $t\in\Piv_i$ and $\pi_i(z)_t=0$ for $t\notin\Piv_i$.
\item The \emph{pivot bound} is $\pbd_i=\sum_{j<i}\tau(j)\ell_j\in\N$.
\item The \emph{cell} is the finite set $\cell_i=\{u\in S_i : 0\le u_t\le\pbd_i\text{ for }
  t\in\Piv_i,\ u_t=0\text{ for }t\notin\Piv_i\}$, and $\ms_i=\card{\cell_i}$.
\item The \emph{reduction error} is $\nu_i(y)=y-\rho_i(y)$ for $y\in\Z^d$, and the \emph{seam} of
  $e\in\Z^d$ is the natural number $\seam_i(e)=\sum_{u\in\cell_i}\nrm{\nu_i(u+\pi_i(e))}$.
\item For $lo,hi\in\Z^d$ the \emph{prism} is the finite set
  \[
  \prism_i(lo,hi)=\{z\in S_i : 0\le z_t\le\pbd_i\text{ for }t\in\Piv_i,\
  lo_t\le z_t\le hi_t\text{ for }t\notin\Piv_i\}.
  \]
\item The \emph{steps} at level $i$ are the maps $\stp_i(j,\cdot)\colon\Z^d\to\Z^d$,
  $\stp_i(j,z)=\rho_i(z+e_j)$, for $j\in\nset d$.
\end{enumerate}
When the subgroup must be named we write $S_i(\Lambda)$, $\rho_i(\Lambda)$, $\Piv_i(\Lambda)$,
$\cell_i(\Lambda)$, $\ms(\Lambda,i)$, $\prism_i(\Lambda;lo,hi)$ and so on.
\end{definition}

The formulas for $\tau$ in \cref{def:section}(a), for $\varepsilon_i$ in \cref{def:section}(c) and
for $\pbd_i$ in \cref{def:cells}(c) involve no pivot coordinate, and they define these numbers for
every $d\in\N$; they are used in this generality in \cref{def:constants}, \cref{lem:eps} and
\cref{prop:locality}(c). The definitions that involve a pivot coordinate require $d\ge1$.

\subsection{Closures}\label{sec:closuredef}

\begin{definition}\label{def:closure}
Let $Y$ be a set, $d\in\N$, $T=(T_0,\dots,T_{d-1})$ a $d$-tuple of maps $Y\to Y$ and $R\subseteq Y$
a finite set.
\begin{enumerate}[label=(\alph*)]
\item A \emph{closure} of $R$ is a $d$-tuple $t=(t_0,\dots,t_{d-1})$ of maps $Y\to Y$ such that
  for all $j,k\in\nset d$: $t_j(z)\in R$ for $z\in R$, $t_j$ is injective on $R$, and
  $t_j(t_k(z))=t_k(t_j(z))$ for $z\in R$.
\item The \emph{cost} of a $d$-tuple $t$ of maps $Y\to Y$ on $R$ is
  $\cost(T,t,R)=\sum_{j\in\nset d}\card{\{z\in R : t_j(z)\ne T_j(z)\}}$.
\item For $c\in\N$, $\Closable(T,R,c)$ holds if some closure $t$ of $R$ satisfies
  $\cost(T,t,R)\le c$; we then say that $R$ is \emph{closable} for $T$ at cost $c$.
\end{enumerate}
\end{definition}

\subsection{Atoms}\label{sec:atomdef}

\begin{definition}\label{def:atoms}
Let $d\ge1$.
\begin{enumerate}[label=(\alph*)]
\item An \emph{atom} is a triple $a=(\beta,q,c)\in\Z^d\times\nset d\times\Z$.
\item For a subgroup $\Lambda\le\Z^d$, $i\in\N$ and $z\in\Z^d$, the atom $a=(\beta,q,c)$
  \emph{holds} at $z$ at level $i$, written $\Holds_i(a,z)$, if $c\le\rho_i(z+\beta)_q$.
\item Let $P,R\subseteq\Z^d$ be finite, $A$ a finite set of atoms and $\mathrm{ev}$ a relation
  between atoms and vectors. Then $\Sat(P,A,\mathrm{ev},R)$ holds if $R\subseteq P$ and for all
  $z,z'\in P$ such that $\mathrm{ev}(a,z)$ holds if and only if $\mathrm{ev}(a,z')$ holds, for
  every $a\in A$, $z\in R$ implies $z'\in R$.
\end{enumerate}
\end{definition}

Thus $\Sat(P,A,\mathrm{ev},R)$ says that $R\subseteq P$ is a union of classes of the equivalence
relation on $P$ under which $z$ and $z'$ are equivalent when every atom of $A$ has the same truth
value at $z$ and at $z'$. With $\mathrm{ev}=\Holds_i$, the atom $(\beta,q,c)$ is the threshold
condition $c\le\rho_i(z+\beta)_q$ on one coordinate of a reduced translate of $z$.

\subsection{Words, charts and bad points}\label{sec:worddef}

\begin{definition}\label{def:words}
Let $X$ be a set, $d\in\N$ and $s=(s_0,\dots,s_{d-1})\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{letter} is a pair $(k,+)$ or $(k,-)$ with $k\in\nset d$, its \emph{index}. It acts
  on $X$ by $\wrd{(k,+)}=s_k$ and $\wrd{(k,-)}=s_k^{-1}$, and its vector is $e_k$ or $-e_k$,
  respectively.
\item A \emph{word} is a finite sequence $\omega=\xi_1\xi_2\cdots\xi_m$ of letters, of
  length $m$; $\omega\omega'$ is the concatenation. The word acts by
  $\wrd\omega=\wrd{\xi_1}\,\wrd{\xi_2}\cdots\wrd{\xi_m}\in\Sym(X)$, so its last letter is
  applied first, and the empty word acts by the identity. Its \emph{exponent sum} $\wsum(\omega)\in\Z^d$
  is the sum of the vectors of its letters.
\item For $k\in\nset d$ and $m\in\Z$, $\blk(k,m)$ is the word of $\abs m$ letters, each equal to
  $(k,+)$ if $m\ge0$ and to $(k,-)$ if $m<0$. For $v\in\Z^d$ the \emph{canonical word} is
  $\canon(v)=\blk(0,v_0)\,\blk(1,v_1)\cdots\blk(d-1,v_{d-1})$.
\item The \emph{chart} at $y\in X$ is the map $\chart y\colon\Z^d\to X$,
  $\chart y(v)=\wrd{\canon(v)}(y)=s_0^{v_0}s_1^{v_1}\cdots s_{d-1}^{v_{d-1}}(y)$.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:bad}
Let $X$ be a set, $d\in\N$ and $s\in\Sym(X)^d$, with words as in \cref{def:words}.
\begin{enumerate}[label=(\alph*)]
\item A point $y\in X$ is \emph{bad} if there are $k<k'$ in $\nset d$ and letters $\xi$ of index
  $k$ and $\xi'$ of index $k'$ with
  $\wrd\xi(\wrd{\xi'}(y))\ne\wrd{\xi'}(\wrd\xi(y))$, that is,
  $s_k^{\epsilon}s_{k'}^{\epsilon'}(y)\ne s_{k'}^{\epsilon'}s_k^{\epsilon}(y)$ for some
  signs $\epsilon,\epsilon'\in\{+,-\}$, read as $\pm1$ in exponents; otherwise it is \emph{good}. We
  write $\Bad(s)$ for the set of bad
  points and, when $X$ is finite, $B=\card{\Bad(s)}$.
\item For $l\in\N$, $\Clean(y,l)$ holds if $\wrd\omega(y)$ is good for every word $\omega$ of length
  at most $l$.
\item For $y,z\in X$ and $l\in\N$, $\Near(y,z,l)$ holds if $\wrd\omega(y)=z$ for some word $\omega$ of
  length at most $l$.
\item For $l\in\N$, the \emph{ball} is the finite set
  $\ball(y,l)=\{\wrd\omega(y) : \omega\text{ a word of length at most }l\}$.
\end{enumerate}
\end{definition}

\subsection{Constants}\label{sec:constants}

\begin{definition}\label{def:constants}
Let $d\in\N$ and $\tau$ as in \cref{def:section}. The following natural numbers depend only on $d$
and on the arguments written; in all of them $d$ is fixed and suppressed from the notation.
\begin{align*}
\cgam&=1+2^{2d+1}\,2^{d^2+1}, &
\cbet&=2^d\,2^{d^2+1}\,\cgam^{\,d},\\
\calp&=2^{d^2+1}, &
\cmu&=(2\tau(d))^d\,2^{d^2},\\
\cQ&=\calp\,\tau(d)\,(1+2^{d+1}), &
\ctwo&=2^d\,(2\tau(d)+1)\,(2^d+1),\\
\cK&=\calp\,2^d\,(2\tau(d)+1), &
\csg&=3\cdot2^d\,\tau(d),\\
\ckD&=\calp\,\tau(d)\,(1+3\cdot2^d), &
\cnD N&=N\,(2\ckD+1)\,(\cQ+3)+\cQ,\\
\crad\rho&=4d\,(2d+1)\,\rho, &
\czero&=2^d\,(1+\tau(d)),\\
\cone&=d\,\czero, &
\ckap&=6\czero+6\cone+4d,\\
\caB&=\crad{\ckap}+10\cone, &
\ckX Y&=\calp\,(\tau(d)+2^dY+2^d\tau(d)),\\
\cys Y&=Y+(\ckX Y+\cQ)\,2^{d+1}, &
\cyB&=\mathrm y^{(d)}(3\czero+6\cone),\\
\ckP&=\ckX{\cyB}, &
\cnNb&=2\,(6d\,\cone+1)^d,\\
\cvol&=(2\tau(d))^d\,(6d)^d\,(2\cbet+6d)^d, &
\cD&=4\,(2\cC)^d,
\end{align*}
where $N,Y,\rho\in\N$ and $\mathrm y^{(d)}$ is the $d$-fold iterate of the map
$Y\mapsto\cys Y$; further
\begin{align*}
\cnTot&=2d\,(4\czero+1)^d+\cnNb\cdot\bigl(2d\,(6\czero+6\cone+1)^d\,((2\ckP+1)(\cQ+3))^d\bigr),\\
\csum&=\sum_{i=0}^{d}\ccl i{\cnTot}{2\czero+1},\qquad
\cC=\csum\,\cvol\,\bigl(1+(4\caB+3)^d\bigr)+d\,(2\caB+1)^d,
\end{align*}
the \emph{seam constants} $\cseam i$, $i\in\N$, are defined by $\cseam0=0$ and
\[
\cseam{i+1}=\cmu\,\bigl(2\tau(d)\,\cseam i+\ctwo\,(\cK+1)\,(1+\cseam i)\bigr),
\]
and the \emph{closure constants} $\ccl iN\lambda$, $i,N,\lambda\in\N$, by recursion on $i$:
\begin{align*}
\ccl0N\lambda&=4^N\,d\,\bigl(2d\,(1+\cseam d)\,\lambda^{d\tm1}\bigr),\\
\ccl{i+1}N\lambda&=4^N\,(d\tm(i+1))\,\Bigl(2d\,(1+\cseam d)\,\lambda^{(d\tm(i+1))\tm1}\\
&\qquad+(2\csg+1)\,(\lambda+1)^{(d\tm(i+1))\tm1}\,\cmu\,\ccl i{\cnD N}{2\tau(d)}\Bigr).
\end{align*}
\end{definition}

\section{The greedy chain of a subgroup of \texorpdfstring{$\Z^d$}{Z\textasciicircum d}}\label{sec:chain}


The greedy chain of $\Lambda\le\Z^d$ plays the role of a system of successive minima: the vectors
of $\Lambda$ of norm at most $r$ lie in $W_{\lev(\Lambda,r)}$ (\cref{lem:short-low}), and the chain
up to $\lev(\Lambda,R)$ depends only on the vectors of norm at most $R$ (\cref{lem:chain-local}),
which makes \cref{sec:section,sec:seam} local. Elimination along it gives forms $\lambda_i$ with
coefficient growth at most $2^i$ (\cref{lem:elim-growth}), which measure the layers $H_{i+1}/H_i$.

\subsection{Elementary facts}\label{sec:chain-elementary}

For $z\in\Z$, $\operatorname{sign}(z)\in\{-1,0,1\}$ is its sign, and the natural number $\abs z$,
compared with rationals, is read in $\Q$; part (f) below says that the readings agree.

\begin{lemma}\label{lem:norms}
Let $d\in\N$, $u,v\in\Z^d$, $m\in\Z$ and $R\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\nset d$, $\abs{v_t}\le\nrm v$ and $\abs{v_t}\le\lone v$; $\nrm v\le R$ if and
only if $\abs{v_{t'}}\le R$ for every
  $t'\in\nset d$; $\nrm v\le\lone v$; $\lone v\le d\,\nrm v$; and if
  $\nrm v\le R$, then $\lone v\le dR$.
\item $\lone0=0$ and $\nrm0=0$; $\lone{u+v}\le\lone u+\lone v$, $\lone{-v}=\lone v$ and
  $\lone{u-v}\le\lone u+\lone v$; $\nrm{u+v}\le\nrm u+\nrm v$, $\nrm{-v}=\nrm v$ and
  $\nrm{u-v}\le\nrm u+\nrm v$; and $\nrm{mv}\le\abs m\,\nrm v$.
\item For every $t\in\nset d$, $\nrm{me_t}\le\abs m$ and $\lone{me_t}=\abs m$.
\item $v\in\bx(R)$ if and only if $\nrm v\le R$, and $\card{\bx(R)}=(2R+1)^d$.
\item $\iota(v)_t=v_t$ for every $t\in\nset d$, $\iota(mv)=m\,\iota(v)$, and $\iota$ is injective.
\item Let $z\in\Z$ and $B\in\N$. The image in $\Q$ of the natural number $\abs z$ is the absolute
  value of $z$ in $\Q$; if $\abs z\le B$ in $\Q$, then $\abs z\le B$ in $\N$; if $\abs z\le B$ in
  $\N$, then $\abs z\le B$ in $\Q$. Further $\abs{\iota(v)_t}\le\nrm v$ in $\Q$ for every $t\in\nset d$,
  $\abs{\operatorname{sign}(z)}\le1$ and $\operatorname{sign}(z)\,\abs z=z$ in $\Q$.
\item For $a,b\in\Q$, $\abs{a-b}\le\abs a+\abs b$; and for $n\in\N$,
  $\sum_{k<n}2^k=2^n-1$ in $\Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each $\abs{v_t}$ is bounded by the supremum $\nrm v$ and by the sum $\lone v$. The supremum is
at most $R$ exactly when every $\abs{v_{t'}}$ is, including the empty family for $d=0$ since
$R\ge0$; applied with $R=\lone v$ this gives $\nrm v\le\lone v$, and bounding the $d$ summands of
$\lone v$ by $\nrm v$ gives the last two claims. (b), (c) and (d) follow from (a) and the
triangle inequality in $\Z$, coordinatewise, $\bx(R)$ being a product of $d$ intervals of $2R+1$
integers. (e) is coordinatewise, and (f) holds because the absolute value of an integer is $z$ or
$-z$ in either reading. In (g), use the triangle inequality for $a$ and $-b$, and induction on $n$.
\end{proof}

The counts of \cref{def:counts} are used as iterated sums over the indices.

\begin{lemma}\label{lem:counts}
Let $X$ be a finite set, $d\in\N$ and $s,t\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item $\dfct(s)=\sum_{i\in\nset d}\sum_{j\in\nset d}c_{ij}$, where
  $c_{ij}=\card{\{x\in X : s_is_j(x)\ne s_js_i(x)\}}$ if $i<j$ and $c_{ij}=0$ otherwise.
\item $\chg(s,t)=\sum_{i\in\nset d}\card{\{x\in X : s_i(x)\ne t_i(x)\}}$.
\item $\sum_{i\in\nset d}\sum_{j\in\nset d}\delta_{ij}=\binom d2$, where $\delta_{ij}=1$ if $i<j$ and
  $\delta_{ij}=0$ otherwise.
\item For finite sets $A$ and $B$ and every subset $Q\subseteq A\times B$,
  $\card Q=\sum_{a\in A}\card{\{b\in B : (a,b)\in Q\}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(d) sums the indicator function of $Q$ first over $b$, and (a) and (b) are the same computation for
the sets of \cref{def:counts}. (c) follows by induction on $d$, splitting off the index $0$: the row
$i=0$ contributes $d$, the others $\binom d2$, and $d+\binom d2=\binom{d+1}2$.
\end{proof}

\subsection{The greedy chain}\label{sec:chain-greedy}

Here $\Lambda\le\Z^d$ is an arbitrary subgroup, with the chain data of \cref{def:chain}. The chain vectors and lengths are defined for every
$i$ but have their intended meaning only under $O_i$, a hypothesis of most statements.

\begin{lemma}\label{lem:chain}
Let $d\in\N$ and $\Lambda\le\Z^d$ a subgroup.
\begin{enumerate}[label=(\alph*)]
\item For every $\Q$-subspace $W\subseteq\Q^d$ with $\Out(\Lambda,W)$ there is $u\in\Z^d$ with
  $\MinOut(\Lambda,W,u)$, and $\MinOut(\Lambda,W,\operatorname{next}(\Lambda,W))$ holds. If $O_i$,
  then $v_i\in\Lambda$, $\iota(v_i)\notin W_i$, $\ell_i\le\nrm w$ for every $w\in\Lambda$ with
  $\iota(w)\notin W_i$, $1\le\ell_i$, and $i<d$.
\item $W_0=0$ and $W_{i+1}=W_i+\Q\,\iota(v_i)$ for every $i$; $W_i\subseteq W_{i+1}$, and
  $W_i\subseteq W_j$ for $i\le j$; $\iota(v_k)\in W_i$ for $k<i$; $O_{i+1}$ implies $O_i$, and $O_j$
  with $i\le j$ implies $O_i$; $O_{i+1}$ implies $\ell_i\le\ell_{i+1}$, and $O_j$ with $i\le j$
  implies $\ell_i\le\ell_j$.
\item If $O_{<i}$, then $i\le\dim_\Q W_i$. There is $i\le d$ such that $O_i$ fails. If $O_{<i}$,
  then $i\le d$.
\item For every $r\in\N$ there is $i\in\N$ such that $O_i$ fails or $r<\ell_i$. For every $r\in\N$,
  $O_{\lev(\Lambda,r)}$ fails or $r<\ell_{\lev(\Lambda,r)}$; for every $i<\lev(\Lambda,r)$, $O_i$
  holds and $\ell_i\le r$; $\lev(\Lambda,r)\le d$; and $\lev(\Lambda,r)\le\lev(\Lambda,r')$ for
  $r\le r'$.
\item $h\in H_i$ if and only if $h\in\Lambda$ and $\iota(h)\in W_i$; $H_i\subseteq H_j$ for $i\le j$;
  and if $k<i$ and $O_k$, then $v_k\in H_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Under $\Out(\Lambda,W)$ a vector of least norm among the $u\in\Lambda$ with
$\iota(u)\notin W$ exists, so $\operatorname{next}(\Lambda,W)$ is chosen from a nonempty set. For
$W=W_i$ this gives the claims on $v_i$, and $\ell_i\ge1$ since $\iota(v_i)\notin W_i$ forces
$v_i\ne0$; the bound $i<d$ is proved in (c). (b) The spans increase by definition, and a witness
outside $W_j$ lies outside $W_i$ for $i\le j$. Under $O_{i+1}$, $v_{i+1}$ lies in $\Lambda$ outside
$W_{i+1}\supseteq W_i$, so it competes at step $i$ and $\ell_i\le\ell_{i+1}$ by (a); induction
gives $\ell_i\le\ell_j$. (c) Under $O_{<i}$ each $\iota(v_k)$, $k<i$, lies in $W_{k+1}$ but not in
$W_k$, so $\dim W_i\ge i$. With (b), $O_i$ gives $i+1\le\dim W_{i+1}\le d$, the last claim of (a);
so $O_d$ fails, and $O_{<i}$ with $i\ge1$ gives $O_{i-1}$, hence $i\le d$. (d) As $O_d$ fails, the
level exists, is at most $d$, and the condition fails below it; for $r\le r'$ the condition for
$r'$ at $\lev(\Lambda,r')$ implies that for $r$. (e) follows from the definition of $H_i$, (a) and
(b).
\end{proof}

\begin{lemma}\label{lem:short-low}
Let $d\in\N$, $\Lambda\le\Z^d$ a subgroup, $r\in\N$ and $w\in\Lambda$ with $\nrm w\le r$. Then
$\iota(w)\in W_{\lev(\Lambda,r)}$.
\end{lemma}

\begin{proof}
Otherwise $w$ witnesses $O_L$ for $L=\lev(\Lambda,r)$, so $r<\ell_L\le\nrm w\le r$ by
\cref{lem:chain}(a),(d).
\end{proof}

Each chain vector is chosen from the set of shortest vectors outside the current span, so subgroups
with the same vectors of norm at most $R$ have the same chain up to the level at radius $R$.

\begin{lemma}\label{lem:chain-local}
Let $d\in\N$, let $\Lambda,\Lambda'\le\Z^d$ be subgroups and $R\in\N$, and assume that for every
$u\in\Z^d$ with $\nrm u\le R$, $u\in\Lambda$ if and only if $u\in\Lambda'$.
\begin{enumerate}[label=(\alph*)]
\item Let $W\subseteq\Q^d$ be a $\Q$-subspace and $u_0\in\Z^d$ with $\MinOut(\Lambda,W,u_0)$ and
  $\nrm{u_0}\le R$. Then for every $u\in\Z^d$, $\MinOut(\Lambda,W,u)$ holds if and only if
  $\MinOut(\Lambda',W,u)$ holds.
\item Let $W\subseteq\Q^d$ be a $\Q$-subspace with $\Out(\Lambda,W)$ and
  $\nrm{\operatorname{next}(\Lambda,W)}\le R$. Then
  $\operatorname{next}(\Lambda',W)=\operatorname{next}(\Lambda,W)$.
\item $W_i(\Lambda')=W_i(\Lambda)$ for every $i\le\lev(\Lambda,R)$, and $v_i(\Lambda')=v_i(\Lambda)$
  for every $i<\lev(\Lambda,R)$.
\item $\lev(\Lambda',R)=\lev(\Lambda,R)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\MinOut(\Lambda,W,u)$, then $\nrm u\le\nrm{u_0}\le R$, so $u\in\Lambda'$, and a shorter
$w\in\Lambda'$ with $\iota(w)\notin W$ would have norm below $R$, hence lie in $\Lambda$, against
the minimality of $u$. The converse is the same argument with $\Lambda$ and $\Lambda'$ exchanged,
using $u_0\in\Lambda'$. (b) By (a) with $u_0=\operatorname{next}(\Lambda,W)$ the two sets of
minimisers coincide, and so do their chosen elements. (c) Induction on $i$: for
$i<\lev(\Lambda,R)$, \cref{lem:chain}(d) gives $O_i$ and $\ell_i(\Lambda)\le R$, so (b) with
$W=W_i(\Lambda)=W_i(\Lambda')$ gives $v_i(\Lambda')=v_i(\Lambda)$ and
$W_{i+1}(\Lambda')=W_{i+1}(\Lambda)$.

(d) Put $L=\lev(\Lambda,R)$, so $W_L(\Lambda')=W_L(\Lambda)$ by (c). If $O_L$ held for $\Lambda'$
with $\ell_L(\Lambda')\le R$, then $v_L(\Lambda')$ would lie in $\Lambda$ outside $W_L(\Lambda)$, so
$O_L$ would hold for $\Lambda$ and $R<\ell_L(\Lambda)\le\nrm{v_L(\Lambda')}\le R$ by
\cref{lem:chain}(a),(d); hence $\lev(\Lambda',R)\le L$. If $L'=\lev(\Lambda',R)<L$, then $O_{L'}$
holds for $\Lambda$ with $\ell_{L'}(\Lambda)\le R$, and by (c) the vector
$v_{L'}(\Lambda)=v_{L'}(\Lambda')$ lies in $\Lambda'$ outside $W_{L'}(\Lambda')$; so $O_{L'}$ holds
for $\Lambda'$ and $R<\ell_{L'}(\Lambda')=\ell_{L'}(\Lambda)\le R$, a contradiction.
\end{proof}

\subsection{Gaussian elimination with maximal pivots}\label{sec:chain-elim}

Here $d\ge1$, $v$ is any sequence in $\Z^d$ with the elimination data of \cref{def:elim}, and $E_i$ and $\lambda_i$ are $\Q$-linear by induction.

\begin{lemma}\label{lem:elim-id}
Let $d\ge1$, $v$ a sequence in $\Z^d$, $i,j,k\in\N$ and $z\in\Q^d$.
\begin{enumerate}[label=(\alph*)]
\item $E_{i+1}(z)=E_i(z)-\lambda_i(z)g_i$, $\lambda_i(z)=E_i(z)_{p_i}$, and
  $\lambda_j(\iota(v_j))=(y_j)_{p_j}$.
\item $z-E_i(z)=\sum_{j<i}\lambda_j(z)g_j$.
\item $z-E_i(z)\in V_i$, and $g_i\in V_{i+1}$.
\item If $z_{p_j}=0$ for every $j<i$, then $E_i(z)=z$.
\item If $E_i(z)=0$, then $z\in V_i$.
\item $V_{i+1}=V_i+\Q\,\iota(v_i)$; $V_i\subseteq V_j$ for $i\le j$; and $\iota(v_k)\in V_i$ for
  $k<i$. (This part holds for every $d\in\N$, with $V_i$ defined by the same formula.)
\item For every $y\in\Q^d$ and $t\in\nset d$, $\abs{y_t}\le\abs{y_{\piv(y)}}$; and if $y\ne0$,
  then $y_{\piv(y)}\ne0$.
\item If $\Good(v,j)$ and $i\le j$, then $\Good(v,i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (f) and (h) restate \cref{def:elim}, and (b) follows from (a) by induction on $i$. For (c),
induction on $i$: if $z-E_i(z)\in V_i$ for all $z$, then
$y_i=\iota(v_i)-(\iota(v_i)-E_i(\iota(v_i)))\in V_{i+1}$ by (f), so $g_i\in V_{i+1}$ and
$z-E_{i+1}(z)=(z-E_i(z))+\lambda_i(z)g_i\in V_{i+1}$; (e) is the case $E_i(z)=0$. (d) follows by
induction from (a), since $E_i(z)=z$ gives $\lambda_i(z)=z_{p_i}=0$. In (g), $\piv(y)$ is chosen
among the maximisers of $\abs{y_t}$ on the nonempty set $\nset d$, and $y_{\piv(y)}=0$ forces $y=0$.
\end{proof}

\begin{lemma}\label{lem:elim-good}
Let $d\ge1$, $v$ a sequence in $\Z^d$, $i,j,k\in\N$ and $z\in\Q^d$.
\begin{enumerate}[label=(\alph*)]
\item If $\Good(v,i)$, then $E_i(z')_{p_j}=0$ for every $j<i$ and every $z'\in\Q^d$.
\item If $\Good(v,i)$ and $j<i$, then $(g_i)_{p_j}=0$.
\item If $y_i\ne0$, then $(g_i)_{p_i}=1$ and $\abs{(g_i)_t}\le1$ for every $t\in\nset d$.
\item If $\Good(v,i)$, then $E_i(\iota(v_j))=0$ for every $j<i$.
\item If $\Good(v,i)$, then $E_i(z)=0$ if and only if $z\in V_i$; in particular $E_i(z)=0$ for
  $z\in V_i$.
\item If $\Good(v,j)$ and $z\in V_j$, then $\lambda_j(z)=0$.
\item If $\Good(v,j)$, then $E_j(g_j)=g_j$.
\item If $\Good(v,j+1)$ and $z\in V_{j+1}$, then $z-\lambda_j(z)g_j\in V_j$.
\item If $\Good(v,j+1)$ and $k<j$, then $p_k\ne p_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) holds because $(y_i)_{p_i}\ne0$ is a coordinate of largest absolute value of $y_i$
(\cref{lem:elim-id}(g)). (a) follows by induction on $i$ from
$E_{i+1}(z')_{p_j}=E_i(z')_{p_j}-\lambda_i(z')(g_i)_{p_j}$: for $j<i$ both terms vanish by the
induction hypothesis, $g_i$ being a multiple of $E_i(\iota(v_i))$, and for $j=i$ the right side is
$\lambda_i(z')-\lambda_i(z')$ by (c), as $y_i\ne0$ under $\Good(v,i+1)$. (b) is (a) for $z'=\iota(v_i)$. (d) follows by induction: for
$j<i$, $E_i(\iota(v_j))=0$ gives $\lambda_i(\iota(v_j))=0$, and
$E_{i+1}(\iota(v_i))=y_i-(y_i)_{p_i}g_i=0$ as $(y_i)_{p_i}\ne0$. By (d) and linearity $E_i$
vanishes on $V_i$, and \cref{lem:elim-id}(e) gives the converse, which is (e); (f) follows. (g) is
\cref{lem:elim-id}(d) with (b). For (h), $E_j(z-\lambda_j(z)g_j)=E_j(z)-\lambda_j(z)g_j=E_{j+1}(z)=0$
by (g) and (e) at $j+1$; apply \cref{lem:elim-id}(e). For (i), $(y_j)_{p_k}=0$ by (a) at $j$, while
$(y_j)_{p_j}\ne0$.
\end{proof}

As $\abs{(g_k)_t}\le1$ when $y_k\ne0$, the elimination coefficients grow at most geometrically.

\begin{lemma}\label{lem:elim-growth}
Let $d\ge1$ and $v$ a sequence in $\Z^d$.
\begin{enumerate}[label=(\alph*)]
\item Let $j\in\N$ with $\Good(v,j)$, $z\in\Q^d$ and $B\in\Q$ with $\abs{z_{p_k}}\le B$ for every
  $k\le j$. Then $\abs{\lambda_j(z)}\le2^jB$.
\item Let $i\in\N$ with $\Good(v,i)$, $z\in\Q^d$ and $B\in\Q$ with $B\ge0$ and
  $\abs{z_{p_k}}\le B$ for every $k<i$. Then $\abs{(z-E_i(z))_t}\le(2^i-1)B$ for every
  $t\in\nset d$. If moreover $z\in V_i$, then $\abs{z_t}\le(2^i-1)B$ for every $t\in\nset d$.
\item Let $j\in\N$ with $\Good(v,j)$. Then $\abs{(y_j)_t}\le2^j\nrm{v_j}$ for every $t\in\nset d$,
  and $\abs{\lambda_j(\iota(v_j))}\le2^j\nrm{v_j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Strong induction on $j$. Evaluating \cref{lem:elim-id}(b) at $p_j$ gives
$\lambda_j(z)=z_{p_j}-\sum_{k<j}\lambda_k(z)\,(g_k)_{p_j}$. Here $\abs{z_{p_j}}\le B$,
$\abs{\lambda_k(z)}\le2^kB$ by the induction hypothesis, and $\abs{(g_k)_{p_j}}\le1$ by
\cref{lem:elim-good}(c) since $y_k\ne0$; so $\abs{\lambda_j(z)}\le B+\sum_{k<j}2^kB=2^jB$.

(b) In $(z-E_i(z))_t=\sum_{j<i}\lambda_j(z)(g_j)_t$ (\cref{lem:elim-id}(b)) each term is at most
$2^jB$ in absolute value by (a) and \cref{lem:elim-good}(c), and $\sum_{j<i}2^j=2^i-1$. If
$z\in V_i$, then $E_i(z)=0$ by \cref{lem:elim-good}(e). (c) In
$y_j=\iota(v_j)-(\iota(v_j)-E_j(\iota(v_j)))$ the first term has coordinates at most $\nrm{v_j}$
and the second at most $(2^j-1)\nrm{v_j}$ by (b) with $B=\nrm{v_j}$; take $t=p_j$ for the second
claim.
\end{proof}

For the chain vectors of a subgroup the elimination does not degenerate before the chain stops.

\begin{lemma}\label{lem:chain-good}
Let $d\in\N$ and $\Lambda\le\Z^d$ a subgroup, with chain vectors $v=(v_i(\Lambda))_i$.
\begin{enumerate}[label=(\alph*)]
\item For every $i\in\N$, $V_i(v)=W_i(\Lambda)$.
\item Let $d\ge1$ and $i\in\N$. If $O_{<i}$, then $\Good(v,i)$.
\item Let $d\ge1$. For every $r\in\N$, $\Good(v,\lev(\Lambda,r))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both spaces are $0$ for $i=0$ and satisfy the same recursion (\cref{lem:elim-id}(f),
\cref{lem:chain}(b)). (b) If $y_m=0$ for some $m<i$, then $\iota(v_m)\in V_m(v)=W_m$ by
\cref{lem:elim-id}(e), against $O_m$ and \cref{lem:chain}(a). (c) is (b) with \cref{lem:chain}(d).
\end{proof}

\section{Heights, short generators and lattice points in boxes}\label{sec:heights}


For a subgroup $\Lambda\le\Z^d$ and an index $i$ with $O_i$, the values of $\lambda_i$ on the layer
$H_{i+1}$ over $H_i$ are the integer multiples of the height $a_i>0$ (\cref{prop:height}), the layer
is generated modulo $H_i$ by $h_i$ with $\nrm{h_i}\le2^{i+1}\ell_i$
(\cref{prop:short-gen,lem:layers}), and $a_i\le2^i\ell_i$ and $\ell_i\le\calp a_i$
(\cref{lem:height-le,prop:height-min}). The $h_i$ define the canonical section of
\cref{sec:section}, and the comparison bounds the points of $H_i$ in a box (\cref{prop:hbox}).
In \cref{sec:heights-reduce,sec:heights-gen}, $d\ge1$ and the elimination data are those of the
chain vectors unless another sequence is named; then $V_i=W_i$ (\cref{lem:chain-good}(a)), and
$O_i$ implies $\Good(v,i+1)$ (\cref{prop:height}(d)).

\subsection{Size reduction}\label{sec:heights-reduce}

For an arbitrary sequence, a vector is reduced modulo the integer span of $v_0,\dots,v_{i-1}$ so
that its coordinates $\lambda_k(\cdot)/\lambda_k(\iota(v_k))$, $k<i$, lie in $[0,1)$.

\begin{lemma}\label{lem:size-reduce}
Let $d\ge1$, $v$ a sequence in $\Z^d$ and $i\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\Good(v,i)$ and $j<i$, then $\lambda_i(\iota(v_j))=0$.
\item If $\Good(v,i+1)$, then $\lambda_i(\iota(v_i))\ne0$.
\item If $\Good(v,i)$, then for every $x\in\Z^d$ and every $n\colon\N\to\Z$,
  $\lambda_i\bigl(\iota\bigl(x-\sum_{j<i}n_jv_j\bigr)\bigr)=\lambda_i(\iota(x))$.
\item If $\Good(v,i)$, then for every $x\in\Z^d$ there is $n\colon\N\to\Z$ such that
  $x'=x-\sum_{j<i}n_jv_j$ satisfies
  \[
  0\le\frac{\lambda_k(\iota(x'))}{\lambda_k(\iota(v_k))}<1\qquad\text{for every }k<i.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds because $\iota(v_j)\in V_i$ (\cref{lem:elim-id}(f), \cref{lem:elim-good}(f)), (b) because
$\lambda_i(\iota(v_i))=(y_i)_{p_i}\ne0$ (\cref{lem:elim-id}(a),(g)), and (c) follows from (a) by
linearity. (d) Induction on $i$, with $n=0$ for $i=0$. For the step, apply the induction hypothesis
to $x-\fl c\,v_i$, where $c=\lambda_i(\iota(x))/\lambda_i(\iota(v_i))$ has a nonzero denominator by
(b). The subtracted multiples of $v_j$, $j<i$, do not change $\lambda_i$ by (c), so the coordinate
$k=i$ of the result is $c-\fl c\in[0,1)$.
\end{proof}

\subsection{Heights and short generators}\label{sec:heights-gen}

\begin{proposition}\label{prop:height}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$.
\begin{enumerate}[label=(\alph*)]
\item There is $\Delta\in\N$ with $\Delta>0$ such that $\Delta\lambda_i(\iota(z))\in\Z$ for every
  $z\in\Z^d$.
\item If $O_i$, there is $a\in\Q$ with $a>0$ such that for every $h\in H_{i+1}$ there is $k\in\Z$
  with $\lambda_i(\iota(h))=ka$, and some $h\in H_{i+1}$ satisfies $\lambda_i(\iota(h))=a$.
\item If $O_i$, then the height $a_i$ has these properties: $a_i>0$, for every $h\in H_{i+1}$ there
  is $k\in\Z$ with $\lambda_i(\iota(h))=ka_i$, and some $h\in H_{i+1}$ satisfies
  $\lambda_i(\iota(h))=a_i$.
\item If $O_i$, then $\Good(v,i+1)$ for $v=(v_m(\Lambda))_m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $\Delta$ be the product of the reduced denominators of the $c_t=\lambda_i(\iota(e_t))$,
$t\in\nset d$; then each $\Delta c_t$ is an integer, and so is
$\Delta\lambda_i(\iota(z))=\sum_tz_t\,\Delta c_t$. (d) $O_i$ gives $O_m$ for $m\le i$
(\cref{lem:chain}(b)); apply \cref{lem:chain-good}(b). (b) By (a),
$\Delta\lambda_i(\iota(H_{i+1}))$ is a subgroup of $\Z$, nonzero because $v_i\in H_{i+1}$
(\cref{lem:chain}(e)) and $\lambda_i(\iota(v_i))\ne0$ by (d) and \cref{lem:size-reduce}(b). By
division with remainder it is generated by its least positive element $n_0$, and $a=n_0/\Delta$
has the required properties. (c) By (b) the set $A_i$ of \cref{def:height} is nonempty, so
$a_i=\cho(A_i)\in A_i$.
\end{proof}

\begin{lemma}\label{lem:height-le}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $O_i$. Then $a_i\le2^i\ell_i$.
\end{lemma}

\begin{proof}
Since $v_i\in H_{i+1}$, $\lambda_i(\iota(v_i))$ is a nonzero integer multiple of $a_i$
(\cref{prop:height}(c),(d), \cref{lem:size-reduce}(b)), and it is at most $2^i\ell_i$ in absolute
value by \cref{lem:elim-growth}(c); as $a_i>0$, the claim follows.
\end{proof}

The next lemma bounds a vector of $W_i$ through its coordinates $\lambda_k$, $k<i$.

\begin{lemma}\label{lem:lam-small}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $O_i$.
\begin{enumerate}[label=(\alph*)]
\item Let $w\in V_i$, $B\in\Q$ with $B\ge0$, and $\abs{\lambda_k(w)}\le2^kB$ for every $k<i$. Then
  $\abs{w_t}\le(2^i-1)B$ for every $t\in\nset d$.
\item For every $k<i$, $\lambda_k(g_i)=0$.
\item For every $k\le i$, $\abs{\lambda_k(\iota(v_k))}\le2^k\ell_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Here $\Good(v,i+1)$ holds (\cref{prop:height}(d)). (a) Since $E_i(w)=0$
(\cref{lem:elim-good}(e)), $w=\sum_{k<i}\lambda_k(w)g_k$ by \cref{lem:elim-id}(b), and
$\abs{(g_k)_t}\le1$, so $\abs{w_t}\le\sum_{k<i}2^kB$. (b) Since $(g_i)_{p_j}=0$ for $j<i$
(\cref{lem:elim-good}(b)), $E_k(g_i)=g_i$ by \cref{lem:elim-id}(d), so
$\lambda_k(g_i)=(g_i)_{p_k}=0$. (c) follows from \cref{lem:elim-growth}(c) and $\ell_k\le\ell_i$
(\cref{lem:chain}(b)).
\end{proof}

\begin{proposition}\label{prop:short-gen}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $O_i$. There is $h\in\Z^d$ with
$h\in H_{i+1}$, $\lambda_i(\iota(h))=a_i$ and $\nrm h\le2^{i+1}\ell_i$. Consequently
$h_i\in H_{i+1}$, $\lambda_i(\iota(h_i))=a_i$ and $\nrm{h_i}\le2^{i+1}\ell_i$.
\end{proposition}

\begin{proof}
The idea is to size-reduce a preimage of $a_i$ along $v_0,\dots,v_{i-1}$: its component along
$g_i$ is then $a_i\le2^i\ell_i$, and its component in $W_i$ has $\lambda$-coordinates bounded by
those of the chain vectors.

Here $\Good(v,i+1)$ holds. Take $h'\in H_{i+1}$ with $\lambda_i(\iota(h'))=a_i$
(\cref{prop:height}(c)), and by \cref{lem:size-reduce}(d) let $x=h'-\sum_{j<i}n_jv_j$ with
$0\le\lambda_k(\iota(x))/\lambda_k(\iota(v_k))<1$ for $k<i$. Since $v_j\in H_{i+1}$ for $j<i$
(\cref{lem:chain}(b),(e)), $x\in H_{i+1}$, and $\lambda_i(\iota(x))=a_i$ by
\cref{lem:size-reduce}(c). Put $w=\iota(x)-a_ig_i$, so $w\in V_i$ by \cref{lem:elim-good}(h). For
$k<i$, $\lambda_k(w)=\lambda_k(\iota(x))$ by \cref{lem:lam-small}(b), so
$\abs{\lambda_k(w)}\le\abs{\lambda_k(\iota(v_k))}\le2^k\ell_i$ by the size reduction, whose
denominator is nonzero by \cref{lem:size-reduce}(b), and \cref{lem:lam-small}(c); hence
$\abs{w_t}\le(2^i-1)\ell_i$ by \cref{lem:lam-small}(a). As $\abs{(g_i)_t}\le1$ and
$a_i\le2^i\ell_i$ (\cref{lem:height-le}), $\abs{x_t}\le a_i+\abs{w_t}\le2^{i+1}\ell_i$ for every
$t$. So $x\in G_i$, and $h_i=\cho(G_i)\in G_i$.
\end{proof}

\begin{lemma}\label{lem:layers}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup, $i\in\N$ with $O_i$, and $h\in H_{i+1}$. There is $k\in\Z$
with $h-kh_i\in H_i$.
\end{lemma}

\begin{proof}
Take $k$ with $\lambda_i(\iota(h))=ka_i$ (\cref{prop:height}(c)). Then $h-kh_i\in H_{i+1}$ and
$\lambda_i(\iota(h-kh_i))=0$ by \cref{prop:short-gen}, so $\iota(h-kh_i)\in V_i=W_i$ by
\cref{lem:elim-good}(h), and $h-kh_i\in H_i$ by \cref{lem:chain}(e).
\end{proof}

Conversely, the height cannot be much smaller than the chain length; the proof applies the
pigeonhole principle to the size reductions of the multiples $kh_i$, $0\le k\le(2^{i+1})^i$.

\begin{proposition}\label{prop:height-min}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $O_i$. Then
$\ell_i\le2\,(2^{i+1})^i\,a_i$ and $\ell_i\le\calp a_i$ in $\Q$.
\end{proposition}

\begin{proof}
Here $\Good(v,i+1)$ holds. Put $T=2^{i+1}$ and $N=T^i$; recall $h_i\in H_{i+1}$ and
$\lambda_i(\iota(h_i))=a_i$ (\cref{prop:short-gen}).

Step 1 (reduction). By \cref{lem:size-reduce}(d), for each $k\in\N$ there is
$R_k=kh_i-\sum_{j<i}n_k(j)v_j$ with $c_k(j)=\lambda_j(\iota(R_k))/\lambda_j(\iota(v_j))\in[0,1)$
for every $j<i$.

Step 2 (pigeonhole). The map $k\mapsto(\fl{Tc_k(j)})_{j<i}$ sends the $N+1$ indices
$k\in\{0,\dots,N\}$ into $\{0,\dots,T-1\}^i$, a set of $N$ elements; so there are $k<k'\le N$ with
$\fl{Tc_k(j)}=\fl{Tc_{k'}(j)}$, hence $\abs{c_{k'}(j)-c_k(j)}\,T\le1$, for every $j<i$.

Step 3. Put $\delta=R_{k'}-R_k$, which lies in $H_{i+1}$ as $v_j\in H_{i+1}$ for $j<i$. By
\cref{lem:size-reduce}(c), $\lambda_i(\iota(\delta))=(k'-k)a_i>0$, so $\iota(\delta)\notin W_i$
(\cref{lem:elim-good}(f)) and $\ell_i\le\nrm\delta$ by \cref{lem:chain}(a).

Step 4. Put $w=\iota(\delta)-\lambda_i(\iota(\delta))g_i\in V_i$ (\cref{lem:elim-good}(h)). For
$j<i$, linearity, \cref{lem:lam-small}(b) and $\lambda_j(\iota(v_j))\ne0$ give
$\lambda_j(w)=(c_{k'}(j)-c_k(j))\lambda_j(\iota(v_j))$, so by Step 2 and \cref{lem:lam-small}(c),
$\abs{\lambda_j(w)}\,T\le\abs{\lambda_j(\iota(v_j))}\le2^j\ell_i$.

Step 5. By \cref{lem:lam-small}(a) with $B=\ell_i/T$, for every $t$
\[
\abs{w_t}\le(2^i-1)\frac{\ell_i}T\le2^i\,\frac{\ell_i}{2\cdot2^i}=\frac{\ell_i}2.
\]
Thus the part of $\delta$ in $W_i$ is at most half the
chain length.

Step 6. At a coordinate $t_0$ with $\abs{\delta_{t_0}}=\nrm\delta$, which exists as $d\ge1$,
$\delta_{t_0}=\lambda_i(\iota(\delta))(g_i)_{t_0}+w_{t_0}$ and $\abs{(g_i)_{t_0}}\le1$, so
$\ell_i\le\abs{\delta_{t_0}}\le(k'-k)a_i+\ell_i/2\le Na_i+\ell_i/2$ and $\ell_i\le2Na_i$. For the
second bound, $i<d$ (\cref{lem:chain}(a)), so $2(2^{i+1})^i=2^{(i+1)i+1}\le2^{d^2+1}=\calp$.
\end{proof}

\subsection{Lattice points in boxes}\label{sec:heights-boxes}

The points of $H_i$ in $\bx(R)$ are counted by peeling off one layer at a time: modulo $h_i$, a
point of $H_{i+1}$ of norm at most $R$ reduces to a point of $H_i$ of norm at most $\cgam R$, and
its coefficient along $h_i$ is bounded through $\lambda_i$ and \cref{prop:height-min}. The constants $\cgam$ and $\cbet$ are those of \cref{def:constants}.

\begin{proposition}\label{prop:hbox}
Let $d\in\N$, $\Lambda\le\Z^d$ a subgroup, and for $i,R\in\N$ let
$\hbx(\Lambda,i,R)=\{h\in\bx(R) : h\in H_i\}$, a finite set.
\begin{enumerate}[label=(\alph*)]
\item For every $R\in\N$, $\card{\hbx(\Lambda,0,R)}=1$.
\item Let $d\ge1$, $i\in\N$ with $O_i$, and $R\in\N$. Then, in $\Q$,
  \[
  \card{\hbx(\Lambda,i+1,R)}\le\Bigl(\frac{2^{i+1}\,\calp R}{\ell_i}+1\Bigr)
  \card{\hbx(\Lambda,i,\cgam R)}.
  \]
\item Let $d\ge1$ and $i\in\N$ with $O_{<i}$. Then for every $R\in\N$, in $\Q$,
  \[
  \card{\hbx(\Lambda,i,R)}\le\prod_{j<i}\Bigl(\frac{2^d\,\calp\cgam^{\,i}R}{\ell_j}+1\Bigr).
  \]
\item Let $d\ge1$ and $i\in\N$ with $O_{<i}$ and $i\le d$. Then for every $R\in\N$, in $\Q$,
  \[
  \card{\hbx(\Lambda,i,R)}\le\prod_{j<i}\Bigl(\frac{\cbet R}{\ell_j}+1\Bigr).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
The chain lengths in the denominators are at least $1$ (\cref{lem:chain}(a)). (a) holds because
$H_0=\{0\}$.

(b) Write $a=a_i$. For $h\in\hbx(\Lambda,i+1,R)$, $\lambda_i(\iota(h))=k(h)a$ with
$k(h)=\fl{\lambda_i(\iota(h))/a}\in\Z$ (\cref{prop:height}(c)), and
$\abs{\lambda_i(\iota(h))}\le2^iR$ by \cref{lem:elim-growth}(a); so $\abs{k(h)}\le K=\fl{2^iR/a}$,
and $K\ell_i\le K\calp a\le2^i\calp R$ by \cref{prop:height-min}. The map
$\Phi(h)=(k(h),h-k(h)h_i)$ is injective. Its second component lies in $H_i$: by \cref{lem:layers}
some $h-k'h_i$ lies in $H_i$, where $\lambda_i$ vanishes (\cref{lem:elim-good}(f)), so $k'=k(h)$. By
\cref{prop:short-gen} and $i<d$, for every $t$
\[
\abs{h_t-k(h)(h_i)_t}\le R+K\,2^{i+1}\ell_i\le R+2^{i+1}\,2^i\,\calp R
\le R+2^{2d+1}\,\calp R=\cgam R.
\]
So $\Phi$ maps $\hbx(\Lambda,i+1,R)$ injectively into $\{-K,\dots,K\}\times\hbx(\Lambda,i,\cgam R)$,
and $2K+1\le2^{i+1}\calp R/\ell_i+1$.

(c) Induction on $i$, with (a) for $i=0$: (b) at radius $R$ and the induction hypothesis at radius
$\cgam R$ give the factor $2^{i+1}\calp R/\ell_i+1$, at most $2^d\calp\cgam^{\,i+1}R/\ell_i+1$ as
$i<d$ and $\cgam\ge1$, and the factors $2^d\calp\cgam^{\,i+1}R/\ell_j+1$, $j<i$. (d) Since $\cgam\ge1$ and $i\le d$,
$2^d\calp\cgam^{\,i}\le\cbet$; compare the products factor by factor.
\end{proof}

Two counting tools for \cref{sec:centre,sec:closecentre} follow: few translates of
$H_{\lev(\Lambda,r)}$ cover $\Lambda$ in a box, and a box is bounded by a lattice count times an
image.

\begin{lemma}\label{lem:reps}
Let $d\in\N$, $\Lambda\le\Z^d$ a subgroup and $r,R\in\N$ with $r\ge1$. There is a finite set
$\mathrm{reps}\subseteq\{w\in\bx(R) : w\in\Lambda\}$ with
$\card{\mathrm{reps}}\le(\fl{2R/r}+1)^d$ such that for every $w\in\bx(R)$ with $w\in\Lambda$ there is
$w_0\in\mathrm{reps}$ with $w-w_0\in H_{\lev(\Lambda,r)}$.
\end{lemma}

\begin{proof}
Sort the points $w$ of $\Lambda$ in $\bx(R)$ by the cell index $(\fl{(w_t+R)/r})_t$, which takes at
most $(\fl{2R/r}+1)^d$ values, and let $\mathrm{reps}$ contain one point of each nonempty cell. Two
points of the same cell differ by less than $r$ in every coordinate, so their difference lies in
$\Lambda$ with norm at most $r$, hence in $H_{\lev(\Lambda,r)}$ by \cref{lem:short-low}.
\end{proof}

\begin{lemma}\label{lem:box-image}
Let $d\in\N$, $Y$ a set, $H\le\Z^d$ a subgroup, $\rho\in\N$ and $f\colon\Z^d\to Y$ such that for all
$v,v'\in\bx(\rho)$, $f(v)=f(v')$ implies $v-v'\in H$. Then
\[
\card{\bx(\rho)}\le\card{\{h\in\bx(2\rho) : h\in H\}}\cdot\card{f(\bx(\rho))}.
\]
\end{lemma}

\begin{proof}
The box $\bx(\rho)$ is the disjoint union of the fibres of $f$ over $f(\bx(\rho))$, and for $v_0$ in
a fibre the map $v\mapsto v-v_0$ embeds that fibre into $\{h\in\bx(2\rho) : h\in H\}$.
\end{proof}

\section{The canonical section}\label{sec:section}


This section builds from the greedy chain and the short generators a set of representatives $S_i$
of $\Z^d/H_i$ with the reduction $\rho_i\colon\Z^d\to S_i$ (\cref{def:section}): $S_{i+1}$ keeps, in
every orbit $\{\rho_i(z+kh_i):k\in\Z\}$, the first point with nonnegative $p_i$-coordinate
(\cref{prop:fundamental}). It then bounds the size $\ms_i$ of the cell above and below by products
of the chain lengths (\cref{prop:ms-le,prop:ms-ge,cor:ms-step,lem:ms-prod}).

Throughout this section and \cref{sec:seam}, $d\ge1$ unless stated otherwise, $\Lambda\le\Z^d$ is a
subgroup, and the objects of \cref{def:chain,def:elim,def:height,def:section,def:cells} are those of
$\Lambda$, the elimination data being those of the sequence $v=(v_i)_i$ of chain vectors. We write
$\lambda_i(z)$ for $\lambda_i(\iota(z))$, and we use that $\iota(H_i)\subseteq W_i$
(\cref{lem:chain}(e)) and $W_i=V_i(v)$ (\cref{lem:chain-good}(a)).

\subsection{The function \texorpdfstring{$\tau$}{tau} and the conditions SecOK}\label{sec:section-secok}

\begin{lemma}\label{lem:tau}
For all $i,j\in\N$:
\begin{enumerate}[label=(\alph*)]
\item $\tau(i)\le\tau(i+1)$;
\item if $i\le j$ then $\tau(i)\le\tau(j)$;
\item $1\le\tau(i)$;
\item $2^i+2\,(2^i-1)\,\tau(i\tm1)\le\tau(i)$, as an inequality of rational numbers.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) and (c) are read off the recursion $\tau(i+1)=2^{i+1}+2^{i+2}\tau(i)$ with $\tau(0)=1$,
and (b) follows from (a) by induction. For (d), both sides equal $1$ when $i=0$, and for $i=m+1$
the left side is $2^{m+1}+(2^{m+2}-2)\tau(m)\le\tau(m+1)$.
\end{proof}

The properties of $(S_i,\rho_i)$ that the construction propagates from level $i$ to level $i+1$ are
collected in the following definition.

\begin{definition}\label{def:secok}
Let $i\in\N$. The condition $\SecOK(i)$ holds if the following five statements hold.
\begin{enumerate}[label=(\arabic*)]
\item $\rho_i(z)-z\in H_i$ for every $z\in\Z^d$.
\item $\rho_i(z)\in S_i$ for every $z\in\Z^d$.
\item For all $z,z'\in S_i$ with $z'-z\in H_i$ we have $z=z'$.
\item For every $z\in S_i$ and every $f\in\Z^d$ with $f_{p_j}=0$ for all $j<i$ we have $z+f\in S_i$.
\item For every $z\in S_i$ and every $j<i$ we have $0\le z_{p_j}$ and $z_{p_j}\le\tau(j)\ell_j$.
\end{enumerate}
By \cref{def:section}, $z\in S_{i+1}$ if and only if $z\in S_i$, $0\le z_{p_i}$, and
$\rho_i(z+kh_i)_{p_i}<0$ for every integer $k<0$.
\end{definition}

Conditions (1) to (3) say that $S_i$ is a set of representatives of $\Z^d/H_i$ and that $\rho_i$ is
the reduction to it; condition (4) says that membership in $S_i$ depends only on the pivot
coordinates $p_j$, $j<i$; condition (5) bounds these coordinates.

\subsection{Algebra of the reduction}\label{sec:section-algebra}

\begin{lemma}\label{lem:rho-algebra}
Let $i\in\N$ and assume $\SecOK(i)$. Let $z,z',\eta,f,a,c,w\in\Z^d$.
\begin{enumerate}[label=(\alph*)]
\item If $z\in S_i$ then $\rho_i(z)=z$.
\item If $\eta\in H_i$ then $\rho_i(z+\eta)=\rho_i(z)$.
\item If $z'-z\in H_i$ then $\rho_i(z')=\rho_i(z)$.
\item If $f_{p_j}=0$ for all $j<i$, then $z+f\in S_i$ if and only if $z\in S_i$.
\item If $f_{p_j}=0$ for all $j<i$, then $\rho_i(z+f)=\rho_i(z)+f$.
\item $\rho_i(\rho_i(a)+c)=\rho_i(a+c)$.
\item If $O_i$ holds, $w\in S_i$ and $j<i$, then $\abs{w_{p_j}}\le\tau(i\tm1)\,\ell_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a), (b) and (e) apply condition (3) to two points of $S_i$ whose difference is a sum of
reduction errors $\rho_i(\cdot)-(\cdot)\in H_i$ (condition (1)), plus $\eta$ in (b): the points are
$z$ and $\rho_i(z)$, then $\rho_i(z)$ and $\rho_i(z+\eta)$, then $\rho_i(z+f)$ and $\rho_i(z)+f$,
the last in $S_i$ by (4). Parts (c) and (f) follow from (b), and (d) is condition (4) applied to $f$
and to $-f$. For (g), condition (5) gives $0\le w_{p_j}\le\tau(j)\ell_j$, and
$\tau(j)\le\tau(i\tm1)$ by \cref{lem:tau}(b) and $\ell_j\le\ell_i$ by \cref{lem:chain}(b).
\end{proof}

\subsection{The section is a fundamental domain}\label{sec:section-fundamental}

\begin{lemma}[Orbit lemma]\label{lem:orbit}
Let $i\in\N$ and assume $\SecOK(i)$ and $O_i$. Then for every $z\in\Z^d$ and every $k\in\Z$,
\[
\bigl\lvert\rho_i(z+kh_i)_{p_i}-\lambda_i(z)-k\,a_i\bigr\rvert\le\varepsilon_i .
\]
\end{lemma}

\begin{proof}
By \cref{prop:height}(d) and \cref{lem:elim-id}(h), $\Good(v,i)$ holds. Put $w=\rho_i(z+kh_i)$. Since
$w-(z+kh_i)\in H_i$ (condition (1)), $\lambda_i$ vanishes on $V_i(v)$ (\cref{lem:elim-good}(f)) and
$\lambda_i(h_i)=a_i$ (\cref{prop:short-gen}), we have $\lambda_i(w)=\lambda_i(z)+ka_i$. As $w\in S_i$,
\cref{lem:rho-algebra}(g) gives $\abs{w_{p_j}}\le\tau(i\tm1)\ell_i$ for $j<i$, so by
\cref{lem:elim-growth}(b) every coordinate of $\iota(w)-E_i(\iota(w))$ is at most
$(2^i-1)\tau(i\tm1)\ell_i=\varepsilon_i$ in absolute value; its $p_i$-coordinate is
$w_{p_i}-\lambda_i(w)=w_{p_i}-\lambda_i(z)-ka_i$.
\end{proof}

\begin{lemma}\label{lem:kstar}
Let $i\in\N$ and assume $\SecOK(i)$ and $O_i$. For every $z\in\Z^d$ there is $k\in\Z$ with
$0\le\rho_i(z+kh_i)_{p_i}$ such that $k\le k'$ for every $k'\in\Z$ with $0\le\rho_i(z+k'h_i)_{p_i}$.
\end{lemma}

\begin{proof}
Put $\lambda=\lambda_i(z)$, $\varepsilon=\varepsilon_i$, and recall $a_i>0$ (\cref{prop:height}(c)).
By \cref{lem:orbit}, every admissible $k$ satisfies $k\ge-(\lambda+\varepsilon)/a_i$, and
$k_0=\lceil(\varepsilon-\lambda)/a_i\rceil$ is admissible, since
$\rho_i(z+k_0h_i)_{p_i}\ge\lambda+k_0a_i-\varepsilon\ge0$; so a least admissible $k$ exists.
\end{proof}

By \cref{lem:layers}, $H_{i+1}$ is generated by $H_i$ and $h_i$, so a class of $\Z^d/H_{i+1}$ is
represented at level $i$ by the points $\rho_i(z+kh_i)$, $k\in\Z$, whose $p_i$-coordinates grow like
$ka_i$ up to $\pm\varepsilon_i$ (\cref{lem:orbit}). The first of them with a nonnegative coordinate
exists by this growth, it is the only point of the class kept in $S_{i+1}$, and its coordinate is
less than $a_i+2\varepsilon_i$ because the preceding one has a negative coordinate. The orbit lemma
controls these coordinates only up to $\pm\varepsilon_i$, so they are not known to grow
monotonically; this is why $S_{i+1}$ asks for negative coordinates at all earlier translates and not
only at the preceding one.

\begin{proposition}[The section is a fundamental domain]\label{prop:fundamental}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\SecOK(0)$ holds.
\item Let $i\in\N$. If $\SecOK(i)$ and $O_i$ hold, then $\SecOK(i+1)$ holds.
\item Let $i\in\N$. If $O_m$ holds for every $m<i$, then $\SecOK(i)$ holds.
\item Let $r\in\N$ and $i\le\lev(\Lambda,r)$. Then $\SecOK(i)$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Here $S_0=\Z^d$, $\rho_0=\mathrm{id}$ and $H_0=0$, since $W_0=0$ and $\iota$ is injective; the
five conditions are immediate.

(b) We use $H_i\subseteq H_{i+1}$ (\cref{lem:chain}(e)) and $h_i\in H_{i+1}$
(\cref{prop:short-gen}).

Conditions (1) and (2). Let $z\in\Z^d$, let $k$ be the integer of \cref{lem:kstar} for $z$, and put
$w=\rho_i(z+kh_i)$. Then $w\in S_{i+1}$: we have $w\in S_i$ and $0\le w_{p_i}$; and for $k'<0$,
\cref{lem:rho-algebra}(f) gives $\rho_i(w+k'h_i)=\rho_i(z+(k+k')h_i)$, whose $p_i$-coordinate is
negative by the minimality of $k$. Moreover $w-z=\bigl(w-(z+kh_i)\bigr)+kh_i\in H_{i+1}$. So the set
$\{w\in S_{i+1}:w-z\in H_{i+1}\}$ is nonempty, and its chosen element $\rho_{i+1}(z)$ satisfies (1)
and (2).

Condition (3). Let $z,z'\in S_{i+1}$ with $z'-z\in H_{i+1}$. By \cref{lem:layers} there is
$k\in\Z$ with $z'-z-kh_i\in H_i$, and, as $z,z'\in S_i$, \cref{lem:rho-algebra}(a),(c) give $\rho_i(z+kh_i)=z'$ and
$\rho_i(z'-kh_i)=z$. If $k<0$, the membership $z\in S_{i+1}$ gives $z'_{p_i}<0$; if $k>0$, the
membership $z'\in S_{i+1}$ gives $z_{p_i}<0$. Both contradict the definition of $S_{i+1}$, so $k=0$,
$z'-z\in H_i$, and $z=z'$ by (3) at level $i$.

Condition (4). Let $z\in S_{i+1}$ and let $f$ vanish at $p_j$ for every $j\le i$. Then $z+f\in S_i$
by (4) at level $i$, $(z+f)_{p_i}=z_{p_i}\ge0$, and for $k<0$ \cref{lem:rho-algebra}(e) gives
$\rho_i(z+f+kh_i)_{p_i}=\rho_i(z+kh_i)_{p_i}<0$.

Condition (5). Let $z\in S_{i+1}$; then $z\in S_i$. For $j<i$ this is (5) at level $i$. For $j=i$, $0\le z_{p_i}$ by definition. Since
$\rho_i(z)=z$, \cref{lem:orbit} with $k=0$ gives $z_{p_i}\le\lambda_i(z)+\varepsilon_i$, and with
$k=-1$ it gives $\lambda_i(z)-a_i-\varepsilon_i\le\rho_i(z-h_i)_{p_i}<0$. Hence
$z_{p_i}<a_i+2\varepsilon_i\le2^i\ell_i+2(2^i-1)\tau(i\tm1)\ell_i\le\tau(i)\ell_i$, by
\cref{lem:height-le} and by \cref{lem:tau}(d) multiplied by $\ell_i$.

(c) follows from (a) and (b) by induction, and (d) from (c) and \cref{lem:chain}(d).
\end{proof}

\subsection{Pivots and cells}\label{sec:section-cells}

\begin{lemma}\label{lem:pivots-cells}
Let $i,j\in\N$ and $z,a,b,u,w\in\Z^d$.
\begin{enumerate}[label=(\alph*)]
\item If $j<i$ then $p_j\in\Piv_i$. For $t\in\nset d$, $t\in\Piv_i$ if and only if $p_j=t$ for some
  $j<i$.
\item If $j<i$ then $\pi_i(z)_{p_j}=z_{p_j}$. For every $j<i$, $(z-\pi_i(z))_{p_j}=0$. Further
  $\pi_i(z)+(z-\pi_i(z))=z$, and if $z_t=0$ for every $t\notin\Piv_i$ then $\pi_i(z)=z$.
\item $\pi_i(a+b)=\pi_i(a)+\pi_i(b)$. If $i\le j$ then $\Piv_i\subseteq\Piv_j$ and
  $\pi_i(\pi_j(z))=\pi_i(z)$.
\item If $z\in S_{i+1}$ then $z\in S_i$. For $t\in\nset d$, $t\in\Piv_{i+1}$ if and only if
  $t\in\Piv_i$ or $t=p_i$.
\item If $\Good(v,i)$ holds, then $\card{\Piv_i}=i$ and the number of free coordinates at level $i$
  is $\card{\nset d\setminus\Piv_i}=d\tm i$.
\item If $\Good(v,i+1)$ holds, then $p_i\notin\Piv_i$; and if moreover $u_t=0$ for every
  $t\notin\Piv_{i+1}$, then $u=\pi_i(u)+u_{p_i}\,e_{p_i}$.
\item Assume $\SecOK(i)$. Then $z\in S_i$ if and only if $\pi_i(z)\in S_i$;
  $\rho_i(z)=\rho_i(\pi_i(z))+(z-\pi_i(z))$; $u\in\cell_i$ if and only if $u\in S_i$ and $u_t=0$ for
  every $t\notin\Piv_i$; if $z\in S_i$ then $\pi_i(z)\in\cell_i$; for every $y\in\Z^d$,
  $\nu_i(y)\in H_i$; and $\nu_i(z)=\nu_i(\pi_i(z))$.
\item Assume $\SecOK(i)$ and $\Good(v,i+1)$. Then $\rho_i(w+t\,e_{p_i})=\rho_i(w)+t\,e_{p_i}$ for every
  $t\in\Z$.
\item Assume $\SecOK(i)$ and $\SecOK(i+1)$. If $u\in\cell_{i+1}$ then $\pi_i(u)\in\cell_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) to (d) are checked coordinate by coordinate from the definitions of $\Piv_i$, $\pi_i$ and
$S_{i+1}$. Under $\Good(v,i+1)$ the pivots $p_0,\dots,p_i$ are pairwise distinct
(\cref{lem:elim-good}(i) with \cref{lem:elim-id}(h)), and likewise $p_0,\dots,p_{i-1}$ under
$\Good(v,i)$; this gives (e), the first statement of (f) and, comparing coordinates, the second;
in (h) it shows that $t\,e_{p_i}$ vanishes at every $p_j$ with $j<i$, so that
\cref{lem:rho-algebra}(e) applies. For (g), $f=z-\pi_i(z)$ vanishes at the $p_j$ with $j<i$, so
\cref{lem:rho-algebra}(d),(e) give the first two statements; the third follows from condition (5),
since $\tau(j)\ell_j\le\pbd_i$ for $j<i$; the fourth follows from the first and the third;
$\nu_i(y)\in H_i$ is condition (1); and $\nu_i(z)=\nu_i(\pi_i(z))$ follows from the second
statement. Part (i) follows from (d) and the fourth statement of (g).
\end{proof}

\subsection{The size of the cell}\label{sec:section-size}

\begin{proposition}\label{prop:ms-le}
Let $i\in\N$ and assume $\SecOK(i)$. Then $\ms_i\le\prod_{j<i}\bigl(\tau(j)\ell_j+1\bigr)$.
\end{proposition}

\begin{proof}
By condition (5) the map $u\mapsto(u_{p_j})_{j<i}$ sends $\cell_i$ into
$\prod_{j<i}\{0,1,\dots,\tau(j)\ell_j\}$, and it is injective there, because points of $\cell_i$
vanish off $\Piv_i=\{p_j:j<i\}$.
\end{proof}

The lower bound for $\ms_i$ rests on the minimality of the chain vectors: a nonzero vector of
$H_i$ whose pivot coordinates are small compared with the chain lengths would be shorter than the
chain vector it must compete with.

\begin{lemma}\label{lem:small-zero}
Let $i\in\N$ and assume that $O_m$ holds for every $m<i$. Let $\delta\in H_i$ and let
$N\colon\N\to\N$ be a function such that
\begin{enumerate}[label=(\roman*)]
\item $2^d\,(N_j\tm1)<\ell_j$ for every $j<i$;
\item $N_j\le N_k$ for all $j\le k<i$;
\item $\abs{\delta_{p_j}}\le N_j-1$ for every $j<i$, as an inequality of rational numbers;
\item $1\le N_j$ for every $j<i$.
\end{enumerate}
Then $\delta=0$.
\end{lemma}

\begin{proof}
By \cref{lem:chain-good}(b), $\Good(v,i)$ holds, and $\iota(\delta)\in V_i(v)$, so
$E_i(\iota(\delta))=0$ (\cref{lem:elim-good}(e)) and $\iota(\delta)=\sum_{j<i}\lambda_j(\delta)\,g_j$
(\cref{lem:elim-id}(b)). Suppose that some $\lambda_j(\delta)$ is nonzero, and let $k_0$ be the
largest such $j$. Then $\iota(\delta)\in V_{k_0+1}(v)$, as $g_j\in V_{j+1}(v)$
(\cref{lem:elim-id}(c),(f)), and $\iota(\delta)\notin W_{k_0}$, as $\lambda_{k_0}$ vanishes on
$W_{k_0}=V_{k_0}(v)$ (\cref{lem:elim-good}(f)); so the minimality of $v_{k_0}$ (\cref{lem:chain}(a)) gives
$\ell_{k_0}\le\nrm\delta$. On the other hand, by (ii) to (iv), the pivot coordinates $p_j$, $j\le k_0$,
of $\delta$ are at most $N_{k_0}-1\ge0$ in absolute value, so \cref{lem:elim-growth}(b) with
$\Good(v,k_0+1)$ and $k_0<d$ (\cref{lem:chain}(a), as $O_{k_0}$ holds) gives $\nrm\delta\le(2^{k_0+1}-1)(N_{k_0}-1)\le2^d(N_{k_0}\tm1)$,
which is less than $\ell_{k_0}$ by (i). Hence all $\lambda_j(\delta)$ vanish, and $\delta=0$.
\end{proof}

\begin{proposition}\label{prop:ms-ge}
Let $i\in\N$. For $y\colon\{0,\dots,i-1\}\to\N$ put $\emb_i(y)=\sum_{j<i}y_j\,e_{p_j}\in\Z^d$.
\begin{enumerate}[label=(\alph*)]
\item If $\Good(v,i)$ holds, then $\emb_i(y)_{p_j}=y_j$ for every $y$ and every $j<i$.
\item If $O_m$ holds for every $m<i$, then
  \[
  \prod_{j<i}\Bigl(1+\fl{(\ell_j\tm1)/2^d}\Bigr)\le\ms_i .
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Under $\Good(v,i)$ the pivots $p_j$, $j<i$, are pairwise distinct (\cref{lem:elim-good}(i) with
\cref{lem:elim-id}(h)).

(b) Here $\SecOK(i)$ and $\Good(v,i)$ hold (\cref{prop:fundamental}(c), \cref{lem:chain-good}(b)).
Put $N_j=1+\fl{(\ell_j\tm1)/2^d}$; conditions (i), (ii) and (iv) of \cref{lem:small-zero} hold since
$\ell_j\ge1$ for $j<i$ and the $\ell_j$ are nondecreasing (\cref{lem:chain}(a),(b)). For $y$ in
$P=\prod_{j<i}\{0,\dots,N_j-1\}$ put $f(y)=\pi_i(\rho_i(\emb_i(y)))\in\cell_i$
(\cref{lem:pivots-cells}(g)); it suffices that $f$ is injective. If $f(y)=f(y')$, the difference
$\delta\in H_i$ of the reduction errors of $\emb_i(y)$ and $\emb_i(y')$ (condition (1)) has
$\delta_{p_j}=y_j-y'_j$ for $j<i$, by (a) and \cref{lem:pivots-cells}(b), which is condition (iii);
so $\delta=0$ by \cref{lem:small-zero}, and $y=y'$.
\end{proof}

\begin{corollary}\label{cor:ms-step}
Let $i\in\N$ and assume that $O_m$ holds for every $m<i+1$. Then $\ms_i\,\ell_i\le\cmu\,\ms_{i+1}$.
\end{corollary}

\begin{proof}
By \cref{lem:ms-prod}, $\ms_i\le(2\tau(d))^i\prod_{j<i}\ell_j$. Since
$\ell_j\le2^d\bigl(1+\fl{(\ell_j\tm1)/2^d}\bigr)$, \cref{prop:ms-ge}(b) at level $i+1$ gives
$\prod_{j\le i}\ell_j\le(2^d)^{i+1}\ms_{i+1}$. Multiply, using $i+1\le d$ (\cref{lem:chain}(a)) and
$2\tau(d)\ge1$.
\end{proof}

\begin{lemma}\label{lem:ms-prod}
Let $b\in\N$ and assume that $O_m$ holds for every $m<b$. Then, as an inequality of rational
numbers, $\ms_b\le(2\tau(d))^b\prod_{j<b}\ell_j$.
\end{lemma}

\begin{proof}
By \cref{prop:fundamental}(c) and \cref{prop:ms-le}, $\ms_b\le\prod_{j<b}(\tau(j)\ell_j+1)$, and
each factor is at most $2\tau(d)\ell_j$ since $b\le d$ (\cref{lem:chain}(c)), $\ell_j\ge1$ and
$1\le\tau(j)\le\tau(d)$ (\cref{lem:tau}).
\end{proof}

\section{The seam estimate and locality}\label{sec:seam}


This section proves three properties of the canonical section. Its passage from level $i$ to
level $i+1$ has a bounded description (\cref{lem:level-step}), used in \cref{prop:descent}. The seam
estimate (\cref{prop:seam}) bounds the jumps of $\rho_i$ after a unit step, summed over the cell, by
$\cseam i\,\ms_i$, which makes the closure of a prism cost only its boundary (\cref{prop:prism}).
Up to the level $\lev(\Lambda,r)$ the construction depends only on the vectors of $\Lambda$ of norm
at most $2^dr$ (\cref{prop:locality}), which \cref{prop:nb-region} uses.

\subsection{From level \texorpdfstring{$i$}{i} to level \texorpdfstring{$i+1$}{i+1}}\label{sec:seam-step}

\begin{lemma}\label{lem:eps}
Let $d\in\N$, $i\in\N$, and assume $O_i$. Then $\varepsilon_i\le2^d\,\tau(d)\,\ell_i$.
\end{lemma}

\begin{proof}
Here $i<d$ (\cref{lem:chain}(a)), so $2^i-1\le2^d$, and $\tau(i\tm1)\le\tau(d)$ by
\cref{lem:tau}(b).
\end{proof}

\begin{lemma}\label{lem:level-step}
Let $i\in\N$ and assume $\SecOK(i)$ and $O_i$.
\begin{enumerate}[label=(\alph*)]
\item For every $y\in\Z^d$ there is $k\in\Z$ with $\rho_{i+1}(y)=\rho_i(y+kh_i)$.
\item Let $y\in\Z^d$ and $k,k'\in\Z$. If $\rho_i(y+kh_i)\in S_{i+1}$ and $\rho_i(y+k'h_i)\in S_{i+1}$,
  then $k=k'$.
\item Let $y\in\Z^d$ and $Y\in\Q$ with $\abs{y_{p_j}}\le Y$ for every $j\le i$, and let $k\in\Z$ with
  $\rho_i(y+kh_i)\in S_{i+1}$. Then $\abs k\,a_i\le\tau(i)\ell_i+2^iY+\varepsilon_i$.
\item Let $z\in S_i$ with $0\le z_{p_i}$ and $z_{p_i}\le\tau(d)\ell_i$. Then $z\in S_{i+1}$ if and
  only if $\rho_i(z-qh_i)_{p_i}<0$ for every $q\in\N$ with $1\le q\le\cQ$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{prop:fundamental}(b), $\SecOK(i+1)$ holds. We use $H_i\subseteq H_{i+1}$,
$h_i\in H_{i+1}$, $\lambda_i(h_i)=a_i>0$ and $\Good(v,i+1)$ (\cref{lem:chain}(e),
\cref{prop:short-gen}, \cref{prop:height}(c),(d)).

(a) For the integer $k$ of \cref{lem:kstar}, $\rho_i(y+kh_i)\in S_{i+1}$, as in the proof of
\cref{prop:fundamental}(b); it differs from $\rho_{i+1}(y)$ by an element of $H_{i+1}$, so the two
are equal by condition (3) of $\SecOK(i+1)$.

(b) The two points differ by $(k'-k)h_i$ plus two reduction errors, an element of $H_{i+1}$, so they
are equal by condition (3) of $\SecOK(i+1)$. Hence $(k-k')h_i\in H_i$ and
$(k-k')a_i=\lambda_i((k-k')h_i)=0$, as $\lambda_i$ vanishes on $V_i(v)$ (\cref{lem:elim-good}(f));
since $a_i>0$, $k=k'$.

(c) For $w=\rho_i(y+kh_i)$ combine $0\le w_{p_i}\le\tau(i)\ell_i$ (condition (5) of $\SecOK(i+1)$),
$\abs{w_{p_i}-\lambda_i(y)-ka_i}\le\varepsilon_i$ (\cref{lem:orbit}) and $\abs{\lambda_i(y)}\le2^iY$
(\cref{lem:elim-growth}(a)).

(d) The forward implication is the definition of $S_{i+1}$. Conversely, as $z\in S_i$, $0\le z_{p_i}$
and the assumption covers $-\cQ\le k<0$, it remains to show $\rho_i(z+kh_i)_{p_i}<0$ for
$k\le-\cQ-1$. Since $\rho_i(z)=z$, \cref{lem:orbit} at $0$
and at $k$ gives $\rho_i(z+kh_i)_{p_i}\le z_{p_i}+2\varepsilon_i+ka_i$, and by \cref{lem:eps}, the
bound on $z_{p_i}$, $\ell_i\ge1$ and $\ell_i\le\calp a_i$ (\cref{prop:height-min}),
\[
\calp\bigl(z_{p_i}+2\varepsilon_i\bigr)\le\calp\,\tau(d)(1+2^{d+1})\,\ell_i=\cQ\,\ell_i
<(-k)\,\ell_i\le(-k)\,\calp\,a_i ,
\]
so $z_{p_i}+2\varepsilon_i+ka_i<0$.
\end{proof}

\subsection{The seam estimate}\label{sec:seam-estimate}

The proof of \cref{prop:seam} is an induction on the level. The following lemmas carry out the
step from $i$ to $i+1$; in \cref{lem:second,lem:nu-succ,lem:seam-bad} the translation is
$\pi_{i+1}(e)$ with $\nrm e\le1$.

\begin{lemma}\label{lem:nu-bound}
Let $i\in\N$ and assume $\SecOK(i)$ and $O_i$. Let $z\in\Z^d$ and $V\in\Q$ with $0\le V$ and
$\abs{z_{p_j}}\le V$ for every $j<i$. Then for every $t\in\nset d$,
\[
\abs{\nu_i(z)_t}\le(2^i-1)\bigl(V+\tau(d)\ell_i\bigr).
\]
\end{lemma}

\begin{proof}
Here $\Good(v,i)$ holds (\cref{prop:height}(d), \cref{lem:elim-id}(h)), and $\nu_i(z)\in H_i$
(\cref{lem:pivots-cells}(g)), so $\iota(\nu_i(z))\in V_i(v)$. For $j<i$,
$\nu_i(z)_{p_j}=z_{p_j}-\rho_i(z)_{p_j}$ with $0\le\rho_i(z)_{p_j}\le\tau(j)\ell_j\le\tau(d)\ell_i$
(conditions (2) and (5), and $j<i<d$ with \cref{lem:chain}(a),(b) and \cref{lem:tau}(b)), so
$\abs{\nu_i(z)_{p_j}}\le V+\tau(d)\ell_i$, and \cref{lem:elim-growth}(b) gives the claim.
\end{proof}

\begin{lemma}\label{lem:second}
Let $i\in\N$ and assume that $O_m$ holds for every $m<i+1$. Let $e\in\Z^d$ with $\nrm e\le1$ and
$u\in\cell_{i+1}$, and put $x=u+\pi_{i+1}(e)$. Then
\[
\nrm{\rho_i(x)-\rho_{i+1}(\rho_i(x))}\le\ctwo\,\ell_i .
\]
\end{lemma}

\begin{proof}
Here $\SecOK(i)$, $\SecOK(i+1)$ and $\Good(v,i+1)$ hold, $i<d$ and $\ell_i\ge1$
(\cref{prop:fundamental}(c), \cref{prop:height}(d), \cref{lem:chain}(a)). Put $y=\rho_i(x)$ and
$c'=(2\tau(d)+1)(1+2^d)$, so that $\ctwo=2^dc'$. As $y-\rho_{i+1}(y)\in H_{i+1}$ and
$2^{i+1}-1\le2^d$, \cref{lem:elim-growth}(b) at level $i+1$ (with \cref{lem:norms}) reduces the claim to
$\abs{(y-\rho_{i+1}(y))_{p_j}}\le c'\ell_i$ for $j\le i$. Here $0\le\rho_{i+1}(y)_{p_j}\le\tau(d)\ell_i$
by condition (5), and $0\le y_{p_j}\le\tau(d)\ell_i$ for $j<i$ by conditions (2) and (5) at level $i$
(with \cref{lem:tau}(b), \cref{lem:chain}(b)). Every coordinate of
$\pi_{i+1}(e)$ is $e_t$ or $0$, hence at most $\nrm e\le1$ in absolute value (\cref{lem:norms}), so
condition (5) for $u\in S_{i+1}$ gives $\abs{x_{p_j}}\le\tau(d)\ell_i+1$ for every $j\le i$. For
$j=i$, $y=x-\nu_i(x)$, and
$\abs{\nu_i(x)_{p_i}}\le2^d(2\tau(d)\ell_i+1)$ by \cref{lem:nu-bound} with $V=\tau(d)\ell_i+1$.
Summing, each pivot coordinate is at most $(2\tau(d)\ell_i+1)(1+2^d)\le c'\ell_i$.
\end{proof}

\begin{lemma}\label{lem:nu-succ}
Let $i\in\N$ and assume that $O_m$ holds for every $m<i+1$. Let $e\in\Z^d$ with $\nrm e\le1$ and
$u\in\cell_{i+1}$. Then
\[
\nrm{\nu_{i+1}(u+\pi_{i+1}(e))}\le\nrm{\nu_i(\pi_i(u)+\pi_i(e))}+c,
\]
where $c=0$ if $\rho_i(u+\pi_{i+1}(e))\in S_{i+1}$ and $c=\ctwo\,\ell_i$ otherwise.
\end{lemma}

\begin{proof}
Put $x=u+\pi_{i+1}(e)$; $\SecOK(i)$ and $\SecOK(i+1)$ hold by \cref{prop:fundamental}(c). Since
$\nu_i(x)\in H_i\subseteq H_{i+1}$ (\cref{lem:chain}(e)), \cref{lem:rho-algebra}(c) at level $i+1$ gives
$\rho_{i+1}(x)=\rho_{i+1}(\rho_i(x))$; and $\nu_i(x)=\nu_i(\pi_i(x))$ with
$\pi_i(x)=\pi_i(u)+\pi_i(e)$ (\cref{lem:pivots-cells}(g),(c)). Hence
\[
\nu_{i+1}(x)=\bigl(x-\rho_i(x)\bigr)+\bigl(\rho_i(x)-\rho_{i+1}(\rho_i(x))\bigr)
=\nu_i(\pi_i(u)+\pi_i(e))+\bigl(\rho_i(x)-\rho_{i+1}(\rho_i(x))\bigr).
\]
By the triangle inequality (\cref{lem:norms}), it remains to bound the second summand: it vanishes
if $\rho_i(x)\in S_{i+1}$ (\cref{lem:rho-algebra}(a) at level $i+1$),
and \cref{lem:second} bounds its norm by $\ctwo\,\ell_i$ otherwise.
\end{proof}

\begin{lemma}\label{lem:sum-first}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $A$ and $B$ be sets, $s\subseteq A$ and $t\subseteq B$ finite, $\varphi\colon A\to B$ with
  $\varphi(x)\in t$ for every $x\in s$, $G\colon B\to\N$ and $n\in\N$, and assume
  $\card{\{x\in s:\varphi(x)=y\}}\le n$ for every $y\in t$. Then
  $\sum_{x\in s}G(\varphi(x))\le n\sum_{y\in t}G(y)$.
\item Let $i\in\N$ and assume that $O_m$ holds for every $m<i+1$. Then for every $e\in\Z^d$,
  \[
  \sum_{u\in\cell_{i+1}}\nrm{\nu_i(\pi_i(u)+\pi_i(e))}\le\bigl(\tau(i)\ell_i+1\bigr)\,\seam_i(e).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Split the sum over the fibres of $\varphi$.

(b) By \cref{prop:fundamental}(c) and \cref{prop:height}(d), $\SecOK(i)$, $\SecOK(i+1)$ and
$\Good(v,i+1)$ hold. Apply (a) with $s=\cell_{i+1}$, $t=\cell_i$, $\varphi=\pi_i$ and
$G(u')=\nrm{\nu_i(u'+\pi_i(e))}$, whose sum over $\cell_i$ is $\seam_i(e)$; $\pi_i$ maps
$\cell_{i+1}$ into $\cell_i$ by \cref{lem:pivots-cells}(i). In a fibre over $u'$ every point is
$u=u'+u_{p_i}e_{p_i}$ (\cref{lem:pivots-cells}(f)), with $u_{p_i}\in\{0,\dots,\tau(i)\ell_i\}$ by
condition (5) of $\SecOK(i+1)$, so the fibre has at most $n=\tau(i)\ell_i+1$ points.
\end{proof}

\Cref{lem:seam-bad} is the core of the seam estimate. A point $u\in\cell_{i+1}$ is exceptional
when the translate $\rho_i(u+\pi_{i+1}(e))$ fails one of the conditions on the $p_i$-coordinates of
$\rho_i(\cdot-qh_i)$, $q\in\N$, that define $S_{i+1}$, and only $q\le\cK$ can occur. For each such
$q$ and each fibre $\pi_i(u)=u'$, the exceptional values $u_{p_i}$ lie in an interval with at most
$1+\nrm{\nu_i(w+\pi_i(e))}$ elements, where $w=\pi_i(\rho_i(u'-qh_i))$. The map
$u'\mapsto\pi_i(\rho_i(u'-qh_i))$ is injective on $\cell_i$, hence a permutation of the cell, so
these bounds summed over $u'$ are at most $\ms_i+\seam_i(e)$, with no further factor.

\begin{lemma}\label{lem:seam-bad}
Let $i\in\N$ and assume that $O_m$ holds for every $m<i+1$. Let $e\in\Z^d$ with $\nrm e\le1$. Then
\[
\card{\{u\in\cell_{i+1}:\rho_i(u+\pi_{i+1}(e))\notin S_{i+1}\}}\le(\cK+1)\bigl(\ms_i+\seam_i(e)\bigr).
\]
\end{lemma}

\begin{proof}
Here $\SecOK(i)$, $\SecOK(i+1)$ and $\Good(v,i+1)$ hold, $i<d$ and $\ell_i\ge1$
(\cref{prop:fundamental}(c), \cref{prop:height}(d), \cref{lem:chain}(a)). Write $p=p_i$, $h=h_i$
and $e'=\pi_{i+1}(e)$, whose coordinates are coordinates of $e$ or $0$, hence at most $1$ in
absolute value. Call $u\in\cell_{i+1}$ \emph{exceptional} if $\rho_i(u+e')\notin S_{i+1}$. For
$q\in\N$ and $u'\in\Z^d$ put
\[
\alpha(q,u')=\rho_i(u'-qh)_p,\qquad \beta(q,u')=\rho_i(u'+e'-qh)_p,
\]
and let $F(q,u')$ be the set of $u\in\cell_{i+1}$ with $\pi_i(u)=u'$ such that exactly one of the two
inequalities $0\le u_p+\alpha(q,u')$ and $0\le u_p+\beta(q,u')$ holds.

Step 1: every exceptional $u$ lies in $F(q,\pi_i(u))$ for some $q\le\cK$, and $\pi_i(u)\in\cell_i$.
Let $u'=\pi_i(u)$. Then $u'\in\cell_i$ (\cref{lem:pivots-cells}(i)), $u'_p=0$ since
$p\notin\Piv_i$, and $u=u'+u_pe_p$ (\cref{lem:pivots-cells}(f)). By \cref{lem:pivots-cells}(h) and
\cref{lem:rho-algebra}(f), for every $k\in\Z$,
\[
\rho_i(u+kh)_p=u_p+\rho_i(u'+kh)_p,\qquad
\rho_i(\rho_i(u+e')+kh)_p=u_p+\rho_i(u'+e'+kh)_p .
\]
In particular $\rho_i(u+e')_p=u_p+\beta(0,u')$ and $u_p+\alpha(0,u')=u_p+u'_p=u_p\ge0$, as $\rho_i(u')=u'$
(\cref{lem:rho-algebra}(a)), while
$u_p+\alpha(q,u')=\rho_i(u-qh)_p<0$ for $q\ge1$, as $u\in S_{i+1}$. Since $\rho_i(u+e')\in S_i$ is
not in $S_{i+1}$, either $u_p+\beta(0,u')<0$, and $q=0$ works, or there is $k<0$ with
$u_p+\beta(-k,u')=\rho_i(\rho_i(u+e')+kh)_p\ge0$, and $q=-k$ works. In the second case,
\cref{lem:rho-algebra}(f) and \cref{lem:orbit} with $z=u+e'$ give
$0\le\lambda_i(u+e')+ka_i+\varepsilon_i$. By condition (5) of $\SecOK(i+1)$,
$\abs{(u+e')_{p_j}}\le\tau(d)\ell_i+1$ for $j\le i$, so \cref{lem:elim-growth}(a) gives
$\abs{\lambda_i(u+e')}\le2^i(\tau(d)\ell_i+1)$. With \cref{lem:eps}, $2^i\le2^d$ and $1\le\ell_i$,
\[
(-k)\,a_i\le2^i(\tau(d)\ell_i+1)+2^d\tau(d)\ell_i\le2^d(2\tau(d)+1)\,\ell_i ,
\]
and $\ell_i\le\calp a_i$ (\cref{prop:height-min}) gives $(-k)\ell_i\le\calp\,2^d(2\tau(d)+1)\ell_i=
\cK\,\ell_i$, so $-k\le\cK$.

Step 2: $\card{F(q,u')}\le\abs{\alpha(q,u')-\beta(q,u')}$. The map $u\mapsto u_p$ is injective on
$F(q,u')$, since $u=u'+u_pe_p$. For $u\in F(q,u')$, either $-\alpha\le u_p<-\beta$ or
$-\beta\le u_p<-\alpha$, so $u_p$ lies in a half-open integer interval with $\abs{\alpha-\beta}$
elements.

Step 3: for every $q\in\N$, $\sum_{u'\in\cell_i}\abs{\alpha(q,u')-\beta(q,u')}\le\ms_i+\seam_i(e)$.
For $u'\in\cell_i$ put $r(u')=\rho_i(u'-qh)$ and $w'(u')=\pi_i(r(u'))$. By
\cref{lem:rho-algebra}(f), \cref{lem:pivots-cells}(c) and \cref{lem:pivots-cells}(g),
\[
\rho_i(u'+e'-qh)=\rho_i(r(u')+e')=r(u')+e'-\nu_i\bigl(w'(u')+\pi_i(e)\bigr),
\]
and taking $p$-coordinates,
$\abs{\alpha(q,u')-\beta(q,u')}\le1+\nrm{\nu_i(w'(u')+\pi_i(e))}$. The map $w'$ sends $\cell_i$ into
$\cell_i$ (\cref{lem:pivots-cells}(g)), and it is injective. Indeed, if $w'(u_1)=w'(u_2)$, then
$f=r(u_1)-r(u_2)$ vanishes at the $p_j$, $j<i$ (\cref{lem:pivots-cells}(b)), so
$\rho_i(u_2-qh+f)=r(u_1)$ by \cref{lem:rho-algebra}(e); hence $(u_2+f)-u_1\in H_i$ is a difference of
two reduction errors, and condition (3) of $\SecOK(i)$ gives $u_1=u_2+f$, where $u_2+f\in S_i$ by
condition (4). Applying $\pi_i$, as $u_1,u_2$ vanish off $\Piv_i$ and $f$ vanishes on $\Piv_i$, gives
$u_1=u_2$. So $w'$ permutes $\cell_i$, and
\[
\sum_{u'\in\cell_i}\abs{\alpha(q,u')-\beta(q,u')}\le\ms_i+\sum_{w\in w'(\cell_i)}\nrm{\nu_i(w+\pi_i(e))}
\le\ms_i+\seam_i(e).
\]

Step 4. By Step 1, the exceptional points lie in the union of the sets $F(q,u')$ with $q\le\cK$ and
$u'\in\cell_i$; Steps 2 and 3 bound its size by $(\cK+1)(\ms_i+\seam_i(e))$.
\end{proof}

\begin{proposition}[Seam estimate]\label{prop:seam}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $i\in\N$: if $O_m$ holds for every $m<i$, then for every $e\in\Z^d$ with
  $\nrm e\le1$,
  \[
  \seam_i(e)\le\cseam i\,\ms_i .
  \]
\item For every $d\in\N$ and all $i\le j$ in $\N$, $\cseam i\le\cseam{i+1}$ and $\cseam i\le\cseam j$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $i$. For $i=0$, $\nu_0=0$, so $\seam_0(e)=0=\cseam0\,\ms_0$. Let $O_m$ hold
for every $m<i+1$, let $\nrm e\le1$, and let $N$ be the number of exceptional points of
\cref{lem:seam-bad}. Summing \cref{lem:nu-succ} over $\cell_{i+1}$ and applying
\cref{lem:sum-first}(b) gives
\[
\seam_{i+1}(e)\le\bigl(\tau(i)\ell_i+1\bigr)\seam_i(e)+N\,\ctwo\,\ell_i .
\]
Here $\tau(i)\ell_i+1\le2\tau(d)\ell_i$ (\cref{lem:chain}(a), \cref{lem:tau}(b),(c)); the induction
hypothesis bounds $\seam_i(e)$ by $\cseam i\,\ms_i$, and with it \cref{lem:seam-bad} bounds $N$ by
$(\cK+1)(1+\cseam i)\,\ms_i$. Hence
\[
\seam_{i+1}(e)\le\bigl(2\tau(d)\cseam i+\ctwo(\cK+1)(1+\cseam i)\bigr)\,\ms_i\,\ell_i ,
\]
and \cref{cor:ms-step}, $\ms_i\ell_i\le\cmu\ms_{i+1}$, together with the recursion of
\cref{def:constants} gives $\seam_{i+1}(e)\le\cseam{i+1}\,\ms_{i+1}$.

(b) Since $2\tau(d)\ge1$ and $\cmu\ge1$, the recursion gives $\cseam i\le\cseam{i+1}$; the second
statement follows by induction on $j$.
\end{proof}

\subsection{Locality of the construction}\label{sec:seam-locality}

Every object of \cref{def:chain,def:elim,def:height,def:section,def:cells} is a chosen element of a
set of candidates, and the choice depends only on the set (\cref{sec:conventions}); up to the level
$\lev(\Lambda,r)$ these sets depend only on the vectors of $\Lambda$ of norm at most $2^dr$ (\cref{prop:locality}). For a
second subgroup $\Lambda'$, primes denote its objects: $v'_i$, $\ell'_i$, $W'_i$, $H'_i$, $p'_i$,
$\lambda'_i$, $a'_i$, $h'_i$, $S'_i$, $\rho'_i$, $\Piv'_i$, $\pbd'_i$ and $\prism'_i$.

\begin{proposition}[Locality]\label{prop:locality}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $d\ge1$, let $v=(v_k)_k$ and $v'=(v'_k)_k$ be sequences in $\Z^d$ and $i\in\N$. If
  $v_k=v'_k$ for every $k<i$, then $E_i(v)=E_i(v')$. If $v_k=v'_k$ for every $k\le i$, then
  $y_i(v)=y_i(v')$, $p_i(v)=p_i(v')$ and $\lambda_i(v)=\lambda_i(v')$.
\end{enumerate}
Let $d\in\N$, let $\Lambda,\Lambda'\le\Z^d$ be subgroups and $R,r\in\N$ such that $u\in\Lambda$ if
and only if $u\in\Lambda'$, for every $u\in\Z^d$ with $\nrm u\le R$, and $2^dr\le R$. Put
$L=\lev(\Lambda,r)$.
\begin{enumerate}[label=(\alph*),start=2]
\item For every $u\in\Z^d$ with $\nrm u\le r$, $u\in\Lambda$ if and only if $u\in\Lambda'$; and
  $\lev(\Lambda',r)=L$.
\item If $i<L$, then $v'_i=v_i$, $\ell'_i=\ell_i$, and $v'_k=v_k$ for every $k\le i$. If $i\le L$,
  then $W'_i=W_i$ and $\pbd'_i=\pbd_i$.
\end{enumerate}
If moreover $d\ge1$, then:
\begin{enumerate}[label=(\alph*),start=4]
\item If $i\le L$, then $H_i\subseteq H'_i$ and $H'_i=H_i$.
\item If $i<L$, then $p'_i=p_i$, $\lambda'_i=\lambda_i$, $a'_i=a_i$ and $h'_i=h_i$.
\item If $i\le L$, then $(S'_i,\rho'_i)=(S_i,\rho_i)$, $S'_i=S_i$, $\Piv'_i=\Piv_i$
  and $\prism'_i(lo,hi)=\prism_i(lo,hi)$ for all $lo,hi\in\Z^d$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Induction on $i$: by \cref{def:elim}, $E_{i+1}$ is determined by $E_i$ and $v_i$, and so are
$y_i$, $p_i$ and $\lambda_i$. (b) The vectors of norm at most $r$ have norm at most $R$, so
\cref{lem:chain-local}(d) with radius $r$ applies. (c) By (b) and \cref{lem:chain-local}(c) with
radius $r$, $v'_i=v_i$ for $i<L$ and $W'_i=W_i$ for $i\le L$; the equalities of the $\ell_i$ and of
$\pbd_i=\sum_{j<i}\tau(j)\ell_j$ follow.

(d) We show $H_i\subseteq H'_i$ for $i\le L$ by induction on $i$; the same argument with $\Lambda$
and $\Lambda'$ exchanged, valid since $\lev(\Lambda',r)=L$ by (b), gives equality. Here $H_0=0$. Let
$i+1\le L$, so that $O_i$ holds and $\ell_i\le r$ (\cref{lem:chain}(d)), and let $h\in H_{i+1}$. By
\cref{lem:layers}, $h-kh_i\in H_i\subseteq H'_i\subseteq H'_{i+1}$ for some $k\in\Z$. The short
generator lies in $\Lambda$ and has $\nrm{h_i}\le2^{i+1}\ell_i\le2^dr\le R$ (\cref{prop:short-gen},
$i+1\le d$), so $h_i\in\Lambda'$, and $\iota(h_i)\in W_{i+1}=W'_{i+1}$ by (c); thus
$h_i\in H'_{i+1}$, and $h\in H'_{i+1}$.

(e) By (c) and (a), $p'_i=p_i$ and $\lambda'_i=\lambda_i$, and $H'_{i+1}=H_{i+1}$ by (d); the height
and the short generator are chosen elements of sets defined from these data and $\ell_i$
(\cref{def:height}), so they agree.

(f) By induction on $i$: both pairs are $(\Z^d,\mathrm{id})$ for $i=0$, and for $i+1\le L$ the pair
$(S_{i+1},\rho_{i+1})$ is defined from $(S_i,\rho_i)$, $p_i$, $h_i$ and $H_{i+1}$ (\cref{def:section}),
which agree by the induction hypothesis, (e) and (d). Then $\Piv'_i=\Piv_i$ by (e),
$\pbd'_i=\pbd_i$ by (c), and the prisms, defined from $S_i$, $\Piv_i$ and $\pbd_i$, agree.
\end{proof}

\section{Closing finite sets and prisms}\label{sec:closure}

This section and the next prove that a finite set $R\subseteq\Z^d$ cut out of a prism by boundedly
many threshold conditions can be closed against the steps $\stp_i$, the $d$-tuple of maps
$z\mapsto\stp_i(j,z)=\rho_i(z+e_j)$, at a cost of the order of its boundary. Here we collect the
calculus of closures and close a whole prism by wrapping it around in its free coordinates, at a cost
bounded through the seam estimate \cref{prop:seam}; this bound, \cref{prop:prism}, enters every
step of the induction in \cref{thm:closable-sat}.

\subsection{Closures and costs}\label{sec:closure-calculus}

In this subsection $Y$ is a set, $d\in\N$ and $T=(T_0,\dots,T_{d-1})$ is a $d$-tuple of maps
$Y\to Y$.

\begin{lemma}\label{lem:cost-calculus}
Let $Y$, $d$ and $T$ be as above.
\begin{enumerate}[label=(\alph*)]
\item $\Closable(T,\emptyset,0)$ holds; if $R\subseteq Y$ is finite and $R=\emptyset$, then
  $\Closable(T,R,c)$ holds for every $c\in\N$; and if $\Closable(T,R,c)$ holds and $c\le c'$, then
  $\Closable(T,R,c')$ holds.
\item If $R_1,R_2\subseteq Y$ are finite and disjoint, $\Closable(T,R_1,c_1)$ and
  $\Closable(T,R_2,c_2)$, then $\Closable(T,R_1\cup R_2,c_1+c_2)$.
\item Let $I$ be a set, $f\colon Y\to I$, $c\colon I\to\N$, $S\subseteq I$ finite and $R\subseteq Y$
  finite with $f(z)\in S$ for every $z\in R$. If $\Closable(T,\{z\in R: f(z)=k\},c(k))$ holds for
  every $k\in S$, then $\Closable\bigl(T,R,\sum_{k\in S}c(k)\bigr)$ holds.
\item Let $I$ be a set, $B\colon I\to\{\text{finite subsets of }Y\}$, $c\colon I\to\N$ and
  $J\subseteq I$ finite. If $B(k)\cap B(k')=\emptyset$ for all $k\ne k'$ in $J$ and
  $\Closable(T,B(k),c(k))$ holds for every $k\in J$, then
  $\Closable\bigl(T,\bigcup_{k\in J}B(k),\sum_{k\in J}c(k)\bigr)$ holds.
\item For every finite $U\subseteq Y$, $\Closable(T,U,d\,\card U)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (e) The identity maps form a closure of every finite set; on $\emptyset$ each summand of its
cost vanishes, on $U$ each of the $d$ summands is at most $\card U$, and costs are monotone in the
bound.
(b) For closures $t^{(m)}$ of $R_m$ let $t_j$ be $t^{(1)}_j$ on $R_1$ and $t^{(2)}_j$ elsewhere. As
$R_1\cap R_2=\emptyset$, $t_j$ agrees with $t^{(m)}_j$ on $R_m$ and maps each $R_m$ into itself, so
injectivity and commutation on $R_1\cup R_2$ reduce to those of $t^{(m)}$ on $R_m$, and the costs add.
(c) and (d) follow by induction on $S$ and on $J$ from (a) and (b), adding one fibre,
respectively one set $B(k)$, at a time.
\end{proof}

\begin{lemma}\label{lem:transport}
Let $Y,Y'$ be sets, $d\in\N$, $T$ and $T'$ $d$-tuples of maps $Y\to Y$ and $Y'\to Y'$,
$R\subseteq Y$ finite, $c\in\N$ and $g\colon Y\to Y'$ a map that is injective on $R$ and satisfies
$g(T_j(z))=T'_j(g(z))$ for all $j\in\nset d$ and $z\in R$. If $\Closable(T,R,c)$ holds, then
$\Closable(T',g(R),c)$ holds.
\end{lemma}

\begin{proof}
Let $t$ be a closure of $R$ with $\cost(T,t,R)\le c$. For $p\in g(R)$ put
$t'_j(p)=g\bigl(t_j(\cho\{z\in R: g(z)=p\})\bigr)$, and $t'_j(p)=p$ otherwise. As $g$ is injective
on $R$, $t'_j(g(z))=g(t_j(z))$ for $z\in R$, so $t'$ inherits from $t$ the invariance of $g(R)$, the
injectivity and the commutation. If $t'_j(g(z))\ne T'_j(g(z))=g(T_j(z))$, then $t_j(z)\ne T_j(z)$;
hence $\cost(T',t',g(R))\le\cost(T,t,R)$. Injectivity of $g$ is used only on $R$,
and the relation $g\circ T_j=T'_j\circ g$ only on $R$.
\end{proof}

\begin{lemma}\label{lem:perm-closure}
Let $Y$ be a finite set, $d\in\N$ and $t$ a closure of $Y$ (that is, of the set $R=Y$). Then there
are $u_0,\dots,u_{d-1}\in\Sym(Y)$ with $u_j(z)=t_j(z)$ for all $j\in\nset d$ and
$z\in Y$, and $u=(u_0,\dots,u_{d-1})$ is pairwise commuting.
\end{lemma}

\begin{proof}
An injective map of the finite set $Y$ to itself is a bijection, and the permutations $t_j$
commute by the definition of a closure.
\end{proof}

A closure against the steps of level $i$ of a set of points of $S_{i+1}$ costs no more against the
steps of level $i+1$.

\begin{lemma}\label{lem:lift}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $\SecOK(i)$ and $\SecOK(i+1)$. Let
$R\subseteq S_{i+1}$ be finite and $c\in\N$. If $\Closable(\stp_i,R,c)$ holds, then
$\Closable(\stp_{i+1},R,c)$ holds.
\end{lemma}

\begin{proof}
The same closure $t$ works: we show that $t_j(z)=\rho_i(y)$ with $y=z+e_j$ and $z\in R$ implies
$t_j(z)=\rho_{i+1}(y)$. Both points lie in $S_{i+1}$ ($R\subseteq S_{i+1}$ and \cref{def:secok}(2)),
and their difference $(\rho_{i+1}(y)-y)-(\rho_i(y)-y)$ lies in $H_{i+1}$ by \cref{def:secok}(1) and
$H_i\subseteq H_{i+1}$ (\cref{lem:chain}(e)), so they are equal by \cref{def:secok}(3) at level $i+1$.
\end{proof}

\subsection{Closing a prism by wrapping}\label{sec:closure-prism}

\begin{definition}\label{def:wrap}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $d\in\N$. For $F\subseteq\nset d$ and $lo,hi,z\in\Z^d$, $\InBox_F(lo,hi)(z)$ holds if
  $lo_t\le z_t\le hi_t$ for every $t\in F$.
\end{enumerate}
Let now $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$.
\begin{enumerate}[label=(\alph*),resume]
\item For $lo,hi,y\in\Z^d$ the \emph{wrap} $\wrap_i(lo,hi)(y)\in\Z^d$ is given by
  \[
  \wrap_i(lo,hi)(y)_t=\begin{cases}y_t,&t\in\Piv_i,\\
  lo_t+\bigl((y_t-lo_t)\bmod(hi_t-lo_t+1)\bigr),&t\notin\Piv_i.\end{cases}
  \]
\item For $lo,hi,z\in\Z^d$ the \emph{representative} is
  $\rep_i(lo,hi)(z)=\wrap_i(lo,hi)(\rho_i(z))$.
\end{enumerate}
When $i$, $lo$ and $hi$ are fixed we write $\wrap(y)$ and $\rep(z)$.
\end{definition}

\begin{lemma}\label{lem:wrap}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup, $i\in\N$, $lo,hi\in\Z^d$, and write $F=\nset d\setminus\Piv_i$.
\begin{enumerate}[label=(\alph*)]
\item If $\SecOK(i)$, then $z\in\prism_i(lo,hi)$ if and only if $z\in S_i$ and $\InBox_F(lo,hi)(z)$.
\item For all $y\in\Z^d$ and $j<i$, $\wrap(y)_{p_j}=y_{p_j}$, that is,
  $(\wrap(y)-y)_{p_j}=0$.
\item For all $y\in\Z^d$ and $t\in F$, $hi_t-lo_t+1$ divides $(\wrap(y)-y)_t$.
\item If $lo_t\le hi_t$ for every $t\in F$, then $\InBox_F(lo,hi)(\wrap(y))$ for every $y\in\Z^d$.
\item If $\InBox_F(lo,hi)(y)$, then $\wrap(y)=y$.
\end{enumerate}
Assume $\SecOK(i)$ in the remaining parts.
\begin{enumerate}[label=(\alph*),resume]
\item If $y\in S_i$, then $\wrap(y)\in S_i$.
\item If $lo_t\le hi_t$ for every $t\in F$, then $\rep(z)\in\prism_i(lo,hi)$ for every $z\in\Z^d$.
\item If $z\in\prism_i(lo,hi)$, then $\rep(z)=z$.
\item If $\eta\in H_i$, then $\rep(z+\eta)=\rep(z)$ for every $z\in\Z^d$.
\item If $f\in\Z^d$ satisfies $f_{p_j}=0$ for every $j<i$ and $hi_t-lo_t+1$ divides $f_t$ for every
  $t\in F$, then $\rep(y+f)=\rep(y)$ for every $y\in\Z^d$.
\item $\rep(\rep(a)+c)=\rep(a+c)$ for all $a,c\in\Z^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The pivot conditions of the prism hold on all of $S_i$: a pivot coordinate is $p_j$ with $j<i$,
and $0\le z_{p_j}\le\tau(j)\ell_j\le\pbd_i$ (\cref{lem:pivots-cells}(a), \cref{def:secok}(5)).
(b) to (e) The wrap keeps the pivot coordinates and replaces a free coordinate $y_t$ by $lo_t$ plus
the residue of $y_t-lo_t$ modulo $m=hi_t-lo_t+1$; this changes $y_t$ by a multiple of $m$ (by $0$ if
$m=0$), lands in $[lo_t,hi_t]$ if $m>0$, and fixes $y_t$ if $y_t\in[lo_t,hi_t]$.

(f) to (j) Part (f) follows from (b) and \cref{def:secok}(4); (g) from \cref{def:secok}(2), (f), (d)
and (a); (h) from (a), \cref{lem:rho-algebra}(a) and (e); (i) from \cref{lem:rho-algebra}(b); and (j)
from \cref{lem:rho-algebra}(e), $\rho_i(y+f)=\rho_i(y)+f$, since adding $f$ changes no pivot
coordinate and changes each free coordinate by a multiple of its modulus.
(k) By (b) and (c), $f=\wrap(\rho_i(a))-\rho_i(a)$ satisfies the hypotheses of (j), so
$\rep(\rep(a)+c)=\rep(\rho_i(a)+c)$, which is $\rep(a+c)$ by (i), as $\rho_i(a)-a\in H_i$
(\cref{def:secok}(1)).
\end{proof}

\begin{lemma}\label{lem:rep-closure}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $\SecOK(i)$, and let $lo,hi\in\Z^d$ with
$lo_t\le hi_t$ for every $t\notin\Piv_i$. Then the $d$-tuple of maps $z\mapsto\rep_i(lo,hi)(z+e_j)$,
$j\in\nset d$, is a closure of $\prism_i(lo,hi)$.
\end{lemma}

\begin{proof}
Write $t_j(z)=\rep(z+e_j)$. The prism is invariant by \cref{lem:wrap}(g). By \cref{lem:wrap}(k),(h),
$\rep(t_j(z)-e_j)=\rep(z)=z$ for $z$ in the prism, so $t_j$ is injective there, and
$t_jt_k(z)=\rep(z+e_k+e_j)=t_kt_j(z)$ by \cref{lem:wrap}(k).
\end{proof}

The steps $\stp_i$ differ from translations by the reduction error, which depends only on the
pivot coordinates.

\begin{lemma}\label{lem:step-apply}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $\SecOK(i)$. For all $j,t\in\nset d$ and
$z\in\Z^d$,
\[
\stp_i(j,z)_t=z_t+(e_j)_t-\nu_i\bigl(\pi_i(z)+\pi_i(e_j)\bigr)_t.
\]
\end{lemma}

\begin{proof}
Apply $\rho_i(w)=\rho_i(\pi_i(w))+(w-\pi_i(w))$ (\cref{lem:pivots-cells}(g)) to $w=z+e_j$, with
$\pi_i(z+e_j)=\pi_i(z)+\pi_i(e_j)$ (\cref{lem:pivots-cells}(c)) and $\nu_i(x)=x-\rho_i(x)$.
\end{proof}

\begin{lemma}\label{lem:fibre}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $\SecOK(i)$; let $lo,hi\in\Z^d$, write
$F=\nset d\setminus\Piv_i$, and let $t\in F$, $u\in\Z^d$, $\delta\in\Z$ and $L\in\N$ with
$hi_{t'}-lo_{t'}+1\le L$ for every $t'\in F$. Then
\[
\card{\{z\in\prism_i(lo,hi): \pi_i(z)=u\text{ and not }lo_t\le z_t+\delta\le hi_t\}}
\le2\abs\delta\,L^{\card F\tm1}.
\]
\end{lemma}

\begin{proof}
A point $z$ of the set has the pivot coordinates of $u$ and its free coordinates in the box
(\cref{lem:wrap}(a)), so it is determined by $z_t$ and the $\card F-1$ other free coordinates, each
of which takes at most $L$ values. As $z_t\in[lo_t,hi_t]$ and $z_t+\delta\notin[lo_t,hi_t]$, the
coordinate $z_t$ is among the $\abs\delta$ smallest or the $\abs\delta$ largest integers of the
interval, which leaves at most $2\abs\delta$ values.
\end{proof}

\begin{proposition}\label{prop:prism}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$ with $\SecOK(i)$; let $lo,hi\in\Z^d$, write
$F=\nset d\setminus\Piv_i$, and let $L\in\N$ with $hi_t-lo_t+1\le L$ for every $t\in F$. Let $t^{\rep}$
be the $d$-tuple of maps $z\mapsto\rep_i(lo,hi)(z+e_j)$.
\begin{enumerate}[label=(\alph*)]
\item $\displaystyle\cost\bigl(\stp_i,t^{\rep},\prism_i(lo,hi)\bigr)\le\sum_{j\in\nset d}\sum_{t\in F}
  2\bigl(\ms_i+\seam_i(e_j)\bigr)L^{\card F\tm1}$.
\item If moreover $O_{<i}$, then
  $\Closable\bigl(\stp_i,\prism_i(lo,hi),2d\,(d-i)\,(1+\cseam d)\,\ms_i\,L^{(d-i)\tm1}\bigr)$; here
  $i\le d$ by \cref{lem:chain}(c).
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Fix $j$, and for $t\in F$ let $P_t$ be the set of $z\in P=\prism_i(lo,hi)$ with
$\stp_i(j,z)_t\notin[lo_t,hi_t]$. By \cref{lem:wrap}(e), $t^{\rep}_j(z)=\wrap(\stp_i(j,z))$ differs
from $\stp_i(j,z)$ only if $z\in P_t$ for some $t\in F$.
Fix $t\in F$. A point $z\in P$ lies in $S_i$, so
$u=\pi_i(z)\in\cell_i$ (\cref{lem:wrap}(a), \cref{lem:pivots-cells}(g)), and by \cref{lem:step-apply}
the step moves the coordinate $t$ of all points over $u$ by the same amount
$\delta(u)=(e_j)_t-\nu_i(u+\pi_i(e_j))_t$, with $\abs{\delta(u)}\le1+\nrm{\nu_i(u+\pi_i(e_j))}$
(\cref{lem:norms}). By \cref{lem:fibre} the part of $P_t$ over $u$ is a strip with at most
$2\abs{\delta(u)}L^{\card F\tm1}$ points. Summing over the $\ms_i$ points $u\in\cell_i$ and using the
definition of the seam gives $\card{P_t}\le2(\ms_i+\seam_i(e_j))L^{\card F\tm1}$, and summing over
$t\in F$ and $j$ gives (a).

(b) By \cref{lem:chain-good}(b) and \cref{lem:pivots-cells}(e), $\card F=d-i$. If $hi_t<lo_t$ for
some $t\in F$, then $P=\emptyset$ by \cref{lem:wrap}(a), and \cref{lem:cost-calculus}(a) applies.
Otherwise $t^{\rep}$ is a closure of $P$ (\cref{lem:rep-closure}), and in (a)
$\seam_i(e_j)\le\cseam i\,\ms_i\le\cseam d\,\ms_i$ by \cref{prop:seam}(a),(b), as $\nrm{e_j}\le1$ and
$i\le d$ (\cref{lem:chain}(c)); the $d(d-i)$ summands of (a) give the bound.
\end{proof}

\section{Definable sets and their closure}\label{sec:definable}

This section proves the closure theorem \cref{thm:closable-sat} by induction on the level $i$. A set
cut out of a prism of level $i+1$ by atoms at level $i+1$ is, inside a prism of level $i$, cut out
by boundedly many atoms at level $i$ (\cref{prop:descent}); the prism is cut along the strips in which
the atoms are not determined by the free coordinates, and the strips are tiled by cubes of side
$\ell_i$ on which the induction hypothesis applies. Throughout, $d\ge1$, $\Lambda\le\Z^d$ is a
subgroup, the notation of \cref{sec:closure} is in force, $\Holds_i$ also denotes the relation
$(a,z)\mapsto\Holds_i(a,z)$, and $q$ is the \emph{coordinate} of an atom $a=(\beta,q,c)$.

\subsection{Atoms and their descent}\label{sec:definable-descent}

\begin{definition}\label{def:descent}
Let $i,K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item The \emph{normalisation} of an atom $a=(\beta,q,c)$ at level $i$ is
  $\nrmA_i(a)=(\rho_i(\beta),q,c)$.
\item For $y\in\Z^d$, $\CanAt_i(y)$ holds if $0\le\rho_i(y)_{p_i}\le\tau(d)\ell_i$ and
  $\rho_i(y-q'h_i)_{p_i}<0$ for every $q'\in\N$ with $1\le q'\le\cQ$.
\item The \emph{expansion} of an atom $a=(\beta,q,c)$ is the finite set of atoms
  \begin{multline*}
  \expand_i^K(a)=\bigcup_{\substack{k\in\Z\\-K\le k\le K}}\Bigl(\bigl\{(\beta+kh_i,q,c),\,
  (\beta+kh_i,p_i,0),\,(\beta+kh_i,p_i,\tau(d)\ell_i+1)\bigr\}\\
  \cup\bigl\{(\beta+kh_i-q'h_i,p_i,0): q'\in\N,\ 1\le q'\le\cQ\bigr\}\Bigr).
  \end{multline*}
\item The \emph{base atoms} are $\baseA_i=\{(-q'h_i,p_i,0):q'\in\N,\ 1\le q'\le\cQ\}$.
\item For a finite set $A$ of atoms, the \emph{descent} of $A$ is
  \[
  \descA_i(A)=\bigcup_{a'\in\{\nrmA_{i+1}(a):a\in A\}}\expand_i^{\ckD}(a')\;\cup\;\baseA_i .
  \]
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:descent-count}
Let $i,K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\card{\expand_i^K(a)}\le(2K+1)(\cQ+3)$ for every atom $a$.
\item $\card{\descA_i(A)}\le\cnD{\card A}$ for every finite set $A$ of atoms.
\item If $N\le N'$, then $\cnD N\le\cnD{N'}$.
\item If $b\in\expand_i^K(a)$, then the coordinate of $b$ is the coordinate of $a$ or $p_i$.
\item If $\Good(v,i+1)$ holds for the chain vectors and every atom of $A$ has its coordinate outside
  $\Piv_{i+1}$, then every atom of $\descA_i(A)$ has its coordinate outside $\Piv_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) to (d) are read off \cref{def:descent,def:constants}: the expansion has at most $\cQ+3$
atoms, of coordinate $q$ or $p_i$, for each of the $2K+1$ values of $k$, and the descent adds the
$\cQ$ base atoms to at most $\card A$ expansions with $K=\ckD$. For (e), normalisation keeps the
coordinate, and $p_i\notin\Piv_i\subseteq\Piv_{i+1}$ (\cref{lem:pivots-cells}(f),(c)).
\end{proof}

The next lemma says that at level $i$ an atom is, up to a strip of width proportional to the
chain lengths, the half-space $\{z: z_q\ge c-\rho_i(\beta)_q\}$ of $S_i$.

\begin{lemma}\label{lem:strip}
Let $i\in\N$ with $\SecOK(i)$.
\begin{enumerate}[label=(\alph*)]
\item $\rho_i(w)_t=w_t-\nu_i(\pi_i(w))_t$ for all $w\in\Z^d$ and $t\in\nset d$.
\item $\rho_i(w+\rho_i(\beta))=\rho_i(w+\beta)$ for all $w,\beta\in\Z^d$.
\item $\Holds_i(\nrmA_i(a),w)$ holds if and only if $\Holds_i(a,w)$ holds, for every atom $a$ and
  $w\in\Z^d$.
\end{enumerate}
In the remaining parts assume also $O_{<i}$, and let $L\in\N$ with $\ell_j\le L$ for every $j<i$.
\begin{enumerate}[label=(\alph*),resume]
\item Let $w\in\Z^d$ and $V\in\Q$ with $V\ge0$ and $\abs{w_{p_j}}\le V$ for every $j<i$. Then
  $\abs{\nu_i(w)_t}\le(2^i-1)(V+\tau(d)L)$ for every $t\in\nset d$.
\item For all $\beta\in\Z^d$, $z\in S_i$ and $q\in\nset d$,
  $\abs{\rho_i(z+\beta)_q-z_q-\rho_i(\beta)_q}\le\csg L$.
\item Let $a=(\beta,q,c)$ be an atom and $z\in S_i$. If $c-\rho_i(\beta)_q+\csg L\le z_q$, then
  $\Holds_i(a,z)$.
\item Let $a=(\beta,q,c)$ be an atom and $z\in S_i$. If $z_q<c-\rho_i(\beta)_q-\csg L$, then
  $\Holds_i(a,z)$ fails.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \cref{lem:pivots-cells}(g), (b) is \cref{lem:rho-algebra}(f), and (c) follows from (b).
(d) The vector $\nu_i(w)$ lies in $H_i$ (\cref{def:secok}(1)), hence in $V_i$ (\cref{lem:chain}(e),
\cref{lem:chain-good}(a)), and its pivot coordinates $w_{p_j}-\rho_i(w)_{p_j}$ are at most $V+\tau(d)L$
in absolute value, as $0\le\rho_i(w)_{p_j}\le\tau(j)\ell_j\le\tau(d)L$ (\cref{def:secok}(2),(5),
\cref{lem:tau}(b), and $j<i\le d$ by \cref{lem:chain}(c)); \cref{lem:elim-growth}(b) concludes, as
$\Good(v,i)$ holds by \cref{lem:chain-good}(b).

(e) By (b), (a) and \cref{lem:pivots-cells}(c), $\rho_i(z+\beta)_q=z_q+\rho_i(\beta)_q-\nu_i(x)_q$
with $x=\pi_i(z)+\pi_i(\rho_i(\beta))$, whose pivot coordinates lie in $[0,2\tau(d)L]$ as
$z,\rho_i(\beta)\in S_i$ (\cref{def:secok}(5), \cref{lem:tau}). Part (d) with $V=2\tau(d)L$ gives
$\abs{\nu_i(x)_q}\le(2^i-1)\,3\tau(d)L\le\csg L$. Parts (f) and (g) follow from (e).
\end{proof}

The next lemma expresses $\rho_{i+1}$ through $\rho_i$: it is the only point of $S_{i+1}$ among
boundedly many translates $\rho_i(y+kh_i)$, and membership in $S_{i+1}$ is decided by atoms.

\begin{lemma}\label{lem:canat}
Let $i\in\N$. In (a), (b) and (c) assume $\SecOK(i)$ and $O_i$.
\begin{enumerate}[label=(\alph*)]
\item For every $y\in\Z^d$, $\CanAt_i(y)$ holds if and only if $\rho_i(y)\in S_{i+1}$.
\item Let $y\in\Z^d$ and $K\in\N$ be such that every $k\in\Z$ with $\rho_i(y+kh_i)\in S_{i+1}$
  satisfies $\abs k\le K$. Then for all $q\in\nset d$ and $c\in\Z$: $c\le\rho_{i+1}(y)_q$ if and
  only if there is $k\in\Z$ with $-K\le k\le K$, $\CanAt_i(y+kh_i)$ and $c\le\rho_i(y+kh_i)_q$.
\item If $z,\beta\in S_{i+1}$, $k\in\Z$ and $\rho_i(z+\beta+kh_i)\in S_{i+1}$, then $\abs k\le\ckD$.
\item For all $w,\beta\in\Z^d$ and $k\in\Z$, $\CanAt_i(w+\beta+kh_i)$ holds if and only if
  $\Holds_i((\beta+kh_i,p_i,0),w)$ holds, $\Holds_i((\beta+kh_i,p_i,\tau(d)\ell_i+1),w)$ fails, and
  $\Holds_i((\beta+kh_i-q'h_i,p_i,0),w)$ fails for every $q'\in\N$ with $1\le q'\le\cQ$. Consequently,
  let $K\in\N$, $z,z',\beta\in\Z^d$, $q\in\nset d$ and $c\in\Z$ be such that
  $\Holds_i(b,z)\Leftrightarrow\Holds_i(b,z')$ for every $b\in\expand_i^K((\beta,q,c))$; then there is
  $k\in[-K,K]$ with $\CanAt_i(z+\beta+kh_i)$ and $c\le\rho_i(z+\beta+kh_i)_q$ if and only if there is
  $k\in[-K,K]$ with $\CanAt_i(z'+\beta+kh_i)$ and $c\le\rho_i(z'+\beta+kh_i)_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
In (a) to (c), $i<d$ (\cref{lem:chain}(a)), $\SecOK(i+1)$ holds (\cref{prop:fundamental}), and
$\rho_i(\rho_i(y)-qh_i)=\rho_i(y-qh_i)$ by \cref{lem:rho-algebra}(f). (a) Every point of $S_{i+1}$
has $p_i$-coordinate in $[0,\tau(i)\ell_i]\subseteq[0,\tau(d)\ell_i]$ (\cref{def:secok}(5) at level
$i+1$, \cref{lem:tau}). If $\rho_i(y)$, a point of $S_i$, has $p_i$-coordinate in this range,
\cref{lem:level-step}(d) says that $\rho_i(y)\in S_{i+1}$ if and only
if $\rho_i(y-qh_i)_{p_i}<0$ for $1\le q\le\cQ$, which is the rest of $\CanAt_i(y)$.

(b) By \cref{lem:level-step}(a),(b), $\rho_{i+1}(y)=\rho_i(y+k_0h_i)$ for the only integer $k_0$ with
$\rho_i(y+k_0h_i)\in S_{i+1}$; by hypothesis $\abs{k_0}\le K$, and by (a) the condition
$\CanAt_i(y+kh_i)$ singles out $k=k_0$.

(c) With $y=z+\beta$, $\abs{y_{p_j}}\le2\tau(d)\ell_i$ for $j\le i$ by \cref{def:secok}(5) at level
$i+1$, \cref{lem:tau} and $\ell_j\le\ell_i$ (\cref{lem:chain}(b)). \Cref{lem:level-step}(c), $i<d$
and \cref{lem:eps} give $\abs k\,a_i\le\tau(i)\ell_i+2^i\cdot2\tau(d)\ell_i+\varepsilon_i
\le\tau(d)(1+3\cdot2^d)\ell_i$. As $a_i>0$ and $\ell_i\le\calp a_i$
(\cref{prop:height,prop:height-min}), $\abs k\,\ell_i\le\calp\,\tau(d)(1+3\cdot2^d)\,\ell_i=\ckD\,\ell_i$
(\cref{def:constants}), and $\ell_i\ge1$ (\cref{lem:chain}(a)).

(d) By \cref{def:atoms}, the three kinds of atoms express the three conditions of
$\CanAt_i(w+\beta+kh_i)$. Hence, for each $k\in[-K,K]$, both conditions on $z$ in the consequence
are one boolean combination of truth values at $z$ of atoms of $\expand_i^K((\beta,q,c))$, the second
being $\Holds_i((\beta+kh_i,q,c),z)$, and the same combination expresses those on $z'$.
\end{proof}

\begin{proposition}\label{prop:descent}
Let $i\in\N$ with $O_{<i+1}$, and let $lo,hi,lo',hi'\in\Z^d$ with $lo_t\le lo'_t$ and
$hi'_t\le hi_t$ for every $t\notin\Piv_{i+1}$. Let $A$ be a finite set of atoms and $R\subseteq\Z^d$
finite with $\Sat(\prism_{i+1}(lo,hi),A,\Holds_{i+1},R)$. Let $lo''$ agree with $lo'$ except that
$lo''_{p_i}=0$, and $hi''$ agree with $hi'$ except that $hi''_{p_i}=\tau(i)\ell_i$. Then
\[
\Sat\bigl(\prism_i(lo'',hi''),\,\descA_i(A),\,\Holds_i,\,\{z\in R:\InBox_{F}(lo',hi')(z)\}\bigr),
\qquad F=\nset d\setminus\Piv_{i+1}.
\]
\end{proposition}

\begin{proof}
We have $O_i$, $\SecOK(i)$, $\SecOK(i+1)$ (\cref{prop:fundamental}), $\Good(v,i+1)$
(\cref{lem:chain-good}(b)) and $i<d$, so $\Piv_{i+1}=\Piv_i\cup\{p_i\}$ with $p_i\notin\Piv_i$
(\cref{lem:pivots-cells}(f),(d)): the coordinates free at level $i+1$ are those free at level $i$
other than $p_i$. Put $P'=\prism_i(lo'',hi'')$ and $R'=\{z\in R:\InBox_F(lo',hi')(z)\}$. The idea is
that the coordinate $p_i$, free at level $i$, is confined to $[0,\tau(i)\ell_i]$, where the base
atoms detect membership in $S_{i+1}$, and that the expansions of the normalised atoms of $A$ evaluate
$\rho_{i+1}$ through $\rho_i$.

Step 1. For $z\in P'$, $z\in S_{i+1}$ if and only if no atom of $\baseA_i$ holds at $z$: by
\cref{lem:wrap}(a) and \cref{lem:tau}, $z\in S_i$ and $0\le z_{p_i}\le\tau(d)\ell_i$, so
\cref{lem:level-step}(d) applies, and $\Holds_i((-qh_i,p_i,0),z)$ says $0\le\rho_i(z-qh_i)_{p_i}$.

Step 2. $R'\subseteq P'$: a point $z\in R'$ lies in $\prism_{i+1}(lo,hi)$, hence in
$S_{i+1}\subseteq S_i$ (\cref{lem:wrap}(a), \cref{lem:pivots-cells}(d)), so
$0\le z_{p_i}\le\tau(i)\ell_i$ (\cref{def:secok}(5) at level $i+1$); its other free coordinates
lie in $[lo'_t,hi'_t]$, so $z\in P'$ by \cref{lem:wrap}(a).

Step 3. Let $z\in R'$ and $z'\in P'$ have the same truth values of all atoms of $\descA_i(A)$. As
$\baseA_i\subseteq\descA_i(A)$ and $z\in P'\cap S_{i+1}$ (Step 2), Step 1 applied to $z$ and to $z'$
gives $z'\in S_{i+1}$, and the free
coordinates of $z'$ at level $i+1$ lie in $[lo'_t,hi'_t]\subseteq[lo_t,hi_t]$; so
$\InBox_F(lo',hi')(z')$ and $z'\in\prism_{i+1}(lo,hi)$ (\cref{lem:wrap}(a)). By the hypothesis
$\Sat(\prism_{i+1}(lo,hi),A,\Holds_{i+1},R)$, $z'\in R'$ follows once every $a\in A$ has the same
truth value at level $i+1$ at $z$ and $z'$. By \cref{lem:strip}(c) we may replace $a$ by
$\nrmA_{i+1}(a)=(\beta,q,c)$, with $\beta\in S_{i+1}$. For $w\in\{z,z'\}$, \cref{lem:canat}(c) bounds
by $\ckD$ every $k$ with $\rho_i(w+\beta+kh_i)\in S_{i+1}$, so by \cref{lem:canat}(b),
$c\le\rho_{i+1}(w+\beta)_q$ if and only if some $k\in[-\ckD,\ckD]$ satisfies
$\CanAt_i(w+\beta+kh_i)$ and $c\le\rho_i(w+\beta+kh_i)_q$. As
$\expand_i^{\ckD}((\beta,q,c))\subseteq\descA_i(A)$, these statements for $w=z$ and $w=z'$ are
equivalent by \cref{lem:canat}(d).
\end{proof}

\subsection{The closure theorem}\label{sec:definable-tiles}

\begin{definition}\label{def:subbox}
Let $d\in\N$ and $F\subseteq\nset d$.
\begin{enumerate}[label=(\alph*)]
\item For $lo',hi',lo,hi\in\Z^d$, $\SubBox_F(lo',hi';lo,hi)$ holds if $lo_t\le lo'_t$ and
  $hi'_t\le hi_t$ for every $t\in F$.
\item For a finite set $\mathcal K\subseteq\nset d\times\Z$ of \emph{cuts} and $lo,hi\in\Z^d$,
  $\Unsplit_F(\mathcal K;lo,hi)$ holds if every $(t,\theta)\in\mathcal K$ with $t\in F$ satisfies
  $\theta\le lo_t$ or
  $hi_t<\theta$.
\end{enumerate}
\end{definition}

We write $R\cap\InBox_F(lo,hi)$ for $\{z\in R:\InBox_F(lo,hi)(z)\}$.

\begin{lemma}\label{lem:cut}
Let $d\in\N$, $T$ a $d$-tuple of maps $\Z^d\to\Z^d$, $F\subseteq\nset d$, $R\subseteq\Z^d$ finite,
$c\in\N$ and $\mathcal K\subseteq\nset d\times\Z$ finite. For all $lo,hi\in\Z^d$: if
$\Closable(T,R\cap\InBox_F(lo',hi'),c)$ holds for all $lo',hi'\in\Z^d$ with $\SubBox_F(lo',hi';lo,hi)$
and $\Unsplit_F(\mathcal K;lo',hi')$, then $\Closable(T,R\cap\InBox_F(lo,hi),2^{\card{\mathcal
K}}c)$ holds.
\end{lemma}

\begin{proof}
Induction on $\mathcal K$, for all $lo,hi$ at once; for $\mathcal K=\emptyset$ take
$(lo',hi')=(lo,hi)$. Let $\mathcal K=\mathcal K_0\cup\{(t,\theta)\}$ with $(t,\theta)\notin\mathcal
K_0$. If $t\in F$ and $lo_t<\theta\le hi_t$, split the box into its parts with $z_t\le\theta-1$ and
$z_t\ge\theta$; their sub-boxes unsplit by $\mathcal K_0$ are unsplit by $\mathcal K$, so each part
costs $2^{\card{\mathcal K_0}}c$ by induction, and \cref{lem:cost-calculus}(b) adds the costs.
Otherwise every sub-box unsplit by $\mathcal K_0$ is unsplit by $\mathcal K$, and induction and
\cref{lem:cost-calculus}(a) conclude.
\end{proof}

\begin{lemma}\label{lem:tiles}
Let $d\in\N$, $T$ a $d$-tuple of maps $\Z^d\to\Z^d$, $F\subseteq\nset d$, $R\subseteq\Z^d$ finite,
$lo,hi\in\Z^d$, $l\in\N$ with $l\ge1$, $M\colon\nset d\to\N$ with $hi_t-lo_t+1\le M_tl$ for every
$t\in F$, and $c\in\N$. Suppose that for every $k\in\Z^d$ with $0\le k_t<M_t$ for all $t\in F$,
\[
\Closable\Bigl(T,\,R\cap\InBox_F\bigl((lo_t+k_tl)_t,\,(\min(hi_t,lo_t+k_tl+l-1))_t\bigr),\,c\Bigr).
\]
Then $\Closable\bigl(T,R\cap\InBox_F(lo,hi),(\prod_{t\in F}M_t)\,c\bigr)$.
\end{lemma}

\begin{proof}
Apply \cref{lem:cost-calculus}(c) to the tile index $f(z)_t=\fl{(z_t-lo_t)/l}$ for $t\in F$ and
$f(z)_t=0$ otherwise. On $R\cap\InBox_F(lo,hi)$ it takes values in a set of $\prod_{t\in F}M_t$
vectors, as $hi_t-lo_t+1\le M_tl$, and its fibres are the sets of the hypothesis.
\end{proof}

\begin{lemma}\label{lem:tile-arith}
\begin{enumerate}[label=(\alph*)]
\item Let $d\in\N$, $F\subseteq\nset d$, $q_0\in F$, $M\colon\nset d\to\N$ and $l,A,B\in\N$ with
  $M_{q_0}\le A$ and $M_tl\le B$ for every $t\in F$ with $t\ne q_0$. Then
  $\bigl(\prod_{t\in F}M_t\bigr)\,l^{\card F-1}\le A\,B^{\card F-1}$.
\item For $s,l\in\N$ with $l\ge1$, $s\le\fl{(s+l-1)/l}\,l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Group the factor $l^{\card F-1}$ with the $\card F-1$ factors $M_t$, $t\ne q_0$. (b) Division
with remainder gives $s+l-1<(\fl{(s+l-1)/l}+1)\,l$.
\end{proof}

The next lemma cuts the prism at the thresholds $\theta^\pm_a$ of \cref{lem:strip}(f),(g). On a
piece outside all strips every atom is constant, so the piece meets $R$ in nothing or in a whole
prism; the pieces inside a strip are left to a hypothesis.

\begin{lemma}\label{lem:cells}
Let $i\in\N$ with $\SecOK(i)$ and $O_{<i}$, and let $L\in\N$ with $\ell_j\le L$ for every $j<i$. Write
$F=\nset d\setminus\Piv_i$. Let $lo,hi\in\Z^d$, $A$ a finite set of atoms whose coordinates lie in
$F$, and $R\subseteq\Z^d$ finite with $\Sat(\prism_i(lo,hi),A,\Holds_i,R)$. For an atom
$a=(\beta,q,c)$ put $\theta^\pm_a=c-\rho_i(\beta)_q\pm\csg L$. Let $c_p,c_s\in\N$ be such that
\begin{enumerate}[label=(\roman*)]
\item $\Closable(\stp_i,\prism_i(lo',hi'),c_p)$ for all $lo',hi'$ with $\SubBox_F(lo',hi';lo,hi)$;
\item $\Closable(\stp_i,R\cap\InBox_F(lo',hi'),c_s)$ for all $lo',hi'$ with
  $\SubBox_F(lo',hi';lo,hi)$ and $lo'_t\le hi'_t$ for every $t\in F$, and every $a=(\beta,q,c)\in A$
  with $\theta^-_a\le lo'_q$ and $hi'_q<\theta^+_a$.
\end{enumerate}
Then $\Closable\bigl(\stp_i,R,4^{\card A}(c_p+c_s)\bigr)$.
\end{lemma}

\begin{proof}
Let $\mathcal K$ be the set of the at most $2\card A$ cuts $(q,\theta^\pm_a)$, $a=(\beta,q,c)\in A$.
As $R=R\cap\InBox_F(lo,hi)$ (\cref{lem:wrap}(a)), by \cref{lem:cut} and \cref{lem:cost-calculus}(a)
it suffices to close $R'=R\cap\InBox_F(lo',hi')$ at cost $c_p+c_s$ for every sub-box $(lo',hi')$
unsplit by $\mathcal K$. If some side is empty, so is $R'$. If some atom has $\theta^-_a\le lo'_q$
and $hi'_q<\theta^+_a$, (ii) applies. Otherwise, being unsplit by both cuts of $a$, the sub-box has
$\theta^+_a\le lo'_q$ or $hi'_q<\theta^-_a$ for every $a\in A$, so every atom of $A$ is constant on
$\prism_i(lo',hi')$ (\cref{lem:strip}(f),(g)). As $R'\subseteq\prism_i(lo',hi')\subseteq\prism_i(lo,hi)$
(\cref{lem:wrap}(a)), the property $\Sat(\prism_i(lo,hi),A,\Holds_i,R)$ gives $R'=\emptyset$ or
$R'=\prism_i(lo',hi')$, and (i) applies.
\end{proof}

The induction of \cref{thm:closable-sat} trades one free coordinate for one level, and a
cancellation preserves the form of the cost. A strip of width $2\csg\ell_i$ around a threshold in a
prism of level $i+1$ with $f$ free sides of length at most $\lambda r$ is cut into at most
$2\csg((\lambda+1)r/\ell_i)^{f-1}$ cubes of side $\ell_i$, each closable at level $i$ at cost of order
$\ms_i\ell_i^{f}$, so the strip costs of order $\ms_i\ell_i\,r^{f-1}$; the increment
$\ms_i\ell_i\le\cmu\ms_{i+1}$ of the cell size (\cref{cor:ms-step}) turns this into
$\ms_{i+1}r^{f-1}$, the form of the claim at level $i+1$, with no power of $\ell_i$ or $r$ lost.

\begin{theorem}\label{thm:closable-sat}
Let $d\ge1$, $\Lambda\le\Z^d$ a subgroup and $i\in\N$. For all $N,\lambda,r\in\N$, $lo,hi\in\Z^d$, every
finite set $A$ of atoms and every finite $R\subseteq\Z^d$ the following holds. If $O_{<i}$, $r\ge1$,
$\ell_j\le r$ for every $j<i$, $\card A\le N$, the coordinate of every atom of $A$ lies outside
$\Piv_i$, $hi_t-lo_t+1\le\lambda r$ for every $t\notin\Piv_i$, and
$\Sat(\prism_i(lo,hi),A,\Holds_i,R)$, then
\[
\Closable\bigl(\stp_i,\,R,\,\ccl iN\lambda\,\ms_i\,r^{(d-i)\tm1}\bigr).
\]
\end{theorem}

\begin{proof}
Induction on $i$, for all $N,\lambda,r,lo,hi,A,R$ at once. For $i=0$, $\SecOK(0)$ holds
(\cref{prop:fundamental}) and $\Piv_0=\emptyset$; \cref{lem:cells} with $L=0$, $c_s=0$ (condition
(ii) is vacuous, as $\theta^-_a=\theta^+_a$) and $c_p=2d\cdot d\,(1+\cseam d)\,\ms_0\,(\lambda r)^{d-1}$
from \cref{prop:prism}(b) with $L=\lambda r$ gives the cost
$4^{\card A}c_p\le4^Nc_p=\ccl0N\lambda\,\ms_0\,r^{d-1}$.

Induction step. Assume the hypotheses at level $i+1$. Then $O_i$, $\SecOK(i)$, $\SecOK(i+1)$
(\cref{prop:fundamental}), $\Good(v,i+1)$ (\cref{lem:chain-good}(b)), $i<d$, $1\le\ell_i\le r$ and
$\ell_j\le\ell_i$ for $j<i+1$ (\cref{lem:chain}(a),(b)). Let $F=\nset d\setminus\Piv_{i+1}$ and
$f=d-(i+1)=\card F$ (\cref{lem:pivots-cells}). By \cref{prop:prism}(b) at level $i+1$ with
$L=\lambda r$, every $\prism_{i+1}(lo',hi')$ with $\SubBox_F(lo',hi';lo,hi)$ is closable at cost
$c_p=2d\,f\,(1+\cseam d)\,\ms_{i+1}(\lambda r)^{f\tm1}$, which is condition (i) of \cref{lem:cells} at
level $i+1$ with $L=\ell_i$. If $f=0$, then $c_p=0$ and $A=\emptyset$, so (ii) is vacuous, and
\cref{lem:cells} with $c_s=0$ gives cost $0$. Let $f\ge1$, and put $c^\ast=\ccl i{\cnD N}{2\tau(d)}$
and $c_s=2\csg\,((\lambda+1)r)^{f-1}\,c^\ast\,\cmu\,\ms_{i+1}$.

For (ii), let $(lo',hi')$ be a sub-box with nonempty sides and $a=(\beta,q,c)\in A$ with
$\theta^-_a\le lo'_q$ and $hi'_q<\theta^+_a$, where $\theta^\pm_a=c-\rho_{i+1}(\beta)_q\pm\csg\ell_i$;
then $q\in F$. With $s_t=\max(hi'_t-lo'_t+1,0)$ and $M_t=\fl{(s_t+\ell_i-1)/\ell_i}$,
$s_t\le M_t\ell_i$ (\cref{lem:tile-arith}(b)), so by \cref{lem:tiles} with $l=\ell_i$ it suffices to
close each tile $R\cap\InBox_F(lk,hk)$, where $lk_t=lo'_t+k_t\ell_i$ and
$hk_t=\min(hi'_t,lo'_t+k_t\ell_i+\ell_i-1)$, at cost $c_{\mathrm t}=c^\ast\,\ms_i\,\ell_i^{(d-i)\tm1}$.

Fix a tile. As $lo_t\le lk_t$ and $hk_t\le hi_t$ for $t\in F$, \cref{prop:descent} gives
$\Sat(\prism_i(lk'',hk''),\descA_i(A),\Holds_i,R\cap\InBox_F(lk,hk))$, where $lk''$ and $hk''$ have
$p_i$-coordinates $0$ and $\tau(i)\ell_i$. The tile lies in $\prism_{i+1}(lo,hi)\subseteq S_{i+1}$
(\cref{lem:wrap}(a)), so by \cref{lem:lift} it suffices to close it against $\stp_i$ at cost
$c_{\mathrm t}$. This is the induction hypothesis at level $i$ with $N'=\cnD N$, $\lambda'=2\tau(d)$,
$r'=\ell_i$, the box $(lk'',hk'')$ and the atoms $\descA_i(A)$, whose hypotheses hold by
\cref{lem:descent-count}(b),(c),(e) and since the free sides at level $i$ are at most
$2\tau(d)\ell_i$: $\tau(i)\ell_i+1\le2\tau(d)\ell_i$ for $p_i$ (\cref{lem:tau}), $\ell_i$ for the others.

It remains to bound the cost $(\prod_{t\in F}M_t)c_{\mathrm t}$ of the strip by $c_s$. In the
coordinate $q$, $s_q\le\theta^+_a-\theta^-_a=2\csg\ell_i$, so $M_q\ell_i\le s_q+\ell_i-1$ gives
$M_q\le2\csg$; for $t\in F$, $t\ne q$, $M_t\ell_i\le\lambda r+\ell_i-1\le(\lambda+1)r$. By
\cref{lem:tile-arith}(a) with $q_0=q$ and by \cref{cor:ms-step}, as $(d-i)\tm1=f$,
\[
\Bigl(\prod_{t\in F}M_t\Bigr)c^\ast\ms_i\ell_i^{f}
=\Bigl(\prod_{t\in F}M_t\Bigr)\ell_i^{f-1}\cdot c^\ast\,(\ms_i\ell_i)
\le2\csg\bigl((\lambda+1)r\bigr)^{f-1}\,c^\ast\,\cmu\,\ms_{i+1}=c_s .
\]
So \cref{lem:cells} gives $\Closable(\stp_{i+1},R,4^{\card A}(c_p+c_s))$, and
$4^{\card A}(c_p+c_s)\le\ccl{i+1}N\lambda\,\ms_{i+1}\,r^{(d-(i+1))\tm1}$ by \cref{def:constants}, as
$4^{\card A}\le4^N$, $d\tm(i+1)=f$ and $2\csg\le f(2\csg+1)$; \cref{lem:cost-calculus}(a) concludes.
\end{proof}

\section{Words, charts and bad points}\label{sec:words}


This section and the next study a tuple $s\in\Sym(X)^d$, $X$ a set and $d\in\N$, near a point all of whose short
images are good, with the notions of \cref{def:words,def:bad}. A letter is written $(k,\epsilon)$,
where $\epsilon\in\{+,-\}$ stands for $\pm1$ in exponents and multiples, so that
$\wrd{(k,\epsilon)}=s_k^{\epsilon}$; we write $\wsum(\xi)=\epsilon e_k$ for the vector of
$\xi=(k,\epsilon)$, and the \emph{flip} of $\xi$ is $(k,-\epsilon)$.

By \cref{prop:abelian}, at a point $y$ with $\Clean(y,m)$ every word of length at most $m+1$ acts
through its exponent sum, so $\chart y$ behaves on a ball like an orbit map of $\Z^d$; all later
computations in charts rest on this. \Cref{lem:bad,prop:balls} bound the bad points and the points
near them by the defect; this is where the defect enters the proof of the upper bound.

\subsection{Computing with words}\label{sec:words-words}

\begin{lemma}\label{lem:words}
Let $X$ be a set, $d\in\N$ and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item For $k\in\nset d$: $\wrd{(k,+)}=s_k$, $\wrd{(k,-)}=s_k^{-1}$, $\wsum((k,+))=e_k$ and
  $\wsum((k,-))=-e_k$. For every $f\in\Sym(X)$ and $x\in X$, $f(f^{-1}(x))=x$ and $f^{-1}(f(x))=x$.
\item The empty word acts by the identity and has exponent sum $0$. For a letter $\xi$ and words
  $\omega,\omega_1,\omega_2$:
  $\wrd{\xi\omega}=\wrd\xi\,\wrd\omega$, $\wrd{\omega_1\omega_2}=\wrd{\omega_1}\,\wrd{\omega_2}$, so
  $\wrd{\omega_1\omega_2}(y)=\wrd{\omega_1}(\wrd{\omega_2}(y))$ for $y\in X$;
  $\wsum(\xi\omega)=\wsum(\xi)+\wsum(\omega)$ and
  $\wsum(\omega_1\omega_2)=\wsum(\omega_1)+\wsum(\omega_2)$.
\item For every letter $\xi$, $\lone{\wsum(\xi)}=1$; for every word $\omega$,
  $\lone{\wsum(\omega)}$ is at most the length of $\omega$.
\item For $k\in\nset d$ and $m\in\Z$, the word $\blk(k,m)$ has length $\abs m$,
  $\wrd{\blk(k,m)}=s_k^m$, $\wsum(\blk(k,m))=me_k$, and every letter of $\blk(k,m)$ has index $k$.
\item For a finite sequence $k_1,\dots,k_r$ in $\nset d$ and words $f(k)$, $k\in\nset d$, the
  concatenation $f(k_1)\cdots f(k_r)$ has exponent sum $\sum_{q=1}^r\wsum(f(k_q))$. For
  $v\in\Z^d$, $\canon(v)$ has length $\lone v$ and $\wsum(\canon(v))=v$; $\canon(0)$ is the empty
  word, and $\chart y(0)=y$ for every $y\in X$.
\item Let $v,v'\in\Z^d$ and $k\in\nset d$ with $v_j=v'_j$ for every $j\ne k$. Then there are words
  $A$ and $C$ such that no letter of $A$ has index $k$, $\canon(v)=A\,\blk(k,v_k)\,C$ and
  $\canon(v')=A\,\blk(k,v'_k)\,C$.
\item For $k\in\nset d$, $\epsilon\in\{+,-\}$ and $m\in\Z$,
  $\wrd{(k,\epsilon)}\,s_k^m=s_k^{\,m+\wsum((k,\epsilon))_k}=s_k^{m+\epsilon}$.
\item The flip of a letter $\xi$ acts by $\wrd\xi^{-1}$. If $\omega=\xi_1\cdots\xi_m$
  and $\omega^\ast=\xi_m^\ast\cdots\xi_1^\ast$, where $\xi^\ast$ is the flip of $\xi$,
  then $\wrd{\omega^\ast}=\wrd\omega^{-1}$.
\item If $\Clean(y,l)$ and $l'\le l$, then $\Clean(y,l')$.
\end{enumerate}
\end{lemma}

\begin{proof}
All parts unwind \cref{def:words}; (a) also uses $ff^{-1}=f^{-1}f=\mathrm{id}$. The action of
words is multiplicative and the exponent sum additive under concatenation, which gives (b); (g) is $s_k^{\pm1}s_k^m=s_k^{m\pm1}$;
(c) follows by induction on the word from $\lone{\pm e_k}=1$ and the triangle inequality
(\cref{lem:norms}), (d) from the fact that $\blk(k,m)$ consists of $\abs m$ copies of $(k,+)$ or of
$(k,-)$ according to the sign of $m$, and (e) from (b), by induction on the number of factors, and
(d), as $\canon(v)$ is the concatenation of the blocks $\blk(k,v_k)$, $k<d$. For (f) take for $A$
and $C$ the concatenations of the blocks $\blk(j,v_j)$ with $j<k$ and with $j>k$; they are the same
for $v'$. In (h), $\omega^\ast=\omega'^\ast\xi^\ast$ for $\omega=\xi\omega'$, and induction gives
$\wrd{\omega^\ast}=\wrd{\omega'}^{-1}\wrd\xi^{-1}=\wrd\omega^{-1}$. (i) holds because a word of
length at most $l'$ has length at most $l$.
\end{proof}

\subsection{Local abelianisation}\label{sec:words-abelian}

\begin{proposition}\label{prop:abelian}
Let $X$ be a set, $d\in\N$ and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item Let $z\in X$ be good and let $(k,\epsilon)$, $(k',\epsilon')$ be letters with $k\ne k'$. Then
  $\wrd{(k,\epsilon)}(\wrd{(k',\epsilon')}(z))=\wrd{(k',\epsilon')}(\wrd{(k,\epsilon)}(z))$. Let
  further $k\in\nset d$, $\epsilon\in\{+,-\}$, $y\in X$ and $A$ a word of length $a$ with no letter
  of index $k$, and suppose that for every $j$ with $1\le j\le a$ the point $\wrd{A_{>j}}(y)$ is good,
  where $A_{>j}$ is the word obtained from $A$ by deleting its first $j$ letters. Then
  $\wrd{(k,\epsilon)}(\wrd A(y))=\wrd A(\wrd{(k,\epsilon)}(y))$.
\item If $y\in X$, $v\in\Z^d$ and $\Clean(y,\lone v)$, then for every letter $(k,\epsilon)$,
  \[
  \wrd{(k,\epsilon)}\bigl(\chart y(v)\bigr)=\chart y\bigl(v+\wsum((k,\epsilon))\bigr)
  =\chart y(v+\epsilon e_k).
  \]
\item If $y\in X$, $m\in\N$ and $\Clean(y,m)$, then every word $\omega$ of length at most $m+1$
  satisfies $\wrd\omega(y)=\chart y(\wsum(\omega))$.
\item If $y\in X$, $a,b\in\Z^d$ and $\Clean(y,\lone a+\lone b)$, then
  $\chart{\chart y(a)}(b)=\chart y(a+b)$.
\end{enumerate}
\end{proposition}

In (a), $\wrd{A_{>j}}(y)$ is the point of the path of $A$ from $y$ reached just before the $j$-th
letter of $A$ is applied. In (b) the new letter is moved past the part of the canonical word that
precedes the block of index $k$, one letter at a time, each time at a good point of this path.

\begin{proof}
(a) If the first identity fails, $z$ is bad by \cref{def:bad}(a), with the two letters taken in the
order of their indices. The second identity follows by induction on $A$: for $A=(k',\epsilon')A'$
the point $z=\wrd{A'}(y)=\wrd{A_{>1}}(y)$ is good and $k'\ne k$, so by the first identity and the
induction hypothesis for $A'$, whose path points $\wrd{A'_{>j}}(y)=\wrd{A_{>j+1}}(y)$ are good,
\[
\wrd{(k,\epsilon)}(\wrd A(y))=\wrd{(k',\epsilon')}\bigl(\wrd{(k,\epsilon)}(\wrd{A'}(y))\bigr)
=\wrd{(k',\epsilon')}\bigl(\wrd{A'}(\wrd{(k,\epsilon)}(y))\bigr)=\wrd A(\wrd{(k,\epsilon)}(y)).
\]

(b) Put $v'=v+\epsilon e_k$. By \cref{lem:words}(f) there are words $A$, $C$, with no letter of $A$
of index $k$, such that $\canon(v)=A\,\blk(k,v_k)\,C$ and $\canon(v')=A\,\blk(k,v'_k)\,C$; by
\cref{lem:words}(e) and (d), $\lone v=a+\abs{v_k}+c$, where $a$ and $c$ are the lengths of $A$ and
$C$. Put $x=s_k^{v_k}(\wrd C(y))$, so that $\chart y(v)=\wrd A(x)$. For $1\le j\le a$ the point
$\wrd{A_{>j}}(x)$ is the image of $y$ under the word $A_{>j}\,\blk(k,v_k)\,C$, of length at most
$\lone v$, and is good by $\Clean(y,\lone v)$. Hence (a) applies to $A$ at $x$, and with
\cref{lem:words}(g),
\[
\wrd{(k,\epsilon)}(\chart y(v))=\wrd A\bigl(s_k^{v_k+\epsilon}(\wrd C(y))\bigr)
=\wrd{A\,\blk(k,v'_k)\,C}(y)=\chart y(v').
\]

(c) By induction on $\omega=\xi\omega'$, starting from $\chart y(0)=y$: we have
$\wrd{\omega'}(y)=\chart y(\wsum(\omega'))$ and $\lone{\wsum(\omega')}\le m$
(\cref{lem:words}(c),(i)), so (b) applies. (d) is (c), with $m=\lone a+\lone b$, for the word
$\canon(b)\,\canon(a)$, which sends $y$ to $\chart{\chart y(a)}(b)$ (\cref{lem:words}(b),(e)).
\end{proof}

\begin{lemma}\label{lem:near}
Let $X$ be a set, $d\in\N$, $s\in\Sym(X)^d$ and $x,y,z\in X$.
\begin{enumerate}[label=(\alph*)]
\item For every $w\in\Z^d$, $\Near(y,\chart y(w),\lone w)$.
\item For every $l\in\N$, $\Near(y,y,l)$.
\item If $\Near(y,z,l)$ and $l\le l'$, then $\Near(y,z,l')$.
\item If $\Near(x,y,a)$ and $\Near(y,z,b)$, then $\Near(x,z,a+b)$.
\item If $\Near(y,z,l)$, then $\Near(z,y,l)$.
\item For every $l\in\N$, $z\in\ball(y,l)$ if and only if $\Near(y,z,l)$.
\item If $m\in\N$, $\Clean(y,m)$ and $\Near(y,z,m+1)$, then there is $w\in\Z^d$ with
  $\lone w\le m+1$ and $z=\chart y(w)$.
\item If $u,v\in\Z^d$ and $\Clean(y,\lone u+\lone{v-u})$, then
  $\Near(\chart y(u),\chart y(v),\lone{v-u})$.
\end{enumerate}
\end{lemma}

\begin{proof}
The witnessing words are $\canon(w)$ for (a) (\cref{lem:words}(e)), the empty word for (b), the same
word for (c), the concatenation $\omega_2\omega_1$ of the two witnesses for (d), and the flipped word
$\omega^\ast$ of \cref{lem:words}(h) for (e); (f) restates \cref{def:bad}(d). For (g) take
$w=\wsum(\omega)$ for a witnessing word $\omega$ (\cref{lem:words}(c), \cref{prop:abelian}(c)). For
(h), $\chart{\chart y(u)}(v-u)=\chart y(v)$ by \cref{prop:abelian}(d), and (a) applies at $\chart y(u)$.
\end{proof}

\subsection{Bad points}\label{sec:words-bad}

\begin{lemma}\label{lem:bad}
Let $X$ be a finite set, $d\in\N$ and $s\in\Sym(X)^d$. Then $B\le4\dfct(s)$. If $\dfct(s)=0$, then
$s$ is pairwise commuting.
\end{lemma}

\begin{proof}
Let $D_{ij}=\{x\in X : s_is_j(x)\ne s_js_i(x)\}$. A bad point $y$, with $k<k'$ and
$\epsilon,\epsilon'$ as in \cref{def:bad}(a), lies in $D_{kk'}$, $s_k(D_{kk'})$, $s_{k'}(D_{kk'})$ or
$s_ks_{k'}(D_{kk'})$ according as $(\epsilon,\epsilon')$ is $(+,+)$, $(-,+)$, $(+,-)$ or $(-,-)$:
write $y=u$, $s_k(u)$, $s_{k'}(u)$ or $s_ks_{k'}(u)$ accordingly; if $u\notin D_{kk'}$, substituting
$s_ks_{k'}(u)=s_{k'}s_k(u)$ makes the two sides of the defining inequality equal, for instance
$s_k^{-1}s_{k'}(y)=s_k^{-1}s_{k'}s_k(u)=s_{k'}(u)=s_{k'}s_k^{-1}(y)$ in the case $(-,+)$. Each of
the four sets has $\card{D_{kk'}}$ elements, so $B\le4\sum_{i<j}\card{D_{ij}}=4\dfct(s)$ by
\cref{lem:counts}(a). If $\dfct(s)=0$, then no point is bad; since a point $x$ with
$s_is_j(x)\ne s_js_i(x)$ for some $i\ne j$ is bad with the letters $(\min(i,j),+)$ and $(\max(i,j),+)$, the tuple
$s$ is pairwise commuting.
\end{proof}

\begin{proposition}\label{prop:balls}
Let $X$ be a finite set, $d\in\N$, $s\in\Sym(X)^d$ and $l\in\N$. Then
\[
\Bigl\lvert\,\bigcup_{\beta\in\Bad(s)}\ball(\beta,l)\Bigr\rvert\le B\,(2l+1)^d.
\]
\end{proposition}

\begin{proof}
Words from a bad point need not act through their exponent sums, so we measure from a point $y$ of
the union to its nearest bad point, and show that $y$ lies in the image of $\Bad(s)\times\bx(l)$,
of size $B(2l+1)^d$ (\cref{lem:norms}), under $(\beta,w)\mapsto\wrd{\canon(w)}^{-1}(\beta)$. Let
$y\in\ball(\beta_0,l)$ with $\beta_0$ bad, so $\Near(y,\beta_0,l)$ by \cref{lem:near}(f),(e), and
let $t$ be least such that $\Near(y,\beta,t)$ for some bad $\beta$; then $t\le l$. If $t=0$, then
$\beta=y=\chart y(0)$ and we take $w=0$. If $t>0$, then $\Clean(y,t-1)$ by the minimality of $t$,
and \cref{lem:near}(g) gives $w$ with $\lone w\le t$ and $\beta=\chart y(w)$. In both cases
$\nrm w\le\lone w\le l$, so $w\in\bx(l)$, and $y=\wrd{\canon(w)}^{-1}(\beta)$.
\end{proof}

\subsection{Synchronised paths}\label{sec:words-sync}

The lattice path below moves from $p$ to $p+\sum_jn_jv_j$ by steps $\operatorname{sign}(n_j)\,v_j$,
advancing all directions at nearly the same relative speed, so that it stays near the segment
between its endpoints; \cref{sec:periods} uses it to stay in a set closed only under short steps.

\begin{definition}\label{def:sync}
Let $d\in\N$, $J$ a finite set, $p\in\Z^d$, $v=(v_j)_{j\in J}$ in $\Z^d$, $n=(n_j)_{j\in J}$ in $\Z$
and $c=(c_j)_{j\in J}$ in $\N$. The \emph{synchronised point} is
\[
\mathrm{sync}(p,v,n,c)=p+\sum_{j\in J}c_j\operatorname{sign}(n_j)\,v_j\in\Z^d.
\]
The step counts $c$ are \emph{synchronised} for $n$ if $c_j\le\abs{n_j}$ for every $j\in J$ and there
is $\theta\in\Q$ with $0\le\theta\le1$ such that $c_j\le\theta\abs{n_j}\le c_j+1$ for every $j\in J$.
\end{definition}

\begin{lemma}\label{lem:sync}
Let $d\in\N$, $J$ a finite set, $p\in\Z^d$, $v=(v_j)_{j\in J}$ in $\Z^d$ and $n=(n_j)_{j\in J}$ in
$\Z$, and let $\rho\in\N$ with $\nrm{v_j}\le\rho$ for every $j\in J$. Put
$q=p+\sum_{j\in J}n_jv_j$.
\begin{enumerate}[label=(\alph*)]
\item If $c=(c_j)_{j\in J}$ in $\N$ is synchronised for $n$, then
  $\nrm{\mathrm{sync}(p,v,n,c)}\le\max(\nrm p,\nrm q)+\card J\rho$.
\item Let $R\in\N$ and let $P$ be a property of vectors of $\Z^d$. Suppose that
  $\max(\nrm p,\nrm q)+\card J\rho\le R$, that $P(p)$ holds, and that for every $x\in\Z^d$ and $j\in J$,
  $P(x)$ and $\nrm{x+\operatorname{sign}(n_j)v_j}\le R$ imply $P(x+\operatorname{sign}(n_j)v_j)$. Then
  for every $m\in\N$ with $m\le\sum_{j\in J}\abs{n_j}$ there is $c=(c_j)_{j\in J}$ in $\N$,
  synchronised for $n$, with $\sum_{j\in J}c_j=m$ and $P(\mathrm{sync}(p,v,n,c))$.
\item Under the hypotheses of (b), $P(q)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\theta$ be as in \cref{def:sync}. The point $(1-\theta)p+\theta q\in\Q^d$ has sup norm at
most $\max(\nrm p,\nrm q)$, as $0\le\theta\le1$, and differs from $\mathrm{sync}(p,v,n,c)$ by
$\sum_{j\in J}\operatorname{sign}(n_j)\bigl(c_j-\theta\abs{n_j}\bigr)v_j$, in which every coefficient
has absolute value at most $1$ and every $v_j$ has sup norm at most $\rho$.

(b) By induction on $m$; for $m=0$ take $c=0$ and $\theta=0$. Given $c$ and $\theta$ for
$m<\sum_j\abs{n_j}$, the set $U=\{j\in J : c_j<\abs{n_j}\}$ is not empty. Choose $j^\ast\in U$ at
which $(c_j+1)/\abs{n_j}$ is least, put $\theta'=(c_{j^\ast}+1)/\abs{n_{j^\ast}}$, and let $c'$
agree with $c$ except that $c'_{j^\ast}=c_{j^\ast}+1$. Then $c'$ is synchronised for $n$ with $\theta'$: we have
$\theta\le\theta'\le1$, because $\theta\abs{n_{j^\ast}}\le c_{j^\ast}+1\le\abs{n_{j^\ast}}$;
$c'_{j^\ast}=\theta'\abs{n_{j^\ast}}\le\abs{n_{j^\ast}}$; for $j\in U\setminus\{j^\ast\}$,
$c_j\le\theta\abs{n_j}\le\theta'\abs{n_j}\le c_j+1$ by the choice of $j^\ast$; and for $j\notin U$,
$c_j=\abs{n_j}$ and $\theta'\abs{n_j}\le c_j$, so equality holds. The new point is
$\mathrm{sync}(p,v,n,c)+\operatorname{sign}(n_{j^\ast})v_{j^\ast}$, of sup norm at most $R$ by (a),
so the step hypothesis gives $P(\mathrm{sync}(p,v,n,c'))$.

(c) For $m=\sum_j\abs{n_j}$, (b) gives $c$ with $c_j=\abs{n_j}$ for every $j$, and then
$\mathrm{sync}(p,v,n,c)=q$.
\end{proof}

\section{The local period lattice}\label{sec:periods}


Let $X$ be a set, $d\in\N$ and $s\in\Sym(X)^d$. Near a clean point $y$ the chart $\chart y$ behaves like an
orbit map of $\Z^d$ (\cref{prop:abelian}), so its short returns $w$, with $\chart y(w)=y$, should be
the short vectors of a subgroup; they are only known to be closed under differences of nearby
elements, and \cref{prop:local-group} shows that this suffices. Hence the subgroup
$\Lambda(y,\rho)$ generated by the returns of norm at most $\rho$ describes exactly when two short
vectors have the same image under $\chart y$ (\cref{prop:periods}(d)), and when the base point moves
from $x$ to a point $\chart x(c)$ of a clean region and the cutoff from $\rho$ to $\rho'\ge\rho$, the two lattices contain the
same vectors of norm at most $\rho$ (\cref{prop:periods}(e)).

\subsection{The local group lemma}\label{sec:periods-group}

For a finite set $J$, a family $v=(v_j)_{j\in J}$ in $\Z^d$ and a $\Q$-linear map
$c\colon\Q^d\to\Q^J$, the \emph{frame reduction} is
$\red(w)=w-\sum_{j\in J}\fl{c(\iota(w))_j}\,v_j$ for $w\in\Z^d$, with $\iota$ as in
\cref{def:vectors}; it depends on $v$ and $c$, which will be clear from the context.

\begin{lemma}\label{lem:frame}
Let $d\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $T\subseteq\Z^d$ be finite. Then there are a finite set $J$, a family $v=(v_j)_{j\in J}$
  with $v_j\in T$ for every $j$, and a $\Q$-linear map $c\colon\Q^d\to\Q^J$ such that
  $c(\iota(v_j))_j=1$ for every $j\in J$, $c(\iota(v_j))_i=0$ for all $i\ne j$ in $J$,
  $\sum_{j\in J}c(x)_j\,\iota(v_j)=x$ for every $x$ in the $\Q$-linear span of $\iota(T)$, and
  $\card J\le d$.
\end{enumerate}
Let further $J$ be a finite set, $v=(v_j)_{j\in J}$ in $\Z^d$ and $c\colon\Q^d\to\Q^J$ a $\Q$-linear
map, and let $w\in\Z^d$.
\begin{enumerate}[label=(\alph*),resume]
\item $w=\red(w)+\sum_{j\in J}\fl{c(\iota(w))_j}\,v_j$.
\item Suppose $c(\iota(v_j))_j=1$ for every $j\in J$ and $c(\iota(v_j))_i=0$ for all $i\ne j$ in
  $J$. Then for every $m\in\Z^J$ and $i\in J$,
  $c\bigl(\iota(w+\sum_jm_jv_j)\bigr)_i=c(\iota(w))_i+m_i$, and
  $\red\bigl(w+\sum_jm_jv_j\bigr)=\red(w)$.
\item Suppose $\sum_{j\in J}c(\iota(w))_j\,\iota(v_j)=\iota(w)$. Then
  \[
  \iota(\red(w))=\sum_{j\in J}\bigl(c(\iota(w))_j-\fl{c(\iota(w))_j}\bigr)\,\iota(v_j),
  \]
  and if moreover $\rho\in\N$ and $\nrm{v_j}\le\rho$ for every $j\in J$, then
  $\nrm{\red(w)}\le\card J\rho$.
\end{enumerate}
\end{lemma}

A family $(J,v,c)$ as in (a) is a \emph{frame} of $T$.

\begin{proof}
(a) Take for $\{\iota(v_j) : j\in J\}$ a basis, chosen inside $\iota(T)$, of the span $W$ of
$\iota(T)$, and for $c(x)$ the coordinates in this basis of $g(x)$, where $g\colon\Q^d\to W$ is a
$\Q$-linear map that is the identity on $W$. (b) is the definition of $\red$, (c) follows from the
linearity of $c$, its hypothesis and $\fl{x+m}=\fl x+m$ for $m\in\Z$, and (d) from applying $\iota$
to the definition of $\red(w)$, with $0\le x-\fl x<1$ and $\abs{(v_j)_t}\le\rho$.
\end{proof}

\begin{proposition}\label{prop:local-group}
Let $d,\rho\in\N$ and $S\subseteq\Z^d$ with $0\in S$, such that $a-b\in S$ for all $a,b\in S$ with
$\nrm{a-b}\le(2d+1)\rho$. Then every $w$ in the subgroup of $\Z^d$ generated by
$\{v\in S : \nrm v\le\rho\}$ with $\nrm w\le(d+1)\rho$ lies in $S$.
\end{proposition}

\begin{proof}
Since $S$ is closed only under short differences, the proof keeps every vector short by reducing it
modulo a frame, and joins two short vectors that differ by a combination of frame vectors by the
synchronised path of \cref{lem:sync}, all of whose points are short. Let
$T=\{v\in S : \nrm v\le\rho\}$, a subset of $\bx(\rho)$, let $(J,v,c)$ be a frame of $T$
(\cref{lem:frame}(a)), $V$ the $\Q$-linear span of $\iota(T)$ and $\red$ the frame reduction; then
$\nrm{v_j}\le\rho$, $\card J\le d$, and $\nrm{\red(x)}\le\card J\rho$ whenever $\iota(x)\in V$
(\cref{lem:frame}(d)). Put $R=(2d+1)\rho$. For $g\in T$ we have $-g=0-g\in S$. Hence if $x\in S$,
$j\in J$, $\sigma\in\{-1,0,1\}$ and $\nrm{x+\sigma v_j}\le R$, then $x+\sigma v_j=x-(-\sigma v_j)\in S$,
since $-\sigma v_j\in S$. This is the step hypothesis of
\cref{lem:sync}(b) for the property ``$x\in S$'', so \cref{lem:sync}(c) gives ($\ast$): if $p\in S$,
$n\in\Z^J$ and $\max(\nrm p,\nrm{p+\sum_jn_jv_j})+\card J\rho\le R$, then $p+\sum_jn_jv_j\in S$.

We show that every $x$ in the subgroup generated by $T$ satisfies $\iota(x)\in V$ and $\red(x)\in S$,
by induction along the steps $y\mapsto g+y$ with $g\in T\cup(-T)$, starting from $\red(0)=0\in S$. Let
$y$ satisfy both claims, and let $g\in T\cup(-T)$, so that $\pm g\in S$, $\nrm g\le\rho$ and
$\iota(g)\in V$. Then $\iota(g+y)\in V$. Put $a=\red(y)+g$. We have $\iota(a)\in V$, since
$\red(y)-y$ is a combination of the $v_j\in T$; $\nrm a\le(\card J+1)\rho\le R$; and
$a=\red(y)-(-g)\in S$ by the hypothesis on $S$. By \cref{lem:frame}(b),(c), $\red(g+y)=\red(a)$, and
$\red(a)=a+\sum_jn_jv_j$ with $n_j=-\fl{c(\iota(a))_j}$ and $\nrm{\red(a)}\le\card J\rho$. Since
$(\card J+1)\rho+\card J\rho\le R$, ($\ast$) with $p=a$ gives $\red(g+y)\in S$.

Finally, for $w$ as in the statement, $\red(w)\in S$ and $\nrm{\red(w)}\le d\rho$ by the claim, and
$w=\red(w)+\sum_j\fl{c(\iota(w))_j}\,v_j$ (\cref{lem:frame}(b)); since
$\max(\nrm{\red(w)},\nrm w)+\card J\rho\le(d+1)\rho+d\rho=R$, ($\ast$) gives $w\in S$.
\end{proof}

\subsection{Returns and the local period lattice}\label{sec:periods-lattice}

\begin{definition}\label{def:returns}
Let $X$ be a set, $d\in\N$, $s\in\Sym(X)^d$ and $y\in X$. For $R\in\N$ the set of \emph{returns} of
$y$ of norm at most $R$ is
\[
\Ret(y,R)=\{w\in\Z^d : \nrm w\le R\text{ and }\chart y(w)=y\}.
\]
For $\rho\in\N$ the \emph{local period lattice} $\Lambda(y,\rho)$ is the subgroup of $\Z^d$
generated by $\Ret(y,\rho)$. The \emph{chart radius} of $\rho$ is $\crad\rho=4d(2d+1)\rho$, as in
\cref{def:constants}.
\end{definition}

\begin{proposition}\label{prop:periods}
Let $X$ be a set, $d\in\N$, $s\in\Sym(X)^d$ and $y\in X$.
\begin{enumerate}[label=(\alph*)]
\item Let $M\in\N$ with $\Clean(y,M)$. For $a,b\in\Z^d$ with $2(\lone a+\lone b)\le M$,
  $\chart y(a)=\chart y(b)$ if and only if $\chart y(a-b)=y$. For $c,w\in\Z^d$ with
  $2(2\lone c+\lone w)\le M$, $\chart{\chart y(c)}(w)=\chart y(c)$ if and only if $\chart y(w)=y$.
\item For every $\rho\in\N$, $\Ret(y,\rho)\subseteq\Lambda(y,\rho)$. Let $\rho\in\N$ with
  $\Clean(y,\crad\rho)$; this hypothesis is also made in (c) and (d). If $w\in\Lambda(y,\rho)$ and
  $\nrm w\le(d+1)\rho$, then $\chart y(w)=y$.
\item For $w\in\Z^d$ with $\nrm w\le\rho$: $w\in\Lambda(y,\rho)$ if and only if $\chart y(w)=y$.
\item For $u,v\in\Z^d$ with $2\nrm u\le\rho$ and $2\nrm v\le\rho$: $\chart y(u)=\chart y(v)$ if and
  only if $u-v\in\Lambda(y,\rho)$.
\item Let $x\in X$, $c\in\Z^d$ and $\rho,\rho',M\in\N$ with $\rho\le\rho'$, $\Clean(x,M)$,
  $\crad\rho\le M$, $2(2\lone c+d\rho)\le M$ and $\Clean(\chart x(c),\crad{\rho'})$. Then for every
  $w\in\Z^d$ with $\nrm w\le\rho$,
  \[
  w\in\Lambda(x,\rho)\iff\chart x(w)=x\iff w\in\Lambda(\chart x(c),\rho').
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
We use $\nrm u\le\lone u\le d\nrm u$, the triangle inequality for $\lone\cdot$ (\cref{lem:norms})
and the monotonicity of $\Clean$ (\cref{lem:words}(i)) without mention.
(a) By \cref{prop:abelian}(d), $\chart{\chart y(a)}(-b)=\chart y(a-b)$ and
$\chart{\chart y(b)}(-b)=y$, so $\chart y(a)=\chart y(b)$ implies $\chart y(a-b)=y$; conversely,
if $\chart y(a-b)=y$, then $\chart y(a)=\chart{\chart y(a-b)}(b)=\chart y(b)$. The second statement
is the first with $a=c+w$ and $b=c$, since $\chart{\chart y(c)}(w)=\chart y(c+w)$ by
\cref{prop:abelian}(d).

(b) The inclusion holds by definition. This is the point where the local structure becomes a
lattice: apply \cref{prop:local-group} to $S=\Ret(y,(2d+1)\rho)$, whose short elements
$\{v\in S : \nrm v\le\rho\}=\Ret(y,\rho)$ generate $\Lambda(y,\rho)$. Here $0\in S$, and for
$a,b\in S$ with $\nrm{a-b}\le(2d+1)\rho$ we have $2(\lone a+\lone b)\le4d(2d+1)\rho=\crad\rho$, so
$\chart y(a)=y=\chart y(b)$ gives $\chart y(a-b)=y$ by (a) with $M=\crad\rho$, that is, $a-b\in S$.
Hence $w\in S$, and $\chart y(w)=y$. With the inclusion, this gives (c).

(d) Here $\nrm{u-v}\le\rho$ and $2(\lone u+\lone v)\le2d\rho\le\crad\rho$, so by (a),
$\chart y(u)=\chart y(v)$ if and only if $\chart y(u-v)=y$, which by (c) holds if and only if
$u-v\in\Lambda(y,\rho)$. (e) The first equivalence is (c) at $x$, and (c) at $\chart x(c)$ with
$\rho'$ shows that $w\in\Lambda(\chart x(c),\rho')$ if and only if
$\chart{\chart x(c)}(w)=\chart x(c)$. As $\lone w\le d\rho$, the second statement of (a) at $x$
shows that this holds if and only if $\chart x(w)=x$.
\end{proof}

\section{The chart at a clean centre}\label{sec:centre}

This section and \cref{sec:closecentre} work at a single point. We fix a set $X$, $d\in\N$ and
$s\in\Sym(X)^d$; words, charts, bad points, $\Clean$, $\Near$ and $\ball$ refer to $s$
(\cref{def:words,def:bad}), $\Lambda(y,\rho)$ is the lattice of \cref{def:returns}, and $d\ge1$
unless a statement says that $d\in\N$ is arbitrary. At a point $x$ clean at radius $\caB r$ the
coordinates are canonical representatives modulo a chain group of $\Lambda(x,\ckap r)$, cut off at
$\pm\czero r$ in the free coordinates; for $r\ge1$ the chart maps them onto a set between
$\ball(x,r)$ and $\ball(x,\cone r)$ and intertwines each $s_j$ with the reduced step, which may
leave the coordinates (\cref{prop:region}). We then remove the collisions of the chart and describe
neighbouring regions by boundedly many atoms.

\subsection{The centre chart}\label{sec:centre-chart}

\begin{definition}\label{def:centre-chart}
Let $x\in X$ and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For a subgroup $\Lambda\le\Z^d$ and $r',R\in\N$ the \emph{representative set}
  $\repOf(\Lambda,r',R)\subseteq\Z^d$ is $\emptyset$ if $r'=0$, and for $r'\ge1$ it is
  $\cho(\mathcal R)$, where $\mathcal R$ is the set of finite sets $F\subseteq\Z^d$ such that
  $F\subseteq\bx(R)\cap\Lambda$, $\card F\le(\fl{2R/r'}+1)^d$, and every $w\in\bx(R)\cap\Lambda$
  has some $w_0\in F$ with $w-w_0\in H_{\lev(\Lambda,r')}(\Lambda)$, and $\mathcal R\ne\emptyset$ by
  \cref{lem:reps}.
\item The \emph{centre lattice} is $\latC(x,r)=\Lambda(x,\ckap r)$, and the \emph{centre level}
  is $\levC(x,r)=\lev(\latC(x,r),r)$.
\item For $R\in\Z$, $\underline R\in\Z^d$ is the constant vector with all coordinates $R$, and
  $\hiC(r)=\underline{\czero r}$.
\item The \emph{coordinates} of $x$ at scale $r$ form the finite set
  $\coords(x,r)=\prism_{\levC(x,r)}(\latC(x,r);-\hiC(r),\hiC(r))$, and the \emph{region} is the
  finite set $\region(x,r)=\chart x(\coords(x,r))=\{\chart x(z):z\in\coords(x,r)\}\subseteq X$.
\end{enumerate}
\end{definition}

When $x$ and $r$ are fixed we write $\latC=\latC(x,r)$ and $b=\levC(x,r)$, and $W_i$, $\ell_i$,
$H_i$, $p_i$, $S_i$, $\rho_i$, $\Piv_i$, $\stp_i$ refer to $\latC$.
The section $S_b$ identifies coordinates only modulo $H_b$, which contains every vector of $\latC$
of norm at most $r$ (\cref{lem:short-low}, \cref{lem:chain}(e)). Longer vectors of $\latC$ outside
$W_b$ can still make $\chart x$ non-injective on $\coords(x,r)$, and \cref{sec:centre-dup} removes
these collisions.

\begin{lemma}\label{lem:coords}
Let $x\in X$ and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $z\in\Z^d$: $z\in\coords(x,r)$ if and only if $z\in S_b$ and $\abs{z_t}\le\czero r$
  for every $t\in\nset d\setminus\Piv_b$. Every $z\in\coords(x,r)$ satisfies $\nrm z\le\czero r$,
  hence $\nrm z\le3\czero r$. More generally, for every subgroup $\Lambda\le\Z^d$, every $R\in\N$
  and every $z\in\prism_{\lev(\Lambda,R)}(\Lambda;-\hiC(R),\hiC(R))$ we have $\nrm z\le\czero R$.
\item Let $\Lambda\le\Z^d$ be a subgroup and $i\in\N$ with $\SecOK(i)$ and $O_m$ for every $m<i$
  (for $\Lambda$), let $L\in\N$ with $\ell_j\le L$ for every $j<i$, let $w\in\Z^d$, and let
  $W,V\in\Q$ with $V\ge0$, $\abs{w_t}\le W$ for every $t\in\nset d$ and $\abs{w(p_j)}\le V$ for
  every $j<i$. Then $\abs{\rho_i(w)_t}\le W+(2^i-1)(V+\tau(d)L)$ for every $t\in\nset d$.
\item Here $d\in\N$ is arbitrary. Assume $\Clean(x,\caB r)$. For $z,z'\in\Z^d$ with
  $2\nrm z\le\ckap r$ and $2\nrm{z'}\le\ckap r$, $\chart x(z)=\chart x(z')$ if and only if
  $z-z'\in\latC(x,r)$. The same holds for $z,z'$ with $\nrm z\le3\czero r$ and
  $\nrm{z'}\le3\czero r$.
\item Here $d\in\N$ is arbitrary. For every $m<b$, $O_m$ holds and $\ell_m\le r$ (for $\latC$).
  If $d\ge1$, then $\SecOK(b)$ holds for $\latC$.
\item Here $d\in\N$ is arbitrary. Let $\Lambda\le\Z^d$ be a subgroup and $r',R\in\N$ with
  $r'\ge1$. Then $\repOf(\Lambda,r',R)\subseteq\bx(R)\cap\Lambda$,
  $\card{\repOf(\Lambda,r',R)}\le(\fl{2R/r'}+1)^d$, and for every $w\in\bx(R)\cap\Lambda$ there is
  $w_0\in\repOf(\Lambda,r',R)$ with $w-w_0\in H_{\lev(\Lambda,r')}(\Lambda)$.
\item For every $d\in\N$ and $a,\rho\in\N$: $\crad{a\rho}=\crad a\,\rho$, $1\le\czero$,
  $\tau(d)\le\czero$, $2^d\le\czero$, $6\czero\le\ckap$ and $10\cone\le\caB$. If $d\ge1$, then
  $1\le\cone$ and $12\cone+2d\ckap\le\crad{\ckap}+10\cone=\caB$.
\item Here $d\in\N$ is arbitrary. If $\Clean(x,\caB r)$, then $\Clean(x,\crad{\ckap r})$, and
  $\Clean(x,l)$ for every $l\in\N$ with $l\le\caB r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(f) All but the last inequality are read off \cref{def:constants}, with $\tau(d)\ge1$
(\cref{lem:tau}); for the last, $2\cone\le\ckap\le d\ckap$ gives
$12\cone+2d\ckap\le10\cone+3d\ckap\le\caB$. Then (g) follows from the monotonicity of $\Clean$ in
the radius (\cref{lem:words}(i)); (d) is \cref{lem:chain}(d) with \cref{prop:fundamental}(d); and
(e) is the defining property of $\repOf$, as $\mathcal R\ne\emptyset$ (\cref{lem:reps}).

(a) The criterion is \cref{lem:wrap}(a) with (d). Free coordinates are bounded by $\czero r$ by
definition, and a pivot coordinate $p_j$, $j<b$, satisfies $0\le z(p_j)\le\tau(j)\ell_j\le\czero r$
by clause (5) of $\SecOK(b)$, $j<d$ (\cref{lem:chain}(a)), \cref{lem:tau}, (d) and (f); the general
statement has the same proof at the level $\lev(\Lambda,R)$. (b) Write $\rho_i(w)=w-\nu_i(\pi_iw)$
(\cref{lem:strip}(a)); as $\pi_iw$ agrees with $w$ on the pivots, \cref{lem:strip}(d) bounds
$\abs{\nu_i(\pi_iw)_t}$ by $(2^i-1)(V+\tau(d)L)$. (c) \Cref{prop:periods}(d) with $\rho=\ckap r$,
using (g); then $6\czero\le\ckap$ for the second statement.
\end{proof}

\begin{proposition}\label{prop:region}
Let $x\in X$ and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\region(x,r)\subseteq\ball(x,\cone r)$.
\item If $\Clean(x,\caB r)$ and $r\ge1$, then $\ball(x,r)\subseteq\region(x,r)$.
\item If $\Clean(x,\caB r)$ and $r\ge1$, then for every $z\in\coords(x,r)$ and every
  $j\in\nset d$, $s_j(\chart x(z))=\chart x(\stp_b(j,z))$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use \cref{lem:coords}(d) ($\SecOK(b)$, $O_m$ and $\ell_m\le r$ for $m<b$) and $b\le d$
(\cref{lem:chain}(c)). (a) For $z\in\coords(x,r)$, $\lone z\le d\nrm z\le\cone r$, and
$\Near(x,\chart x(z),\lone z)$ (\cref{lem:near}(a),(c),(f)).

(b) Let $p\in\ball(x,r)$. As $\Clean(x,r-1)$ (\cref{lem:coords}(g)), \cref{lem:near}(f),(g) give
$p=\chart x(v)$ with $\lone v\le r$. Then $z=\rho_b(v)\in S_b$, and \cref{lem:coords}(b) with
$W=V=L=r$ gives $\abs{z_t}\le r+(2^d-1)(1+\tau(d))r\le\czero r$, so $z\in\coords(x,r)$; as $z-v\in
H_b\subseteq\latC$ and $\nrm z,\nrm v\le\czero r$, \cref{lem:coords}(c) gives $p=\chart x(z)$.

(c) As $\lone z\le\cone r\le\caB r$, \cref{lem:coords}(g) and \cref{prop:abelian}(b) give
$s_j(\chart x(z))=\chart x(z+e_j)$, and $\stp_b(j,z)=\rho_b(z+e_j)$ differs from $z+e_j$ by an
element of $H_b\subseteq\latC$ (clause (1) of $\SecOK(b)$). The coordinates of $z+e_j$ are at
most $\czero r+1$ in absolute value, and by clause (5) of $\SecOK(b)$ its pivot coordinates are
at most $\tau(d)r+1$ in absolute value; so \cref{lem:coords}(b) with $L=r$ gives, as $r\ge1$,
$\nrm{\rho_b(z+e_j)}\le\czero r+1+2^d(2\tau(d)+1)r\le4\czero r$. Since $\czero\le d\czero=\cone$,
$\ckap\ge8\czero\ge2(\czero+1)$, so $2\nrm{z+e_j}\le\ckap r$ and $2\nrm{\rho_b(z+e_j)}\le\ckap r$,
and \cref{lem:coords}(c) gives $\chart x(z+e_j)=\chart x(\rho_b(z+e_j))$.
\end{proof}

\Cref{prop:region}(a) and (b) compare regions with balls in \cref{sec:cover}, and (c) is the
intertwining hypothesis of \cref{lem:transport} in the proof of \cref{thm:centre}.

\subsection{Removing collisions}\label{sec:centre-dup}

On $\Q^d$ we use the \emph{lexicographic order}: $y<y'$ if there is $t\in\nset d$ with
$y_{t'}=y'_{t'}$ for all $t'<t$ and $y_t<y'_t$. It is a total order, and $y<y'$ implies $y+u<y'+u$
for every $u\in\Q^d$; so $\Q^d$ with this order is a totally ordered abelian group. In every
nonempty fibre of $\chart x$ in $\coords(x,r)$ we keep the coordinate at which $E_b$, read
lexicographically, is largest. Two coordinates of a fibre differ by a short vector of $\latC$, and
on $\latC$ the map $E_b$ vanishes exactly on $H_b$, so the other coordinates are recognised by
finitely many representatives of short vectors of $\latC$ modulo $H_b$.

\begin{definition}\label{def:dup}
Let $x\in X$ and $r\in\N$, and let $E_b$ be the elimination map of \cref{def:elim} for the chain
vectors of $\latC=\latC(x,r)$, with $b=\levC(x,r)$.
\begin{enumerate}[label=(\alph*)]
\item For $v\in\Z^d$, $\piC_{x,r}(v)=E_b(\iota(v))\in\Q^d$, with $\Q^d$ ordered
  lexicographically.
\item $\repP(x,r)=\{v\in\repOf(\latC,r,2\czero r):\piC_{x,r}(v)>0\}$.
\item For $z\in\Z^d$, $\Dup_{x,r}(z)$ holds if there is $v\in\repP(x,r)$ with
  $\rho_b(z+v)\in\coords(x,r)$.
\item $\uniq(x,r)=\{z\in\coords(x,r):\Dup_{x,r}(z)\text{ does not hold}\}$.
\end{enumerate}
\end{definition}

We write $\piC=\piC_{x,r}$ and $\Dup=\Dup_{x,r}$ when $x$ and $r$ are fixed.

\begin{proposition}\label{prop:dup}
Let $x\in X$ and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Assume $\Clean(x,\caB r)$ and $r\ge1$. If $z,z'\in\coords(x,r)$, $\chart x(z)=\chart x(z')$
  and $z\ne z'$, then $\piC(z)\ne\piC(z')$, and there is $v\in\repOf(\latC,r,2\czero r)$ with
  $\piC(v)=\piC(z')-\piC(z)$ and $\rho_b(z+v)=z'$.
\item Assume $\Clean(x,\caB r)$ and $r\ge1$. Then $\chart x$ is injective on $\uniq(x,r)$.
\item Assume $\Clean(x,\caB r)$ and $r\ge1$. Then $\chart x(\uniq(x,r))=\region(x,r)$.
\item For all $a,a'\in\Z^d$: $\piC(a+a')=\piC(a)+\piC(a')$ and $\piC(a-a')=\piC(a)-\piC(a')$. For
  $v\in\latC$: $\piC(v)=0$ if and only if $v\in H_b$. If $a-a'\in H_b$, then
  $\piC(a)=\piC(a')$.
\end{enumerate}
\end{proposition}

\begin{proof}
(d) $\piC$ is additive as $\iota$ and $E_b$ are, and on $\latC$ its kernel is $H_b$: $\Good$ holds
at level $b$ and $V_b=W_b$ (\cref{lem:chain-good}(a),(c)), and $\ker E_b=V_b$
(\cref{lem:elim-good}(e)).

(a) By \cref{lem:coords}(a),(c),(e), $z'-z\in\latC$ has norm at most $2\czero r$, and $(z'-z)-v\in
H_b$ for some $v\in\repOf(\latC,r,2\czero r)$. If $\piC(z)=\piC(z')$, then $z'-z\in H_b$ by (d), so
$z=z'$ by clause (3) of $\SecOK(b)$ (\cref{lem:coords}(d)), as $z,z'\in S_b$. By (d),
$\piC(v)=\piC(z')-\piC(z)$, and $\rho_b(z+v)=\rho_b(z')=z'$ by \cref{lem:rho-algebra}(c),(a).

(b) Let $z\ne z'$ in $\uniq(x,r)$ have the same chart point. By (a) we may assume
$\piC(z)<\piC(z')$, after exchanging them, and (a) gives $v$ with $\piC(v)>0$, that is,
$v\in\repP(x,r)$, and $\rho_b(z+v)=z'\in\coords(x,r)$. So $\Dup(z)$ holds, a contradiction.

(c) The inclusion $\subseteq$ is clear. For $p\in\region(x,r)$ let $z$ maximise $\piC$ on the finite
nonempty fibre $F=\{z\in\coords(x,r):\chart x(z)=p\}$. If $\Dup(z)$ held, with $v\in\repP(x,r)$ and
$z''=\rho_b(z+v)\in\coords(x,r)$, then $\nrm{z+v},\nrm{z''}\le3\czero r$ by
\cref{lem:coords}(a),(e), and $z''-(z+v)$ (clause (1) of $\SecOK(b)$) and $v$ lie in $\latC$; so
\cref{lem:coords}(c) gives $\chart x(z'')=\chart x(z+v)=\chart x(z)$, that is, $z''\in F$, while
$\piC(z'')=\piC(z)+\piC(v)>\piC(z)$ by (d). Hence $z\in\uniq(x,r)$ and $p=\chart x(z)$.
\end{proof}

\subsection{Neighbouring regions in the coordinates of a centre}\label{sec:centre-nb}

For a subgroup $\Lambda\le\Z^d$, $i\in\N$ and a finite set $A$ of atoms (\cref{def:atoms}), we say
that $z,z'\in\Z^d$ \emph{agree on $A$ at level $i$} if $\Holds_i(a,z)$ holds if and only if
$\Holds_i(a,z')$ holds, for every $a\in A$; $\expand_i^K(a)$ and $\CanAt_i$ are as in
\cref{def:descent}.

The region of a neighbouring centre at a scale $r_y\in[r,2r]$ is a prism of the same lattice at the
level $b'=\lev(\latC,r_y)$, which may exceed $b$ (\cref{prop:nb-region}), so its boundary atoms live
at level $b'$, whereas \cref{thm:closable-sat} needs atoms at level $b$. The sets $\xexp$ below
carry atoms down from level $b'$ to level $b$ one level at a time; every chain length crossed
exceeds $r$, which bounds the translations needed (\cref{prop:cross}).

\begin{definition}\label{def:nb-atoms}
Let $\Lambda\le\Z^d$ be a subgroup and $b\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $R\in\N$ and $\beta\in\Z^d$,
  $\boxA_b(\Lambda;R,\beta)=\bigcup_{q\in\nset d\setminus\Piv_b}\{(\beta,q,-R),(\beta,q,R+1)\}$.
\item For $R\in\N$, $c\in\Z^d$ and a finite set $F\subseteq\Z^d$,
  $\nbA(\Lambda,b,R,c,F)=\bigcup_{v\in F}\boxA_b(\Lambda;R,-c-v)$.
\item For $t,Y\in\N$ and a finite set $A$ of atoms, the set $\xexp(b,t,Y,A)$ (for $\Lambda$) is
  defined by recursion on $t$:
  \[
  \xexp(b,0,Y,A)=A,\qquad
  \xexp(b,t+1,Y,A)=\xexp\Bigl(b,t,\cys Y,\bigcup_{a\in A}\expand_{b+t}^{\ckX Y}(a)\Bigr).
  \]
\end{enumerate}
We write $\boxA_b(R,\beta)$ when $\Lambda$ is fixed, and $\mathrm y^{(t)}$ for the $t$-fold iterate
of $Y\mapsto\cys Y$.
\end{definition}

Thus $\xexp(b,t,Y,A)$ replaces the atoms of $A$, which are meant to be evaluated at level $b+t$, by
atoms at level $b$, crossing one level at a time with the translation range $\ckX Y$ and the norm
budget $Y$ growing to $\cys Y$ at every step.

\begin{lemma}\label{lem:nb-count}
Let $\Lambda\le\Z^d$ be a subgroup.
\begin{enumerate}[label=(\alph*)]
\item For all $b,R\in\N$ and $\beta\in\Z^d$, $\card{\boxA_b(R,\beta)}\le2d$.
\item For all $b,t,Y\in\N$ and every finite set $A$ of atoms,
  $\card{\xexp(b,t,Y,A)}\le\card A\,\bigl((2\ckX{\mathrm y^{(t)}(Y)}+1)(\cQ+3)\bigr)^t$.
\item Let $j,r\in\N$ with $O_j$ and $\ell_j\le2r$, let $Y,K\in\N$, and let $a=(\beta,q,c)$ be an
  atom with $\nrm\beta\le Yr$. Then every atom $(\beta',q',c')\in\expand_j^K(a)$ satisfies
  $\nrm{\beta'}\le(Y+(K+\cQ)2^{d+1})r$.
\item Let $j,K\in\N$ with $\Good(v,j+1)$ for the chain vectors $v$ of $\Lambda$, and let
  $a=(\beta,q,c)$ be an atom with $q\notin\Piv_{j+1}$. Then every atom $(\beta',q',c')$ of
  $\expand_j^K(a)$ satisfies $q'\notin\Piv_j$.
\item Let $r,b,t,Y\in\N$ and let $A$ be a finite set of atoms such that $b+t\le\lev(\Lambda,r)$ and
  $q\notin\Piv_{b+t}$ for every $(\beta,q,c)\in A$. Then $q'\notin\Piv_b$ for every
  $(\beta',q',c')\in\xexp(b,t,Y,A)$.
\item Here $d\in\N$ is arbitrary. For $Y\le Y'$: $\ckX Y\le\ckX{Y'}$, $\cys Y\le\cys{Y'}$ and
  $\mathrm y^{(t)}(Y)\le\mathrm y^{(t)}(Y')$ for every $t\in\N$. For all $t,Y\in\N$:
  $Y\le\cys Y$ and $Y\le\mathrm y^{(t)}(Y)$. For $t\le t'$ and every $Y$:
  $\mathrm y^{(t)}(Y)\le\mathrm y^{(t')}(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds as $\boxA_b(R,\beta)$ has at most two atoms per coordinate, and (f) is read off
\cref{def:constants}, by induction on $t$ for the iterates. (b) By induction on $t$: the set
$A'=\bigcup_{a\in A}\expand_{b+t}^{\ckX Y}(a)$ has at most $\card A\,(2\ckX Y+1)(\cQ+3)$ atoms
(\cref{lem:descent-count}(a)), $\ckX Y\le\ckX{\mathrm y^{(t+1)}(Y)}$ by (f), and the induction
hypothesis for $\cys Y$ and $A'$ concludes, as $\mathrm y^{(t)}(\cys Y)=\mathrm y^{(t+1)}(Y)$. (c)
An atom of $\expand_j^K(a)$ has first component $\beta+mh_j$ with $\abs m\le K+\cQ$
(\cref{def:descent}), and $\nrm{h_j}\le2^{j+1}\ell_j\le2^{d+1}r$ by \cref{prop:short-gen}, as $j<d$.
(d) By \cref{lem:descent-count}(d), $q'=q\notin\Piv_{j+1}\supseteq\Piv_j$ or $q'=p_j\notin\Piv_j$
(\cref{lem:pivots-cells}(c),(f)). (e) Induction on $t$ with (d) at $j=b+t$, where $\Good(v,b+t+1)$
holds by \cref{lem:chain-good}(c) and \cref{lem:elim-id}(h), as $b+t+1\le\lev(\Lambda,r)$.
\end{proof}

\begin{lemma}\label{lem:box-congr}
Let $\Lambda\le\Z^d$ be a subgroup and $b\in\N$ with $\SecOK(b)$, let $R\in\N$ and
$\beta,z,z'\in\Z^d$. If $z$ and $z'$ agree on $\boxA_b(R,\beta)$ at level $b$, then
$\rho_b(z+\beta)\in\prism_b(-\underline R,\underline R)$ if and only if
$\rho_b(z'+\beta)\in\prism_b(-\underline R,\underline R)$.
\end{lemma}

\begin{proof}
As $\rho_b(z+\beta)\in S_b$ (clause (2) of $\SecOK(b)$), \cref{lem:wrap} shows that it lies in the
prism if and only if, for every free $q$, the atom $(\beta,q,-R)$ holds at $z$ and $(\beta,q,R+1)$
does not; likewise for $z'$, and these atoms form $\boxA_b(R,\beta)$.
\end{proof}

The next proposition carries atoms down from level $\lev(\Lambda,2r)$ to level $\lev(\Lambda,r)$. By
\cref{lem:canat}(b), an atom $(\beta,q,c)$ holds at $z$ at level $j+1$ if and only if some $k$, in a
range containing every $k$ with $\rho_j(z+\beta+kh_j)\in S_{j+1}$, satisfies
$\CanAt_j(z+\beta+kh_j)$ and $c\le\rho_j(z+\beta+kh_j)_q$; as $\ell_j>r$ while all vectors have norm
$O(r)$, these $k$ are bounded by $\ckX Y$, so the atom is decided by the atoms of
$\expand_j^{\ckX Y}$ at level $j$.

\begin{proposition}\label{prop:cross}
Let $\Lambda\le\Z^d$ be a subgroup and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $j\in\N$ with $\lev(\Lambda,r)\le j<\lev(\Lambda,2r)$, let $Y\in\N$, let $a=(\beta,q,c)$
  be an atom and $z,z'\in\Z^d$ with $\nrm\beta\le Yr$, $\nrm z\le Yr$ and $\nrm{z'}\le Yr$. If $z$
  and $z'$ agree on $\expand_j^{\ckX Y}(a)$ at level $j$, then $\Holds_{j+1}(a,z)$ holds if and only
  if $\Holds_{j+1}(a,z')$ holds.
\item Let $b\in\N$ with $\lev(\Lambda,r)\le b$, let $t,Y\in\N$ and let $A$ be a finite set of atoms
  with $b+t\le\lev(\Lambda,2r)$ and $\nrm\beta\le Yr$ for every $(\beta,q,c)\in A$. If
  $z,z'\in\Z^d$ satisfy $\nrm z\le Yr$, $\nrm{z'}\le Yr$ and agree on $\xexp(b,t,Y,A)$ at level
  $b$, then they agree on $A$ at level $b+t$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Since $j<\lev(\Lambda,2r)$, $O_j$ and $\ell_j\le2r$ hold (\cref{lem:chain}(d)), $\SecOK(j)$
holds (\cref{prop:fundamental}(d)) and $j<d$ (\cref{lem:chain}(a)). Moreover $r<\ell_j$: for
$L=\lev(\Lambda,r)\le j$, $O_j$ implies $O_L$, so $r<\ell_L\le\ell_j$ by \cref{lem:chain}(b),(d).
Let $w\in\Z^d$ and $k\in\Z$ with $\nrm w\le Yr$ and $\rho_j(w+\beta+kh_j)\in S_{j+1}$. As
$\nrm{w+\beta}\le2Yr$, \cref{lem:level-step}(c) gives $\abs
k\,a_j\le\tau(j)\ell_j+2^{j+1}Yr+\varepsilon_j$; with $\tau(j)\le\tau(d)$ (\cref{lem:tau}),
$2^{j+1}r\le2^d\ell_j$, $\varepsilon_j\le2^d\tau(d)\ell_j$ (\cref{lem:eps}) and $\ell_j\le\calp a_j$
(\cref{prop:height-min}) this gives $\abs k\,\ell_j\le\ckX Y\,\ell_j$, so $\abs k\le\ckX Y$.

Put $K=\ckX Y$. By the previous paragraph with $w=z$ and \cref{lem:canat}(b) with $y=z+\beta$,
$\Holds_{j+1}(a,z)$, that is, $c\le\rho_{j+1}(z+\beta)_q$, holds if and only if some $k$ with $\abs
k\le K$ satisfies $\CanAt_j(z+\beta+kh_j)$ and $c\le\rho_j(z+\beta+kh_j)_q$; the same holds for
$z'$, and \cref{lem:canat}(d) shows that the two conditions are equivalent.

(b) Induction on $t$, for all $Y$, $A$, $z$, $z'$. With $A'=\bigcup_{a\in A}\expand_{b+t}^{\ckX
Y}(a)$, $\xexp(b,t+1,Y,A)=\xexp(b,t,\cys Y,A')$, and the atoms of $A'$ and $z,z'$ have norm at most
$\cys Y\,r$ (\cref{lem:chain}(d), \cref{lem:nb-count}(c),(f)). So $z,z'$ agree on $A'$ at level
$b+t$ by induction, and on $A$ at level $b+t+1$ by (a) with $j=b+t$.
\end{proof}

The last statement describes the region of a neighbouring centre $y=\chart x(c)$ at a scale
$r_y\in[r,2r]$ in the coordinates of $x$. By (a) and locality, the coordinates of $y$ form the prism
of $\Lambda=\latC(x,r)$ at level $b'=\lev(\Lambda,r_y)$, and $\chart y(z')=\chart x(c+z')$; so
$\chart x(z)$ lies in that region exactly when $z-c$ is congruent modulo $\Lambda$ to a point of the prism,
which is tested on boundedly many representatives of short vectors modulo $H_{b'}$.

\begin{proposition}\label{prop:nb-region}
Let $x\in X$ and $r\in\N$ with $\Clean(x,\caB r)$, let $y\in X$ and $r_y\in\N$ with $r\le r_y$ and
$\Clean(y,\caB r_y)$, and let $c\in\Z^d$ with $y=\chart x(c)$ and $\lone c\le3\cone r$.
\begin{enumerate}[label=(\alph*)]
\item For every $u\in\Z^d$ with $\nrm u\le\ckap r$: $u\in\latC(x,r)$ if and only if
  $u\in\latC(y,r_y)$.
\item Assume further $r\ge1$ and $r_y\le2r$, and let $z\in\coords(x,r)$. Put $\Lambda=\latC(x,r)$
  and $b'=\lev(\Lambda,r_y)$, with $\rho_{b'}$ and prisms taken for $\Lambda$. Then
  $\chart x(z)\in\region(y,r_y)$ if and only if there is
  $v\in\repOf(\Lambda,r_y,(3\czero+3\cone)r)$ with
  $\rho_{b'}(z+(-c-v))\in\prism_{b'}(\Lambda;-\hiC(r_y),\hiC(r_y))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is \cref{prop:periods}(e) with $\rho=\ckap r\le\rho'=\ckap r_y$ and $M=\caB r$. Its
hypotheses follow from \cref{lem:coords}(f),(g): $\crad{\ckap r}\le\caB r$, $2(2\lone c+d\ckap
r)\le(12\cone+2d\ckap)r\le\caB r$, and $\Clean(y,\crad{\ckap r_y})$.

(b) Let $\Lambda'=\latC(y,r_y)$. Then $r_y\ge r\ge1$. By (a) and $2^dr_y\le2\czero r\le\ckap r$,
\cref{prop:locality}(b),(f) give $\levC(y,r_y)=b'$ and
$\coords(y,r_y)=\prism_{b'}(\Lambda;-\hiC(r_y),\hiC(r_y))=:Q$; and $\SecOK(b')$ holds for $\Lambda$
(\cref{prop:fundamental}(d)). For $z'\in Q$, $\nrm{z'}\le2\czero r$ (\cref{lem:coords}(a)), so
$\lone c+\lone{z'}\le5\cone r\le\caB r$ and \cref{prop:abelian}(d) with \cref{lem:coords}(g) gives
$\chart y(z')=\chart x(c+z')$; also $2\nrm{c+z'}\le(6\cone+4\czero)r\le\ckap r$ and $2\nrm z\le\ckap
r$, so \cref{lem:coords}(c) applies to $z$ and $c+z'$.

If $\chart x(z)=\chart y(z')$ with $z'\in Q$, then $z-c-z'\in\Lambda$ by \cref{lem:coords}(c), of
norm at most $(3\czero+3\cone)r$, and \cref{lem:coords}(e) gives $v$ in the representative set with
$(z-c-v)-z'\in H_{b'}$; so $\rho_{b'}(z-c-v)=\rho_{b'}(z')=z'\in Q$ by \cref{lem:rho-algebra}(c),(a)
and $z'\in S_{b'}$ (\cref{lem:wrap}(a)). Conversely, if $z'=\rho_{b'}(z-c-v)\in Q$, then
$z'-(z-c-v)\in H_{b'}$ (clause (1) of $\SecOK(b')$) and $v\in\Lambda$, so $(c+z')-z\in\Lambda$ and
$\chart x(z)=\chart x(c+z')=\chart y(z')\in\region(y,r_y)$ by \cref{lem:coords}(c).
\end{proof}

\section{Closing one centre}\label{sec:closecentre}

We keep the setting of \cref{sec:centre}: $X$ is a set, $d\ge1$, $s\in\Sym(X)^d$, and for a point
$x\in X$ and $r\in\N$ we write $\latC=\latC(x,r)$ and $b=\levC(x,r)$. The part of $\region(x,r)$
outside the regions of boundedly many neighbouring centres has coordinates cut out of $\coords(x,r)$
by at most $\cnTot$ atoms on free coordinates; \cref{thm:closable-sat} closes this set of
coordinates, and the chart carries the closure to $X$ (\cref{thm:centre}). \Cref{prop:volume} then compares $\ms(\latC,b)\,r^{d\tm b}$ with the number of points of a ball
around $x$, and in \cref{sec:cover} the two statements together bound the cost of a piece of the
cover by a multiple of the volume of a ball divided by its radius.

\subsection{The atoms of a centre}\label{sec:closecentre-atoms}

\begin{definition}\label{def:atomsX}
Let $x\in X$ and $r\in\N$, with $\latC=\latC(x,r)$ and $b=\levC(x,r)$; boxes of atoms, $\nbA$ and
$\xexp$ are taken for $\latC$ (\cref{def:nb-atoms}).
\begin{enumerate}[label=(\alph*)]
\item $\dupA(x,r)=\bigcup_{v\in\repP(x,r)}\boxA_b(\czero r,v)$.
\item For $r_y\in\N$ and $c\in\Z^d$,
  \[
  \nbX_{x,r}(r_y,c)=\xexp\bigl(b,\ \lev(\latC,r_y)\tm b,\ 3\czero+6\cone,\
  \nbA(\latC,\lev(\latC,r_y),\czero r_y,c,\repOf(\latC,r_y,(3\czero+3\cone)r))\bigr).
  \]
\item For a finite set $P\subseteq X$ and functions $\varrho\colon X\to\N$ and $\gamma\colon X\to\Z^d$,
  \[
  \atomsX_{x,r}(P,\varrho,\gamma)=\dupA(x,r)\cup\bigcup_{y\in P}\nbX_{x,r}(\varrho(y),\gamma(y)) .
  \]
\item For $P$ and $\varrho$ as in (c),
  $\newC(x,r,P,\varrho)=\{z\in\uniq(x,r):\chart x(z)\notin\region(y,\varrho(y))\text{ for every
  }y\in P\}$.
\end{enumerate}
\end{definition}

The set $\dupA(x,r)$ decides the predicate $\Dup_{x,r}$ of \cref{def:dup}, and $\nbX_{x,r}(r_y,c)$
decides membership in the region of a neighbouring centre $y=\chart x(c)$ at scale $r_y$
(\cref{lem:congr}); their number is bounded in terms of $d$ only.

\begin{lemma}\label{lem:atoms-count}
Let $x\in X$ and $r\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $R,r',r_y,m\in\N$ with $1\le r'\le r_y$ and $R=mr'$, $\fl{2R/r_y}\le2m$.
\item If $r\ge1$, then $\card{\dupA(x,r)}\le2d(4\czero+1)^d$.
\item If $1\le r\le r_y$, then for every $c\in\Z^d$,
  $\card{\nbX_{x,r}(r_y,c)}\le2d(6\czero+6\cone+1)^d\bigl((2\ckP+1)(\cQ+3)\bigr)^d$.
\item Let $r\ge1$, let $P\subseteq X$ be finite with $\card P\le\cnNb$, and let
  $\varrho\colon X\to\N$ satisfy $r\le\varrho(y)\le2r$ for every $y\in P$. Then
  $\card{\atomsX_{x,r}(P,\varrho,\gamma)}\le\cnTot$ for every $\gamma\colon X\to\Z^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\fl{2mr'/r_y}\le\fl{2mr'/r'}=2m$. (b) Each box has at most $2d$ atoms (\cref{lem:nb-count}(a)),
and $\repP(x,r)\subseteq\repOf(\latC,r,2\czero r)$ has at most $(4\czero+1)^d$ elements
(\cref{lem:coords}(e)). (c) The set $\nbA$ in the definition of $\nbX_{x,r}(r_y,c)$ has at most
$2d(6\czero+6\cone+1)^d$ atoms by \cref{lem:nb-count}(a), \cref{lem:coords}(e) and (a) with $r'=r$.
The number of levels crossed is $t=\lev(\latC,r_y)\tm b\le d$ (\cref{lem:chain}(d)), so
\cref{lem:nb-count}(b),(f) bound the expansion factor by $((2\ckP+1)(\cQ+3))^d$, as $\ckX{\mathrm
y^{(t)}(3\czero+6\cone)}\le\ckX{\cyB}=\ckP$. (d) Add (b) and $\card P\le\cnNb$ times (c), and
compare with \cref{def:constants}.
\end{proof}

\begin{lemma}\label{lem:congr}
Let $x\in X$ and $r\in\N$, and let agreement on atoms be taken at level $b=\levC(x,r)$ for
$\latC=\latC(x,r)$.
\begin{enumerate}[label=(\alph*)]
\item If $z,z'\in\Z^d$ agree on $\dupA(x,r)$, then $\Dup_{x,r}(z)$ holds if and only if
  $\Dup_{x,r}(z')$ holds.
\item Assume $\Clean(x,\caB r)$ and $r\ge1$. Let $y\in X$ and $r_y\in\N$ with $r\le r_y\le2r$ and
  $\Clean(y,\caB r_y)$, and let $c\in\Z^d$ with $y=\chart x(c)$ and $\lone c\le3\cone r$. If
  $z,z'\in\coords(x,r)$ agree on $\nbX_{x,r}(r_y,c)$, then $\chart x(z)\in\region(y,r_y)$ if and only
  if $\chart x(z')\in\region(y,r_y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $v\in\repP(x,r)$, \cref{lem:box-congr} with $R=\czero r$ and $\beta=v$ (using $\SecOK(b)$,
\cref{lem:coords}(d)) shows that $\rho_b(z+v)\in\coords(x,r)$ if and only if
$\rho_b(z'+v)\in\coords(x,r)$.

(b) Put $\Lambda=\latC$, $b'=\lev(\Lambda,r_y)$, $Y=3\czero+6\cone$, and let $A$ be the set $\nbA$
with $\nbX_{x,r}(r_y,c)=\xexp(b,b'\tm b,Y,A)$. Then $b\le b'\le\lev(\Lambda,2r)$
(\cref{lem:chain}(d)), the atoms of $A$ have first components $-c-v$ of norm at most $3\cone
r+(3\czero+3\cone)r=Yr$ (\cref{lem:coords}(e)), and $\nrm z,\nrm{z'}\le Yr$; so $z$ and $z'$ agree
on $A$ at level $b'$ by \cref{prop:cross}(b). By \cref{prop:nb-region}(b), membership in
$\region(y,r_y)$ is decided by whether $\rho_{b'}(z-c-v)\in\prism_{b'}(-\hiC(r_y),\hiC(r_y))$ for
some representative $v$, and \cref{lem:box-congr} with $R=\czero r_y$ and $\beta=-c-v$ (as
$\SecOK(b')$ holds, \cref{prop:fundamental}(d)) shows that this is the same for $z$ and $z'$.
\end{proof}

\subsection{The closure theorem for one centre}\label{sec:closecentre-thm}

\begin{theorem}\label{thm:centre}
Let $x\in X$ and $r\in\N$ with $\Clean(x,\caB r)$ and $r\ge1$. Let $P\subseteq X$ be finite with
$\card P\le\cnNb$, and let $\varrho\colon X\to\N$ and $\gamma\colon X\to\Z^d$ be such that for every
$y\in P$: $\Clean(y,\caB\,\varrho(y))$, $r\le\varrho(y)\le2r$, $y=\chart x(\gamma(y))$ and
$\lone{\gamma(y)}\le3\cone r$. Then, with $b=\levC(x,r)$,
\[
\Closable\Bigl((s_j)_{j\in\nset d},\ \{p\in\region(x,r):p\notin\region(y,\varrho(y))\text{ for every }
y\in P\},\ \ccl b{\cnTot}{2\czero+1}\,\ms(\latC(x,r),b)\,r^{d\tm b\tm1}\Bigr).
\]
\end{theorem}

\begin{proof}
Write $A=\atomsX_{x,r}(P,\varrho,\gamma)$ and $\mathcal N=\newC(x,r,P,\varrho)$, with agreement on
atoms at level $b$ for $\latC$. We close $\mathcal N$ in coordinates and transport the closure.

Step 1: every atom $(\beta,q,c)\in A$ has $q\notin\Piv_b$. For $\dupA(x,r)$ this is the definition
of $\boxA_b$. For $y\in P$, the atoms of the set $\nbA$ in $\nbX_{x,r}(\varrho(y),\gamma(y))$ have
coordinates outside $\Piv_{b_y}$, where $b_y=\lev(\latC,\varrho(y))$ satisfies $b\le
b_y\le\lev(\latC,2r)$ (\cref{lem:chain}(d)); so \cref{lem:nb-count}(e), with the scale $2r$ and
$t=b_y\tm b$, gives the claim.

Step 2: $\Sat(\coords(x,r),A,\Holds_b,\mathcal N)$, that is, $\mathcal N$ is a union of classes of
agreement on $A$ inside $\coords(x,r)\supseteq\uniq(x,r)\supseteq\mathcal N$. Let $z\in\mathcal N$
and $z'\in\coords(x,r)$ agree on $A$. By \cref{lem:congr}(a), $\Dup_{x,r}(z')$ fails as
$\Dup_{x,r}(z)$ does, so $z'\in\uniq(x,r)$; and for $y\in P$, \cref{lem:congr}(b) with
$r_y=\varrho(y)$ and $c=\gamma(y)$ shows that $\chart x(z')$ is not in $\region(y,\varrho(y))$, as
$\chart x(z)$ is not. Hence $z'\in\mathcal N$.

Step 3: closing the coordinates. The free sides of $\coords(x,r)=\prism_b(\latC;-\hiC(r),\hiC(r))$
have $2\czero r+1\le(2\czero+1)r$ points, $\card A\le\cnTot$ by \cref{lem:atoms-count}(d), and $O_m$
and $\ell_m\le r$ for $m<b$ (\cref{lem:coords}(d)). So \cref{thm:closable-sat} with $i=b$,
$N=\cnTot$ and $\lambda=2\czero+1$, whose remaining hypotheses are Steps 1 and 2, shows that
$\mathcal N$ is closable for
$(\stp_b(j,\cdot))_{j\in\nset d}$ at cost $\ccl b{\cnTot}{2\czero+1}\,\ms(\latC,b)\,r^{d\tm b\tm1}$.

Step 4: transport to $X$. The chart is injective on $\mathcal N\subseteq\uniq(x,r)$
(\cref{prop:dup}(b)) and satisfies $\chart x(\stp_b(j,z))=s_j(\chart x(z))$ on $\coords(x,r)$
(\cref{prop:region}(c)), so by \cref{lem:transport} $\chart x(\mathcal N)$ is closable for $(s_j)_j$
at the same cost. Finally $\chart x(\mathcal N)$ is the set of the theorem: the inclusion
$\subseteq$ is the definition of $\mathcal N$, and a point of that set is $\chart x(z)$ for some
$z\in\uniq(x,r)$ by \cref{prop:dup}(c), and then $z\in\mathcal N$.
\end{proof}

\subsection{Volume}\label{sec:closecentre-volume}

The next proposition bounds $\ms(\latC,b)\,r^{d\tm b}$ by a constant times the number of points of
the ball of radius $\fl{r/3}$ around $x$; so for $b<d$ the cost in \cref{thm:centre} is at most a
constant times that number divided by $r$ (the case $b=d$ is treated in \cref{sec:cover}). The cell
size is at most a constant times $\prod_{j<b}\ell_j$, and the chart maps a box of side of order $r$
into the ball with fibres in cosets of $H_b$, which has of order $\prod_{j<b}r/\ell_j$ points in the
doubled box.

\begin{proposition}\label{prop:volume}
Let $x\in X$ and $r\in\N$ with $\Clean(x,\caB r)$ and $r\ge1$, and put $b=\levC(x,r)$. Then
\[
\ms(\latC(x,r),b)\,r^{d\tm b}\le\cvol\,\card{\ball(x,\fl{r/3})} .
\]
\end{proposition}

\begin{proof}
Write $\ell_j=\ell_j(\latC)$, $V=\card{\ball(x,\fl{r/3})}\ge1$ (as $x$ lies in the ball,
\cref{lem:near}(b)) and $\Pi=\prod_{j<b}\ell_j$. By \cref{lem:coords}(d), \cref{lem:chain}(a),(d)
and \cref{lem:ms-prod}, $b\le d$, $1\le\ell_j\le r$ for $j<b$, and $\ms(\latC,b)\le(2\tau(d))^b\Pi$;
the numbers $2\tau(d)$, $6d$ and $2\cbet+6d$ are at least $1$. Put $k=\fl{r/(3d)}$. If $k=0$, then
$r\le6d$ and $\ms(\latC,b)\,r^{d-b}\le(2\tau(d))^br^d\le(2\tau(d))^d(6d)^d\le\cvol V$.

Let $k\ge1$, so that $dk\le\fl{r/3}$ and $r\le6dk$. For $v\in\bx(k)$, $\lone v\le dk$, so $\chart
x(\bx(k))\subseteq\ball(x,\fl{r/3})$ (\cref{lem:near}(a),(c),(f)). If $v,v'\in\bx(k)$ have the same
chart point, then $v-v'\in\latC$ by \cref{lem:coords}(c), as $2k\le\ckap r$, and since
$\nrm{v-v'}\le2k\le r$, \cref{lem:short-low} gives $\iota(v-v')\in W_b$, that is, $v-v'\in H_b$. So
\cref{lem:box-image} with $H=H_b$ and $f=\chart x$, and \cref{prop:hbox}(d), give
\[
(2k+1)^d\le\card{\hbx(\latC,b,2k)}\,V\le V\prod_{j<b}\Bigl(\frac{2\cbet k}{\ell_j}+1\Bigr),
\qquad\text{so}\qquad
k^d\,\Pi\le V\prod_{j<b}(2\cbet k+\ell_j)\le(2\cbet+6d)^bk^b\,V,
\]
using $\ell_j\le r\le6dk$. Dividing by $k^b$ gives $k^{d-b}\Pi\le(2\cbet+6d)^bV$, and with
$r\le6dk$,
\[
\ms(\latC,b)\,r^{d-b}\le(2\tau(d))^b(6d)^{d-b}k^{d-b}\Pi\le(2\tau(d))^b(6d)^{d-b}(2\cbet+6d)^bV
\le\cvol V .
\]
\end{proof}

\section{The multiscale cover and the proof of the upper bound}\label{sec:cover}

This section proves the upper bound. Fix a finite set $X$ and $s\in\Sym(X)^d$. For a parameter
$K\in\N$ the points of $X$ are covered at the scales $\scl(K,j)=2^{K\tm j}$, $j=0,1,\dots,K$, from
the coarsest to the finest: at level $j$ a maximal separated set of points that are not yet covered
and are clean at radius $\caB\scl(K,j)$ is selected, and their regions (\cref{def:centre-chart})
are added to the cover. The exponent comes from the following count, in which the closure of one
region (\cref{thm:centre,prop:volume}) enters only through its cost bound: the region of a centre at scale $r$, minus
earlier regions, costs at most $\csum\cvol/r$ times the size of the ball of radius $\fl{r/3}$
around the centre. These balls are disjoint on each level, so the coarsest level costs
$O(n/2^K)$. A centre at a finer scale $r$ is not clean at the scale $2r$, so its ball lies within
distance $O(r)$ of a bad point, and the level costs $O(Br^{d-1})$; the uncovered points, closed by
the identity, cost $O(B)$. For $d\ge2$ the dyadic sum of $r^{d-1}$ over $r<2^K$ is at most
$2^{K(d-1)}$, so the total cost is $O(n/2^K+B\,2^{K(d-1)})$, and $2^{Kd}\approx n/B$ gives
$\chg(s,u)^d=O(n^{d-1}B)$. To apply \cref{thm:centre} one needs that the regions meeting a given
region belong to equal or adjacent levels (\cref{lem:scale}) and are boundedly many
(\cref{lem:packing}).

Throughout the section $d\ge1$, $\Near$, $\Clean$, $\ball$, $\Bad(s)$ and $B=\card{\Bad(s)}$ are as in
\cref{def:bad}, $\region(x,r)$, $\latC(x,r)$ and $\levC(x,r)=\lev(\latC(x,r),r)$ as in
\cref{def:centre-chart}, and the constants as in \cref{def:constants}.

\subsection{Selection}\label{sec:cover-selection}

\begin{definition}\label{def:selection}
Let $X$ be a finite set and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $T\subseteq X$ and $l\in\N$, $\Sep(T,l)$ holds if $\Near(x,y,l)$ fails for
  all $x,y\in T$ with $x\ne y$.
\item For a finite set $S\subseteq X$ and $l\in\N$, $\operatorname{maxSep}(S,l)=\cho(\mathcal M)$,
  where $\mathcal M$ is the set of finite sets $T\subseteq S$ such that $\Sep(T,l)$ holds and for
  every $x\in S$ there is $y\in T$ with $\Near(x,y,l)$.
\item For $K,j\in\N$ the \emph{scale} is $\scl(K,j)=2^{K\tm j}$.
\item For a finite set $C\subseteq X$ and $r\in\N$, the \emph{candidates} are
  $\cand(C,r)=\{x\in X : \Clean(x,\caB r)\text{ and }x\notin C\}$.
\item For $K\in\N$ the \emph{covered sets} $\covS(K,j)$ and the \emph{centres} $\cent(K,j)$,
  $j\in\N$, are defined by recursion on $j$:
  \begin{align*}
  \covS(K,0)&=\emptyset,\qquad
  \cent(K,j)=\operatorname{maxSep}\bigl(\cand(\covS(K,j),\scl(K,j)),\scl(K,j)\bigr),\\
  \covS(K,j+1)&=\covS(K,j)\cup\bigcup_{x\in\cent(K,j)}\region(x,\scl(K,j)).
  \end{align*}
\end{enumerate}
Items (a) and (b) are defined in the same way for every $d\in\N$ and every set $X$.
\end{definition}

Level $0$ has the coarsest scale $2^K$ and level $K$ the scale $1$.

\begin{lemma}\label{lem:selection}
Let $X$ be a finite set, $s\in\Sym(X)^d$, $K,j,j'\in\N$ and $x\in X$.
\begin{enumerate}[label=(\alph*)]
\item For every finite set $S\subseteq X$ and every $l\in\N$ there is a set $T\subseteq S$ with
  $\Sep(T,l)$ such that every $x'\in S$ has some $y\in T$ with $\Near(x',y,l)$. Consequently
  $\operatorname{maxSep}(S,l)\subseteq S$, $\Sep(\operatorname{maxSep}(S,l),l)$ holds, and every
  $x'\in S$ has some $y\in\operatorname{maxSep}(S,l)$ with $\Near(x',y,l)$.
\item $1\le\scl(K,j)$; if $j+1\le K$, then $\scl(K,j)=2\scl(K,j+1)$; if $j\le j'$, then
  $\scl(K,j')\le\scl(K,j)$.
\item If $r\in\N$, $r\ge1$ and $\Clean(x,\caB r)$, then $x\in\region(x,r)$.
\item $\covS(K,j+1)=\covS(K,j)\cup\bigcup_{y\in\cent(K,j)}\region(y,\scl(K,j))$; if $j\le j'$, then
  $\covS(K,j)\subseteq\covS(K,j')$; and a point $p\in X$ lies in $\covS(K,j)$ if and only if there
  are $j''<j$ and $y\in\cent(K,j'')$ with $p\in\region(y,\scl(K,j''))$.
\item If $x\in\cent(K,j)$, then $\Clean(x,\caB\scl(K,j))$ and $x\notin\covS(K,j)$. Moreover
  $\Sep(\cent(K,j),\scl(K,j))$ holds.
\item If $\Clean(x,\caB\scl(K,j))$, then $x\in\covS(K,j+1)$.
\item If $j+1\le K$ and $x\in\cent(K,j+1)$, then $\Clean(x,\caB\cdot2\scl(K,j+1))$ fails.
\item If $x\in\cent(K,j)$ and $x\in\cent(K,j')$, then $j=j'$.
\end{enumerate}
Part (a) holds for every $d\in\N$ and every set $X$, and part (c) for every set $X$.
\end{lemma}
\begin{proof}
(a) A separated $T\subseteq S$ of maximal cardinality exists, and every $x'\in S$ is near a point
of $T$: otherwise $T\cup\{x'\}$ would be separated (\cref{lem:near}(b),(e)). So
$\mathcal M\ne\emptyset$ and $\operatorname{maxSep}(S,l)\in\mathcal M$. Part (b) is arithmetic of
$2^{K\tm j}$; (c) holds as $x\in\ball(x,r)\subseteq\region(x,r)$ (\cref{lem:near}(b),(f),
\cref{prop:region}(b)); (d) is the recursion and an induction on $j$; (e) follows from (a).
(f) If $x\notin\covS(K,j)$, then $x$ is a candidate, so by (a) and (e) it lies in
$\ball(y,\scl(K,j))$ for a centre $y\in\cent(K,j)$ clean at radius $\caB\scl(K,j)$, hence in
$\region(y,\scl(K,j))\subseteq\covS(K,j+1)$ (\cref{lem:near}(e),(f), \cref{prop:region}(b), with $\scl(K,j)\ge1$ by (b)).
(g) As $\scl(K,j)=2\scl(K,j+1)$, cleanliness would put $x$ into $\covS(K,j+1)$ by (f), against
(e). (h) If $j<j'$, then $x\in\region(x,\scl(K,j))\subseteq\covS(K,j')$ by (b), (c), (d), (e), against
(e) at level $j'$.
\end{proof}

\subsection{Overlaps}\label{sec:cover-overlaps}

Two regions that meet have centres at bounded distance; since a centre of a level $j\ge1$ is close
to a bad point, this forces equal or adjacent levels (\cref{lem:scale}).

\begin{lemma}\label{lem:overlap}
Let $X$ be a set, $s\in\Sym(X)^d$, $x,y,\beta\in X$ and $l,r,r'\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $\Clean(x,l)$ fails, then there is a bad point $\beta'$ with $\Near(x,\beta',l)$.
\item If $\Clean(y,l)$ and $\Near(y,\beta,l)$ hold, then $\beta$ is not bad.
\item If $\region(y,r')\cap\region(x,r)\ne\emptyset$, then $\Near(x,y,\cone r+\cone r')$.
\item If $\Clean(x,\caB r)$, $r\ge1$, $r'\le2r$ and $\region(y,r')\cap\region(x,r)\ne\emptyset$,
  then there is $c\in\Z^d$ with $y=\chart x(c)$ and $\lone c\le3\cone r$.
\end{enumerate}
Parts (a) and (b) hold for every $d\in\N$.
\end{lemma}
\begin{proof}
Parts (a) and (b) restate \cref{def:bad}(b),(c). (c) A common point lies in
$\ball(x,\cone r)\cap\ball(y,\cone r')$ by \cref{prop:region}(a), and $\Near$ is symmetric and
transitive (\cref{lem:near}(e),(d)). (d) By (c), $r'\le2r$ and \cref{lem:near}(c), $\Near(x,y,3\cone r)$, where
$3\cone r\ge1$ as $\cone=d\czero\ge1$. Since $3\cone r\le\caB r$ (as $10\cone\le\caB$), $x$ is
clean at radius $3\cone r-1$ (\cref{lem:words}(i)), and \cref{lem:near}(g) gives the vector $c$.
\end{proof}

\begin{lemma}\label{lem:scale}
Let $X$ be a finite set, $s\in\Sym(X)^d$ and $K,j,j'\in\N$ with $j\le K$ and $j'\le j$. If
$x\in\cent(K,j)$, $y\in\cent(K,j')$ and
$\region(y,\scl(K,j'))\cap\region(x,\scl(K,j))\ne\emptyset$, then $j'=j$ or $j'+1=j$.
\end{lemma}
\begin{proof}
The finer centre $x$ sees a bad point within distance $2\caB r$; if the coarser centre $y$ were
two or more levels up, that bad point would lie inside the clean radius of $y$. Precisely, suppose
$j'+2\le j$, and put $r=\scl(K,j)$ and $r'=\scl(K,j')$, so that $r\ge1$ and $4r\le r'$
(\cref{lem:selection}(b)). By \cref{lem:selection}(g) and \cref{lem:overlap}(a) there is a bad
$\beta$ with $\Near(x,\beta,2\caB r)$, so $\Near(y,\beta,\cone r+\cone r'+2\caB r)$ by
\cref{lem:overlap}(c) and \cref{lem:near}(e),(d). As $y$ is clean at radius $\caB r'$
(\cref{lem:selection}(e)), \cref{lem:overlap}(b) forces $\caB r'<\cone r+\cone r'+2\caB r$.
Multiplying by $4$ and using $4r\le r'$ gives $4\caB<5\cone+2\caB$, against $10\cone\le\caB$.
\end{proof}

\begin{lemma}\label{lem:packing}
Let $X$ be a set, $s\in\Sym(X)^d$, $x\in X$ and $r\in\N$ with $\Clean(x,\caB r)$ and $r\ge1$. Let
$Y\subseteq X$ be finite and let $e\colon X\to\N$ and $c\colon X\to\Z^d$ be maps such that
\begin{enumerate}[label=(\roman*)]
\item $e(y)<2$ for every $y\in Y$;
\item $y=\chart x(c(y))$ and $\lone{c(y)}\le3\cone r$ for every $y\in Y$;
\item $\Near(y,y',r)$ fails for all $y,y'\in Y$ with $y\ne y'$ and $e(y)=e(y')$.
\end{enumerate}
Then $\card Y\le\cnNb$.
\end{lemma}
\begin{proof}
We cut the box of radius $M=3\cone r$ in the chart of $x$ into cubes of side $w=\fl{r/d}+1$; two
points of $Y$ of the same type $e$ in one cube are within distance $r$, which (iii) forbids.
Precisely, with $\mathrm{idx}(v)_t=\max\{0,\fl{(v_t+M)/w}\}$, the map
$\phi(y)=(e(y),\mathrm{idx}(c(y)))$ sends $Y$ into $\{0,1\}\times\{0,1,\dots,6d\cone\}^d$, since
$0\le c(y)_t+M\le2M<(6d\cone+1)w$ by (i), (ii), \cref{lem:norms}(a) and $r<dw$. If
$\phi(y)=\phi(y')$, then $e(y)=e(y')$ and $\abs{c(y)_t-c(y')_t}\le\fl{r/d}$ for every $t$, so
$\lone{c(y')-c(y)}\le r$; as $3\cone r+r\le\caB r$, \cref{lem:words}(i) and \cref{lem:near}(h),(c) give $\Near(y,y',r)$,
and $y=y'$ by (iii). So $\phi$ is injective and $\card Y\le2(6d\cone+1)^d=\cnNb$.
\end{proof}

\subsection{Pieces}\label{sec:cover-pieces}

From now on $X$ carries a linear order $<$. The product $\N\times X$ is ordered
lexicographically: $(j',x')\prec(j,x)$ if $j'<j$, or $j'=j$ and $x'<x$. For $c=(j,x)\in\N\times X$
we write $j(c)=j$ and $x(c)=x$.

\begin{definition}\label{def:pieces}
Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$ and $K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item The set of \emph{centres} is $\centres(K)=\{(j,x)\in\N\times X : j\le K,\
  x\in\cent(K,j)\}$.
\item For $c=(j,x)\in\N\times X$, with $r=\scl(K,j)$ and $b=\levC(x,r)$, the \emph{cost} of $c$ is
  \[
  \costC(K,c)=\ccl{b}{\cnTot}{2\czero+1}\cdot\ms(\latC(x,r),b)\cdot r^{(d\tm b)\tm1}.
  \]
\item The \emph{piece} of $c\in\N\times X$ is the set of $p\in\region(x(c),\scl(K,j(c)))$ such that
  $p\notin\region(x(c'),\scl(K,j(c')))$ for every $c'\in\centres(K)$ with $c'\prec c$.
\item $\prevC(K,c)$ is the set of $c'\in\centres(K)$ with $c'\prec c$ and
  $\region(x(c'),\scl(K,j(c')))\cap\region(x(c),\scl(K,j(c)))\ne\emptyset$.
\item For $y\in X$, $\jOf_K(y)=\cho(\{j\in\N : j\le K,\ y\in\cent(K,j)\})$ if this set is
  nonempty, and $\jOf_K(y)=0$ otherwise.
\item For $x,y\in X$ and $r\in\N$, $\cfC(x,r,y)=\cho(F)$ if the set
  $F=\{c\in\Z^d : y=\chart x(c),\ \lone c\le3\cone r\}$ is nonempty, and $\cfC(x,r,y)=0$
  otherwise. This definition is made for every $d\in\N$, every set $X$ and every
  $s\in\Sym(X)^d$.
\end{enumerate}
\end{definition}

We write $\piece(K,c)$ for the piece of $c$.

Each piece is closed by \cref{thm:centre}, applied to the earlier centres whose regions meet the
region of $c$.

\begin{proposition}\label{prop:piece}
Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$ and $K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $j\le K$ and $y\in\cent(K,j)$, then $\jOf_K(y)=j$.
\item Let $d\in\N$, $X$ any set, $s\in\Sym(X)^d$, $x,y\in X$ and $r\in\N$. If there is
  $c\in\Z^d$ with $y=\chart x(c)$ and $\lone c\le3\cone r$, then $y=\chart x(\cfC(x,r,y))$ and
  $\lone{\cfC(x,r,y)}\le3\cone r$.
\item For every $c\in\centres(K)$, the piece $\piece(K,c)$ is closable for $s$ at cost
  $\costC(K,c)$, that is, $\Closable(s,\piece(K,c),\costC(K,c))$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The set defining $\jOf_K(y)$ is $\{j\}$ by \cref{lem:selection}(h). (b) $\cho(F)\in F$.

(c) Write $c=(j,x)$ and $r=\scl(K,j)$, so that $\Clean(x,\caB r)$ and $r\ge1$
(\cref{lem:selection}(e),(b)), and let $P=\{x(c') : c'\in\prevC(K,c)\}$. We apply
\cref{thm:centre} to $x$, $r$, $P$, $\varrho(y)=\scl(K,\jOf_K(y))$ and $\gamma(y)=\cfC(x,r,y)$.
Let $y\in P$, say $y=x(c')$ with $c'\in\prevC(K,c)$. Then $j(c')\le j$ as $c'\prec c$, $\jOf_K(y)=j(c')$ by (a), and
$j(c')=j$ or $j(c')+1=j$ by \cref{lem:scale}, so $r\le\varrho(y)\le2r$ (\cref{lem:selection}(b));
$y$ is clean at radius $\caB\varrho(y)$ by \cref{lem:selection}(e); and \cref{lem:overlap}(d)
together with (b) gives $y=\chart x(\gamma(y))$ and $\lone{\gamma(y)}\le3\cone r$. Further
$\card P\le\cnNb$ by \cref{lem:packing} with $e(y)=j\tm\jOf_K(y)<2$ and the map $\gamma$: two
distinct $y,y'\in P$ with $e(y)=e(y')$ are centres of one level $j''$, and as $r\le\scl(K,j'')$,
$\Near(y,y',r)$ would contradict $\Sep(\cent(K,j''),\scl(K,j''))$ (\cref{lem:near}(c),
\cref{lem:selection}(e)). So \cref{thm:centre} closes the set of points of $\region(x,r)$ outside
the regions $\region(y,\varrho(y))$, $y\in P$, at cost $\costC(K,c)$; this set is $\piece(K,c)$,
because an earlier centre $c'$ whose region meets $\region(x,r)$ lies in $\prevC(K,c)$ and has the
region $\region(x(c'),\varrho(x(c')))$ by (a).
\end{proof}

\subsection{Assembly and counting}\label{sec:cover-counting}

\begin{definition}\label{def:uncovered}
Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$ and $K\in\N$. The set of
\emph{uncovered} points is $\uncov(K)=\{p\in X : p\notin\covS(K,K+1)\}$.
\end{definition}

\begin{lemma}\label{lem:assembly}
Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$ and $K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $c,c'\in\centres(K)$ and $c\ne c'$, then $\piece(K,c)\cap\piece(K,c')=\emptyset$.
\item $\bigcup_{c\in\centres(K)}\piece(K,c)=\covS(K,K+1)$.
\item $\Closable\bigl(s,X,\sum_{c\in\centres(K)}\costC(K,c)+d\,\card{\uncov(K)}\bigr)$.
\item For every map $f\colon\N\times X\to\N$,
  $\sum_{c\in\centres(K)}f(c)=\sum_{j=0}^{K}\sum_{x\in\cent(K,j)}f(j,x)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $c\prec c'$, then $\piece(K,c')$ avoids the region of $c$, which contains $\piece(K,c)$.
(b) Every piece lies in the region of a centre, hence in $\covS(K,K+1)$; conversely a point of
$\covS(K,K+1)$ lies in the region of some centre (both by \cref{lem:selection}(d)), and then in the
piece of the $\prec$-least such centre. (c) By (a), \cref{prop:piece}(c) and
\cref{lem:cost-calculus}(d), the union of the pieces is closable at the sum of their costs; by
\cref{lem:cost-calculus}(e), $\uncov(K)$ is closable at cost $d\card{\uncov(K)}$; by (b) the two
sets partition $X$, and \cref{lem:cost-calculus}(b) applies. (d) $\centres(K)$ is the disjoint
union of the sets $\{j\}\times\cent(K,j)$, $j\le K$.
\end{proof}

\begin{lemma}\label{lem:cost-volume}
\begin{enumerate}[label=(\alph*)]
\item For all $d,N,\lambda\in\N$ with $d\ge1$, $\ccl{d}{N}{\lambda}=0$.
\item Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$, $K,j\in\N$ and $x\in\cent(K,j)$.
  Then
  \[
  \scl(K,j)\cdot\costC(K,(j,x))\le\csum\,\cvol\,\card{\ball(x,\fl{\scl(K,j)/3})}.
  \]
\item Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$ and $K,j\in\N$. Then
  \[
  \scl(K,j)\sum_{x\in\cent(K,j)}\costC(K,(j,x))\le\csum\,\cvol\,
  \Bigl\lvert\bigcup_{x\in\cent(K,j)}\ball(x,\fl{\scl(K,j)/3})\Bigr\rvert.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The recursion of \cref{def:constants} for $\ccl dN\lambda$ has the factor $d\tm d=0$.
(b) Put $r=\scl(K,j)$ and $b=\levC(x,r)$; then $\Clean(x,\caB r)$, $r\ge1$ and $b\le d$
(\cref{lem:selection}(e),(b), \cref{lem:chain}(d)). If $b=d$, the cost is $0$ by (a). If $b<d$,
then $r\cdot r^{(d\tm b)\tm1}=r^{d\tm b}$, the factor $\ccl b{\cnTot}{2\czero+1}$ is a summand of
$\csum$, and \cref{prop:volume} bounds $\ms(\latC(x,r),b)\,r^{d\tm b}$ by
$\cvol\card{\ball(x,\fl{r/3})}$.

(c) By (b) it suffices that the balls are pairwise disjoint: a common point of the balls of
$x\ne x'$ would give $\Near(x,x',2\fl{r/3})$ with $r=\scl(K,j)$ (\cref{lem:near}(f),(e),(d)),
against $\Sep(\cent(K,j),r)$ (\cref{lem:selection}(e), \cref{lem:near}(c)).
\end{proof}

On the levels $j\ge1$ these balls lie near bad points, and so do the uncovered points.

\begin{lemma}\label{lem:charge}
Let $X$ be a finite linearly ordered set, $s\in\Sym(X)^d$ and $K\in\N$.
\begin{enumerate}[label=(\alph*)]
\item If $i\in\N$, $i+1\le K$ and $r=\scl(K,i+1)$, then
  \[
  \Bigl\lvert\bigcup_{x\in\cent(K,i+1)}\ball(x,\fl{r/3})\Bigr\rvert\le
  B\cdot\bigl((4\caB+3)^d\,r^d\bigr).
  \]
\item $\card{\uncov(K)}\le B\cdot(2\caB+1)^d$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $p\in\ball(x,\fl{r/3})$ with $x\in\cent(K,i+1)$. As $x$ is not clean at radius
$2\caB r$ (\cref{lem:selection}(g)), there is a bad $\beta$ with $\Near(x,\beta,2\caB r)$
(\cref{lem:overlap}(a)), so $p\in\ball(\beta,(2\caB+1)r)$ by \cref{lem:near}. By
\cref{prop:balls} the union has at most $B\,(2(2\caB+1)r+1)^d\le B\,(4\caB+3)^dr^d$ points, since
$r\ge1$.

(b) A point $p\notin\covS(K,K+1)$ is not clean at radius $\caB=\caB\scl(K,K)$ by
\cref{lem:selection}(f), so it lies in $\ball(\beta,\caB)$ for a bad $\beta$
(\cref{lem:overlap}(a), \cref{lem:near}(e),(f)), and \cref{prop:balls} with $l=\caB$ applies.
\end{proof}

\begin{lemma}\label{lem:total}
\begin{enumerate}[label=(\alph*)]
\item If $d\ge2$, then $\sum_{m<K}2^{m(d-1)}\le2^{K(d-1)}$ for every $K\in\N$.
\item If $d\ge2$, then $\sum_{j=1}^{K}\scl(K,j)^{d-1}\le2^{K(d-1)}$ for every $K\in\N$.
\item Let $d\ge2$, $X$ a finite linearly ordered set with $n=\card X$, $s\in\Sym(X)^d$ and
  $K\in\N$ with $2^{Kd}B\le n$. Then
  \[
  2^K\Bigl(\sum_{c\in\centres(K)}\costC(K,c)+d\,\card{\uncov(K)}\Bigr)\le\cC\,n.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Induction on $K$, using $2\cdot2^{K(d-1)}\le2^{(K+1)(d-1)}$, which holds as $d\ge2$. (b) The
terms are $\scl(K,j)^{d-1}=2^{(K-j)(d-1)}$ for $1\le j\le K$; reindexing with $m=K-j$ gives the sum
of (a).

(c) Put $C=\csum\cvol$. By \cref{lem:cost-volume}(c), $2^K$ times the cost of level $0$ is at
most $C\,n$. At a level $1\le j\le K$, \cref{lem:cost-volume}(c) and \cref{lem:charge}(a), divided
by $\scl(K,j)\ge1$, bound the cost by $C\,B\,(4\caB+3)^d\,\scl(K,j)^{d-1}$. Summing with
\cref{lem:assembly}(d) and (b), and using $2^{Kd}B\le n$,
\[
2^K\sum_{c\in\centres(K)}\costC(K,c)\le C\,n+C\,(4\caB+3)^d\,2^{Kd}B\le C\,n\,\bigl(1+(4\caB+3)^d\bigr),
\]
and \cref{lem:charge}(b) gives $2^Kd\,\card{\uncov(K)}\le2^{Kd}d\,B\,(2\caB+1)^d\le
d\,(2\caB+1)^d\,n$. The sum of the two bounds is $\cC\,n$.
\end{proof}

\subsection{Proof of the upper bound}\label{sec:cover-proof}

\begin{theorem}\label{thm:upper-ordered}
Let $d\ge2$, let $X$ be a finite linearly ordered set with $n=\card X$, and let
$s\in\Sym(X)^d$. Then there is a pairwise commuting $u\in\Sym(X)^d$ with
\[
\chg(s,u)^d\le\cD\,n^{d-1}\,\dfct(s).
\]
\end{theorem}
\begin{proof}
If $\dfct(s)=0$, then $s$ is pairwise commuting (\cref{lem:bad}); take $u=s$, with $\chg(s,s)=0$ (\cref{lem:counts}(b)). Otherwise the point
of a triple counted by $\dfct(s)$ is bad (\cref{def:bad}(a)), so $1\le B\le n$. Let $K$ be the largest
$k\in\{0,1,\dots,n\}$ with $2^{kd}B\le n$; then $n<2^{(K+1)d}B$, by maximality if $K+1\le n$ and
because $2^{K+1}>n$ otherwise. By \cref{lem:assembly}(c) and \cref{lem:perm-closure} there is a
pairwise commuting $u\in\Sym(X)^d$ agreeing with a closure $t$ of $X$ whose cost is bounded in
\cref{lem:total}(c), so that $E=\chg(s,u)=\cost(s,t,X)$ (\cref{lem:counts}(b)) satisfies
$2^KE\le\cC n$. Hence $(2^K)^dE^d\le\cC^dn^{d-1}n\le(2^K)^d(2\cC)^dn^{d-1}B$, and with
$B\le4\dfct(s)$ (\cref{lem:bad}), $E^d\le4(2\cC)^dn^{d-1}\dfct(s)=\cD\,n^{d-1}\dfct(s)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}(a)]
Apply \cref{thm:upper-ordered} to $X=\nset n$ with its natural order, which gives $C=\cD$.
\end{proof}

\section{The lower bound}\label{sec:lower}

This section proves \cref{thm:main}(b). On the nonzero points of $(\Zm k)^d$, the $i$-th
permutation of the example adds the $i$-th unit vector, except that it skips the origin; these
permutations commute except at three points for each pair of indices (\cref{lem:example}). A
pairwise commuting tuple $t$ close to them agrees with them along most coordinate lines. Moving one
coordinate at a time along such lines shows that some orbit of the $\Z^d$-action defined by $t$
has more than $k^d/2$ points if $t$ differs from the example at few points
(\cref{lem:staircase,lem:lower-arith}), while the same lines show that every $t_i^k$
acts trivially on this orbit, so that its size divides $k^d$ and is at most $k^d/2$
(\cref{thm:lower-bound}); so $t$ must differ from the example at many points.

\subsection{The example}\label{sec:lower-example}

\begin{definition}\label{def:shift}
Let $d,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $P=P(d,k)=\{x\in(\Zm k)^d : x\ne0\}$ is the set of nonzero points of $(\Zm k)^d$. The unit
  vectors $e_i\in(\Zm k)^d$ and the maps $\skp_i$, $i\in\nset d$, are those of \cref{def:counts}.
\item For $i\in\nset d$ and $y\in(\Zm k)^d$, $\mathrm{sb}_i(y)=-e_i$ if $y=e_i$, and
  $\mathrm{sb}_i(y)=y-e_i$ otherwise.
\item Let $k\ge2$. For $i\in\nset d$, $\sigma_i\in\Sym(P)$ is the permutation of $P$ given by
  $\sigma_i(x)=\skp_i(x)$, with inverse $\sigma_i^{-1}(y)=\mathrm{sb}_i(y)$; by
  \cref{lem:example}(a),(b) these maps send $P$ into $P$ and are inverse to each other. We write
  $\sigma=(\sigma_0,\dots,\sigma_{d-1})\in\Sym(P)^d$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:example}
Let $d,k\in\N$ and $i,j\in\nset d$.
\begin{enumerate}[label=(\alph*)]
\item If $u,v\in(\Zm k)^d$ and $u_l\ne v_l$ for some $l\in\nset d$, then $u\ne v$. For
  $x\in(\Zm k)^d$: if $x+e_i\ne0$, then $\skp_i(x)=x+e_i$, and if $x+e_i=0$, then $\skp_i(x)=e_i$.
  For $x\ne0$, $\mathrm{sb}_i(\skp_i(x))=x$, and for $y\ne0$, $\skp_i(\mathrm{sb}_i(y))=y$.
\item Let $k\ge2$. Then $e_i\ne0$; $\skp_i(x)\ne0$ for every $x\in(\Zm k)^d$; $\mathrm{sb}_i(y)\ne0$
  for every $y\ne0$; and $\sigma_i(x)=\skp_i(x)$ for every $x\in P$.
\item Let $k\ge2$ and $i\ne j$. For every $x\in(\Zm k)^d$,
  \[
  \skp_i(\skp_j(x))\ne\skp_j(\skp_i(x))\iff x\in\{-e_i,\ -e_j,\ -e_i-e_j\}.
  \]
\item Let $k\ge2$. If $i\ne j$, then
  $\card{\{x\in P : \sigma_i(\sigma_j(x))\ne\sigma_j(\sigma_i(x))\}}=3$. Moreover
  $\dfct(\sigma)=3\binom d2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) and (b) follow from the definitions by distinguishing the cases $x+e_i=0$ and $y=e_i$,
using that $\pm1\ne0$ in $\Zm k$ for $k\ge2$ and that vectors differing in one coordinate are distinct.

(c) If $x\notin\{-e_i,-e_j,-e_i-e_j\}$, then $x+e_i$, $x+e_j$ and $x+e_i+e_j$ are nonzero, and both
sides equal $x+e_i+e_j$ by (a). At the three points (a) gives, as the vectors $\pm e_i\pm e_j$ that occur are nonzero,
\[
\begin{array}{c|ccc}
x & -e_i & -e_j & -e_i-e_j\\\hline
\skp_i(\skp_j(x)) & e_j & e_i+e_j & e_i\\
\skp_j(\skp_i(x)) & e_i+e_j & e_i & e_j
\end{array}
\]
and the two values differ in the coordinate $i$, $j$ and $i$, respectively.

(d) The three points are nonzero and pairwise distinct (coordinates $i$ and $j$), so (b), (c) and
\cref{lem:counts}(a),(c) give the claims.
\end{proof}

\subsection{Orbits of a commuting tuple}\label{sec:lower-orbits}

\begin{definition}\label{def:orbits}
Let $X$ be a set, $d\in\N$ and $t\in\Sym(X)^d$ pairwise commuting.
\begin{enumerate}[label=(\alph*)]
\item $\zact\colon\Z^d\to\Sym(X)$ is the map $\zact(m)=t_0^{m_0}t_1^{m_1}\cdots t_{d-1}^{m_{d-1}}$.
  Since the $t_i$ commute pairwise, $\zact$ is a group homomorphism.
\item If $X$ is finite, the \emph{orbit} of $x\in X$ is the finite set
  $\orb x=\{\zact(m)(x) : m\in\Z^d\}$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:orbits}
Let $X$ be a set, $d\in\N$ and $t\in\Sym(X)^d$ pairwise commuting.
\begin{enumerate}[label=(\alph*)]
\item $\zact(m e_i)=t_i^m$ for $i\in\nset d$ and $m\in\Z$, where here $e_i\in\Z^d$ is the unit
  vector of \cref{def:vectors}.
\item $\zact(a)\zact(b)=\zact(b)\zact(a)$ for all $a,b\in\Z^d$.
\item $t_i^n(\zact(a)(x))=\zact(a)(t_i^n(x))$ for all $i\in\nset d$, $n\in\N$, $a\in\Z^d$ and
  $x\in X$.
\end{enumerate}
Let moreover $X$ be finite, and $x,y\in X$.
\begin{enumerate}[label=(\alph*),resume]
\item $y\in\orb x$ if and only if $\zact(m)(x)=y$ for some $m\in\Z^d$; $x\in\orb x$; if
  $y\in\orb x$, then $\orb y=\orb x$, $\zact(m)(y)\in\orb x$ for every $m\in\Z^d$, and
  $t_i^n(y)\in\orb x$ for all $i\in\nset d$ and $n\in\N$.
\item If $k\in\N$, $k\ne0$, and $t_i^k(x)=x$ for every $i\in\nset d$, then $\card{\orb x}$ divides
  $k^d$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) to (d) follow from the fact that $\zact$ is a homomorphism from the abelian group
$\Z^d$. (e) The orbit $\orb x$ is in bijection with the cosets of the stabiliser
$G_x=\{m\in\Z^d:\zact(m)(x)=x\}$, so $\card{\orb x}=[\Z^d:G_x]$. If $m\in k\Z^d$, then
$\zact(m)=\prod_i(t_i^k)^{m_i/k}$ by (a), which fixes $x$; so $k\Z^d\le G_x$, and
$[\Z^d:G_x]$ divides $[\Z^d:k\Z^d]=k^d$.
\end{proof}

\subsection{Clean lines and staircases}\label{sec:lower-lines}

For $z\in(\Zm k)^d$, $i\in\nset d$ and $c\in\Zm k$ we write $z[i\mapsto c]$ for the vector that
agrees with $z$ except at the coordinate $i$, where it equals $c$. The \emph{$i$-line} through $z$
is $\{z[i\mapsto c] : c\in\Zm k\}$.

\begin{definition}\label{def:clean-line}
Let $d,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For $x,y\in(\Zm k)^d$ and $m\in\N$, the \emph{staircase} $\stair(x,y,m)\in(\Zm k)^d$ has
  coordinates $\stair(x,y,m)_j=y_j$ for $j<m$ and $\stair(x,y,m)_j=x_j$ for $j\ge m$.
\item Let $k\ge2$, $t\in\Sym(P)^d$ and $i\in\nset d$. For $z\in(\Zm k)^d$, $\CleanLine_i(z)$ holds if
  for every $c\in\Zm k$ the point $z[i\mapsto c]$ is nonzero and
  $\sigma_i(z[i\mapsto c])=t_i(z[i\mapsto c])$. We write
  $D_i=D_i(t)=\card{\{x\in P : \sigma_i(x)\ne t_i(x)\}}$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:clean-lines}
Let $d,k\in\N$, $i\in\nset d$, $z\in(\Zm k)^d$ and $c\in\Zm k$.
\begin{enumerate}[label=(\alph*)]
\item $z[i\mapsto c]+e_i=z[i\mapsto c+1]$.
\end{enumerate}
Let moreover $k\ge2$ and $t\in\Sym(P)^d$.
\begin{enumerate}[label=(\alph*),resume]
\item $\CleanLine_i(z[i\mapsto c])$ holds if and only if $\CleanLine_i(z)$ holds.
\item If $\CleanLine_i(z)$ holds and $w\in P$ equals $z[i\mapsto c]$, then $t_i(w)=z[i\mapsto c+1]$,
  and $t_i^n(w)=z[i\mapsto c+n]$ for every $n\in\N$. If $x\in P$ and $\CleanLine_i(x)$ holds, then
  $t_i^k(x)=x$.
\item $\card{\{b\in(\Zm k)^d : \CleanLine_i(b)\text{ fails and }b_i=0\}}\le D_i+1$.
\item $\card{\{x\in P : \CleanLine_i(x)\text{ fails}\}}\le k\,(D_i+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (a) and (b) are immediate, the $i$-lines through $z$ and through $z[i\mapsto c]$ being the
same. (c) On a clean $i$-line, $t_i=\sigma_i=\skp_i$, and $\skp_i$ adds $e_i$ because the line
avoids $0$; so $t_i(w)=z[i\mapsto c+1]$ by (a) and \cref{lem:example}(a), and induction on $n$
gives $t_i^n(w)=z[i\mapsto c+n]$. With $z=x$, $c=x_i$ and $n=k$ this gives $t_i^k(x)=x$.

(d) If the line through $b$ is not clean, it contains $0$, in which case $b=0$ as $b_i=0$, or a
point $x\in P$ with $\sigma_i(x)\ne t_i(x)$, in which case $b=x[i\mapsto0]$. (e) The map
$x\mapsto(x[i\mapsto0],x_i)$ is injective and, by (b), sends the set into the product of the set of
(d) with $\Zm k$.
\end{proof}

\begin{lemma}\label{lem:staircase}
Let $d,k\in\N$ and $x,y\in(\Zm k)^d$.
\begin{enumerate}[label=(\alph*)]
\item $\stair(x,y,0)=x$, $\stair(x,y,d)=y$, and for $i\in\nset d$: $\stair(x,y,i)_i=x_i$,
  $\stair(x,y,i+1)=\stair(x,y,i)[i\mapsto y_i]$ and $\stair(x,y,i)[i\mapsto x_i]=\stair(x,y,i)$.
\end{enumerate}
Let moreover $k\ge2$ and $t\in\Sym(P)^d$.
\begin{enumerate}[label=(\alph*),resume]
\item If $t$ is pairwise commuting, $x,y\in P$ and $\CleanLine_i(\stair(x,y,i))$ holds for every
  $i\in\nset d$, then $y\in\orb x$.
\item For every $i\in\nset d$,
  $\card{\{(x,y)\in P\times P : \CleanLine_i(\stair(x,y,i))\text{ fails}\}}\le k^{d+1}(D_i+1)$.
\item If $t$ is pairwise commuting, then
  \[
  \card P\cdot\card P\le\sum_{x\in P}\card{\orb x}
  +\sum_{i\in\nset d}\card{\{(x,y)\in P\times P : \CleanLine_i(\stair(x,y,i))\text{ fails}\}}.
  \]
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is immediate. (b) The staircase moves from $x$ to $y$ one coordinate at a time, and the move in the coordinate
$i$ runs along the clean $i$-line through $\stair(x,y,i)$. By induction on $m\le d$,
$\stair(x,y,m)$ is a point of $P$ in $\orb x$: for $m=0$ it is $x$, and if $w=\stair(x,y,i)$ is
one, then with $n\in\{0,\dots,k-1\}$ representing $y_i-x_i$, (a) and \cref{lem:clean-lines}(c) give
$t_i^n(w)=w[i\mapsto x_i+n]=\stair(x,y,i+1)$, a point of $P$ in $\orb x$ by \cref{lem:orbits}(d).
For $m=d$ this is $y\in\orb x$.

(c) The map $(x,y)\mapsto\bigl(\stair(x,y,i)[i\mapsto0],\,u,\,y_i\bigr)$, where $u_j=x_j$ for
$j\le i$ and $u_j=y_j$ for $j>i$, is injective: $u$ and $y_i$ give $x_j$ for $j\le i$ and $y_j$
for $j\ge i$, and the first component gives $y_j$ for $j<i$ and $x_j$ for $j>i$. By \cref{lem:clean-lines}(b) it maps
the set into the product of the set of \cref{lem:clean-lines}(d) with $(\Zm k)^d\times\Zm k$, of
cardinality at most $(D_i+1)k^{d+1}$.

(d) By (b), for fixed $x\in P$ every $y\in P$ lies in $\orb x$ or has some $i$ with
$\CleanLine_i(\stair(x,y,i))$ failing. Summing over $x$ with \cref{lem:counts}(d) gives the claim.
\end{proof}

\subsection{The lower bound}\label{sec:lower-bound}

\begin{lemma}\label{lem:lower-arith}
\begin{enumerate}[label=(\alph*)]
\item If $a,b\in\N$, $a$ divides $b$ and $a<b$, then $2a\le b$.
\item Let $k,d,E,M,A,B,N\in\N$ with $k\ge2$, $E\ge1$, $A=kB$, $A\ge4$, $N+1=A$,
  $8(d+1)E<B$ and $N\cdot N\le N\cdot M+kA(E+d)$. Then $A<2M$ and $k(E+d)<M$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) $b=ac$ with $c\ge2$, since $c=0$ and $c=1$ contradict $a<b$. (b) Put $Q=k(E+d)\ge1$.
Multiplying $8(d+1)E+1\le B$ by $k$ and using $E\ge1$ gives $6Q+1\le A$, so $6Q\le N$ and
$6kA(E+d)\le NA$. Six times the last hypothesis then gives $6N^2\le N(6M+A)$, and dividing by
$N=A-1\ge3$ gives $6M\ge5A-6$. Finally $5A-6>3A$ as $A\ge4$, and $5A-6\ge30Q-1>6Q$, so that $A<2M$ and $Q<M$.
\end{proof}

\begin{theorem}\label{thm:lower-bound}
Let $d\ge2$ and $k\ge2$, and let $t\in\Sym(P)^d$ be pairwise commuting, where $P=P(d,k)$. Then
\[
k^{d-1}\le8(d+1)\,\chg(\sigma,t).
\]
\end{theorem}
\begin{proof}
Let $E=\chg(\sigma,t)=\sum_iD_i$ (\cref{lem:counts}(b)). Then $E\ge1$, since otherwise
$t=\sigma$ would commute, while $\sigma_0$ and $\sigma_1$ do not commute at $-e_0$
(\cref{lem:example}(b),(c)).

Suppose that $8(d+1)E<k^{d-1}$. Let $x_0\in P$ (nonempty, as $e_0\in P$) have an orbit of maximal size $M$, so that
$\sum_{x\in P}\card{\orb x}\le\card P\cdot M$. By \cref{lem:staircase}(d),(c) and
$\sum_i(D_i+1)=E+d$, $\card P\cdot\card P\le\card P\cdot M+k\cdot k^d\,(E+d)$, and
\cref{lem:lower-arith}(b), with $A=k^d=\card P+1\ge k^2\ge4$, $B=k^{d-1}$ and $N=\card P$, gives
\[
k^d<2M\qquad\text{and}\qquad k(E+d)<M.
\]
The second inequality makes the orbit of $x_0$ too large to lie on unclean lines: for each $i$,
at most $k(D_i+1)\le k(E+d)<M$ points of $P$ lie on unclean $i$-lines
(\cref{lem:clean-lines}(e)), so some $w_i\in\orb{x_0}$ satisfies $\CleanLine_i(w_i)$. Writing $x_0=\zact(m)(w_i)$
(\cref{lem:orbits}(d)), \cref{lem:orbits}(c) and \cref{lem:clean-lines}(c) give
\[
t_i^k(x_0)=\zact(m)(t_i^k(w_i))=\zact(m)(w_i)=x_0.
\]
So $M$ divides $k^d$ by \cref{lem:orbits}(e), and as $M\le\card P<k^d$,
\cref{lem:lower-arith}(a) gives $2M\le k^d$, contradicting $k^d<2M$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}(b)]
Take $s=\sigma$ of \cref{def:shift} and apply \cref{lem:example}(b),(d) and
\cref{thm:lower-bound}. With the proof of \cref{thm:main}(a) in \cref{sec:cover-proof}, this
completes the proof of \cref{thm:main}.
\end{proof}

\section{Finitely generated abelian groups}\label{sec:abelian}


This section proves \cref{thm:abelian}. A tuple $s\in\Sym(X)^{m+l}$, $m,l\in\N$, is indexed by
$\nset{m+l}$; we call the indices $i\in\nset m$ the free indices and the indices $m+\nu$,
$\nu\in\nset l$, the power indices. For $q\in\N^l$ the numbers $\tor_q(s)$, $\frel q(s)$ and
the condition $\Rel_q$ are those of \cref{def:relators}; a power index $m+\nu$ with $q_\nu=0$ imposes no
power relation, as $s_{m+\nu}^0=1$. Several statements concern a tuple
$s\in\Sym(X)^d$ with an arbitrary $d\in\N$ together with an \emph{order vector} $o\in\N^d$, which
prescribes the relations $s_k^{o_k}=1$; an entry $o_k=0$ prescribes no relation, as $s_k^0=1$. Words,
charts, bad points, $\Clean$, $\Near$ and $\ball$ are those of \cref{def:words,def:bad} for the tuple
$s$ at hand; for another tuple $u$ we write $\chart y^u$, $\Clean_u$ and $\Near_u$ for the charts and
the predicates of $u$, and $\Bad(u)$ for its set of bad points.

\subsection{Relators and defective points}\label{sec:abelian-relators}

\begin{definition}\label{def:order-vector}
Let $m,l\in\N$ and $q\in\N^l$. The \emph{order vector} of $m$ and $q$ is $\ordv mq\in\N^{m+l}$, given by
$\ordv mq_i=0$ for $i\in\nset m$ and $\ordv mq_{m+\nu}=q_\nu$ for $\nu\in\nset l$.
\end{definition}

\begin{definition}\label{def:defective}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$ and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item The set of \emph{torsion-defective} points is
  $\TorS_o(s)=\{p\in X : s_k^{o_k}(p)\ne p\text{ for some }k\in\nset d\}$.
\item The set of \emph{defective} points is $\Bad_o(s)=\Bad(s)\cup\TorS_o(s)$.
\item The \emph{torsion sum} is the natural number
  $\tsm_o(s)=\sum_{k\in\nset d}\card{\{p\in X : s_k^{o_k}(p)\ne p\}}$.
\end{enumerate}
\end{definition}

The torsion sum counts pairs $(k,p)$, and for the order vector of $m$ and $q$ it equals the torsion
count of \cref{def:relators} (\cref{lem:relators}(h)).

\begin{lemma}\label{lem:relators}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$ and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item $\Bad(s)\subseteq\Bad_o(s)$ and $\TorS_o(s)\subseteq\Bad_o(s)$.
\item $\card{\TorS_o(s)}\le\tsm_o(s)$.
\item $\card{\Bad_o(s)}\le4\dfct(s)+\tsm_o(s)$.
\item If $\Bad_o(s)=\emptyset$, then $\dfct(s)=0$ and $\tsm_o(s)=0$.
\item If $\tsm_o(s)=0$, then $s_k^{o_k}=1$ for every $k\in\nset d$.
\item $\chg(s,s)=0$.
\end{enumerate}
Let further $m,l\in\N$ and $q\in\N^l$.
\begin{enumerate}[label=(\alph*),resume]
\item $\sum_{k\in\nset{m+l}}\ordv mq_k=\sum_{\nu\in\nset l}q_\nu$.
\end{enumerate}
Let finally $s\in\Sym(X)^{m+l}$.
\begin{enumerate}[label=(\alph*),resume]
\item $\tor_q(s)=\tsm_{\ordv mq}(s)$.
\item $\frel q(s)\le\bigl((m+l)^2+l\bigr)\card X$.
\item $\card{\Bad_{\ordv mq}(s)}\le4\frel q(s)$.
\item If $\Bad_{\ordv mq}(s)=\emptyset$, then $\frel q(s)=0$.
\item If $\frel q(s)=0$, then $\Rel_q(s)$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The two sets are the parts of the union defining $\Bad_o(s)$. (b) $\TorS_o(s)$ is the union over
$k\in\nset d$ of the sets $\{p\in X : s_k^{o_k}(p)\ne p\}$, and the cardinality of a union is at most
the sum of the cardinalities. (c) By the same bound for the union $\Bad(s)\cup\TorS_o(s)$,
$\card{\Bad(s)}\le4\dfct(s)$ (\cref{lem:bad}) and (b).

(d) By \cref{lem:counts}(a), $\dfct(s)$ is the sum of the numbers
$\card{\{x\in X : s_is_j(x)\ne s_js_i(x)\}}$ over $i<j$. A point $x$ with $s_is_j(x)\ne s_js_i(x)$ and
$i<j$ is bad with the letters $(i,+)$ and $(j,+)$ (\cref{def:bad}(a)), hence lies in $\Bad_o(s)$ by (a);
as $\Bad_o(s)=\emptyset$, every summand is $0$. Every summand of $\tsm_o(s)$ counts a subset of
$\TorS_o(s)\subseteq\Bad_o(s)=\emptyset$ and is $0$ as well.

(e) The summand of index $k$ is at most the sum $\tsm_o(s)=0$, so $s_k^{o_k}$ moves no point.
(f) In \cref{lem:counts}(b) every summand counts the empty set.

(g) Split the sum over $\nset{m+l}$ into the indices $i\in\nset m$, at which $\ordv mq_i=0$, and the
indices $m+\nu$, at which $\ordv mq_{m+\nu}=q_\nu$.

(h) By \cref{lem:counts}(d), applied to the set of pairs counted by $\tor_q(s)$ and summed over
$\nu$, $\tor_q(s)=\sum_{\nu\in\nset l}\card{\{x\in X : s_{m+\nu}^{q_\nu}(x)\ne x\}}$. Split the sum
defining $\tsm_{\ordv mq}(s)$ in the same way as in (g): for $i\in\nset m$ the summand counts the
points moved by $s_i^0=1$ and is $0$, and for the index $m+\nu$ it is the summand of $\nu$ above.

(i) $\dfct(s)$ counts a subset of $X\times\nset{m+l}\times\nset{m+l}$, of $(m+l)^2\card X$ elements,
and $\tor_q(s)$ counts a subset of $\nset l\times X$, of $l\card X$ elements.

(j) By (c) and (h), $\card{\Bad_{\ordv mq}(s)}\le4\dfct(s)+\tor_q(s)\le4\bigl(\dfct(s)+\tor_q(s)\bigr)
=4\frel q(s)$.

(k) By (d) and (h), $\dfct(s)=0$ and $\tor_q(s)=\tsm_{\ordv mq}(s)=0$.

(l) As $\frel q(s)=\dfct(s)+\tor_q(s)=0$, $\dfct(s)=0$, so $s$ is pairwise commuting by \cref{lem:bad};
and $\tsm_{\ordv mq}(s)=\tor_q(s)=0$ by (h), so (e) at the index $m+\nu$ gives
$s_{m+\nu}^{q_\nu}=s_{m+\nu}^{\ordv mq_{m+\nu}}=1$ for every $\nu\in\nset l$.
\end{proof}

\subsection{Charts as ordered products}\label{sec:abelian-charts}

A chart vector can be reduced modulo the orders when the power relations hold at the points that the
chart passes. The following lemma proves this without any commutation, by writing the chart as an
ordered product of powers and testing each factor at the point that the factors to its right reach.

\begin{definition}\label{def:residue}
Let $d\in\N$ and $o\in\N^d$.
\begin{enumerate}[label=(\alph*)]
\item For $c\in\Z^d$, the \emph{residue} $\res_o(c)\in\Z^d$ is given by $\res_o(c)_j=c_j\bmod o_j$
  for $j\in\nset d$, with the convention $a\bmod0=a$ of \cref{sec:conventions}.
\item For $L\in\N$, the \emph{residue box} is the finite set
  \[
  \bx_o(L)=\{v\in\Z^d : -L\le v_k\le L\text{ if }o_k=0,\ \text{and }0\le v_k\le o_k-1\text{ if }o_k\ge1,
  \text{ for every }k\in\nset d\}.
  \]
\item For $L\in\N$, the \emph{volume} is $\vol_o(L)=\prod_{k\in\nset d}v_k$, where $v_k=2L+1$ if
  $o_k=0$ and $v_k=o_k$ if $o_k\ge1$.
\end{enumerate}
\end{definition}

For a finite sequence $\kappa=(\kappa_1,\dots,\kappa_r)$ in a set $I$ and maps $f\colon I\to\Sym(X)$
we write $\prod_\kappa f=f_{\kappa_1}f_{\kappa_2}\cdots f_{\kappa_r}$, so that $f_{\kappa_r}$ acts
first and the empty product is the identity; $\alpha\,k\,\beta$ denotes the concatenation of a
sequence $\alpha$, an element $k\in I$ and a sequence $\beta$.

\begin{lemma}\label{lem:ordered-charts}
Let $X$ be a set, $d\in\N$, $s\in\Sym(X)^d$ and $y\in X$.
\begin{enumerate}[label=(\alph*)]
\item For a finite sequence $(i_1,\dots,i_r)$ in a set $I$ and words $\omega(i)$, $i\in I$,
  $\wrd{\omega(i_1)\,\omega(i_2)\cdots\omega(i_r)}=\wrd{\omega(i_1)}\,\wrd{\omega(i_2)}\cdots
  \wrd{\omega(i_r)}$.
\item For every $w\in\Z^d$, $\chart y(w)=\bigl(s_0^{w_0}s_1^{w_1}\cdots s_{d-1}^{w_{d-1}}\bigr)(y)$.
\item For every $w\in\Z^d$ and every finite sequence $(j_1,\dots,j_r)$ in $\nset d$,
  \[
  \Near\Bigl(y,\ \bigl(s_{j_1}^{w_{j_1}}s_{j_2}^{w_{j_2}}\cdots s_{j_r}^{w_{j_r}}\bigr)(y),\
  \sum_{i=1}^r\abs{w_{j_i}}\Bigr).
  \]
\item Let $I$ be a set, $f,g\colon I\to\Sym(X)$ and $\kappa$ a finite sequence in $I$. Suppose that
  $f_k\bigl((\prod_\beta f)(y)\bigr)=g_k\bigl((\prod_\beta f)(y)\bigr)$ for all sequences
  $\alpha,\beta$ in $I$ and all $k\in I$ with $\kappa=\alpha\,k\,\beta$. Then
  $(\prod_\kappa f)(y)=(\prod_\kappa g)(y)$.
\item Let $f\in\Sym(X)$, $o\in\N$ and $z\in X$ with $f^o(z)=z$, and let $a,b\in\Z$ with $o\mid a-b$.
  Then $f^a(z)=f^b(z)$.
\item Let $o\in\N^d$ and $w,v\in\Z^d$ with $o_k\mid w_k-v_k$ for every $k\in\nset d$. Suppose that for
  every $k\in\nset d$ with $w_k\ne v_k$ and every $z\in X$ with $\Near(y,z,\lone w-\abs{w_k})$,
  $s_k^{o_k}(z)=z$. Then $\chart y(w)=\chart y(v)$.
\item Let $o\in\N^d$ with $o_k\ge1$ for every $k\in\nset d$. Then
  $\lone{\res_o(c)}+d\le\sum_{k\in\nset d}o_k$ for every $c\in\Z^d$.
\item Let $u\in\Sym(X)^d$ with $u_iu_j=u_ju_i$ for all $i,j\in\nset d$. Then $\Clean_u(y,l)$ holds for
  every $l\in\N$; $\chart{\chart y^u(a)}^u(b)=\chart y^u(a+b)$ for all $a,b\in\Z^d$; and
  $\chart y^u(e_k)=u_k(y)$ for every $k\in\nset d$.
\item Let $u\in\Sym(X)^d$ and $o\in\N^d$ with $u_k^{o_k}=1$ for every $k\in\nset d$, and let
  $c,c'\in\Z^d$ with $o_k\mid c_k-c'_k$ for every $k\in\nset d$. Then $\chart y^u(c)=\chart y^u(c')$.
\item For every $o\in\N^d$, $\res_o(0)=0$.
\end{enumerate}
\end{lemma}

In (f), $\abs{w_k}\le\lone w$ (\cref{lem:norms}(a)), so $\lone w-\abs{w_k}$ is a natural number. No commutation is assumed
in (f) and (i).

\begin{proof}
(a) By induction on $r$, with \cref{lem:words}(b) for the concatenation of $\omega(i_1)$ and the rest.

(b) The word $\canon(w)$ is the concatenation of the words $\blk(k,w_k)$ over the sequence
$(0,1,\dots,d-1)$ (\cref{def:words}(c)), so by (a) and $\wrd{\blk(k,w_k)}=s_k^{w_k}$
(\cref{lem:words}(d)), $\wrd{\canon(w)}=s_0^{w_0}s_1^{w_1}\cdots s_{d-1}^{w_{d-1}}$.

(c) The word $\blk(j_1,w_{j_1})\cdots\blk(j_r,w_{j_r})$ has length $\sum_i\abs{w_{j_i}}$ and acts by
$s_{j_1}^{w_{j_1}}\cdots s_{j_r}^{w_{j_r}}$, by \cref{lem:words}(d) and (a).

(d) By induction on $\kappa$. For the empty sequence both sides are $y$. Let $\kappa=k\,\beta$. Every
decomposition $\beta=\alpha'\,k'\,\beta'$ gives the decomposition $\kappa=(k\,\alpha')\,k'\,\beta'$, so
the hypothesis holds for $\beta$, and by induction $(\prod_\beta f)(y)=(\prod_\beta g)(y)$. The
decomposition of $\kappa$ with empty $\alpha$ gives $f_k((\prod_\beta f)(y))=g_k((\prod_\beta f)(y))$.
Hence
\[
\Bigl(\prod_\kappa f\Bigr)(y)=f_k\Bigl(\Bigl(\prod_\beta f\Bigr)(y)\Bigr)
=g_k\Bigl(\Bigl(\prod_\beta f\Bigr)(y)\Bigr)=g_k\Bigl(\Bigl(\prod_\beta g\Bigr)(y)\Bigr)
=\Bigl(\prod_\kappa g\Bigr)(y).
\]

(e) Write $a=b+oj$ with $j\in\Z$. Then $f^a(z)=f^b\bigl((f^o)^j(z)\bigr)$, and $(f^o)^j$ fixes $z$, as
$f^o$ and hence $(f^o)^{-1}$ fix $z$.

(f) By (b), $\chart y(w)=(\prod_\kappa f)(y)$ and $\chart y(v)=(\prod_\kappa g)(y)$ for the sequence
$\kappa=(0,1,\dots,d-1)$ and $f_k=s_k^{w_k}$, $g_k=s_k^{v_k}$. We verify the hypothesis of (d). Let
$\kappa=\alpha\,k\,\beta$ and $z=(\prod_\beta f)(y)$. If $w_k=v_k$, then $f_k=g_k$. Otherwise, by (c),
$\Near(y,z,\sum_{j\in\beta}\abs{w_j})$, where the sum runs over the entries of $\beta$; as every index
occurs exactly once in $\kappa$, $\sum_{j\in\beta}\abs{w_j}+\abs{w_k}\le\lone w$, so
$\Near(y,z,\lone w-\abs{w_k})$ by \cref{lem:near}(c). By hypothesis $s_k^{o_k}(z)=z$, and (e) with
$o_k\mid w_k-v_k$ gives $s_k^{w_k}(z)=s_k^{v_k}(z)$. Now (d) applies.

(g) For every $k$, $0\le c_k\bmod o_k<o_k$ as $o_k\ge1$, so $\abs{\res_o(c)_k}+1\le o_k$; summing over
$k\in\nset d$ gives the claim.

(h) Let $k<k'$ and $\epsilon,\epsilon'\in\{+,-\}$. As $u_k$ and $u_{k'}$ commute, so do $u_k^{\epsilon}$
and $u_{k'}^{\epsilon'}$, in each of the four cases of signs; hence no point of $X$ is bad for $u$
(\cref{def:bad}(a)), and $\Clean_u(y,l)$ holds for every $l$. Then \cref{prop:abelian}(d) for $u$,
with $\Clean_u(y,\lone a+\lone b)$, gives $\chart{\chart y^u(a)}^u(b)=\chart y^u(a+b)$, and
\cref{prop:abelian}(b) for $u$ with $v=0$ and the letter $(k,+)$, together with $\chart y^u(0)=y$
(\cref{lem:words}(e)), gives $u_k(y)=\chart y^u(e_k)$.

(i) Apply (f) to $u$, $c$ and $c'$: its hypothesis holds at every point $z$, since $u_k^{o_k}=1$.

(j) $0\bmod o_j=0$ for every $j$.
\end{proof}

\subsection{Balls around defective points}\label{sec:abelian-balls}

\begin{lemma}\label{lem:residue-box}
Let $d\in\N$, $o\in\N^d$ and $L\in\N$.
\begin{enumerate}[label=(\alph*)]
\item $\card{\bx_o(L)}=\vol_o(L)$.
\item If $w\in\Z^d$ and $\abs{w_k}\le L$ for every $k\in\nset d$ with $o_k=0$, then
  $\res_o(w)\in\bx_o(L)$.
\item Let $m,l\in\N$ and $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$. Then
  $\vol_{\ordv mq}(L)=(2L+1)^m\prod_{\nu\in\nset l}q_\nu$.
\item If $o_k\ge1$ for every $k\in\nset d$, then $\vol_o(L)=\prod_{k\in\nset d}o_k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\bx_o(L)$ is the product of the sets $\{-L,\dots,L\}$, of $2L+1$ elements, for the $k$ with
$o_k=0$ and $\{0,\dots,o_k-1\}$, of $o_k$ elements, for the $k$ with $o_k\ge1$. (b) If $o_k=0$, then
$\res_o(w)_k=w_k\bmod0=w_k$ and $\abs{w_k}\le L$; if $o_k\ge1$, then $0\le w_k\bmod o_k<o_k$.
(c) Split the product over $\nset{m+l}$ into the indices $i\in\nset m$, whose factors are $2L+1$, and
the indices $m+\nu$, whose factors are $q_\nu$ as $q_\nu\ne0$. (d) Every factor is $o_k$, as $o_k\ne0$.
\end{proof}

The following proposition is the counterpart of \cref{prop:balls} in which the defective points take
the place of the bad points and the residue box takes the place of the box $\bx(l)$.

\begin{proposition}\label{prop:balls-torsion}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$, $s\in\Sym(X)^d$ and $L\in\N$. Then
\[
\Bigl\lvert\,\bigcup_{\beta\in\Bad_o(s)}\ball(\beta,L)\Bigr\rvert\le\card{\Bad_o(s)}\cdot\vol_o(L).
\]
Let further $m,l\in\N$, $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$, and
$s\in\Sym(X)^{m+l}$. Then
\[
\Bigl\lvert\,\bigcup_{\beta\in\Bad(s)}\ball(\beta,L)\Bigr\rvert\le\card{\Bad_{\ordv mq}(s)}\cdot
\Bigl(\prod_{\nu\in\nset l}q_\nu\Bigr)\cdot(2L+1)^m.
\]
\end{proposition}

In the second bound the union runs over the bad points of $s$ only, while the factor counts the
defective points for the order vector of $m$ and $q$.

\begin{proof}
We show that the first union lies in the image of $\Bad_o(s)\times\bx_o(L)$ under the map
$(\beta,v)\mapsto\wrd{\canon(v)}^{-1}(\beta)$; by \cref{lem:residue-box}(a) this image has at most
$\card{\Bad_o(s)}\cdot\vol_o(L)$ elements. Let $y\in\ball(\beta_0,L)$ with $\beta_0\in\Bad_o(s)$, so that
$\Near(y,\beta_0,L)$ by \cref{lem:near}(f),(e). Let $t$ be the least natural number such that
$\Near(y,\beta,t)$ for some $\beta\in\Bad_o(s)$, and fix such a $\beta$; then $t\le L$. We find
$v\in\bx_o(L)$ with $\beta=\chart y(v)$.

If $t=0$, then $\beta$ is the image of $y$ under the empty word, so $\beta=y=\chart y(0)$
(\cref{lem:words}(e)), and $v=0$ lies in $\bx_o(L)$ by \cref{lem:residue-box}(b) for $w=0$ and
$\res_o(0)=0$ (\cref{lem:ordered-charts}(j)).

Let $t>0$. Then $\Clean(y,t-1)$: if $\wrd\omega(y)$ were bad for a word $\omega$ of length at most
$t-1$, then $\wrd\omega(y)\in\Bad_o(s)$ by \cref{lem:relators}(a) and $\Near(y,\wrd\omega(y),t-1)$,
against the minimality of $t$. As $\Near(y,\beta,(t-1)+1)$, \cref{lem:near}(g) gives $w\in\Z^d$ with
$\lone w\le t$ and $\beta=\chart y(w)$. Put $v=\res_o(w)$. Since $\abs{w_k}\le\lone w\le t\le L$ for
every $k$ (\cref{lem:norms}(a)), $v\in\bx_o(L)$ by \cref{lem:residue-box}(b). We apply
\cref{lem:ordered-charts}(f) to $w$ and $v$. For every $k$, $o_k$ divides $w_k-(w_k\bmod o_k)$. Let
$k$ satisfy $w_k\ne v_k$; then $w_k\ne0$, since $0\bmod o_k=0$, so $\abs{w_k}\ge1$, and every $z$ with
$\Near(y,z,\lone w-\abs{w_k})$ satisfies $\Near(y,z,t-1)$ by \cref{lem:near}(c). If
$s_k^{o_k}(z)\ne z$, then $z\in\TorS_o(s)\subseteq\Bad_o(s)$ (\cref{lem:relators}(a)), against the
minimality of $t$; so $s_k^{o_k}(z)=z$. Hence $\beta=\chart y(w)=\chart y(v)$.

In both cases $\beta=\chart y(v)=\wrd{\canon(v)}(y)$, so $y=\wrd{\canon(v)}^{-1}(\beta)$
(\cref{lem:words}(a)), which proves the first bound.

For the second bound, $\Bad(s)\subseteq\Bad_{\ordv mq}(s)$ (\cref{lem:relators}(a)), so the union over
$\Bad(s)$ is contained in the union over $\Bad_{\ordv mq}(s)$. The first bound for $o=\ordv mq$ and
\cref{lem:residue-box}(c) give the factor $\card{\Bad_{\ordv mq}(s)}\cdot(2L+1)^m\prod_\nu q_\nu$.
\end{proof}

\subsection{The cover under a bound on balls}\label{sec:abelian-cover}

In this subsection $d\ge1$, $X$ is a finite linearly ordered set with $n=\card X$,
$s\in\Sym(X)^d$, and $\scl$, $\cent$, $\covS$, $\centres$, $\costC$ and $\uncov$ are the objects of
\cref{sec:cover} for $s$, with the constants $\csum$, $\cvol$ and $\caB$ of \cref{def:constants} at
dimension $d$. For $m,B,Q\in\N$ we consider the condition
\begin{equation*}
\Bigl\lvert\,\bigcup_{\beta\in\Bad(s)}\ball(\beta,L)\Bigr\rvert\le B\,Q\,(2L+1)^m\qquad
\text{for every }L\in\N.\tag{BB}
\end{equation*}
Here $m$ need not equal $d$. In this subsection $B$ is an arbitrary parameter satisfying (BB); in the
application in \cref{thm:abelian-upper} it equals $\card{\Bad_{\ordv mq}(s)}$, which may exceed
$\card{\Bad(s)}$. The three statements below are the counterparts of \cref{lem:charge}, \cref{lem:total}(c)
and \cref{thm:upper-ordered}, with (BB) as hypothesis in place of \cref{prop:balls} and with the exponent
$m$ in place of $d$; their proofs follow the proofs of those statements.

\begin{definition}\label{def:rank-constants}
For $d,m,Q\in\N$, with $\csum$, $\cvol$ and $\caB$ of \cref{def:constants} at dimension $d$, let
\[
\cR dmQ=\csum\,\cvol\,\bigl(1+(4\caB+3)^m\,Q\bigr)+d\,(2\caB+1)^m\,Q.
\]
For $m,l\in\N$ and $q\in\N^l$, let $S=\sum_{\nu\in\nset l}q_\nu$, $Q=\prod_{\nu\in\nset l}q_\nu$ and
\[
\cA mlq=2^m\Bigl(\bigl(1+(m+l)S\bigr)^m\cdot4\bigl(2\cR{m+l}mQ\bigr)^m+(m+l)^m\bigl((m+l)^2+l\bigr)^{m\tm1}\Bigr).
\]
\end{definition}

\begin{lemma}\label{lem:charge-bb}
Let $d\ge1$, $X$ a finite linearly ordered set, $s\in\Sym(X)^d$ and $m,B,Q,K\in\N$, and suppose that
(BB) holds.
\begin{enumerate}[label=(\alph*)]
\item If $i\in\N$, $i+1\le K$ and $r=\scl(K,i+1)$, then
  \[
  \Bigl\lvert\,\bigcup_{x\in\cent(K,i+1)}\ball(x,\fl{r/3})\Bigr\rvert\le B\,Q\,\bigl((4\caB+3)^m\,r^m\bigr).
  \]
\item $\card{\uncov(K)}\le B\,Q\,(2\caB+1)^m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have $r\ge1$ (\cref{lem:selection}(b)). Let $x\in\cent(K,i+1)$ and $p\in\ball(x,\fl{r/3})$. As
$\Clean(x,\caB\cdot2r)$ fails (\cref{lem:selection}(g)), \cref{lem:overlap}(a) gives a bad point $\beta$
with $\Near(x,\beta,2\caB r)$. Then $\Near(\beta,x,2\caB r)$ and $\Near(x,p,\fl{r/3})$, so
$\Near(\beta,p,2\caB r+\fl{r/3})$, and as $\fl{r/3}\le r$, $\Near(\beta,p,(2\caB+1)r)$
(\cref{lem:near}(e),(f),(d),(c)). Hence the union lies in
$\bigcup_{\beta\in\Bad(s)}\ball(\beta,(2\caB+1)r)$ (\cref{lem:near}(f)), which has at most
$BQ\,(2(2\caB+1)r+1)^m$ points by (BB) with $L=(2\caB+1)r$. As $r\ge1$,
$2(2\caB+1)r+1\le(4\caB+3)r$, and $((4\caB+3)r)^m=(4\caB+3)^mr^m$.

(b) Let $p\in\uncov(K)$, that is, $p\notin\covS(K,K+1)$. Then $\Clean(p,\caB\scl(K,K))$ fails by
\cref{lem:selection}(f), and $\scl(K,K)=1$. So \cref{lem:overlap}(a) gives a bad point $\beta$ with
$\Near(p,\beta,\caB)$, and $p\in\ball(\beta,\caB)$ by \cref{lem:near}(e),(f). Now (BB) with $L=\caB$
applies.
\end{proof}

\begin{lemma}\label{lem:total-bb}
Let $d\ge1$, $X$ a finite linearly ordered set with $n=\card X$, $s\in\Sym(X)^d$ and $m,B,Q,K\in\N$
with $m\ge2$ and $2^{Km}B\le n$, and suppose that (BB) holds. Then
\[
2^K\Bigl(\sum_{c\in\centres(K)}\costC(K,c)+d\,\card{\uncov(K)}\Bigr)\le\cR dmQ\,n.
\]
\end{lemma}

\begin{proof}
Put $C=\csum\cvol$. We first bound $2^K\sum_{x\in\cent(K,j)}\costC(K,(j,x))$ for $j\le K$. For $j=0$,
$\scl(K,0)=2^K$, and \cref{lem:cost-volume}(c) bounds this number by $C$ times the size of a subset of
$X$, hence by $Cn$. For $j=i+1\le K$, \cref{lem:cost-volume}(c) and \cref{lem:charge-bb}(a) give, with
$r=\scl(K,j)$ and $m\ge1$,
\[
r\sum_{x\in\cent(K,j)}\costC(K,(j,x))\le C\,BQ\,(4\caB+3)^m\,r^m
=r\cdot C\,B\,Q\,(4\caB+3)^m\,r^{m-1},
\]
and cancelling $r\ge1$ (\cref{lem:selection}(b)) bounds the sum by $CBQ(4\caB+3)^m\scl(K,j)^{m-1}$.
By \cref{lem:assembly}(d) the sum over $\centres(K)$ is the sum of these level sums over $j\le K$, so
\[
2^K\sum_{c\in\centres(K)}\costC(K,c)\le C\,n+2^K\,C\,B\,Q\,(4\caB+3)^m\sum_{j=1}^K\scl(K,j)^{m-1}.
\]
By \cref{lem:total}(b) with $m$ in place of $d$, $\sum_{j=1}^K\scl(K,j)^{m-1}\le2^{K(m-1)}$, and
$2^K2^{K(m-1)}=2^{Km}$, so the second term is at most $CQ(4\caB+3)^m\,2^{Km}B\le CQ(4\caB+3)^m\,n$. By
\cref{lem:charge-bb}(b) and $2^K\le2^{Km}$, which holds as $m\ge1$,
\[
2^K\,d\,\card{\uncov(K)}\le2^{Km}\,d\,BQ\,(2\caB+1)^m\le d\,(2\caB+1)^m\,Q\,n.
\]
The sum of the three bounds is $Cn+CQ(4\caB+3)^mn+d(2\caB+1)^mQn=\cR dmQ\,n$.
\end{proof}

\begin{theorem}\label{thm:upper-bb}
Let $d\ge1$, $X$ a finite linearly ordered set with $n=\card X$, $s\in\Sym(X)^d$ and $m,B,Q\in\N$ with
$m\ge2$ and $1\le B\le n$, and suppose that (BB) holds. Then there is a pairwise commuting
$\sigma\in\Sym(X)^d$ with
\[
\chg(s,\sigma)^m\le\bigl(2\cR dmQ\bigr)^m\,n^{m-1}\,B.
\]
\end{theorem}

\begin{proof}
Let $K$ be the largest $k\in\{0,1,\dots,n\}$ with $2^{km}B\le n$; $k=0$ qualifies as $B\le n$. Then
$n<2^{(K+1)m}B$: if $K+1\le n$, by the maximality of $K$; otherwise $n\le K<K+1<2^{K+1}\le
2^{(K+1)m}\le2^{(K+1)m}B$, as $m\ge1$ and $B\ge1$. By \cref{lem:assembly}(c) there is a closure $t$ of
$X$ with $\cost(s,t,X)\le\sum_{c\in\centres(K)}\costC(K,c)+d\card{\uncov(K)}$, and by
\cref{lem:perm-closure} a pairwise commuting $\sigma\in\Sym(X)^d$ with $\sigma_j(z)=t_j(z)$ for all $j$
and $z$. By \cref{lem:counts}(b) and \cref{def:closure}(b), $E=\chg(s,\sigma)=\cost(s,t,X)$, the
conditions $s_j(z)\ne\sigma_j(z)$ and $t_j(z)\ne s_j(z)$ being the same. With $c=\cR dmQ$,
\cref{lem:total-bb} gives $2^KE\le cn$. Hence, using $n<2^{(K+1)m}B=2^m(2^K)^mB$,
\[
(2^K)^mE^m\le c^mn^m=c^mn^{m-1}n\le c^mn^{m-1}\,2^m(2^K)^mB=(2^K)^m\,(2c)^m\,n^{m-1}B,
\]
and cancelling $(2^K)^m>0$ gives the claim.
\end{proof}

\subsection{Imposing the power relations}\label{sec:abelian-relations}

\begin{definition}\label{def:restrict}
Let $X$ be a finite set, $W\subseteq X$ and $f\in\Sym(X)$ with $f(p)\in W$ for every $p\in W$. The
\emph{restriction} $\restr fW\in\Sym(X)$ is the permutation with $\restr fW(p)=f(p)$ for $p\in W$ and
$\restr fW(p)=p$ for $p\notin W$; it is a permutation of $X$ because $f$ maps the finite set $W$
injectively into itself, hence onto $W$.
\end{definition}

\begin{lemma}\label{lem:restrict}
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a set, $W\subseteq X$ finite and $f\in\Sym(X)$ with $f(p)\in W$ for every $p\in W$.
  Then $f^j(p)\in W$ for every $p\in W$ and every $j\in\N$.
\item Let $X$ be a set, $s,\sigma\in\Sym(X)$, $p\in X$ and $n\in\N$ with
  $s\bigl(s^c(p)\bigr)=\sigma\bigl(s^c(p)\bigr)$ for every $c<n$. Then $\sigma^c(p)=s^c(p)$ for every
  $c\le n$.
\end{enumerate}
Let now $X$ be a finite set, $W\subseteq X$ and $f\in\Sym(X)$ with $f(p)\in W$ for every $p\in W$.
\begin{enumerate}[label=(\alph*),resume]
\item $\restr fW(p)=f(p)$ for $p\in W$, and $\restr fW(p)=p$ for $p\notin W$.
\item For every $j\in\N$, $(\restr fW)^j(p)=f^j(p)$ for $p\in W$, and $(\restr fW)^j(p)=p$ for
  $p\notin W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on $j$: $f^0(p)=p\in W$, and $f^{j+1}(p)=f(f^j(p))\in W$. (b) By induction on
$c\le n$: $\sigma^0(p)=p=s^0(p)$, and for $c<n$,
$\sigma^{c+1}(p)=\sigma(\sigma^c(p))=\sigma(s^c(p))=s(s^c(p))=s^{c+1}(p)$. (c) is
\cref{def:restrict}. (d) By induction on $j$ with (c), using (a) for $p\in W$:
$(\restr fW)^{j+1}(p)=\restr fW(f^j(p))=f(f^j(p))$ as $f^j(p)\in W$, and for $p\notin W$ every
power fixes $p$.
\end{proof}

\begin{proposition}\label{prop:impose}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$ and $s,\sigma\in\Sym(X)^d$ with $\sigma$ pairwise
commuting. Then there is a pairwise commuting $t\in\Sym(X)^d$ with $t_k^{o_k}=1$ for every
$k\in\nset d$ and
\[
\chg(s,t)\le\Bigl(1+d\sum_{k\in\nset d}o_k\Bigr)\chg(s,\sigma)+d\,\tsm_o(s).
\]
\end{proposition}

\begin{proof}
Let $W=\{p\in X : \sigma_k^{o_k}(p)=p\text{ for every }k\in\nset d\}$ and $S=X\setminus W$, the set of
$p$ with $\sigma_k^{o_k}(p)\ne p$ for some $k$. The set $W$ is invariant under every $\sigma_k$: for
$p\in W$ and $j\in\nset d$, $\sigma_j^{o_j}$ commutes with $\sigma_k$, as $\sigma_j$ does, so
$\sigma_j^{o_j}(\sigma_k(p))=\sigma_k(\sigma_j^{o_j}(p))=\sigma_k(p)$. Put $t_k=\restr{\sigma_k}W$
(\cref{def:restrict}).

The tuple $t$ is pairwise commuting: for $p\in W$, as $\sigma_j(p),\sigma_i(p)\in W$,
$t_it_j(p)=\sigma_i\sigma_j(p)=\sigma_j\sigma_i(p)=t_jt_i(p)$ by \cref{lem:restrict}(c), and for
$p\notin W$ both sides are $p$. Further $t_k^{o_k}=1$: for $p\in W$,
$t_k^{o_k}(p)=\sigma_k^{o_k}(p)=p$ by \cref{lem:restrict}(d), and for $p\notin W$, $t_k^{o_k}(p)=p$ by
the same lemma.

Let $\Dev_k=\{x\in X : s_k(x)\ne\sigma_k(x)\}$, so that $\chg(s,\sigma)=\sum_k\card{\Dev_k}$ by
\cref{lem:counts}(b). If $s_k(p)\ne t_k(p)$, then $p\in\Dev_k$ if $p\in W$, as $t_k(p)=\sigma_k(p)$,
and $p\in S$ otherwise; so by \cref{lem:counts}(b)
\[
\chg(s,t)\le\sum_{k\in\nset d}\bigl(\card{\Dev_k}+\card S\bigr)=\chg(s,\sigma)+d\,\card S.
\]
Let $p\in S$, say $\sigma_k^{o_k}(p)\ne p$. If $s_k^c(p)\in\Dev_k$ for some $c<o_k$, then $p$ lies in
the image of $\Dev_k$ under $(s_k^c)^{-1}$. Otherwise $s_k(s_k^c(p))=\sigma_k(s_k^c(p))$ for every
$c<o_k$, and \cref{lem:restrict}(b) gives $s_k^{o_k}(p)=\sigma_k^{o_k}(p)\ne p$, so $p$ lies in the set
counted by the $k$-th summand of $\tsm_o(s)$. Hence
\[
\card S\le\tsm_o(s)+\sum_{k\in\nset d}o_k\card{\Dev_k}
\le\tsm_o(s)+\Bigl(\sum_{j\in\nset d}o_j\Bigr)\chg(s,\sigma),
\]
since the image of $\Dev_k$ under a permutation has $\card{\Dev_k}$ elements and $o_k\le\sum_jo_j$.
Combining the two bounds,
$\chg(s,t)\le\chg(s,\sigma)+d\,\tsm_o(s)+d\bigl(\sum_ko_k\bigr)\chg(s,\sigma)$, which is the claim.
\end{proof}

For an index $k$ with $o_k=0$ the proposition imposes no relation on $t_k$.

\subsection{Proof of the upper bound for rank at least two}\label{sec:abelian-upper}

\begin{lemma}\label{lem:pow-bounds}
Let $m,d,l,n,F,E,E_\sigma,B,T,R,S\in\N$ with $m\ge2$ such that
\begin{enumerate}[label=(\roman*)]
\item $E_\sigma^m\le(2R)^m\,n^{m-1}B$,
\item $B\le4F$,
\item $E\le(1+dS)E_\sigma+dT$,
\item $T\le F$,
\item $F\le(d^2+l)\,n$.
\end{enumerate}
Then
\[
E^m\le2^m\Bigl((1+dS)^m\cdot4(2R)^m+d^m(d^2+l)^{m-1}\Bigr)\,n^{m-1}F.
\]
\end{lemma}

\begin{proof}
By (i) and (ii), $E_\sigma^m\le4(2R)^mn^{m-1}F$, so
$((1+dS)E_\sigma)^m\le(1+dS)^m\cdot4(2R)^m\,n^{m-1}F$. By (iv) and (v),
$(dT)^m=d^mT^m\le d^mF^m=d^mF^{m-1}F\le d^m\bigl((d^2+l)n\bigr)^{m-1}F=d^m(d^2+l)^{m-1}n^{m-1}F$. For
$a,b\in\N$, $(a+b)^m\le2^{m-1}(a^m+b^m)\le2^m(a^m+b^m)$, by the convexity of $x\mapsto x^m$ on
$[0,\infty)$. With (iii),
\[
E^m\le\bigl((1+dS)E_\sigma+dT\bigr)^m\le2^m\bigl(((1+dS)E_\sigma)^m+(dT)^m\bigr),
\]
and the two bounds above give the claim.
\end{proof}

\begin{theorem}\label{thm:abelian-upper}
Let $m,l\in\N$ with $m\ge2$, $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$, $n\in\N$ and
$s\in\Sym(\nset n)^{m+l}$. Then there is $t\in\Sym(\nset n)^{m+l}$ with $\Rel_q(t)$ and
\[
\chg(s,t)^m\le\cA mlq\,n^{m-1}\,\frel q(s).
\]
\end{theorem}

\begin{proof}
Put $d=m+l$, so $d\ge1$, and $F=\frel q(s)$, $o=\ordv mq$, $Q=\prod_\nu q_\nu$, $S=\sum_\nu q_\nu$ and
$R=\cR dmQ$. If $F=0$, take $t=s$: $\Rel_q(s)$ holds and $\chg(s,s)=0$ by \cref{lem:relators}(l),(f),
and $0^m=0$ as $m\ge1$.

Let $F\ge1$, and put $B=\card{\Bad_o(s)}$. Then $B\ge1$, since otherwise $\Bad_o(s)=\emptyset$ and $F=0$
by \cref{lem:relators}(k); $B\le n$, as $\Bad_o(s)\subseteq\nset n$; and $B\le4F$ by
\cref{lem:relators}(j). By the second bound of \cref{prop:balls-torsion}, (BB) holds for $s$ with these
$m$, $B$ and $Q$. So \cref{thm:upper-bb}, for $X=\nset n$ with its natural order, gives a pairwise
commuting $\sigma\in\Sym(\nset n)^d$ with $E_\sigma=\chg(s,\sigma)$ satisfying
$E_\sigma^m\le(2R)^mn^{m-1}B$. \Cref{prop:impose} with the order vector $o$ gives a pairwise commuting
$t$ with $t_k^{o_k}=1$ for every $k$, hence $t_{m+\nu}^{q_\nu}=t_{m+\nu}^{o_{m+\nu}}=1$ for every
$\nu$ (\cref{def:order-vector}), so that $\Rel_q(t)$ holds, and with
\[
E=\chg(s,t)\le(1+dS)E_\sigma+d\,\tor_q(s)
\]
by \cref{lem:relators}(g),(h). Put $T=\tor_q(s)$; then $T\le F=\dfct(s)+\tor_q(s)$, and
$F\le(d^2+l)n$ by \cref{lem:relators}(i). \Cref{lem:pow-bounds} gives $E^m\le\cA mlq\,n^{m-1}F$,
by \cref{def:rank-constants}.
\end{proof}

\begin{proof}[Proof of \cref{thm:abelian}(a)]
Let $m,l\in\N$ with $m\ge2$ and $q\in\N^l$ with $q_\nu\ge1$ for every $\nu$, and take $C=\cA mlq$. For
every $n\in\N$ and every $s\in\Sym(\nset n)^{m+l}$, \cref{thm:abelian-upper} gives
$t\in\Sym(\nset n)^{m+l}$ with $\Rel_q(t)$ and $\chg(s,t)^m\le C\,n^{m-1}\frel q(s)$.
\end{proof}

\subsection{Finite abelian groups}\label{sec:abelian-finite}

When every entry of $o$ is positive, the residue box $\bx_o(L)$ does not depend on $L$, and the tuple
is restricted to the union of the charts, on residue boxes, of the points that are far from all
defective points.

\begin{definition}\label{def:far}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$ and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item The set of \emph{far} points is the set $\Far_o(s)$ of $p\in X$ such that
  $\Near(p,\beta,\sum_{k\in\nset d}o_k)$ fails for every $\beta\in\Bad_o(s)$.
\item The \emph{hull} is $\Hull_o(s)=\{\chart p(\res_o(c)) : p\in\Far_o(s),\ c\in\Z^d\}$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:far}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$ and $s\in\Sym(X)^d$.
\begin{enumerate}[label=(\alph*)]
\item For every $c\in\Z^d$ and every $k\in\nset d$, $\res_o(c+o_ke_k)=\res_o(c)$.
\item For every $c\in\Z^d$ and all $j,k\in\nset d$, $o_j$ divides
  $\bigl(\res_o(c)+e_k\bigr)_j-\res_o(c+e_k)_j$.
\item If $p\in\Far_o(s)$, $z\in X$ and $\Near(p,z,\sum_io_i)$, then $s_j^{o_j}(z)=z$ for every
  $j\in\nset d$.
\item If $p\in\Far_o(s)$, then $\Clean(p,\sum_io_i)$.
\item If $o_i\ge1$ for every $i\in\nset d$ and $p\in\Far_o(s)$, then
  $s_k\bigl(\chart p(\res_o(c))\bigr)=\chart p\bigl(\res_o(c+e_k)\bigr)$ for every $k\in\nset d$ and
  every $c\in\Z^d$.
\item $\chart p(\res_o(c))\in\Hull_o(s)$ for every $p\in\Far_o(s)$ and every $c\in\Z^d$; and
  $\Far_o(s)\subseteq\Hull_o(s)$.
\item If $o_i\ge1$ for every $i\in\nset d$, then $s_k(z)\in\Hull_o(s)$ for every $k\in\nset d$ and
  every $z\in\Hull_o(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The coordinates $i\ne k$ are unchanged, and $(c_k+o_k)\bmod o_k=c_k\bmod o_k$, also for $o_k=0$.
(b) $o_j$ divides $c_j-(c_j\bmod o_j)$ and $(c+e_k)_j-((c+e_k)_j\bmod o_j)$, hence their
difference, which is $\res_o(c+e_k)_j-(\res_o(c)+e_k)_j$, and so the negative of this difference.

(c) Otherwise $z\in\TorS_o(s)\subseteq\Bad_o(s)$ (\cref{lem:relators}(a)) and $\Near(p,z,\sum_io_i)$,
against $p\in\Far_o(s)$. (d) If $\wrd\omega(p)$ were bad for a word $\omega$ of length at most
$\sum_io_i$, then $\wrd\omega(p)\in\Bad(s)\subseteq\Bad_o(s)$ and $\Near(p,\wrd\omega(p),\sum_io_i)$,
against $p\in\Far_o(s)$.

(e) As $k\in\nset d$, $d\ge1$, and $\lone{\res_o(c)}+1\le\lone{\res_o(c)}+d\le\sum_io_i$ by
\cref{lem:ordered-charts}(g). By (d) and \cref{lem:words}(i), $\Clean(p,\lone{\res_o(c)})$, so
\cref{prop:abelian}(b) with the letter $(k,+)$ gives
$s_k(\chart p(\res_o(c)))=\chart p(\res_o(c)+e_k)$. Put $w=\res_o(c)+e_k$ and $v=\res_o(c+e_k)$. For
every $i$, $o_i\mid w_i-v_i$ by (b), and $\lone w\le\lone{\res_o(c)}+1\le\sum_io_i$ by
\cref{lem:norms}(b),(c). So every $z$ with $\Near(p,z,\lone w-\abs{w_i})$ satisfies
$\Near(p,z,\sum_io_i)$ (\cref{lem:near}(c)) and is fixed by $s_i^{o_i}$ by (c), and
\cref{lem:ordered-charts}(f) gives $\chart p(w)=\chart p(v)$.

(f) The first claim is \cref{def:far}(b). For the second take $c=0$: $\chart p(\res_o(0))=\chart p(0)=p$
by \cref{lem:ordered-charts}(j) and \cref{lem:words}(e).

(g) Write $z=\chart p(\res_o(c))$ with $p\in\Far_o(s)$ and $c\in\Z^d$. By (e),
$s_k(z)=\chart p(\res_o(c+e_k))$, which lies in $\Hull_o(s)$ by (f).
\end{proof}

\begin{proposition}\label{prop:finite}
Let $X$ be a finite set, $d\in\N$, $o\in\N^d$ with $o_k\ge1$ for every $k\in\nset d$, and
$s\in\Sym(X)^d$. Then there is a pairwise commuting $t\in\Sym(X)^d$ with $t_k^{o_k}=1$ for every
$k\in\nset d$ and
\[
\chg(s,t)\le d\,\Bigl(\prod_{k\in\nset d}o_k\Bigr)\,\card{\Bad_o(s)}.
\]
\end{proposition}

\begin{proof}
Put $W=\Hull_o(s)$; by \cref{lem:far}(g), $s_k(W)\subseteq W$ for every $k$, and we put
$t_k=\restr{s_k}W$. For $p\in\Far_o(s)$ and $c\in\Z^d$, the point $\chart p(\res_o(c))$ lies in $W$
(\cref{lem:far}(f)), so \cref{lem:restrict}(c) and \cref{lem:far}(e) give
\[
t_k\bigl(\chart p(\res_o(c))\bigr)=s_k\bigl(\chart p(\res_o(c))\bigr)=\chart p\bigl(\res_o(c+e_k)\bigr),
\]
and by induction on $n\in\N$, $t_k^n(\chart p(\res_o(c)))=\chart p(\res_o(c+ne_k))$.

Let $z\in X$. If $z\in W$, write $z=\chart p(\res_o(c))$ with $p\in\Far_o(s)$. Then $t_it_j(z)$ and
$t_jt_i(z)$ both equal $\chart p(\res_o(c+e_i+e_j))$, and $t_k^{o_k}(z)=\chart p(\res_o(c+o_ke_k))=z$
by \cref{lem:far}(a). If $z\notin W$, then $t_i(z)=t_j(z)=z$ and $t_k^{o_k}(z)=z$ by
\cref{lem:restrict}(c),(d). So $t$ is pairwise commuting and $t_k^{o_k}=1$ for every $k$.

Let $k\in\nset d$ and $z\in X$ with $s_k(z)\ne t_k(z)$. Then $z\notin W$, as $t_k(z)=s_k(z)$ on $W$, so
$z\notin\Far_o(s)$ by \cref{lem:far}(f): there is $\beta\in\Bad_o(s)$ with $\Near(z,\beta,\sum_io_i)$,
and $z\in\ball(\beta,\sum_io_i)$ by \cref{lem:near}(e),(f). By \cref{prop:balls-torsion} and
\cref{lem:residue-box}(d), the union of these balls over $\beta\in\Bad_o(s)$ has at most
$\card{\Bad_o(s)}\,\vol_o(\sum_io_i)=\card{\Bad_o(s)}\prod_io_i$ points. Summing over the $d$ indices
$k$ (\cref{lem:counts}(b)) gives the claim.
\end{proof}

\begin{corollary}\label{cor:rank-zero}
Let $l\in\N$, $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$, $X$ a finite set and
$s\in\Sym(X)^{0+l}$. Then there is $t\in\Sym(X)^{0+l}$ with $\Rel_q(t)$ and
\[
\chg(s,t)\le4\,l\,\Bigl(\prod_{\nu\in\nset l}q_\nu\Bigr)\,\frel q(s).
\]
\end{corollary}

\begin{proof}
Let $o=\ordv0q$. Every index of $\nset{0+l}$ is of the form $0+\nu$, so $o_k\ge1$ for every $k$, and
$\prod_ko_k=\prod_\nu q_\nu$ (\cref{def:order-vector}). \Cref{prop:finite} gives a pairwise commuting
$t$ with $t_{0+\nu}^{q_\nu}=1$ for every $\nu$, so $\Rel_q(t)$, and with
$\chg(s,t)\le(0+l)\bigl(\prod_\nu q_\nu\bigr)\card{\Bad_o(s)}$. By \cref{lem:relators}(j),
$\card{\Bad_o(s)}\le4\frel q(s)$.
\end{proof}

\subsection{Rank one}\label{sec:abelian-rankone}

For $m=1$ the permutations of the power indices are first replaced, by \cref{prop:finite}, by pairwise
commuting permutations that satisfy the power relations, and the permutation of the free index is then
changed to commute
with them.

\begin{definition}\label{def:avoid}
Let $X$ be a finite set, $l\in\N$, $u\in\Sym(X)^l$, $B\subseteq X$ and $x\in X$. The point $x$
\emph{avoids} $B$ under $u$, written $\Av(u,B,x)$, if $\chart x^u(c)\notin B$ for every $c\in\Z^l$.
\end{definition}

\begin{proposition}\label{prop:extension}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $X$ be a set, $l\in\N$ and $u\in\Sym(X)^l$ with $u_\nu u_\mu=u_\mu u_\nu$ for all
  $\nu,\mu\in\nset l$. Then $\chart{\chart x^u(c)}^u(-c)=x$ for every $x\in X$ and every $c\in\Z^l$.
\item Let $X$ be a finite set, $l\in\N$, $u\in\Sym(X)^l$ pairwise commuting, $q\in\N^l$ with
  $u_\nu^{q_\nu}=1$ and $q_\nu\ge1$ for every $\nu\in\nset l$, and $a\in\Sym(X)$. Then there is
  $a'\in\Sym(X)$ with $a'u_\nu=u_\nu a'$ for every $\nu\in\nset l$ and
  \[
  \card{\{x\in X : a(x)\ne a'(x)\}}\le\Bigl(\prod_{\nu\in\nset l}q_\nu\Bigr)\cdot
  \card{\{x\in X : a(u_\nu(x))\ne u_\nu(a(x))\text{ for some }\nu\in\nset l\}}.
  \]
\end{enumerate}
\end{proposition}

In the proof, $a'$ is constructed to agree with $a$ at every point $x$ with $\Av(u,B,x)$, where $B$ is
the set of the points at which $a$ fails to commute with some $u_\nu$.

\begin{proof}
(a) By \cref{lem:ordered-charts}(h), $\chart{\chart x^u(c)}^u(-c)=\chart x^u(c-c)=\chart x^u(0)$, which
is $x$ by \cref{lem:words}(e).

(b) Charts are those of $u$. Let $B=\{x\in X : a(u_\nu(x))\ne u_\nu(a(x))\text{ for some }\nu\}$, and
let $G$ be the set of $x\in X$ with $\Av(u,B,x)$. We write $a^{-i}=(a^{-1})^i$ for $i\in\N$.

Step 1. $\card{X\setminus G}\le\card B\prod_\nu q_\nu$. Let $x\notin G$, so that $g=\chart x(c)\in B$ for
some $c\in\Z^l$. By (a), $x=\chart g(-c)$, and as $q_\nu$ divides $-c_\nu-\res_q(-c)_\nu$ for every
$\nu$, \cref{lem:ordered-charts}(i) gives $x=\chart g(\res_q(-c))$, where $\res_q(-c)\in\bx_q(0)$ by
\cref{lem:residue-box}(b), whose hypothesis is empty as all $q_\nu\ge1$. So $X\setminus G$ is contained
in the union over $g\in B$ of the images $\chart g(\bx_q(0))$, each of at most
$\card{\bx_q(0)}=\vol_q(0)=\prod_\nu q_\nu$ points (\cref{lem:residue-box}(a),(d)).

Step 2. For $x\in X$ and $c\in\Z^l$, $x\in G$ if and only if $\chart x(c)\in G$; in particular
$u_\nu(x)\in G$ if and only if $x\in G$. If $x\in G$, then
$\chart{\chart x(c)}(c')=\chart x(c+c')\notin B$ for every $c'$ by \cref{lem:ordered-charts}(h), so
$\chart x(c)\in G$. Conversely, if $\chart x(c)\in G$, then $\chart{\chart x(c)}(-c)\in G$ by what was
just shown, and this point is $x$ by (a). The last claim follows with $c=e_\nu$, as
$\chart x(e_\nu)=u_\nu(x)$ (\cref{lem:ordered-charts}(h)).

Step 3. If $x\in G$, then $x=\chart x(0)\notin B$, so $a(u_\nu(x))=u_\nu(a(x))$ for every $\nu$. Hence,
for $y\in X$ and $\nu\in\nset l$:
\begin{enumerate}[label=(\roman*)]
\item if $a^{-1}(y)\in G$, then $a^{-1}(u_\nu(y))=u_\nu(a^{-1}(y))$, by applying $a^{-1}$ to
  $a(u_\nu(a^{-1}(y)))=u_\nu(y)$;
\item $a^{-1}(u_\nu(y))\in G$ if and only if $a^{-1}(y)\in G$. If $a^{-1}(u_\nu(y))\in G$, let
  $x=u_\nu^{-1}(a^{-1}(u_\nu(y)))$; then $x\in G$ by Step 2, as $u_\nu(x)\in G$, so
  $u_\nu(a(x))=a(u_\nu(x))=u_\nu(y)$, hence $a(x)=y$ and $a^{-1}(y)=x\in G$. If $a^{-1}(y)\in G$, then
  $a^{-1}(u_\nu(y))=u_\nu(a^{-1}(y))$ by (i), which lies in $G$ by Step 2.
\end{enumerate}

Step 4. Let $x\notin G$. As $X$ is finite, $a^{-1}$ has an order $h\ge1$, and $a^{-((h-1)+1)}(x)=x\notin G$;
so there is a least $e(x)\in\N$ with $a^{-(e(x)+1)}(x)\notin G$, and $a^{-(i+1)}(x)\in G$ for every
$i<e(x)$. For $x\in G$ put $e(x)=0$. Define $f\colon X\to X$ by $f(x)=a(x)$ for $x\in G$ and
$f(x)=a^{-e(x)}(x)$ for $x\notin G$.

Step 5. $f$ is injective. We first show: if $x,y\notin G$, $i,j\in\N$, $i<j\le e(y)$ and
$a^{-i}(x)=a^{-j}(y)$, then a contradiction follows. Indeed $a^{-j}=a^{-i}a^{-((j-i-1)+1)}$, so
$x=a^{-((j-i-1)+1)}(y)$ with $j-i-1<e(y)$, and $x\in G$ by Step 4. Now let $f(x)=f(y)$. If $x,y\in G$,
then $a(x)=a(y)$ and $x=y$. If $x\in G$ and $y\notin G$, then $a(x)=a^{-e(y)}(y)$, so
$x=a^{-(e(y)+1)}(y)\notin G$, a contradiction; the case $x\notin G$, $y\in G$ is symmetric. If
$x,y\notin G$, then $a^{-e(x)}(x)=a^{-e(y)}(y)$: if $e(x)<e(y)$ or $e(y)<e(x)$, the statement just
shown, with $i=e(x)$, $j=e(y)$ or with the roles of $x$ and $y$ exchanged, gives a contradiction, and if
$e(x)=e(y)$, then $x=y$ as $a^{-e(x)}$ is injective. An injective map of the finite set $X$ to itself
is a bijection; let $a'\in\Sym(X)$ be $f$.

Step 6. $a'u_\nu=u_\nu a'$ for every $\nu$. Let $x\in X$. If $x\in G$, then $u_\nu(x)\in G$ by Step 2,
and $a'(u_\nu(x))=a(u_\nu(x))=u_\nu(a(x))=u_\nu(a'(x))$ by Step 3. Let $x\notin G$; then
$u_\nu(x)\notin G$ by Step 2. By induction on $i\le e(x)$, $a^{-i}(u_\nu(x))=u_\nu(a^{-i}(x))$: the
step from $i$ to $i+1\le e(x)$ applies (i) to $y=a^{-i}(x)$, as $a^{-1}(y)=a^{-(i+1)}(x)\in G$ by Step 4.
Hence, for $i\le e(x)$, $a^{-(i+1)}(u_\nu(x))=a^{-1}(u_\nu(a^{-i}(x)))$, and by (ii) this point lies
in $G$ if and only if $a^{-(i+1)}(x)\in G$. It follows that $e(u_\nu(x))=e(x)$: if
$e(u_\nu(x))<e(x)$, then $a^{-(e(u_\nu(x))+1)}(x)\in G$, hence $a^{-(e(u_\nu(x))+1)}(u_\nu(x))\in G$,
against the definition of $e(u_\nu(x))$; if $e(x)<e(u_\nu(x))$, then
$a^{-(e(x)+1)}(u_\nu(x))\in G$, hence $a^{-(e(x)+1)}(x)\in G$, against the definition of $e(x)$.
Therefore $a'(u_\nu(x))=a^{-e(x)}(u_\nu(x))=u_\nu(a^{-e(x)}(x))=u_\nu(a'(x))$.

Step 7. If $a(x)\ne a'(x)$, then $x\notin G$, since $a'(x)=a(x)$ for $x\in G$. Step 1 gives the bound.
\end{proof}

\begin{lemma}\label{lem:rank-one-counts}
Let $X$ be a finite set, $l\in\N$ and $s\in\Sym(X)^{1+l}$, and put $u=(s_{1+\nu})_{\nu\in\nset l}$.
\begin{enumerate}[label=(\alph*)]
\item $\dfct(u)\le\dfct(s)$.
\item $\sum_{\nu\in\nset l}\card{\{x\in X : s_0(s_{1+\nu}(x))\ne s_{1+\nu}(s_0(x))\}}\le\dfct(s)$.
\item For every $q\in\N^l$, $\tsm_q(u)=\tor_q(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cref{lem:counts}(a), $\dfct(s)$ is the sum of the numbers $c_{ij}$ over $i,j\in\nset{1+l}$. Split
both indices into $0$ and the indices $1+\nu$. (a) The terms with $i=1+\nu$ and $j=1+\nu'$ are the
terms of $\dfct(u)$ in \cref{lem:counts}(a), as $1+\nu<1+\nu'$ if and only if $\nu<\nu'$; the other
terms are nonnegative. (b) The terms with $i=0$ and $j=1+\nu$, where $0<1+\nu$, are the summands of (b).
(c) By \cref{lem:counts}(d), $\tor_q(s)$ is the sum over $\nu$ of the numbers of $x$ with
$s_{1+\nu}^{q_\nu}(x)\ne x$, which are the summands of $\tsm_q(u)$.
\end{proof}

\begin{theorem}\label{thm:rank-one}
Let $X$ be a finite set, $l\in\N$, $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$,
$Q=\prod_{\nu\in\nset l}q_\nu$ and $s\in\Sym(X)^{1+l}$. Then there is $t\in\Sym(X)^{1+l}$ with
$\Rel_q(t)$ and
\[
\chg(s,t)\le\bigl(Q(1+8lQ)+4lQ\bigr)\,\frel q(s).
\]
\end{theorem}

\begin{proof}
Let $F=\frel q(s)$, $a=s_0$ and $u=(s_{1+\nu})_{\nu\in\nset l}$.

By \cref{prop:finite} for $u$ and the order vector $q$ there is a pairwise commuting
$u'\in\Sym(X)^l$ with $(u'_\nu)^{q_\nu}=1$ for every $\nu$ and $\chg(u,u')\le lQ\,\card{\Bad_q(u)}$. By
\cref{lem:relators}(c) and \cref{lem:rank-one-counts}(a),(c),
$\card{\Bad_q(u)}\le4\dfct(u)+\tsm_q(u)\le4\dfct(s)+\tor_q(s)\le4F$, so $\chg(u,u')\le4lQF$.

By \cref{prop:extension}(b) for $u'$, $q$ and $a$ there is $a'\in\Sym(X)$ with $a'u'_\nu=u'_\nu a'$
for every $\nu$ and $\card{\{x : a(x)\ne a'(x)\}}\le Q\card N$, where $N$ is the set of $x$ with
$a(u'_\nu(x))\ne u'_\nu(a(x))$ for some $\nu$. Let $\Dev$ be the set of $z\in X$ with
$u_\nu(z)\ne u'_\nu(z)$ for some $\nu$; it is the union over $\nu$ of the sets counted in
$\chg(u,u')$ by \cref{lem:counts}(b), so $\card\Dev\le\chg(u,u')\le4lQF$. Let $\Ca$ be the set of $x$
with $a(u_\nu(x))\ne u_\nu(a(x))$ for some $\nu$; by the same union bound and
\cref{lem:rank-one-counts}(b), $\card\Ca\le\dfct(s)\le F$. If $x\notin\Dev$ and $a(x)\notin\Dev$, then
$u'_\nu(x)=u_\nu(x)$ and $u'_\nu(a(x))=u_\nu(a(x))$ for every $\nu$, so $x\in N$ implies $x\in\Ca$.
Hence $N\subseteq\Ca\cup\Dev\cup a^{-1}(\Dev)$, and $\card N\le F+2\cdot4lQF=(1+8lQ)F$.

Let $t=(a',u'_0,\dots,u'_{l-1})\in\Sym(X)^{1+l}$. It is pairwise commuting: two indices $1+\nu$ and
$1+\mu$ give $u'_\nu u'_\mu=u'_\mu u'_\nu$, the indices $0$ and $1+\nu$ give $a'u'_\nu=u'_\nu a'$,
and $t_0t_0=t_0t_0$. Further $t_{1+\nu}^{q_\nu}=(u'_\nu)^{q_\nu}=1$, so $\Rel_q(t)$ holds. By
\cref{lem:counts}(b), splitting off the index $0$,
\[
\chg(s,t)=\card{\{x : a(x)\ne a'(x)\}}+\chg(u,u')\le Q(1+8lQ)F+4lQF.
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:abelian}(b)]
Let $m,l\in\N$ with $m\le1$ and $q\in\N^l$ with $q_\nu\ge1$ for every $\nu$, put $Q=\prod_\nu q_\nu$ and
take $C=Q(1+8lQ)+4lQ$. Let $n\in\N$ and $s\in\Sym(\nset n)^{m+l}$. If $m=0$, \cref{cor:rank-zero} with
$X=\nset n$ gives $t$ with $\Rel_q(t)$ and $\chg(s,t)\le4lQ\,\frel q(s)\le C\,\frel q(s)$. If $m=1$,
\cref{thm:rank-one} with $X=\nset n$ gives $t$ with $\Rel_q(t)$ and $\chg(s,t)\le C\,\frel q(s)$.
\end{proof}

\subsection{The lower bound with power relations}\label{sec:abelian-lower}

For $s\in\Sym(X)^m$ and $l\in\N$ we write $s\frown1^l=(s_0,\dots,s_{m-1},1,\dots,1)\in\Sym(X)^{m+l}$,
whose last $l$ entries are the identity.

\begin{lemma}\label{lem:append-one}
Let $X$ be a finite set and $m,l\in\N$.
\begin{enumerate}[label=(\alph*)]
\item For every $s\in\Sym(X)^m$ and every $q\in\N^l$, $\tor_q(s\frown1^l)=0$.
\item For every $s\in\Sym(X)^m$, $\dfct(s\frown1^l)=\dfct(s)$.
\item For all $s,t\in\Sym(X)^{m+l}$,
  $\chg\bigl((s_i)_{i\in\nset m},(t_i)_{i\in\nset m}\bigr)\le\chg(s,t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The entries $m+\nu$ of $s\frown1^l$ are the identity, and $1^{q_\nu}=1$ moves no point, so the
set of pairs counted by $\tor_q(s\frown1^l)$ is empty. (b) By \cref{lem:counts}(a), split both sums
over $\nset{m+l}$ into the indices in $\nset m$ and the indices $m+\nu$. In a term with an index
$m+\nu$ one of the two permutations is the identity, which commutes with every permutation, so the
term vanishes; for $i,j\in\nset m$ the condition $i<j$ is the same in $\nset m$ and in $\nset{m+l}$, so the
remaining terms are those of $\dfct(s)$. (c) By \cref{lem:counts}(b), $\chg(s,t)$ is the sum over
$\nset{m+l}$, and the left-hand side is the part of this sum over $\nset m$.
\end{proof}

\begin{proof}[Proof of \cref{thm:abelian}(c)]
Let $m,l,k\in\N$ with $m\ge2$ and $k\ge2$, $q\in\N^l$ and $P=\{x\in(\Zm k)^m : x\ne0\}$. By
\cref{thm:main}(b) with $d=m$ there is $\sigma\in\Sym(P)^m$ with $\sigma_i(x)=\skp_i(x)$ for all
$i\in\nset m$ and $x\in P$, with $\dfct(\sigma)=3\binom m2$, and with $k^{m-1}\le8(m+1)\chg(\sigma,t')$
for every pairwise commuting $t'\in\Sym(P)^m$. Put $s=\sigma\frown1^l$. Then $s_i=\sigma_i$, so
$s_i(x)=\skp_i(x)$, for $i\in\nset m$, and $s_{m+\nu}=1$ for $\nu\in\nset l$. By
\cref{lem:append-one}(a),(b),
$\frel q(s)=\dfct(s)+\tor_q(s)=\dfct(\sigma)+0=3\binom m2$. Let $t\in\Sym(P)^{m+l}$ with $\Rel_q(t)$.
Then $t$ is pairwise commuting, hence so is $t'=(t_i)_{i\in\nset m}$, and as
$(s_i)_{i\in\nset m}=\sigma$, \cref{lem:append-one}(c) gives
$k^{m-1}\le8(m+1)\chg(\sigma,t')\le8(m+1)\chg(s,t)$. Only the commutation of $t$ has been used.
\end{proof}

\subsection{Normalised distances and the degree of polynomial stability}\label{sec:abelian-stability}

This subsection restates \cref{thm:abelian} in the normalised Hamming distance and derives the
stability rate and the degree of polynomial stability of the standard presentation, as
\cref{sec:consequences} does for the relators $E^d_{\mathrm{comm}}$. The notation and the conventions of \cref{sec:consequences}
apply: division by $0$ gives $0$, $d_H$ and $\delta$ are those of \cref{def:hamming}, and $L_E$,
$G_E$, $\mathrm{SR}_E$ and $\deg$ are those of \cref{def:stability,def:degree}.

\begin{definition}\label{def:abelian-defect}
Let $m,l\in\N$ and $q\in\N^l$.
\begin{enumerate}[label=(\alph*)]
\item For a finite set $X$ and $s\in\Sym(X)^{m+l}$ put
  \[
  \delta_q(s)=\delta(s)+\sum_{\nu\in\nset l}d_H(s_{m+\nu}^{q_\nu},1).
  \]
\item Let $x_0,\dots,x_{m+l-1}$ be the free generators of $\mathcal F(\nset{m+l})$. Then
  $E_q=\{x_ix_jx_i^{-1}x_j^{-1} : i,j\in\nset{m+l},\ i<j\}\cup\{x_{m+\nu}^{q_\nu} : \nu\in\nset l\}
  \subseteq\mathcal F(\nset{m+l})$.
\end{enumerate}
\end{definition}

The first part of $E_q$ is $E^{m+l}_{\mathrm{comm}}$ of \cref{def:degree}(d).

\begin{corollary}\label{cor:abelian-normalised}
Let $m,l\in\N$ and $q\in\N^l$.
\begin{enumerate}[label=(\alph*)]
\item For every finite set $X$ and all $s,t\in\Sym(X)^{m+l}$, $\delta_q(s)=\frel q(s)/\card X$ and
  $d_H(s,t)=\chg(s,t)/\card X$.
\item If $m\ge2$ and $q_\nu\ge1$ for every $\nu\in\nset l$, there is $C\in\N$ such that for every
  $n\in\N$ with $n\ge1$ and every $s\in\Sym(\nset n)^{m+l}$ there is $t\in\Sym(\nset n)^{m+l}$ with
  $\Rel_q(t)$ and $d_H(s,t)^m\le C\,\delta_q(s)$.
\item If $m\le1$ and $q_\nu\ge1$ for every $\nu\in\nset l$, there is $C\in\N$ such that for every
  $n\in\N$ with $n\ge1$ and every $s\in\Sym(\nset n)^{m+l}$ there is $t\in\Sym(\nset n)^{m+l}$ with
  $\Rel_q(t)$ and $d_H(s,t)\le C\,\delta_q(s)$.
\item Let $m\ge2$, let $k\in\N$ with $k\ge2$, and let $P=\{x\in(\Zm k)^m : x\ne0\}$. Then
  $\card P=k^m-1$. Put $N=k^m-1$. There is $s\in\Sym(P)^{m+l}$ with $s_i(x)=\skp_i(x)$ for all
  $i\in\nset m$ and $x\in P$, with $s_{m+\nu}=1$ for every $\nu\in\nset l$, with
  \[
  \delta_q(s)=\frac{3m(m-1)}{2N},
  \]
  and such that every $t\in\Sym(P)^{m+l}$ with $\Rel_q(t)$ satisfies
  \[
  d_H(s,t)\ge\frac{k^{m-1}}{8(m+1)N}.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{lem:counts}(d), $\tor_q(s)$ is the sum over $\nu\in\nset l$ of the numbers of $x\in X$
with $s_{m+\nu}^{q_\nu}(x)\ne x$. Dividing this identity and those of \cref{lem:normalised-counts} by
$\card X$, which is additive also when $\card X=0$, gives $\delta_q(s)=(\dfct(s)+\tor_q(s))/\card X$
and the second identity.

(b) Let $C$ and $t$ be given by \cref{thm:abelian}(a). By (a) and as $n\ge1$,
$d_H(s,t)^m=\chg(s,t)^m/n^m\le C\,n^{m-1}\frel q(s)/n^m=C\,\delta_q(s)$.

(c) Let $C$ and $t$ be given by \cref{thm:abelian}(b). By (a),
$d_H(s,t)=\chg(s,t)/n\le C\,\frel q(s)/n=C\,\delta_q(s)$.

(d) The set $P$ omits one of the $k^m$ elements of $(\Zm k)^m$, so $\card P=N\ge3$. Take the tuple
$s$ of \cref{thm:abelian}(c). By (a), $\delta_q(s)=\frel q(s)/N=3\binom m2/N$, and for $t$ with
$\Rel_q(t)$, $d_H(s,t)=\chg(s,t)/N\ge k^{m-1}/(8(m+1)N)$.
\end{proof}

\begin{lemma}\label{lem:abelian-relators}
Let $m,l\in\N$ and $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$.
\begin{enumerate}[label=(\alph*)]
\item The map $(i,j)\mapsto x_ix_jx_i^{-1}x_j^{-1}$ is injective on the set of pairs
  $(i,j)\in\nset{m+l}\times\nset{m+l}$ with $i<j$, the map $\nu\mapsto x_{m+\nu}^{q_\nu}$ is injective on
  $\nset l$, and $x_ix_jx_i^{-1}x_j^{-1}\ne x_{m+\nu}^{q_\nu}$ for all $i,j\in\nset{m+l}$ and
  $\nu\in\nset l$.
\item For every finite set $X$ and every $s\in\Sym(X)^{m+l}$, $L_{E_q}(s)=\delta_q(s)$.
\item For every set $X$, a tuple $t\in\Sym(X)^{m+l}$ is an $E_q$-solution if and only if
  $\Rel_q(t)$.
\item For every $n\in\N$ and every $\Phi\in\Sym(\nset n)^{m+l}$, $G_{E_q}(\Phi)\le m+l$.
\item Let $X$ be a finite set, $s\in\Sym(X)^{m+l}$ and $c\in\mathbb R$. If $c\le d_H(s,t)$ for every
  $t\in\Sym(X)^{m+l}$ with $\Rel_q(t)$, then $c\le G_{E_q}(s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first claim is \cref{lem:comm-relators}(d). The reduced word of $x_{m+\nu}^{q_\nu}$ is the word
of $q_\nu\ge1$ letters $x_{m+\nu}$, so its first letter determines $\nu$. If $i=j$, then
$x_ix_jx_i^{-1}x_j^{-1}=1$, whose reduced word is empty, while that of $x_{m+\nu}^{q_\nu}$ has length
$q_\nu\ge1$; if $i\ne j$, the reduced word of $x_ix_jx_i^{-1}x_j^{-1}$ contains the letter $x_i^{-1}$
by \cref{lem:comm-relators}(c), which that of $x_{m+\nu}^{q_\nu}$ does not contain.

(b) By (a) the two parts of $E_q$ are disjoint and are indexed injectively, so $L_{E_q}(s)$ is the sum
of $L_{E^{m+l}_{\mathrm{comm}}}(s)$, which is $\delta(s)$ by \cref{lem:comm-relators}(e), and of the
numbers $d_H(s(x_{m+\nu}^{q_\nu}),1)=d_H(s_{m+\nu}^{q_\nu},1)$.

(c) By \cref{lem:comm-relators}(g), $t$ sends every commutator of $E_q$ to $1$ if and only if it is
pairwise commuting, and $t(x_{m+\nu}^{q_\nu})=t_{m+\nu}^{q_\nu}$.

(d) The tuple $1$ satisfies $\Rel_q(1)$, so by (c) it is an $E_q$-solution, and the defining set of
$G_{E_q}(\Phi)$, which is bounded below by $0$, contains $d_H(\Phi,1)\le m+l$ by
\cref{lem:hamming}(a).

(e) By (c) and (d), the defining set of $G_{E_q}(s)$ is nonempty, and by (c) each of its elements
is at least $c$.
\end{proof}

\begin{corollary}\label{cor:abelian-rate}
Let $m,l\in\N$ and $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$.
\begin{enumerate}[label=(\alph*)]
\item If $m\ge2$, there is a real number $C\ge0$ such that $\mathrm{SR}_{E_q}(\delta)\le
  C\,\delta^{1/m}$ for every real number $\delta\ge0$; there are real numbers $c>0$ and $\delta_0>0$
  such that $c\,\delta^{1/m}\le\mathrm{SR}_{E_q}(\delta)$ for every real number $\delta$ with
  $0<\delta\le\delta_0$; and $\mathrm{SR}_{E_q}=\Theta(\delta^{1/m})$ as $\delta\to0^+$.
\item If $m\le1$, there is a real number $C\ge0$ such that $\mathrm{SR}_{E_q}(\delta)\le C\,\delta$
  for every real number $\delta\ge0$.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $\mathrm{SR}=\mathrm{SR}_{E_q}$. By \cref{lem:abelian-relators}(b),(c), $L_{E_q}(\Phi)=\delta_q(\Phi)$,
and the $E_q$-solutions are the tuples $t$ with $\Rel_q(t)$.

(a) Let $C_0$ be given by \cref{cor:abelian-normalised}(b) and $C=C_0^{1/m}$. Let $\delta\ge0$,
$n\ge1$ and $\Phi\in\Sym(\nset n)^{m+l}$ with $L_{E_q}(\Phi)\le\delta$. There is $t$ with $\Rel_q(t)$
and $d_H(\Phi,t)^m\le C_0\,\delta_q(\Phi)\le C_0\delta$, so $G_{E_q}(\Phi)\le d_H(\Phi,t)\le
C\,\delta^{1/m}$, as the defining set of $G_{E_q}(\Phi)$ is bounded below by $0$. As
$C\,\delta^{1/m}\ge0$, the supremum $\mathrm{SR}(\delta)$ is at most $C\,\delta^{1/m}$.

For real numbers $\delta\le\delta'$ we have $\mathrm{SR}(\delta)\le\mathrm{SR}(\delta')$, by the
argument of \cref{lem:rate-lower}(a), with the bound $m+l$ of \cref{lem:abelian-relators}(d) for the
defining sets. For $k\in\N$ with $k\ge2$ put $N_k=k^m-1$ and $\delta_k=3m(m-1)/(2N_k)$. Transport the
tuple of \cref{cor:abelian-normalised}(d) along a bijection $\beta\colon P\to\nset{N_k}$. Conjugation
by $\beta$ preserves products, powers and the identity, hence the condition $\Rel_q$ in both
directions, and by \cref{lem:hamming}(b) it preserves every summand of $\delta_q$ and of $d_H$. For
the transported tuple $s$ we thus have $L_{E_q}(s)=\delta_q(s)=\delta_k$, and
$k^{m-1}/(8(m+1)N_k)\le G_{E_q}(s)$ by \cref{lem:abelian-relators}(e); as the defining set of
$\mathrm{SR}(\delta_k)$ is bounded above by $m+l$, also $G_{E_q}(s)\le\mathrm{SR}(\delta_k)$. Hence
\[
\frac{k^{m-1}}{8(m+1)N_k}\le\mathrm{SR}(\delta_k)\qquad(k\ge2).
\]
With these two facts in place of \cref{lem:rate-lower}(a),(b), the computation of the proof of
\cref{lem:rate-lower}(c) with $d$ replaced by $m$ gives the second claim, with $A=3m(m-1)$,
$\delta_0=A/2$ and $c=1/(24(m+1)A^{1/m})$. The third claim follows from the first two and
$\mathrm{SR}\ge0$ (\cref{lem:global-defect}(e)) as in the proof of \cref{cor:rate}.

(b) Let $C$ be given by \cref{cor:abelian-normalised}(c). For $\delta\ge0$, $n\ge1$ and $\Phi$ with
$L_{E_q}(\Phi)\le\delta$ there is $t$ with $\Rel_q(t)$ and $G_{E_q}(\Phi)\le d_H(\Phi,t)\le
C\,\delta_q(\Phi)\le C\delta$, and $C\delta\ge0$.
\end{proof}

\begin{corollary}\label{cor:abelian-degree}
Let $m,l\in\N$ and $q\in\N^l$ with $q_\nu\ge1$ for every $\nu\in\nset l$.
\begin{enumerate}[label=(\alph*)]
\item $\deg(\mathrm{SR}_{E_q})=\max(m,1)$, and $\max(m,1)$ is the least element of the set of the real
  numbers $k\ge1$ such that $\mathrm{SR}_{E_q}=O(\delta^{1/k})$ as $\delta\to0^+$.
\item Let $F\colon\mathbb R\to\mathbb R$, and suppose that there are real numbers $C>0$ and
  $\delta_0>0$ such that for every $\delta$ with $0<\delta<\delta_0$ we have $F(\delta)\ge0$,
  \[
  F(\delta)\le\mathrm{SR}_{E_q}(C\delta)+C\delta\quad\text{and}\quad
  \mathrm{SR}_{E_q}(\delta)\le F(C\delta)+C\delta.
  \]
  Then $\deg(F)=\max(m,1)$, and $\max(m,1)$ is the least element of the set of the real numbers
  $k\ge1$ such that $F=O(\delta^{1/k})$ as $\delta\to0^+$.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $\mathrm{SR}=\mathrm{SR}_{E_q}$; by \cref{lem:global-defect}(e), $\mathrm{SR}\ge0$.

(a) Let $m\ge2$. By \cref{cor:abelian-rate}(a), $\mathrm{SR}=O(\delta^{1/m})$ with $c=C$ and
$\varepsilon=1$, so $m$ belongs to the set. Let $k\ge1$ be real with $\mathrm{SR}=O(\delta^{1/k})$,
with $c$ and $\varepsilon$ as in \cref{def:degree}(a), and suppose that $k<m$. By
\cref{lem:example-limit}(b),(c) for $d=m$ there is $j\ge2$ with $0<\delta_j<\varepsilon$ and
$c\,\delta_j^{1/k}<j^{m-1}/(8(m+1)N_j)$, while $j^{m-1}/(8(m+1)N_j)\le\mathrm{SR}(\delta_j)\le
c\,\delta_j^{1/k}$ by the proof of \cref{cor:abelian-rate}(a); this is a contradiction, so $m\le k$.
Let $m\le1$. By \cref{cor:abelian-rate}(b), $\mathrm{SR}(\delta)\le C\delta=C\delta^{1/1}$ for
$\delta\ge0$, so $1$ belongs to the set, and every element of the set is at least $1$. In both cases
$\max(m,1)$ is the least element of the set, hence its infimum in $[-\infty,+\infty]$, which is the
degree by \cref{def:degree}(b).

(b) For real $k\ge1$, \cref{lem:transfer} applied in both directions with the same $C$ and
$\delta_0$ shows that $F=O(\delta^{1/k})$ if and only if $\mathrm{SR}=O(\delta^{1/k})$. So the set of
(b) is that of (a), whose least element and infimum is $\max(m,1)$.
\end{proof}

\section{A lower bound when the set may be enlarged}\label{sec:flexible}


This section proves \cref{thm:flexible}. In this section $a$ and $b$ denote the permutations of
\cref{def:torus}.

\begin{definition}\label{def:torus}
Let $k\in\N$ and $X=\Zm{2k}\times\Zm{2k}\times\Zm2$. For $N\in\N$ and $x\in\Zm N$, let
$\val(x)\in\N$ be the representative of $x$ in $\{0,\dots,N-1\}$ if $N\ge1$, and $\val(x)=\abs x$ if
$N=0$. For a statement $\mathcal P$, $\ind{\mathcal P}\in\Zm2$ is $1$ if $\mathcal P$ holds and $0$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item The \emph{twist} is the map $\twc\colon\Zm{2k}\times\Zm{2k}\to\Zm2$,
  $\twc(x,y)=\ind{y=-1\text{ and }\val(x)<k}$.
\item The \emph{shift} $a\in\Sym(X)$ is given by $a(x,y,e)=(x+1,y,e)$, with inverse
  $(x,y,e)\mapsto(x-1,y,e)$.
\item The \emph{twisted shift} $b\in\Sym(X)$ is given by $b(x,y,e)=\bigl(x,\ y+1,\ e+\twc(x,y)\bigr)$,
  with inverse $(x,y,e)\mapsto\bigl(x,\ y-1,\ e-\twc(x,y-1)\bigr)$.
\item For $r\in\N$, the tuple $s\in\Sym(X)^{r+2}$ is given by $s_0=a$, $s_1=b$ and $s_i=1$ for
  $i\in\nset{r+2}$ with $i\ge2$.
\end{enumerate}
\end{definition}

For a set $U$, $\mu\in\N$, a finite sequence $\kappa=(\kappa_1,\dots,\kappa_p)$ in $\nset\mu$ and $f\in\Sym(U)^\mu$ we write
$f_\kappa=f_{\kappa_1}f_{\kappa_2}\cdots f_{\kappa_p}$, so that $f_{\kappa_p}$ acts first. For a set
$I$, elements $i,j\in I$ and $c\in\N$, we write $i^cj^c$ for the sequence of $2c$ terms whose first $c$
terms are $i$ and whose last $c$ terms are $j$.

\begin{lemma}\label{lem:word-errors}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $U$ be a finite set, $Y$ a set, $\zeta\colon U\to Y$ a map, $\mu\in\N$, $f\in\Sym(U)^\mu$,
  $g\in\Sym(Y)^\mu$ and $\kappa=(\kappa_1,\dots,\kappa_p)$ a finite sequence in $\nset\mu$. Then
  \[
  \card{\{x\in U : \zeta(f_\kappa(x))\ne g_\kappa(\zeta(x))\}}\le
  \sum_{j=1}^p\card{\{x\in U : \zeta(f_{\kappa_j}(x))\ne g_{\kappa_j}(\zeta(x))\}}.
  \]
\item Let $I$ be a set, $M$ a monoid, $h\colon I\to M$, $i,j\in I$ and $c\in\N$. Then the product of
  the values of $h$ along the sequence $i^cj^c$, in its order, is $h(i)^c\,h(j)^c$.
\item Let $I$ be a set, $h\colon I\to\N$, $i,j\in I$ and $c\in\N$. Then the sum of the values of $h$
  along the sequence $i^cj^c$ is $c\,h(i)+c\,h(j)$.
\end{enumerate}
\end{lemma}

The map $\zeta$ in (a) need not be injective.

\begin{proof}
(a) By induction on $\kappa$. For the empty sequence $f_\kappa$ and $g_\kappa$ are the identities and
the left-hand side is $0$. Let $\kappa=i\,\kappa'$, so that $f_\kappa=f_if_{\kappa'}$ and
$g_\kappa=g_ig_{\kappa'}$. If $\zeta(f_i(f_{\kappa'}(x)))\ne g_i(g_{\kappa'}(\zeta(x)))$, then
$\zeta(f_{\kappa'}(x))\ne g_{\kappa'}(\zeta(x))$, or $\zeta(f_i(x'))\ne g_i(\zeta(x'))$ for
$x'=f_{\kappa'}(x)$: otherwise
$\zeta(f_i(x'))=g_i(\zeta(x'))=g_i(g_{\kappa'}(\zeta(x)))$. The set of $x$ of the second kind is the
image of $\{x'\in U : \zeta(f_i(x'))\ne g_i(\zeta(x'))\}$ under the bijection $f_{\kappa'}^{-1}$, so
it has the same number of elements. The bound for a union and the induction hypothesis for $\kappa'$
give the claim. (b) and (c) follow by splitting the sequence into its two halves: the product of $c$
copies of $h(i)$ is $h(i)^c$, and the sum of $c$ copies of $h(i)$ is $c\,h(i)$.
\end{proof}

\begin{lemma}\label{lem:val}
\begin{enumerate}[label=(\alph*)]
\item Let $N\ge1$, $x\in\Zm N$ and $j\in\N$ with $j<N$. Then $\val(x+j)=\val(x)+j$ if $\val(x)+j<N$,
  and $\val(x+j)=\val(x)+j-N$ otherwise.
\item Let $N\ge2$ and $x\in\Zm N$. Then $\val(x+1)=\val(x)+1$ if $\val(x)+1<N$, and $\val(x+1)=0$
  otherwise.
\item Let $N\ge2$ and $z\in\Zm N$. Then $z=-1$ if and only if $\val(z)+1=N$.
\item Let $N\ge2$, $y\in\Zm N$ and $j\in\N$ with $j<N$. Then $y+j=-1$ if and only if
  $\val(y)+j+1=N$.
\item Let $N\ge1$ and let $\mathcal P$ be a property of natural numbers. Then
  $\card{\{x\in\Zm N : \mathcal P(\val(x))\}}=\card{\{j\in\N : j<N\text{ and }\mathcal P(j)\}}$.
\item For statements $\mathcal P$ and $\mathcal P'$, $\ind{\mathcal P}=\ind{\mathcal P'}$ in $\Zm2$ if and only if $\mathcal P$ holds exactly when
  $\mathcal P'$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\val(x+j)$ is the remainder of $\val(x)+j$ modulo $N$, and $\val(x)+j<2N$ as $\val(x)<N$ and
$j<N$. (b) is (a) for $j=1<N$, with $\val(x)+1-N=0$ when $\val(x)+1\ge N$, as $\val(x)+1\le N$.
(c) If $z=-1$, then $\val(z+1)=\val(0)=0$, so by (b) $\val(z)+1\ge N$, since $\val(z)+1\ge1$; as $\val(z)<N$, this gives $\val(z)+1=N$.
Conversely, if $\val(z)+1=N$, then $\val(z+1)=0$ by (b), so $z+1=0$. (d) By (c), $y+j=-1$ if and only
if $\val(y+j)+1=N$. By (a), if $\val(y)+j<N$, then $\val(y+j)=\val(y)+j$, and the condition reads
$\val(y)+j+1=N$. Otherwise $\val(y+j)=\val(y)+j-N$, and both conditions fail: $\val(y+j)+1=N$ would
give $\val(y)+j+1=2N$, which is impossible as $\val(y)+j+1\le2N-1$, and $\val(y)+j+1=N$ is impossible
as $\val(y)+j\ge N$. (e) $\val$ is
injective on $\Zm N$, takes values below $N$, and $\val$ of the image of $j<N$ in $\Zm N$ is $j$; so
$\val$ is a bijection from the left-hand set onto the right-hand set. (f) Distinguish the four cases of
truth values, using $0\ne1$ in $\Zm2$.
\end{proof}

\begin{lemma}\label{lem:torus}
Let $k\in\N$, with $X$, $\twc$, $a$, $b$ as in \cref{def:torus}, and $p=(x,y,e)\in X$.
\begin{enumerate}[label=(\alph*)]
\item For every $j\in\N$, $a^j(p)=(x+j,y,e)$.
\item Let $k\ge1$. For every $j\in\N$ with $j\le2k$,
  $b^j(p)=\bigl(x,\ y+j,\ e+\ind{\val(x)<k\text{ and }2k\le\val(y)+j}\bigr)$.
\item Let $k\ge1$. Then
  \begin{gather*}
  a^kb^k(p)=\bigl(x+k,\ y+k,\ e+\ind{\val(x)<k\text{ and }k\le\val(y)}\bigr),\\
  b^ka^k(p)=\bigl(x+k,\ y+k,\ e+\ind{k\le\val(x)\text{ and }k\le\val(y)}\bigr).
  \end{gather*}
\item Let $k\ge1$. Then $a^kb^k(p)\ne b^ka^k(p)$ if and only if $k\le\val(y)$, and the set of
  $p'\in X$ with $a^kb^k(p')\ne b^ka^k(p')$ has $4k^2$ elements.
\item Let $k\ge1$. Then $a(b(p))\ne b(a(p))$ if and only if $\val(y)+1=2k$ and
  $\val(x)+1\in\{k,2k\}$; and the set of $p'\in X$ with $a(b(p'))\ne b(a(p'))$ has $4$ elements.
\item Let $k\ge1$ and $r\in\N$, and let $s\in\Sym(X)^{r+2}$ be the tuple of \cref{def:torus}(d). Then
  $\dfct(s)=4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on $j$: $a^{j+1}(p)=a(x+j,y,e)=(x+j+1,y,e)$.

(b) By induction on $j$. For $j=0$, $2k\le\val(y)$ fails as $\val(y)<2k$. Let $j+1\le2k$, so $j<2k$,
and write $\mathcal P$ for the statement $\val(x)<k$. By the induction hypothesis and \cref{def:torus}(c),
\[
b^{j+1}(p)=b\bigl(x,\ y+j,\ e+\ind{\mathcal P\text{ and }2k\le\val(y)+j}\bigr)
=\bigl(x,\ y+j+1,\ e+\ind{\mathcal P\text{ and }2k\le\val(y)+j}+\ind{y+j=-1\text{ and }\mathcal P}\bigr),
\]
and by \cref{lem:val}(d), with $2k\ge2$ and $j<2k$, $y+j=-1$ if and only if $\val(y)+j+1=2k$. The
statements $2k\le\val(y)+j$ and $\val(y)+j+1=2k$ do not hold together, and one of them holds if and
only if $2k\le\val(y)+j+1$. So the sum of the two indicators is
$\ind{\mathcal P\text{ and }2k\le\val(y)+j+1}$.

(c) By (b) with $j=k\le2k$ and (a), $a^kb^k(p)=\bigl(x+k,\ y+k,\ e+\ind{\val(x)<k\text{ and }
2k\le\val(y)+k}\bigr)$, and $2k\le\val(y)+k$ if and only if $k\le\val(y)$. By (a) and (b),
$b^ka^k(p)=b^k(x+k,y,e)=\bigl(x+k,\ y+k,\ e+\ind{\val(x+k)<k\text{ and }k\le\val(y)}\bigr)$. By
\cref{lem:val}(a) with $N=2k$ and $j=k<2k$: if $\val(x)+k<2k$, then $\val(x+k)=\val(x)+k\ge k$ and
$\val(x)<k$; otherwise $\val(x+k)=\val(x)-k<k$ and $\val(x)\ge k$. So $\val(x+k)<k$ if and only if
$k\le\val(x)$.

(d) By (c) the first two coordinates of $a^kb^k(p)$ and $b^ka^k(p)$ agree, so by \cref{lem:val}(f) the
two points differ if and only if the statements ``$\val(x)<k$ and $k\le\val(y)$'' and
``$k\le\val(x)$ and $k\le\val(y)$'' are not equivalent; as exactly one of $\val(x)<k$ and
$k\le\val(x)$ holds, this is the case if and only if $k\le\val(y)$. Hence the set of such $p'$ is
$\Zm{2k}\times\{y'\in\Zm{2k} : k\le\val(y')\}\times\Zm2$. By \cref{lem:val}(e) the middle factor has as
many elements as $\{j<2k : k\le j\}$, that is $k$, so the set has $2k\cdot k\cdot2=4k^2$ elements.

(e) By \cref{def:torus}, $a(b(p))=(x+1,\ y+1,\ e+\twc(x,y))$ and $b(a(p))=(x+1,\ y+1,\ e+\twc(x+1,y))$.
By \cref{lem:val}(f) they differ if and only if $y=-1$ and the statements $\val(x)<k$ and
$\val(x+1)<k$ are not equivalent. By \cref{lem:val}(c) with $2k\ge2$, $y=-1$ if and only if
$\val(y)+1=2k$. By \cref{lem:val}(b), $\val(x+1)<k$ if and only if $\val(x)+1<k$ or $\val(x)+1=2k$, as
$\val(x+1)=0<k$ in the second case. If $\val(x)<k$, the two statements are not
equivalent exactly when $\val(x)+1=k$, since $\val(x)+1\ne2k$ as $k\ge1$; if $\val(x)\ge k$, exactly
when $\val(x)+1=2k$. So they are not equivalent if and only if $\val(x)+1\in\{k,2k\}$. Hence the set of such
$p'$ is $\{x'\in\Zm{2k} : \val(x')+1\in\{k,2k\}\}\times
\{y'\in\Zm{2k} : \val(y')+1=2k\}\times\Zm2$. By \cref{lem:val}(e) the first factor has as many elements
as $\{j<2k : j+1=k\text{ or }j+1=2k\}=\{k-1,2k-1\}$, which has two elements as $k\ge1$, and the second
as many as $\{2k-1\}$; so the set has $2\cdot1\cdot2=4$ elements.

(f) By \cref{lem:counts}(a), $\dfct(s)$ is the sum of the numbers $c_{ij}$ over $i,j\in\nset{r+2}$. If
$j\ge2$, then $s_j=1$ and $s_is_j(z)=s_i(z)=s_js_i(z)$ for every $z$, so $c_{ij}=0$. Every pair $i<j$
other than $(0,1)$ has $j\ge2$, and the pairs with $i\ge j$ contribute $0$. So
$\dfct(s)=c_{01}=\card{\{p'\in X : a(b(p'))\ne b(a(p'))\}}=4$ by (e).
\end{proof}

\begin{proof}[Proof of \cref{thm:flexible}]
Let $k,r\in\N$ with $k\ge1$, and let $s\in\Sym(X)^{r+2}$ be the tuple of \cref{def:torus}(d). Then
$s_0(x,y,e)=(x+1,y,e)$ and $s_1(x,y,e)=(x,\ y+1,\ e+\ind{y=-1\text{ and }\val(x)<k})$ for every
$(x,y,e)\in X$, $s_i=1$ for $i\ge2$, and $\dfct(s)=4$ by \cref{lem:torus}(f).

Let $Y$ be a set, $\zeta\colon X\to Y$ an injective map and $t_0,\dots,t_{r+1}\in\Sym(Y)$ with
$t_it_j=t_jt_i$ for all $i,j$. For $i\in\nset{r+2}$ let
$D_i=\card{\{p\in X : \zeta(s_i(p))\ne t_i(\zeta(p))\}}$. By \cref{lem:counts}(d), the number of pairs
$(i,p)\in\nset{r+2}\times X$ with $\zeta(s_i(p))\ne t_i(\zeta(p))$ is $\sum_iD_i$, and
$D_0+D_1\le\sum_iD_i$.

By \cref{lem:word-errors}(a) for the sequence $0^k1^k$, with \cref{lem:word-errors}(b),(c), the set
$A_1$ of $p\in X$ with $\zeta(a^kb^k(p))\ne t_0^kt_1^k(\zeta(p))$ has at most $kD_0+kD_1$ elements. By
the same lemma for the sequence $1^k0^k$, the set $A_2$ of $p\in X$ with
$\zeta(b^ka^k(p))\ne t_1^kt_0^k(\zeta(p))$ has at most $kD_1+kD_0$ elements. As $t_0$ and $t_1$
commute, so do $t_0^k$ and $t_1^k$, and $t_1^kt_0^k=t_0^kt_1^k$.

Let $p\in X$ with $a^kb^k(p)\ne b^ka^k(p)$. Since $\zeta$ is injective,
$\zeta(a^kb^k(p))\ne\zeta(b^ka^k(p))$, so at least one of these two points differs from
$t_0^kt_1^k(\zeta(p))$, and $p\in A_1\cup A_2$. By \cref{lem:torus}(d),
\[
4k^2\le\card{A_1}+\card{A_2}\le2k\,(D_0+D_1),
\]
and dividing by $2k\ge1$ gives $2k\le D_0+D_1\le\sum_iD_i$.
\end{proof}

\begin{corollary}\label{cor:flexible}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $k,r\in\N$ with $k\ge1$ and $X=\Zm{2k}\times\Zm{2k}\times\Zm2$. There is
  $s\in\Sym(X)^{r+2}$ with $s_0$ and $s_1$ as in \cref{thm:flexible} and $s_i=1$ for every
  $i\in\nset{r+2}$ with $i\ge2$, such that $\card X=8k^2$, $\delta(s)=\dfct(s)/\card X$,
  $\delta(s)=1/(2k^2)$ and $1/(4k)=\sqrt{\delta(s)}/(2\sqrt2)$, and such that for every set $Y$, every
  injective map $\zeta\colon X\to Y$ and all $t_0,\dots,t_{r+1}\in\Sym(Y)$ with $t_it_j=t_jt_i$ for all
  $i,j\in\nset{r+2}$, the number $c$ of pairs $(i,p)\in\nset{r+2}\times X$ with
  $\zeta(s_i(p))\ne t_i(\zeta(p))$ satisfies
  \[
  \frac c{\card X}\ge\frac1{4k},
  \]
  and, if $Y$ is finite, also
  \[
  \frac{c+(r+2)\card{Y\setminus\zeta(X)}}{\card Y}\ge\frac1{4k}.
  \]
\item For every $d\in\N$ with $d\ge2$ and every real number $\theta>1/2$ there is no real number $C$
  such that for every $n\in\N$ with $n\ge1$ and every $s\in\Sym(\nset n)^d$ there are a set $Y$, an
  injective map $\zeta\colon\nset n\to Y$ and $t_0,\dots,t_{d-1}\in\Sym(Y)$ with $t_it_j=t_jt_i$ for
  all $i,j\in\nset d$ and
  \[
  \frac{\card{\{(i,p)\in\nset d\times\nset n : \zeta(s_i(p))\ne t_i(\zeta(p))\}}}n\le
  C\,\delta(s)^{\theta},
  \]
  and none such that the same holds with $Y$ finite and with the numerator increased by
  $d\,\card{Y\setminus\zeta(\nset n)}$.
\item There is a real number $C$ such that for every $n\in\N$ with $n\ge1$ and every
  $s\in\Sym(\nset n)^2$ there is a pairwise commuting $t\in\Sym(\nset n)^2$ with
  \[
  \frac{\card{\{(i,p)\in\nset2\times\nset n : s_i(p)\ne t_i(p)\}}}n\le C\,\delta(s)^{1/2},
  \]
  and there are a finite set $Y$, an injective map $\zeta\colon\nset n\to Y$ and a pairwise commuting
  $t\in\Sym(Y)^2$ for which the quotient of the second assertion of (b) for $d=2$ is at most
  $C\,\delta(s)^{1/2}$.
\end{enumerate}
\end{corollary}

Here $\delta$ is the commutator defect of \cref{def:hamming}(c), and real powers follow the
conventions of \cref{sec:consequences}.

\begin{proof}
(a) Take the tuple $s$ of \cref{thm:flexible}. The set $X$ has $2k\cdot2k\cdot2=8k^2$ points, and
$\delta(s)=\dfct(s)/\card X=4/(8k^2)=1/(2k^2)$ by \cref{lem:normalised-counts}(b), so
$\sqrt{\delta(s)}=1/(\sqrt2\,k)$ and $\sqrt{\delta(s)}/(2\sqrt2)=1/(4k)$. By \cref{thm:flexible},
$c\ge2k$, so $c/\card X\ge2k/(8k^2)=1/(4k)$. Let $Y$ be finite and $h=\card{Y\setminus\zeta(X)}$. As
$\zeta$ is injective, $\card Y=8k^2+h$, and the second inequality reads
$4k\,c+4k(r+2)h\ge8k^2+h$, which holds as $4kc\ge8k^2$ and $4k(r+2)\ge1$.

(b) Suppose that such a $C$ exists, and write $d=r+2$ with $r\in\N$. Since $2\theta-1>0$, there is
$k\in\N$ with $k\ge1$ and $k^{2\theta-1}>4\max(C,0)$. Then, as $1/(2k^2)\le1/k^2$ and $\theta\ge0$,
\[
C\Bigl(\frac1{2k^2}\Bigr)^{\theta}\le\max(C,0)\,k^{-2\theta}
=\frac{\max(C,0)}{k^{2\theta-1}k}<\frac1{4k}.
\]
Let $s$ and $X$ be as in (a) for $k$ and $r$, let $n=8k^2=\card X$, and transport $s$ along a
bijection $\beta\colon X\to\nset n$ to $s'=(\beta s_i\beta^{-1})_i$, so that $\delta(s')=\delta(s)$ by
\cref{lem:hamming}(b). The assumption gives $Y$, $\zeta$ and $t$ for $s'$. The map $\zeta\beta$ is
injective, and $\zeta(s'_i(\beta(p)))\ne t_i(\zeta(\beta(p)))$ if and only if
$\zeta\beta(s_i(p))\ne t_i(\zeta\beta(p))$, so the count for $s'$ and $\zeta$ equals the count $c$ for
$s$ and $\zeta\beta$. By (a),
\[
\frac1{4k}\le\frac cn\le C\,\delta(s)^{\theta}=C\Bigl(\frac1{2k^2}\Bigr)^{\theta}<\frac1{4k},
\]
a contradiction. A number $C$ as in the second assertion would satisfy the first, as a finite set is
a set and the numerator only decreases when $d\,\card{Y\setminus\zeta(\nset n)}$ is dropped.

(c) Let $C_0$ be given by \cref{cor:abelian-normalised}(b) for $m=2$ and $l=0$, and $C=\sqrt{C_0}$.
For $s\in\Sym(\nset n)^2$ with $n\ge1$ it gives $t$ with $\Rel_q(t)$, so that $t$ is pairwise
commuting by \cref{lem:relators-zero}, and $d_H(s,t)^2\le C_0\,\delta_q(s)=C_0\,\delta(s)$, as the sum
over $\nset0$ in \cref{def:abelian-defect}(a) is $0$. By \cref{lem:normalised-counts}(a) the left-hand
side of (c) is $d_H(s,t)$, which is at most $\sqrt{C_0\,\delta(s)}=C\,\delta(s)^{1/2}$. For $Y=\nset n$, the identity map
$\zeta$ and this $t$, the set $Y\setminus\zeta(\nset n)$ is empty and the quotient of (b) is this
left-hand side.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item What is the least possible growth in $d$ of the constant $C$ in \cref{thm:main}(a)?
\item This question concerns the model in which points may be added, recalled in
\cref{sec:intro-earlier} \cite[Section~6, p.~45]{BeckerMosheiff2021}. Let $d\ge3$. Is there a real number $\theta>1/d$ and a
constant $C$ such that for every $n\ge1$ and every $s\in\Sym(\nset n)^d$ there are a finite set $Y$, an
injective map $\zeta\colon\nset n\to Y$ and pairwise commuting $t_0,\dots,t_{d-1}\in\Sym(Y)$ with
\[
\frac{\card{\{(i,p)\in\nset d\times\nset n : \zeta(s_i(p))\ne t_i(\zeta(p))\}}+d\,\card{Y\setminus\zeta(\nset n)}}{n}
\le C\,\delta(s)^{\theta}?
\]
By \cref{cor:flexible}(b), every such $\theta$ is at most $1/2$, and the question concerns the
exponents $\theta$ with $1/d<\theta\le1/2$.
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:main} they are declarations of batch \texttt{B0041} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0012/lean} of \cite{li2026math}; for the numbered statements of
\cref{sec:consequences} they are declarations of that Lake project and, in the row of \cref{lem:comm-relators}, also declarations of Mathlib, where a path such as \path{Mathlib/GroupTheory/Commutator/Basic.lean} denotes that file of Mathlib at the commit \texttt{fc4f59e5} recorded in \path{papers/P0012/lean/lake-manifest.json}; for \cref{thm:abelian,thm:flexible}
they are declarations of batch \texttt{B0065} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revB}{8}} and of the Lake project \texttt{papers/P0012/lean-abelian} of \cite{li2026math};
for \cref{lem:relators-zero}, for the numbered statements of \cref{sec:abelian-stability} and for
\cref{cor:flexible} they are declarations of that Lake project; for \cref{def:relators} and the other
numbered statements of \cref{sec:abelian,sec:flexible} they are declarations of batch \texttt{B0065}; for all
other numbered statements they are declarations of batch \texttt{B0041}. A path such as
\texttt{B0041/Statements/Main.lean} denotes the file \texttt{batches/B0041/B0041/Statements/Main.lean}
of \cite{clarelab2026math} at commit \texttt{\rev}, the commit of the tag \texttt{B0041}, and the
names in it are relative to the namespace \texttt{B0041}. A path such as \texttt{B0065/Upper/Rank.lean}
denotes the file \texttt{batches/B0065/B0065/Upper/Rank.lean} of \cite{clarelab2026math} at commit
\texttt{\revB}, the commit of the tag \texttt{B0065}, and the names in it are relative to the namespace
\texttt{B0065}; the batch \texttt{B0065} contains, in its directory \texttt{batches/B0065/B0041}, unchanged
copies of those files of batch \texttt{B0041}, as it stands at commit \texttt{\StrLeft{\revB}{8}}, on
which its proofs depend; at that commit some files and declarations of batch \texttt{B0041} bear
other names than at commit \texttt{\StrLeft{\rev}{8}}. References to declarations of batch
\texttt{B0065} in the table concern its directory \texttt{batches/B0065/B0065}, and the copies of
files of batch \texttt{B0041} that it imports are not listed separately. The paths \texttt{P0012/Theorems.lean}
and \texttt{P0012/Stability.lean} denote the files \path{papers/P0012/lean/P0012/Theorems.lean} and
\path{papers/P0012/lean/P0012/Stability.lean} of \cite{li2026math}, and the names in them are
relative to the namespace \texttt{P0012}. The paths \texttt{P0012Abelian/Theorems.lean},
\texttt{P0012Abelian/Stability.lean} and \texttt{P0012Abelian/Additions.lean} denote the files
\path{papers/P0012/lean-abelian/P0012Abelian/Theorems.lean},
\path{papers/P0012/lean-abelian/P0012Abelian/Stability.lean} and
\path{papers/P0012/lean-abelian/P0012Abelian/Additions.lean} of \cite{li2026math}, and the names in them are
relative to the namespace \texttt{P0012Abelian}. The module \texttt{P0012/Stability.lean} defines the
normalised distances and the quantities of Becker and Mosheiff of \cref{sec:consequences} and
proves the numbered statements of \cref{sec:consequences}. The module \texttt{P0012Abelian/Stability.lean}
defines the same quantities again, as its Lake project imports only batch \texttt{B0065}, defines those of
\cref{def:abelian-defect}, and proves the numbered statements of \cref{sec:abelian-stability} and
\cref{cor:flexible}, the latter together with \texttt{P0012Abelian/Additions.lean}.

\input{leanmap}

\end{document}